\documentclass[11pt,a4paper]{article}
\ifdefined\pdfcompresslevel\pdfcompresslevel=9\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=3\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage{fancyhdr,xcolor,enumitem,longtable}
\definecolor{ink}{HTML}{000000}
\definecolor{accent}{HTML}{000000}
\definecolor{quiet}{HTML}{222222}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,hidelinks,pdfhighlight=/N,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Deterministic Quadratic-Time Sorting of X+Y with Pair-Sum and Gap Comparisons},
pdfauthor={Mingxuan Yin},
pdfsubject={Deterministic sorting of indexed sums on a word RAM with two
comparison oracles},
pdfkeywords={X+Y sorting, deterministic algorithms, word RAM, comparison oracles}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\runningpart}{Contents}
\setlist[enumerate]{leftmargin=2.0em,itemsep=0.22em,topsep=0.4em,parsep=0pt}
\makeatletter
\renewcommand{\l@section}[2]{\addpenalty{\@secpenalty}\vskip .64em plus .06em\relax\begingroup\@dottedtocline{1}{0pt}{2.3em}{#1}{#2}\endgroup}
\renewcommand{\l@part}[2]{\ifnum\c@tocdepth >-2\relax
  \addpenalty{-\@highpenalty}\addvspace{1.15em plus .2em}
  \begingroup\bfseries\color{ink}\@dottedtocline{0}{0em}{2.3em}{#1}{#2}\endgroup
  \nobreak\fi}
\makeatother
\newcommand{\one}{\mathsf{C}_{1}}
\newcommand{\two}{\mathsf{C}_{2}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\eps}{\varepsilon}

\title{\bfseries Deterministic Quadratic-Time Sorting of \(X+Y\)\\
with Pair-Sum and Gap Comparisons}
\author{Mingxuan Yin\\[.25em]
\normalsize Southern University of Science and Technology (SUSTech)}
\date{}
\begin{document}
\pdfbookmark[0]{Deterministic Quadratic-Time Sorting of X+Y with Pair-Sum and Gap Comparisons}{titlepage}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Given two lists of \(n\) arbitrary real numbers, we seek to order all
\(n^2\) indexed pairs by their sums, breaking ties in lexicographic
index order. We propose a deterministic algorithm with worst-case
running time \(O(n^2)\). The bound includes preprocessing and the cost
of writing the output.

We first order the pairs in each of several Cartesian products into
ordered groups of polylogarithmic size. Comparisons across consecutive
groups determine which predictions to correct. To order the remaining
groups we use several predictions for each pair. Each comparison during
insertion identifies a gap between two pair sums. We locate this gap
among previously recorded gaps, or return a suitable upper bound,
using only comparisons. We give a deterministic procedure for
answering these requests as the lists change.

The algorithm uses a word RAM with \(\Theta(\log n)\)-bit words.
It can compare two original pair sums and compare two differences
of such sums. These are the only operations on the real inputs.
The integer predictions can have \((\log n)^{O(1)}\) bits.
We charge for the words used to compute and process them.
\end{abstract}

\section*{Overview of the results}
\renewcommand{\arraystretch}{1.18}
\noindent%
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Construction & Worst-case time & Statement\\
\midrule
Indexed order of all sums & \(\Theta(n^2)\) & Theorem~\ref{thm:main}\\
Ordered groups in each product & \(O(n^2)\) in total & Proposition~\ref{prop:panel}\\
Locating differences & \(O(n^2)\) per wave & Proposition~\ref{prop:gaps}\\
Sorting small groups & \(O(n^2)\) per wave & Proposition~\ref{prop:tiny}\\
\bottomrule
\end{tabular*}\par
\renewcommand{\arraystretch}{1}\par\medskip

\noindent
Section~\ref{sec:model} specifies the comparisons and word operations.
Part~I constructs the ordered groups. Part~II sorts the small groups
and merges the products in a constant number of waves.
Section~\ref{sec:K} accounts for all input operations and costs.
\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage
\renewcommand{\runningpart}{Preliminaries}
\bookmarksetup{startatroot}
\section{The problem and the model}\label{sec:intro}
Let \(X=(x_1,\ldots,x_n)\) and \(Y=(y_1,\ldots,y_n)\) be lists
of arbitrary real numbers. A label \(e=(i,j)\) has sum
\(s_e=x_i+y_j\). Put \(N=n^2\). We return the permutation of all
\(N\) labels in lexicographic order of
\[
                     (s_e,i,j).
\]
The output has \(N\) entries even when the sums all coincide.
Writing them takes \(\Omega(N)\) time.

\subsection{Comparisons and words}\label{sec:model}
For any original labels \(e,f,g,h\) the two comparisons return
\[
 \one(e,f)=\sgn(s_e-s_f),\qquad
 \two(e,f,g,h)=\sgn\bigl((s_e-s_f)-(s_g-s_h)\bigr).
\]
The arguments are specified by their indices, which may repeat.
Each call costs one unit. In particular, to compare two differences
of \(X\)-coordinates, use the same \(Y\)-coordinate in all four
labels. One obtains the corresponding test on the other axis in
the same way. The numerical value of a sum or difference is never
returned.

A word has \(\Theta(\log n)\) bits with a sufficiently large
constant factor. We use integer arithmetic including multiplication
and division, shifts, Boolean operations, comparisons and indirect
addressing. We charge for initializing the entries used and for
constructing lookup tables. A longer integer occupies an array of
words. Operations on such an array are charged for their full work.
The algorithm uses no random bits.

\begin{theorem}[Deterministic quadratic-time sorting]\label{thm:main}
For arbitrary real lists \(X,Y\) of length \(n\), the construction
returns the entire indexed order in worst-case \(\Theta(n^2)\) time
and \(O(n^2)\) words of space in the model of Section~\ref{sec:model}.
\end{theorem}

\paragraph{Information in the second comparison.}
For \(X=(0,2)\) and \(Y=(0,b)\), all \(b>2\) give the same order of
the four labels. The first two consecutive gaps are \(2\) and \(b-2\).
Their order changes as \(b\) passes through \(4\). The second oracle
can detect this change. Our algorithm uses that information to order
records from earlier comparisons and to check proposed locations in
lists of thresholds. It cannot call an oracle on a multiple of a gap
or obtain its numerical size. The example distinguishes the two sources
of information. It gives no time lower bound for a different algorithm.

\subsection{Previous work}
Fredman~\cite{fredman} proved a quadratic comparison bound.
Lambert~\cite{lambert} gave a construction using a quadratic number
of comparisons. Kane, Lovett and Moran~\cite[Theorem 1.2]{klm}
proved a near-linear decision-tree bound with comparisons of the two
types above. For the distinction between comparisons and total time see
also Problem~41 of the Open Problems Project~\cite{topp}.

Recent preprints address total time under several sets of operations.
Zamir~\cite{zamir} gives an expected \(O(N\log\log n)\) bound and
Okechukwu~\cite{oke} proposes an expected \(O(N)\) bound, both with
comparisons involving a bounded number of terms.
Chen and Yin~\cite{cy} propose randomized and deterministic quadratic
bounds on an additive real RAM, where a register operation may add
packed integers of polynomial bit length. We adapt the partial coloring
and integer-prefix methods of that work in
Sections~\ref{sec:D1}--\ref{sec:D4}. Here a long integer
is an array of words, and processing the array is charged.
Korogi's deterministic real RAM draft~\cite{korogi-real} uses exact
field operations. His randomized draft~\cite[Theorem 1.1 and Appendix A]{korogi-two}
gives an expected quadratic-time algorithm using the same two comparison types.
His later draft~\cite{korogi-pair} proposes expected quadratic time with
pair-sum comparisons alone.

We adapt the branching, graph-maintenance, repair,
and approximate-equality arguments of
Korogi~\cite[\S\S7--8, 10--14]{korogi-pair}.
Our main additions include deterministic sampling for changing
histories, learning with unobserved cutoffs, and the analysis
of adaptive gap queries.

\subsection{Reduction to three propositions}\label{sec:reduction}
The following three propositions isolate the interfaces between the
parts of the proof. The dependence of the small positive exponents on
one another is specified in Section~\ref{sec:J5}. Throughout,
\(w=\lceil\log_2(4n)\rceil\). A \emph{site} is an input position on
one of the two axes. A label uses two sites. A \emph{task} is a finite
list of labels to be ordered independently of other lists.

\begin{proposition}[Ordering within panels]\label{prop:panel}
Use the panel assignment of Section~\ref{sec:E1}. In \(O(N)\) total time, the
procedure of Section~\ref{sec:B5} produces a correction list and a sequence of
groups in each panel. The correction list costs \(O(N)\) to sort.
Every retained group has size at most \(w^G\) for a fixed \(G\).
In the true order all members of one group precede all members of the
next. No internal ordering is required at this stage.
\end{proposition}

\begin{proposition}[Finding gap positions]\label{prop:gaps}
For the synchronized batches of Section~\ref{sec:E2} and Section~\ref{sec:H2}, a request
with positive gap \(d\) and a sorted list of offered thresholds receives
either its exact position, including equality, or a threshold \(s\ge d\).
For a fixed \(a>0\), at most \(O(N/w^a)\) requests receiving an upper
threshold have \(s>5d\). Total work in one wave is \(O(N)\).
\end{proposition}

\begin{proposition}[Ordering small tasks]\label{prop:tiny}
There is a fixed \(\lambda>0\) such that a wave of disjoint tasks
of size at most \(g=\lfloor w^\lambda\rfloor\), with the parent colors
of Section~\ref{sec:E1}, can be sorted exactly in \(O(N)\) total time.
The algorithm may choose the order in which the tasks are processed.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the propositions]
Apply Proposition~\ref{prop:panel}. In each panel, sort the unresolved
groups and concatenate them. Section~\ref{sec:E1} reduces this step
to a constant number of waves of Proposition~\ref{prop:tiny}.
For the merge across panels, construct the independent rank groups
of Section~\ref{sec:E1}. Restrict each panel list stably to each such group.
At most \(k^2\) sorted lists remain per group, where \(k\) is the
number of blocks on one axis. Taking every
\(\lceil k^2+w^2\rceil\)-th label of each list reduces the merge
to a second collection of tasks of size polynomial in \(w\).
Section~\ref{sec:E1} bounds the cost of all sample merges and shows
that the tasks again require only constantly many waves.
Proposition~\ref{prop:tiny} uses Proposition~\ref{prop:gaps}
during checked insertion. All final lists, including the correction
lists, are ordered by actual comparisons. Merge them as described in
Section~\ref{sec:E1}. A label set aside at any step leaves the active list and
returns exactly once in a correction merge. Thus the result is the
required permutation, including labels with equal sums. All tables
are constructed within the time bound, so the number of words used
is also \(O(N)\).
\end{proof}

\subsection{Conventions and order of construction}\label{sec:notation}
Use \(\eps i\) and \(\eps^2j\) as analytical perturbations of
\(x_i\) and \(y_j\). For a finite instance a sufficiently small
positive \(\eps\) realizes all the required signs simultaneously.
The implementation resolves a zero sign by the corresponding signed
index differences. Two differences may still be equal. If \(e\)
is represented by the vector of its two incidences, the row \(h=e-f\)
has four signed occurrences. We orient it by the perturbed order.
In the proofs \(x\) may denote the full vector of \(2n\) perturbed
coordinates, so \(hx>0\) is the gap of the oriented row. We use this
notation also when the proof rescales all coordinates by one positive
factor. The machine stores only labels and signs.

Throughout, \(\poly(w)\) means a polynomial with fixed exponents, which
may change between uses. An \(n^{2-c}\poly(w)\) term for any fixed
\(c>0\) absorbs every fixed logarithmic power, whereas an operation
charged to all \(N\) records has no such allowance. Tables with
\(2^{o(w)}\) entries and polynomial work in \(w\) per entry are built
explicitly. Numerically specified powers can be rounded to comparable
powers of two, with strict thresholds rounded outward as specified.
One fixed initial range of \(n\) can use ordinary comparison sorting.
The constants in this asymptotic construction are very large.

\paragraph{Terminology.}
A \emph{posting} is a fixed set of coefficients used for a batch of
predictions. A \emph{report} identifies a failed check. A \emph{packet}
is a collection of reports used for one update. A \emph{date} is a
block of work sharing one calibration of the earlier reports. A
\emph{marker} is the indicator of a set of sites. A \emph{chart} is
the representation of the input, up to controlled error, at one
threshold in Section~\ref{sec:B1}. Letters used as local parameters are
defined in their respective sections.

\paragraph{Order of the computation.}
First assign the Cartesian products, called panels, to dates as in
Section~\ref{sec:E1.1}. At the beginning of a date use the admitted
comparisons from earlier dates to prepare the data of
Section~\ref{sec:B1}. In each batch of this date fix an additive
integer score, apply the procedure of
Sections~\ref{sec:D2}--\ref{sec:D4} to each whole panel and check
the boundaries of consecutive groups. The failed checks in this
batch affect only subsequent predictions. The list used to prepare
the next date is reduced at the end of the present date.

Sort the remaining groups within the panels. After this first set
of calls, restrict the panel lists to the independent rank groups of
Section~\ref{sec:E1.2}. The sample merge in Section~\ref{sec:E1.3}
gives a second set of calls. In either case a wave consists of disjoint
tasks with the same upper bound on their sizes. New states may be
used for each wave.

Within a wave, Section~\ref{sec:E2} assigns whole tasks to phases
and epochs. At an epoch boundary construct the lists for comparisons
already seen. During a batch advance the insertions in the active
tasks together. For each check, compare the proposed neighbors in
the true order. A failed check can stop the task and supply a report.
Sort such a task directly. Section~\ref{sec:H3} bounds the work of
the reports and of these direct sorts. Finish by merging the sorted
corrections with the retained lists.

\paragraph{Order of the proofs.}
Two arguments are used before their proofs. The matrix approximation
in Section~\ref{sec:D1} uses only its listed integer or dyadic data.
The relation bound of Sections~\ref{sec:F1}--\ref{sec:F2} uses the
counting argument of Section~\ref{sec:A7}, the interpolation in
Section~\ref{sec:B3} and the branching estimate of
Section~\ref{sec:C1.2}. None of these requires the calibration
conclusion. The relation bound in turn provides the bit estimates
in Sections~\ref{sec:C5} and~\ref{sec:G1}. Its proof is applied to
the sequence that a run generates. The algorithm receives no part
of a future sequence.

\clearpage
\renewcommand{\runningpart}{Part I \enspace Ordering Cartesian products}
\part{Ordering the Cartesian products}\label{part:panels}

\section{Learning bounded local variables and free potentials}\label{sec:A}

This section proves the update bound used in both sorting procedures. Write
\(w=\lceil \log_{2}(4n)\rceil\), \(N=n^{2}\), \(P\) for an arbitrary fixed
polynomial in \(w\), which may change. A cost \(n^{1+o(1)} P\) means word
operations with all long bit costs included. Statements here have no
real-number operations.

\subsection{Variables and reports}\label{sec:A1}

There are global variables \(y\) of dimension \(\le P\), including scale
coordinates \(\sigma_l\). The admissible global region includes known linear
restrictions such as \(1\le \sigma_l\le 2^B\) and ordering, with \(B\le P\),
and all of \(y\) is in a given box of this height. The constant scale 1 is
allowed. The remaining variables are \(z_i\) in balls of radii \(K_i
\sigma_{l(i)}\sqrt{(q_i)}\), and prices \(p_v\) in \([-2^B,2^B]\) with an
optional origin \(p_0=0\). There are \(\le P\) balls, \(\sum q_i\le q\) and
\(\le q\) coordinates of each type altogether, \(n\le q\le nP\), \(1\le
K_i\le K\le P\). The \(q_i\) specify radius weights, not necessarily
dimensions. Signs and scales may of course be absent. Every report at a
posting specifies a violated inequality
\[
F_h=a_h y+c_h+\sum_i b_{hi}z_i+p_{j(h)}-p_{k(h)}>0.
\]
We call \(F_h\le 0\) a violation. Terms have \(\le B\)-bit dyadic
descriptions, by further increasing \(B\) if necessary. The following
conditions hold.
\begin{itemize}
\item Updates consist of between \(q/P\) and \(O(q)\) such reports and form
a matching on nonzero price vertices, ignoring a canceled difference.
\item Each row has a positive dyadic multiplier \(G_h\) depending on the row
type, of absolute size between \(2^{-B}\) and \(2^B\). The target
inequalities have extra margin \(F_h\ge 128 \sigma_{l(h)}/G_h\). At a center
\(y\) pick a power of two \(\gamma_h\) in
\([G_h/\sigma_{l(h)},2G_h/\sigma_{l(h)}]\). The matrix of coefficients of
normalized locals \(u_i=z_i/\sigma_{l(i)}\) in \(f_h=\gamma_h F_h\) has norm
\(\le P\) for each packet. This suffices even if \(\sigma_l\) vary greatly.
Matrix-vector and transpose operations per packet, including on global
coefficients, are available in \(nP\) time.
\item The set of global targets, with existential locals and prices
achieving the above margins on all valid reports in one run, contains a ball
of radius \(2^{-B}\). It suffices that this holds at any prefix of valid
updates. Increase \(B\) to allow the stated ball and the full
small-description conditions at once. The algorithm need not be told which
updates are valid and may cap all operations on invalid sequences.

\end{itemize}
\begin{lemma}[Learning with changing prices]\label{lem:learning}
Under the preceding assumptions a deterministic posting rule makes fewer
than \(P'\) qualifying updates on any valid sequence, for a fixed polynomial
\(P'\) depending only on the preceding bounds. It uses \(n^{1+o(1)} P'\)
word operations per posting or copied state up to increasing \(P'\), and
posts coordinates on dyadic grids of polynomial bit length.
\end{lemma}
In particular choosing an arbitrarily large polynomial number of finer trial
times \emph{after} \(P'\) does not change the bound. An empty time uses the
current posting and does not advance the rule. An all-valid impossible
one-row duty may be used in a history with invalid tags, as the guarantee
then makes no assertion.

\subsection{Fixed center}\label{sec:A2}

Use a central-cut ellipsoid for \(y\). At a candidate enforce the global box
and known restrictions by ordinary central cuts first. Keep \(y\) and
\(\gamma\) fixed for \(L\ge 4\) updates, \(L\) a power of four chosen later.
Put \(R=\sqrt{L}\), \(\mu=1/(1024L)\), \(\varepsilon=L^{-4}\). Write \(C\)
for the product of the normalized balls and the price box. Let \(H\) be
continuous and linear between successive powers of two \(\ge 1\), where
\(H(2^j)=j\). For \(x\le 1\) set \(H(x)=x-1\). Let \(\phi\) be the linear
interpolation of \(x^{2}/(256R)\) at steps \(1/L\) on \([-R,R]\), with the
extreme intervals extrapolated on either side. Its slopes have magnitude at
most \(1/128\).

Post \(u=p=0\) at first. Old successful occurrences \(h\) carry a power
\(\lambda_h\ge 1/2\) and a slope \(d_h\). At update \(t\), write
\((u^t,p^t)\) for the old posting and use the following concave objective,
omitting a proximal term for prices,
\[
\sum_{\mathrm{new}} H(f_h)- \sum_{\mathrm{old}}[\phi(f_h/\lambda_h)-d_h
f_h/\lambda_h+\mu|f_h/\lambda_h|]-(R/2)\|u-u^t\|^2.
\]
Each occurrence is distinct. On return \((u',p')=(u^{t+1},p^{t+1})\) take
supporting lines for \(H\), \(\phi\) and absolute value, denoting their
slopes \(k_h\), \(d'_h\) and \(s_h\) respectively. These are global affine
upper or lower supports as appropriate, possibly with nonzero gaps at the
returned point. Let \(e_h,e'_h,e''_h\) be the nonnegative gaps there. We
ensure
\[
\begin{gathered}
\sum_{\mathrm{new}} e_h+\sum_{\mathrm{old}}(e'_h+\mu e''_h)\le\varepsilon q, \\
 \sum_{h}g_h(f_h(y,u,p)-f_h(y,u',p'))\le R\langle
u'-u^t,u-u'\rangle+\varepsilon q \qquad((u,p)\in C),
\end{gathered}
\]
where \(g=k\) on new rows and \(g=(d-d'-\mu s)/\lambda\) on old rows, and
the \(f\) notation uses normalized locals. Slopes may be averages. The
objective is never evaluated on true hidden input numbers.

Store new rows precisely when \(x=f_h(y,u',p')\ge 1/2\) and \(e\le 1/10\).
On such a birth put \(\lambda=2^{\lfloor \log_{2} x\rfloor}\) and use an
exact slope of \(\phi\) at \(x/\lambda\). For all old rows replace \(d\) by
\(d'\) for the next update. The slopes satisfy
\[
0\le k\le1,\quad k x\le 2+2e,\quad k\lambda\ge1/8\ \text{on success},\quad
k\ge.8\ \text{if}x<1/2,\ e\le.1.
\]
For the second inequality compare the support at \(x/2\) for \(x>0\). For
the third compare at \(2x\), since \(H(2x)-H(x)\ge 1/2\). For the fourth
compare at 1. The use of piecewise \(H\) is restricted to the known bounded
range, extended far enough for these checks.

\subsection{The separating functional}\label{sec:A3}

Let \(A_h\) be the sum of all \(g\) on this occurrence from birth through
the phase. Then \(A_h\ge 0\) even on invalid inputs. In fact at success the
old \(d\) terms telescope and \(\mu L\le 1/1024\), so \(A_h\ge
1/(16\lambda_h)\). Let \(m\) count all reports and
\[
S(y)=\sup_{(u,p)\in C}\sum_h A_h f_h(y,u,p).
\]
Define \(D_d(x,t)=\phi(x)-\phi(t)-d(x-t)\). For an old row, \(t\) and \(v\)
its before and after normalized responses \(f_h/\lambda_h\), we have exactly
\[
(d-d')v= D_d(0,t)-D_{d'}(0,v)-D_d(v,t).
\]
Also \(sv\ge|v|-e''\). Summing the stationarity inequality against a fixed
point of \(C\) and taking its supremum gives
\begin{equation}
\begin{aligned}&
S(y)+ \sum_{\mathrm{old}} D_d(v,t)+(R/2)\sum \|\Delta u\|^2+\mu\sum_{\mathrm{old}}|v| \\
&\qquad \le 3m+O(qRK^2+L\varepsilon q).
\end{aligned}
\label{eq:A.1}
\end{equation}
Here a stored \(D(0,t)\) at birth costs at most one, the last \(D\) is
\(\ge-e'\), and the sum of new contributions uses \(kx\le 2+2e\). The
proximal terms telescope by the squared distance identity, using \(\sum
K_i^{2}q_i\le K^{2}q\).

Regard the same \(A_h\) and \(\gamma_h\) as fixed at any candidate
\(y^{*}\). There is an affine function of \(y^{*}\) equal to the
corresponding supremum over its own balls and box. In fact take the fixed
coefficient vector of each raw \(z_i\), multiply its Euclidean norm by
\(K_i\sqrt{(q_i)}\sigma_{l(i)}^*\), and add the support of the price box and
the global terms. Use dyadic \emph{upper} approximations to these fixed
norms so the error on the whole global box is \(\le 1\) (or \(2^{-P}\) if
needed). All feasible targets must have this affine upper bound at least
\[
\sum_h 128 A_h\gamma_h\sigma_{l(h)}^*/G_h.
\]
If this inequality strictly fails at \(y\) we have a central cut, including
an infeasibility certificate if the normal is zero. Otherwise \(S(y)\ge
128\sum A_h-1\), with additive error absorbed below. Thus the argument
compares to targets with unrelated scales. No normalized copy of a different
target was put in the current balls.

\subsection{A phase without a cut}\label{sec:A4}

Put \(M=m+qRK^{2}\). In \eqref{eq:A.1} every negative \(D\) for an old step
costs at most its preceding \(e'\), so their total loss is \(O(\varepsilon
qL)\). Among failed births with \(e\le.1\) we have \(A_h\ge.8\). Hence the
failures number at most \(m/10+O(qRK^{2})\). The remaining consequences are
\[
\sum\|\Delta u\|^2=O(M/R),\quad \sum_{\mathrm{old}}|v|=O(LM),\quad
\sum_{\mathrm{old}}\min(1,|v-t|^2)=O(RM).
\]
For the third estimate the old pairs with either argument outside \([-R,R]\)
are \(O(LM/R)\), as birth ratios are \(<2\). On the interval compare the
approximate support to \(\phi\) at the midpoint. The linear interpolation
differs from the quadratic by \(O(1/(RL^{2}))\), so \(D_d(v,t)\ge
c(v-t)^{2}/R-O(1/(RL^{2})+e'_{\mathrm{prev}})\). The number of old
incidences is \(O(q L^{2})\).

Write \(\beta_h\) for the normalized local row. Discard successes where
\(|\beta_h \Delta u|\ge \lambda_h/2\). Their number is \(O(P^{2}M/R)\) by
the packet operator bound and \(\lambda \ge 1/2\). On all remaining
successes,
\[
|\Delta p_j-\Delta p_k|\ge\lambda_h/(2\gamma_h)
\]
since the original posting failed. These prices cannot cancel. Color the
occurrence by its dyadic scale \(b=\lambda_h/(2\gamma_h)\), with
\(O(B+\log(qK)+\log P)\) colors since posted values lie in the fixed domain.
For each time \(t\) and color \(b\) let \(E_{tb}\) be the sum on earlier
retained successes of this color of \(\min(1,|(\Delta p_j-\Delta
p_k)/b|^{2})\). Then \(\sum E_{tb}\le O((1+P^{2})RM)\), since each previous
packet has operator norm at most \(P\) and \(\sum_t L\Vert \Delta
u\Vert^{2}=O(RM)\). Constants denoted \(P\) in this paragraph are fixed
independently of \(L\).

Here is the charging argument. For one color use \(2q\) vertices including
\(q\) dummy copies of the origin to give a matching each time. Starting at
the identity, left multiply by \((1-a)I+aK_t\) where \(K_t\) swaps today's
pairs and \(a\le 1/2\). Let \(U\) denote the product before today's update.
With \(\Delta p/b\) as the current real function on vertices, the expected
truncated squared difference across a uniform transition \((i,j)\) of \(U\)
is \(O(aE_{tb}/q)\). To check this, embed \(x\) as \((\cos(tx),\sin(tx))\)
in \(L^{2}\) of a standard Gaussian \(t\), giving squared distance
\(2(1-\exp(-(x-y)^2/2))\). For any symmetric positive contractions \(B_i\),
setting \(v_i=B_i v_{i-1}\) gives
\[
\langle v_0,v_0-v_s\rangle \le\sqrt{\sum_i\langle v_0,(I-B_i)v_0\rangle}
\sqrt{\sum_i\langle v_{i-1},(I-B_i)v_{i-1}\rangle}.
\]
The second sum is at most \(\Vert v_0\Vert^{2}-\Vert v_s\Vert^{2}\), at most
twice the left side. This proves the transition claim using double
stochasticity. Thus all but \(O(aE_{tb})\) rows of \(U\) put mass \(\ge
3/4\) within \(1/4\) of their own current value. At any new pair with both
rows good their variation distance is \(\ge 1/2\). Strict concavity of
entropy, quantitatively by Pinsker applied to each row and its mixture,
gives \(\Omega(a)\) gain per such pair, all others giving nonnegative total
gain. Total row entropies are at most \(2q \log(2q)\). Summing colors and
taking \(a=c/((1+P^{2})R)\) for a sufficiently small absolute \(c\) yields
\[
m\le q\sqrt L\cdot\operatorname{poly}(B,K,P,\log(2q)).
\]
Indeed the term \(O(a\sum E_{tb})\) is absorbed, as is \(O(P^{2}M/R)\) for
\(R\) sufficiently large. Choose \(L\) as a large fixed polynomial so this
is less than \(L\) times the minimum packet size. Every full phase then
gives a cut.

\subsection{Implementation with finite precision}\label{sec:A5}

For a fixed normalized \(u\) maximize the unpenalized concave expression
exactly over prices. Equivalently minimize a sum of convex piecewise affine
functions of \(p_j-p_i\) on the box. Each is an affine function plus terms
\(c(p_j-p_i-a)_+\) with \(c\ge 0\). Use an arc from \(i\) to \(j\) of
capacity \(c\) and cost \(a\). An affine slope is fixed flow on an arc
(reverse for negative slope), and the price box is given by hard constraints
\(p_j-p_i\le a\) with both directions to the origin. The primal potential
for a minimum cost circulation minimizes this expression, by maximizing each
affine form with its hinge flow in \([0,c]\) and enforcing flow balance.
More explicitly, optimal residual potentials have \(p_j-p_i\le a\) on
unsaturated arcs and \(\ge a\) on positive arcs. Thus hinge flows are
legitimate subgradients, and the hard arc terms give price stationarity
against every point in the box. Fixed flows always provide the prescribed
slope. For different constituent functions sharing a price gap keep their
own arcs. Terms whose prices cancel can be evaluated directly. Shift
potentials to \(p_0=0\).

Scale all flows and costs independently by common powers of two. Use van den
Brand et al., \cite{mcf}, Theorem 1.1, which gives an exact deterministic
integral minimum-cost flow in time \(m_0^{1+o(1)} \log(2U) \log(2C)\) for
integral demands and capacities bounded by \(U\) and integral costs bounded
by \(C\), with \(m_0\) the graph size including isolated vertices. Their
computational model at the end of \S{}2 uses fixed-point words of
polynomially many bits in the logarithm of the input length. Each such
operation can be simulated at \(\poly(w)\) cost, absorbed here since \(m_0=n
\poly(w)\) or smaller. The long parameters have \(\log(2U),\log(2C)\le
\poly(w)\). Fixed flows may be replaced by induced vertex demands. Hard arcs
may be capped at one plus the sum of finite capacities and fixed flow
magnitudes. The box arcs allow a feasible routing. In any optimal
circulation after restoring the fixed flows, cycles using only hard arcs are
impossible because their costs are positive. All other cycles in a flow
decomposition have total flow no greater than the finite total. Thus hard
arcs are unsaturated.

Recover residual potentials with one additional call of the same theorem.
The residual, excluding fixed arcs, has no negative cycle. Add a source with
zero-cost arcs to all vertices and send one unit to each, using capacity
greater than the number of vertices on every residual and source arc,
keeping the residual costs only. The optimum is the sum of source shortest
distances, since shortest paths realize it and the distances give a lower
bound. Every positive-flow arc is tight for these distances by the
nonnegative reduced costs. All vertices are reachable by positive-flow arcs
by conservation, so traversing them recovers every distance. These integral
distances are feasible potentials for the original residual, of polynomial
bit length in \(w\). Translate to the prescribed origin and undo the
scaling. This proves the needed exact price stationarity with \(n^{1+o(1)}
\poly(w)\) word operations.

At a fixed \(u\) the returned slopes for the original maximization satisfy
exact price stationarity. Average over a power-of-two number \(I\) of trials
of projected subgradient ascent in the normalized \(u\)-balls. The trial
vector is the summed local linear slope minus \(R(u_a-u^t)\). Its norm is
bounded by \(D\sqrt{q}\), \(D=O(PL+RK)\), by the packet norm and bounded
slopes. Step size within a factor of two of \(K/(D\sqrt{I})\) gives, for
every feasible \(u\), average inner product of this vector with \(u-u_a\) at
most \(O(KDq/\sqrt{I})\), by the squared distance recurrence. Choose \(I\)
polynomially large to make this less than \(\varepsilon q/8\) and round
within Euclidean error \(\le \varepsilon K\sqrt{q}/(100 I(1+K+D)^2)\) per
step or smaller, retaining feasibility by inward rounding. This still gives
\(\le \varepsilon q/4\). Projection onto each ball uses bisection on squared
norms to polynomial accuracy. Add exact price stationarity and average. At
the mean posting \((u',p')\) the resulting inequality against that mean
bounds the sum of the gaps of the averaged support lines, plus \(R\) times
the variance of the trial locals. This follows by concavity of the objective
at the mean separately for each term. Against a general \((u,p)\), expand
the differences around the mean, subtract this nonnegative contribution, and
obtain the two inequalities of Section~\ref{sec:A2}. The issue of possibly
huge price components never requires a small step in price space.

The breakpoints occur on dyadic grids. Slopes of \(H\) and \(\phi\),
\(\mu\), \(\gamma\) and \(\lambda\) and their needed reciprocal powers have
polynomial bit bounds. Active price flows and shifted costs may be taken on
common dyadic grids. Slopes for the constituent absolute and \(\phi\) terms
are recovered by undoing the multiplier in their respective hinge, always a
signed power of two. The averaged lines retain polynomial bit lengths. In
particular one may use the individual hinge grids of the continuous
interpolation and sum their exact contributions, or compute each mean
supporting intercept using its adjacent interpolation pieces. Over \(L\)
updates denominator exponents grow by at most a polynomial per update, not
by a factor for every reported row. Projection rounding for \(u\) always
uses a fixed grid. The ellipsoid in \(d\le P\) global dimensions can use
normal vectors formed from these dyadic sums and upward-rounded block norms,
with no square-root oracle. Upper-bound the target box and take an initially
containing ball of polynomial bit radius. For specificity, in unit-ball
coordinates move by \(h=1/(4d)\) along the retained direction, take semiaxis
\(1-h\) on it and other squared semiaxes \(1+1/(5d^{2})\). The entire
retained half-ball is covered, by convexity of the quadratic test on the
direction coordinate and checking endpoints 0 and 1. Log-volume decreases by
at least \(3/(20d)\), using the interval formula for \(d=1\). Round center
and symmetric shape to dyadic mesh \(\le \xi r^{2}/(10d)\), \(r=2^{-B}\),
\(\xi=1/(100d^{2})\), adding \(d\) times mesh to the diagonal and
multiplying shape by \((1+\xi)^{2}\). Before rounding each new semiaxis is
\(\ge r\) on any valid run. Therefore this covers rounding loss and adds at
most \(2d\xi\) to the log-volume. The number of cuts is
\(O(d^{2}(B+\log(2d)))\) and all coordinates have polynomial bit
descriptions by the bounded per-step radius growth. For the exact center in
original coordinates use \(h E g/\sqrt{(g^T E g)}\) as displacement for
inward normal \(g\) and shape \(E\), with the square root approximated to
the stated accuracy. For shape use the exact rank-one correction with
squared denominator then round. Abort the state on exceeding these budgets
or any zero normal contradiction. On invalid continuations one can post any
bounded legal center with well-formed local variables, for example reset to
the first legal trial. This establishes Section~\ref{sec:A1}.

\subsection{Two wrappers for ordered conditional validity}\label{sec:A6}

First suppose there is one cutoff \(\theta\) and an update with tag \(r\) is
guaranteed valid if \(r\le \theta\), but \(\theta\) is unobserved. A special
bottom tag is always valid. An offered update has mass \(m\in(0,M_0]\). For
a learner with no valid path of \(k\) qualifying updates one can ensure
\[
\sum_{r\le\theta}m\le \varepsilon\sum m+O(k^2 M_0/\varepsilon)
\]
without ranks in a prior universe. At depth \(i=0,\ldots,k\) keep a copy of
one length-\(i\) history with maximum tag \(c_i\), initially bottom for
\(i=0\) and \(+\infty\) if missing. Put \(Q\) equal to total previous mass,
\(n_i\) the previous mass with tag \(\ge c_i\). Thus \(n_0=Q\). Before a
posting choose the largest \(i<k\) with \(n_i-n_{i+1}\ge
D=4kM_0/\varepsilon\), or \(i=0\) by default. Use this state's prediction
and if offered a qualifying update, offer the extended copy for position
\(i+1\) at maximum tag \(\max(c_i,r)\), replacing only if smaller. Include
each packet in the mass counts regardless of replacement. This preserves the
sorted thresholds. At a step with \(r<c_i\), necessarily \(i>0\) and
\(n_{i+1}\) increases by at least \(D\). Other \(n_j\) never decrease, so
the mass \(B\) of such steps is \(\le kQM_0/D\) at all prefixes. Inductively
\(Q-n_j\le B+2(j-1)D\) for \(1\le j\le k\). On a costly step \(B\) covers
any loss. Otherwise \(n_j\) increases by the packet mass for \(j\le i+1\),
and for \(j>i+1\) use the inductive bound at \(i+1\) and the intervening
gaps \(<D\) plus the new mass. Since \(c_k>\theta\) this proves the
assertion. The copies need not be nested and may be explicitly copied and
replayed for polynomially many postings.

Second suppose a joint procedure receives at most one packet at a posting,
of one of \(J\ge 1\) channels \(j\) and tag \(r\). It is valid if \(r\le
\theta_j\), taking \(\theta\) unknown but with a known finite ordered prior
universe for each channel, uniform or with individual hidden cutoff mass
\(\ge n^{-C}\). Tags may be bottom unconditionally. Write \(B\) for the
total mass of packets not certified by this rule, whether or not the updates
would otherwise be valid. One can ensure total packet mass
\[
O(k J^2 w M_0+J B).
\]
Keep separate normalized prior weights. On \((j,r,m)\), if the weight of
\(\theta_j<r\) exceeds \(h=1/(8J)\), reject training and multiply that lower
segment by \(1-\eta m/M_0\) where \(\eta=1/(4k)\). Otherwise train and
record the tag. Bottom always trains. Upon \(k\) trainings at least one
trained packet was invalid. For each channel with trainings double all
weights with \(\theta_j\) below its largest trained tag in this run. Reset
the base state and training list. Immediately before doubling, each of those
segments still has probability \(\le h\) since rejections only downweight
initial segments. Thus \(\log\) product weight at the true cutoff vector
gains at least \(\ln 2-Jh\ge 1/2\) per reset. A rejection gains at least
\((m/M_0)\eta(h-2\cdot 1_{\mathrm{invalid}})\) there. The \(\log\) product
starts \(\ge-O(Jw)\) and is \(\le 0\). Consequently the number of resets is
\(\le O(Jw+\eta B/M_0)\), and rejected mass \(\le O(kJ^{2}wM_0+JB)\).
Applied packets contribute at most \(kM_0\) per run, giving the claim. A
polynomial number of steps with polynomial-bit masses is implemented
exactly, maintaining unnormalized rational weights constant on intervals
between probed tags. There is no product over all possible cutoff tuples in
the algorithm.

\subsection{Stabbing scale intervals}\label{sec:A7}

\begin{lemma}[Intervals of reported differences]\label{lem:intervals}
Suppose disjoint label pairs are reported on \(T\ge w^{1000}\) dates, at
most \(C N/T\) per date and at most \(C n/T\) occurrences per site there. A
subset is split into \(\le T^{.05}\) sets per date. Each such set has a
hidden \(D>0\) and a linear map on the \(2n\) sites that distinguishes every
report of the set and annihilates every earlier report with gap \(\le D\)
except \(\le N/T^4\). All its own gaps are positive and \(\le D/T^8\). Then
the total size of these sets is \(O(N/T^{.1})\).
\end{lemma}
All statements are analytic, including restrictions to a subhistory.

\begin{proof} We first give a counting argument used twice. Group time steps
by dyadic sizes \([m,2m)\le 2M\), within one such group give each site the
unit vector at that coordinate. Suppose each report \(h\) cannot be
represented by a signed sum of at most \(C w(n/\sqrt{m}+nd/m)\) earlier
reports of this group, where \(d\) bounds the current per-site load. Then
total reports across all steps are \(O(wn\sqrt{M}+w^{2}nd)\). Use tuples of
\(a=\lceil 10^5(n/\sqrt{m}+nd/m)\rceil\) independent uniform sites on each
axis, population \(U=n^{2a}\). Given a uniform report of a step, take two
copies of the same tuple, overwrite the same independently uniform pair of
slots by the two labels. For either marginal with replacement law \(\mu\)
the density relative to uniform is the average of \(N\mu_{ij}\) over slots.
Its second moment minus one is \(\le 2nd/(am)+N/(a^{2}m)\) by coinciding
slots and the bounds \(\mu_{ij}\le 1/m\), \(\mu_{i\cdot},\mu_{\cdot j}\le
d/m\). Adjust the two marginals to uniform by individual maximal couplings.
A subcoupling of mass \(\ge.98\) remains on tuple pairs with difference a
current \(h\). Hence a matching in the two copies has size \(\ge.49U\) by
greed. After identifying the copies the new edges have degree \(\le 2\).

Add all these edges at once to a graph on tuples, starting empty. Endpoints
of a new edge have distance greater than \(2L+1\) before addition,
\(L=\lceil 4\log_{2}(2U)\rceil\), by the hypothesis on signed sums. For each
such edge there are \(\ge L/2\) radii in \([1,L]\) at which both old balls
grew by at most four over the previous radius, since each endpoint has at
most \((\log_{2} U)/2\) exceptional radii. At every such radius the smaller
ball grows by at least \(5/4\) upon addition, acquiring the disjoint
opposite ball of radius one less. Charge its center and radius. Each
addition makes \(\Omega(UL)\) charges and each center-radius incurs \(O(\log
U)\) total. Thus each size group has \(O(\log U)=O(aw)\) steps. Sum the
resulting geometric bound in \(m\), with \(O(w)\) terms for the \(nd\)
contribution.

For the asserted interval lemma ignore sets smaller than \(N/T^{1.2}\),
costing \(O(N/T^{.15})\). Associate \([m_s,D_s]\) using a median gap of each
remaining set. Build a tree by stabbing at a median of the left endpoints
and assigning all intervals containing the pivot, recursing on the two
disjoint sides. Depth \(O(\log(2T))\). Within a node use only bottom halves
of each set. All their gaps are \(\le\) the pivot. Delete the union of old
exceptions over its witnesses, costing \(\le N/T^{2.95}\) in this node.
Combining all sets of a date, the surviving rows are outside the old linear
span. The counting lemma bounds bottom mass and hence total node mass by
\(O(N(w/\sqrt{T}+w^{2}/T))\le O(N/T^{.49})\). At every represented date at
least \(N/T^{1.2}\) original records occurred in this node, so there are
\(O(T^{.71})\) dates, with total load \(O(n/T^{.29})\) at any site. At a
fixed depth take top halves. Order the nodes from left to right, their
interval hulls \([l,u]\) disjoint. All current gaps lie in \([l,u/T^8]\),
all earlier ones below \(l/T^8\). Therefore the signed sum condition holds
for \(Cw(n/\sqrt{m}+nd/m)\) terms, since each nonempty node has
\(\ge.5N/T^{1.2}\) top reports. Apply the lemma with the weaker node caps
\(O(N/T^{.27})\), \(O(n/T^{.27})\). Summing the depths gives the stated
bound.

\end{proof}

\paragraph{Approximate annihilation.} The same conclusion holds if
first-stage maps on old nonexceptional reports merely have magnitude \(\le
T^{-8}\) while their own reports have magnitude \(\ge 1\). Indeed use one
bottom-half set per represented date, omit the union of exceptions, and
remove dates with fewer than \(.2N/T^{1.2}\) survivors, bounded by the
deletion count. The first application now also has the signed sum condition
by gap separation. This gives the same date-count bound within a node, which
directly gives the weaker node caps for the second application.

\section{A single additive prediction for each panel}\label{sec:B}

We use an elementary contract on a decreasing sequence of ordered
thresholds. Its deterministic construction is separate. Set \(w=\lceil
\log_{2}(4n)\rceil\), \(N=n^{2}\). Orient \(h=e-f\), the difference of two
incidence vectors of labels \(X_i+Y_j\), by \(\one\) on distinct labels with
ties broken in order of indices. Think of the actual vector \(x\) as
perturbed by infinitesimals times \(i\) and their squares times \(j\),
respectively. Formally a sufficiently small ordinary positive perturbation
works simultaneously on the finite universe of all queries, since each
relevant sign is lexicographic in the three coefficients. A true gap
\(g=hx\) is positive, its comparison to another uses \(\two\), then the two
index differences. Equal gaps may remain equal. Calibration never calls an
oracle for a number computed using such a gap. All thresholds below are
references to actual gaps, except for zero or infinite sentinels.

\subsection{The calibration statement}\label{sec:B1}

Choose a large fixed outer power \(T\ge w^{10000}\), a power of two. The
dates form a chronology of disjoint tasks, \(\le CN/T\) labels and \(\le
Cn/T\) per site per date. Within a date collect a label-disjoint list of
oriented comparison reports up to a cap \(\lceil N/T^{1.05}\rceil\),
allowing a whole final microbatch beyond the cap if convenient. An outer
date has access to admissions of earlier completed dates only. If the
history is empty, a chart with all singletons and no nontrivial eligible
comparisons is available. In general take its maximum gap \(t_0\) and \(\le
2T^6\) additional decreasing thresholds down to 0 so that between any two
successive thresholds the open interval holds at most \(N/T^6\) historical
gaps. Coalesce ties. With ceilings use spacing \(\lfloor N/T^6\rfloor\), and
include zero. Per-date comparison sorting of each new list costs \(O(w)\)
per admission. Repeated scans of all past admissions at every date would be
wasteful. Maintain a balanced tree with subtree counts, querying ranks for
the thresholds. The calibration procedure can construct the following data
in total quadratic word time.
\smallskip\noindent\textbf{(1)} At each threshold \(t\) the span \(R\) of
indicators of a family of parts, at most \(O(w^{2})\) through a site. \(R\)
increases as \(t\) descends, with all singleton indicators at zero. All but
\(O(N/T^{10})\) historical rows of gap \(\le t\) annihilate \(R\), with this
loss measured separately for each threshold. Across a fine step, the new
span is contained in the old one plus indicators in the new span supported
on a named set \(W\). The sum of sizes of these supports is \(O(n w^{3})\).
Each family obeys for distinct \(S\) the joint bound
\[
\frac{|\bigcap_{j=1}^r S_j|}{n}\le C^r\prod_{j=1}^r\frac{|S_j|}{n},\qquad C=\poly(w),
\]
for any \(r\) distinct parts, replacing \(n\) by \(2n\) for the size of the
site universe if needed.
\smallskip\noindent\textbf{(2)} There is one set of omitted sites per date
of size \(\le n/T^{10}\). On retained sites, at \(t>0\) one has for the
proof
\[
x=b+ Z a+ t\, y+ t u,\qquad b\in R,\qquad \|u\|_2\le K\sqrt n.
\]
Here \(Z\) has \(\poly(w)\) integer columns of \(\poly(w)\) bit length. The
vector \(a\) may be unbounded. \(K\) is a fixed polynomial. A computed site
matrix \(Y\) with polynomially many columns has a limit \(Y^{0}\) whose
entries are bounded by \(2^{\poly(w)}\). Each column of \(Z\) is in \(R\)
plus \(Y^{0}\) times coefficients of size \(\le 2^{\poly(w)}\), and \(y\) is
also such a combination of \(Y^{0}\) modulo \(R\). Any marker term in \(y\)
may be included in \(b\) initially. \(Y\) approximates \(Y^{0}\) to
arbitrary absolute error \(2^{-\poly(w)}\), with the exponent chosen
\emph{after} all those bounds. The polynomial bit budgets for the
existential columns and coefficients are independent of that requested
precision. No \(z\) or \(y\) hidden in this statement is supplied to any
word algorithm. One can replace \(Y^{0}\) by an object depending on the
requested accuracy if the same bounds and exact statements about it hold
uniformly.

Use a baseline permanent closure of the omitted sites. If any part has fewer
than \(1/(4m)\) of its sites still retained, add its support to the omitted
set. Here \(m\) bounds the total membership over all thresholds and is
polynomial in \(w\). The added volume is at most a fourth of the final
omitted size by charging against the part sizes with multiplicity \(m\).
This costs a factor at most \(4/3\), drops all parts supported on omitted
sites in the restricted description, and preserves the joint bound with
\(C\) multiplied by \(4m\). Original marker tests on comparisons avoiding
the omissions are unchanged.
\smallskip\noindent\textbf{(3)} Group individual steps with support \(>\rho
n\) into their own heavy steps, and greedily pack remaining runs into light
steps of total support \(\le \rho n\), \(\rho=T^{-.010}\). The number \(J\)
of steps is \(O(1+w^{3}/\rho)\le T^{.012}\). Use \(t_0>\ldots>t_J=0\) for
the new list, \(R_i\) the corresponding spans. On a light step \(i\) let
\(W_i\) be the union of supports. Enlarge by the same closure rule applied
to the old parts with \(m\) taken for one snapshot, retaining outside
\(W_i\) a fraction at least \(1/(4m)\) of every unabsorbed old part. The
enlargement is by at most \(4/3\). The old absorbed indicators may
themselves be counted as new-span terms on \(W_i\). Therefore every
\(b_i-b_{i-1}\), \(b_j\in R_j\), decomposes as \(o_i+p_i\), with \(o_i\) in
the unabsorbed old span and \(p_i\in R_i\) supported on \(W_i\). On heavy
steps use \(o_i\in R_i\), \(W_i\) empty and \(p_i=0\). All closure and
subsequent intersection computations take \(n \poly(w)\) time by lists and
membership counters. Light labels meeting \(W_i\) twice and labels meeting
omitted sites are excluded. Whole tasks containing them may be excluded on
tasks of size \(w^\lambda\). The budgets are in the scheduling proof. No
omission restriction applies to the test in the old-history claim of item 1,
where the \emph{original} part indicators are used.

\subsection{The inequalities tested by each prediction}\label{sec:B2}

Normalize the proof's \(x\) so its least positive gap is \(\ge 100\).
Introduce global scales \(S_0\ge \ldots \ge S_J\ge 1\) (these are computed
candidates, not estimates obtained by measurement). Set \(R_*=T^{24}\),
\(\delta\) a power of two at most \(1/(10^5 R_*(J+1))\) within factor two.
On retained sites write
\[
r_i=Y_i a_i+u_i \quad(i<J),\qquad r_J=0.
\]
Here \(a_i\) are new global variables, \(u_i\) are local blocks of norm
\(\le K'\sqrt{n} S_i\). There will also be \(O_i\) in the indicated \(o_i\)
span, with additional variables explained below. For each light step there
are free prices \(p_i\) supported on \(W_i\). No constraint forces them into
\(R_i\) on a posting. A single additive scalar is
\[
z=\sum_{i=1}^J(O_i+p_i).
\]
Require the following inequalities, where absolute values mean two affine inequalities.
\begin{itemize}
\item On all retained sites and all steps,
\begin{equation}
|O_i+p_i+r_i-r_{i-1}|<\delta S_{i-1}.
\label{eq:B.1}
\end{equation}
\item For an action at level \(j\), require \(|hp_i|<\delta S_J\) at all
\(i<j\). This is included only on those \(h\) assigned such an action. At
level \(j\) take \(v_j=r_j\) for a heavy step or the top \(j=0\), and
\(v_j=p_j+r_j\) for a light step. Ordinary actions require \(h v_j>S_j/2\).
Pressure actions require \(h v_j>S_j/(2R_*)\), and only their inlier tags
\(g\ge t_j/R_*\) need be feasible. Pressure actions are never at zero.

\end{itemize}
For distinct allowed labels use the following assignment. If \(h\) does not
kill \(R_0\) assign a top escape, with no duties. If it does and \(g\ge
t_0\) choose top ordinary. For \(g<t_0\) choose \(j\) first with \(g\ge
t_j\). Use ordinary \(j\) if \(h\) kills \(R_{j-1}\) and, in the heavy case,
\(R_j\). Otherwise the first marker mismatch \(r\le j\) is present. If light
then \(r<j\) and \(g<t_r\), so choose pressure at \(r\). If heavy then
\(g<t_{r-1}\), so choose pressure at \(r-1\). This respects eligibility in
all cases. In particular all \(O_i\) through the action vanish on \(h\), and
the actual prices at earlier steps in the analytical decomposition also
vanish. Heavy \(j=J\) cannot be ordinary because \(h\) is nonzero. Pressure
at a light predecessor of a heavy exit uses the light comparison formula,
with no further restrictions.

Every reported inversion with \(hz\le 0\) at a posting, except a top escape,
violates one of these inequalities. If all held, telescoping \eqref{eq:B.1}
after the action would give on the four sites an error of at most \(4J\delta
S_j\), and the earlier price terms cost at most \(J\delta S_J\). The action
gain is larger. This argument includes an outlier pressure action, for which
a violated inequality may be invalid. Each reported duty has at most one
price difference by the label exclusions, including site equations compared
to the origin.

\subsection{Existence of simultaneous short target parameters}\label{sec:B3}

The following interpolation identity requires only the intersection property
and bounded membership. For an indicator matrix \(M\) (site rows, part
columns) there are integer matrices \(A,E\) of polynomial absolute row sum
such that \(AM=I-E\), with \(E\) supported on a polynomial number of
columns. This also holds for the part families restricted to the retained
sites outside \(W_i\) and to the remaining old columns. The full
intersection bound survives by the fraction guaranteed on each remaining
part. To recall the proof of \cite[(13.3)]{korogi-pair}, draw \(L\) letters
independently, each part \(S\) with probability \(|S|/(2mn')\) where \(n'\)
counts padded sites, or blank otherwise. Realize by equiprobable copies. For
type \(S\) choose a uniform site \(i\in S\), and prescribe the other
membership letters of \(i\) at random distinct tuple positions. Compare to a
tuple with those positions blank, sharing the others. For either endpoint
the density has bounded second moment for \(L\) polynomially large. In two
independent prescriptions, each overlap of \(r\) positions contributes
reciprocal letter probabilities. Given a first prescription, the joint
probability of seeing its \(r\) distinct part letters in a second compatible
site is at most \(C^{r+1}\prod|S_j|/n'\), and matching the positions costs
\(\le(2/L)^r\). The reciprocal factors cancel the sizes. The blank endpoint
costs \(\le(4m/L)^r\). Summing over overlap sets gives the bound. Hence the
support gives a matching of at least a constant fraction of the tuple space,
by Cauchy--Schwarz. The graph ball argument of Section~\ref{sec:A7} retains
polynomially many types such that every other type has a difference of tuple
sums realized on a path of polynomial length of retained types. That
difference is \(M_i-e_S\). Rearranging gives the identity. In particular if
\(M c\) has bounded entries but \(c\) is unbounded, there exists another
\(c'\) with the same image and bit-height magnitude \(2^{\poly(w)}\)
whenever the entry magnitudes have that bound. Indeed write \(c'=A(M c)+E
b\) and solve \(M E b=(I-MA)(M c)\) on the few exceptional letters by a
nonzero integer minor. This argument is valid for real right sides with the
stated magnitude bound.

First work with the existential matrices. In the contract approximate
\(y_i\) by a frozen dyadic column \(\hat y_i\) and \(u_i\) (the residual
divided by \(t_i\)) by a frozen dyadic vector \(\hat u_i\) with absolute
precision \(\xi\) and \(\poly(w)\) bits. Use
\[
r_i=Z_i a_i+S_i(\hat y_i+\hat u_i).
\]
At the actual scales \(t_i\), \(S_J=1\), take \(b_J=x\). Apply the
interpolation identity to the coefficient vector of \(o_i\), using
observations \(r_{i-1}-r_i\) on the retained sites outside \(W_i\) and
additional global variables for the exceptional coefficients. The predicted
\(O_i\) is in the exact required span and at the true values differs by
\(\le \poly(w) \xi S_{i-1}\) pointwise. This applies also on heavy steps
using all new parts. Take \(\xi\) small compared with \(\delta\) and all
these polynomial factors. On the actual decomposition \(hp_i=0\) for earlier
steps and the action at \(j\) differs from \(g\) by at most \(O(\xi S_j)\).
Thus \eqref{eq:B.1} and the previous price bounds hold with \(\delta/8\) on
the right, and inlier pressure and ordinary gains hold with \(3/4\)
replacing \(1/2\) in the lower bounds. The strict versions can be relaxed to
closed versions at these stronger thresholds. No error amplified by
\(t_{j-1}/t_j\) enters the action requirement. The inlier set is fixed by
the true inputs and need not be found.

All clauses are now rational linear in polynomially many globals and in
univariate price differences with coefficients \(\pm 1\), using a common
dyadic denominator of polynomial bit height (take all fixed thresholds
dyadic or clear a common polynomial-bit denominator). No local \(u\)
variable is present in this step. For fixed globals the price constraints
are feasible iff all simple directed cycles are nonnegative, viewing each as
an upper difference inequality. Include a dummy origin. Each cycle has at
most \(n \poly(w)\) edges and so gives another short rational linear
inequality, regardless of the total number of cycles. Include the scale
restrictions. By nonnegative splitting and a basic feasible point, one
common denominator of \(\poly(w)\) bits suffices for all globals. Shortest
paths from a super-source then give prices of the same height after
including the common input grid. Restore the origin by translation. This
proves a simultaneous short realization with slack to spare.

Replace each \(r_i\) of the short solution by its representation using
\(Y_i\), with local block \(S_i\hat u_i\) as in Section~\ref{sec:B2}. By the
contract this changes \(r_i\) to \(r_i-C_i+e_i\) with \(C_i\in R_i\),
\(C_J=0\), \(\Vert e_i\Vert_\infty \le 3\xi S_i\). Indeed multiply the fixed
coefficient descriptions of the \(Z_i\) by the short \(a_i\), and of \(y_i\)
by \(S_i\). Approximate \(Y_i^{0}\) sufficiently closely after these bounds
are fixed, and include the earlier rounding of \(\hat y_i\). Every \(C_i\)
has magnitude at most \(2^{\poly(w)}\). Add \(C_i-C_{i-1}\) to \(O_i+p_i\)
according to the original support decomposition. All such terms may be taken
with coefficients bounded by \(2^{\poly(w)}\). For this, expand \(C_i\) in
its markers with the bounded-image argument, then rewrite each final
descendant in terms of its initial ancestor and the signed smaller-side
indicators along the split path. Any entirely new root or descendant is
supported in \(W_i\). On heavy steps the old span lies in the new one and
one may use the bounded-image argument there. This keeps the price
corrections in \(R_i\). No membership in \(R_i\) is needed of the old short
solution's prices themselves. Every earlier price test persists because the
correction is killed by \(h\). The total correction in an action, apart from
\(e_i\), is \(-hC_{j-1}\) or \(-hC_0\) at the top, both zero. The
consistency errors change by at most \(6\xi S_{i-1}\). Thus we still have
\eqref{eq:B.1} and the other clauses with fixed fractional slack.

\subsection{Representing the local and global terms}\label{sec:B4}

For an individual step normalize the columns of the relevant full marker
matrix on retained sites by the square roots of their sizes outside \(W_i\).
Call the result \(B\) and its restriction outside \(W_i B'\). Let \(G=B'^{T}
B'\), \(E=G-I\). We have
\[
\|B\|^2\le \operatorname{poly}(w),\qquad \|E\|_F^2\le\operatorname{poly}(w).
\]
The first follows from the per-site membership and surviving fraction. The
second follows from \(|S\cap T|\le C|S||T|/n\) for restricted columns and
\(\sum_{S,T}|S\cap T|\le O(nm^{2})\). All matrices \(B,B',E\) are sparse
with \(n \poly(w)\) entries.

One can compute \(D\) of polynomially many columns such that \(\Vert
DD^{T}-E^{T} E\Vert \le.1\) in \(n \poly(w)\) time. Use a binary tree over
rows of \(E\), keeping a row stack in each node. Start with the actual row.
At a merge form the vertical concatenation of child stacks and orthogonally
rotate its rows to diagonalize their small Gram. Discard squared singular
values below
\[
.01\, a_{\mathrm{node}}/((w+2)\max(1,a_{\mathrm{root}})),\qquad
a_{\mathrm{node}}=\sum_{\text{original rows in node}}\|E_i\|^{2}.
\]
Take a sufficiently large constant in place of \(w+2\) if the tree has \(n
\poly(w)\) leaves, or count the actual levels. Every node retains only
\(O((w+1)\max(1,a_{\mathrm{root}}))\) rows by trace, and error adds across
children, totaling \(\le.02\) across levels. Implement on the union of
original nonzero coordinates per node, of total length \(n \poly(w)\) over
the tree. Floating approximations are unnecessary. The \(a\)'s are rational
sums of squares of normalized overlaps, so round them with absolute errors
\(\le n^{-20}\) by direct word computations including independent square
roots for \(E\). Add \(n^{-12}\) to the threshold and permit factors two.
Rotate by planar Jacobi steps on the small row Gram, then apply the
resulting matrix to the tall stack. Exact rotations eliminate twice the
largest squared off-diagonal entry from the off-diagonal sum of squares. In
polynomially many steps reduce to off-diagonal norm \(\le n^{-20}\).
Computing each applied rotation to \(n^{-50}\) or finer with a fresh dyadic
rounding suffices by the bounded norms and polynomially many orthogonal
actions. \(A\) near-zero pivot may be omitted below the working tolerance.
Test the resulting diagonal energies. At this precision the local omitted
Gram norm is at most twice the displayed threshold plus \(O(n^{-12})\), and
the retained count is polynomial by the trace bound plus total roundoff
\(o(n^{-12})\). Use the transpose of the last stack for \(D\). The
eigenvalues of \(G+DD^{T}\) now lie between \(.6\) and \(\poly(w)\), since
\(\lambda+(\lambda-1)^{2}\ge.75\). The empty-column case requires no
operations.

Write \(O_i=B c\) in the target of Section~\ref{sec:B3}. If \(d=D^{T} c\) then
\[
c=(G+DD^\top)^{-1} \big[B'^\top(Y_{i-1}a_{i-1}-Y_i a_i)_{\mathrm{outside}}+D d\big]+v_i.
\]
The omitted right-hand side before inversion is \(B'^{T}\) applied to the
difference of local blocks plus the errors of \eqref{eq:B.1}, since the
price vanishes outside \(W_i\). Hence \(\Vert v_i\Vert \le \poly(w)\sqrt{n}
S_{i-1}\). Take \(d\) as new global variables and \(v_i\) as one new local
block. The coefficients \(c\) and hence \(d\) are bounded by
\(2^{\poly(w)}\). Precompute the global operator columns on a dyadic grid of
arbitrary polynomial bit precision by sparse geometric iteration, since the
inverse condition is polynomial. Store the coefficients on the original
indicators, thereby retaining exact span membership even after rounding. The
local map \(v_i\mapsto B v_i\) can use a positive dyadic normalization
within a factor two of each exact normalization, absorbing the change by
rescaling the witness \(v_i\), with the same norm guarantee. Global
approximation errors may be made smaller than \(\xi\) since the whole height
bound is fixed before that calculation. This proves the required chart
implementation. In particular no inversion of a large integer Gram to exact
precision is assumed.

Increase all variable bounds by fixed slack factors, including the bounds
for local balls and prices. To get nonempty interior in the scale variables
multiply a homogeneous solution by two and increase each \(S_i\) by a
strictly decreasing positive amount of magnitude at most \(2^{-\poly(w)}\),
leaving room in the box. The other clauses have slack \(\ge c \delta\) times
their own scale before this small perturbation. All variables, operator
entries and their counts give a common Lipschitz upper bound
\(2^{\poly(w)}\), hence an inner global ball of radius \(2^{-\poly(w)}\)
with the target locals and prices fixed. The hypotheses of
Section~\ref{sec:A1} now hold with \(G_h\) a power of two of order
\(1/\delta\) with a sufficiently large constant. For \eqref{eq:B.1} the duty
scale is \(S_{i-1}\), so normalization of the current and previous blocks
costs only a polynomial since \(S_i\le S_{i-1}\). The earlier price tests
have no local term and use \(S_J\). The action uses its own scale. For any
packet on disjoint underlying sites the local operator bound follows by
coordinate restrictions and the norm bound for \(B\), or by summing the
polynomial number of restricted operators. The nonorigin price vertices form
a matching. Thus a valid run of qualifying updates has polynomial length
from Section~\ref{sec:A}.

\subsection{Training from a single comparison order}\label{sec:B5}

We use whole Cartesian panels, each the product of an \(X\) block and a
\(Y\) block. Both axes have \(k\) blocks of equal size up to discarded
labels, \(k\) a large power of two chosen last. Comparisons internal to
panels have oriented gaps belonging up to sign to the sum of the two lists
of within-block ordered differences, each of length \(\le N/k\). Sort both
lists directly in \(O((N/k)w)\) by \(\two\) with a dummy opposite
coordinate. Every sum of elements of these two lists is an actual difference
of original labels, with the prescribed perturbation. For the multi-cutoff
rule in Section~\ref{sec:A6} give every channel the uniform prior on all
cuts of the product of these lists in order. Store counts on intervals of
increasing ranks of the probed tags, ties all included or all excluded. At a
proposed tag \(r=-g\) count the number of sums \(\le r\) by one staircase
since both lists are ordered. This costs \(O(N/k)\) applications of \(\two\)
and word operations on \(O(1)\)-word counts, and does not construct a
universe of \(n^4\) numbers. In particular choose the last rank for a tied
run when testing whether the cutoff contains it. Some cut of mass \(\ge
1/(n^4+1)\) agrees with the unknown truth on all tags, even if the cutoff is
never an actual gap. The number of probes is polynomial in \(w\)
independently of \(k\). The cutoff \(\theta_j\) is \(-t_j/R_*\) in the proof
only.

Assume \(U\) balanced microbatches per date, \(M=O(N/(TU))\) labels and
\(\Delta=O(n/(TU))\) occurrences of each site per microbatch. For this
paragraph assume a numerical ordering subroutine for arbitrary fixed
additive integer scores of \(\poly(w)\) bits giving ordered groups of size
\(\poly(w)\) within panels, correct across groups after erasing at most
\(N/w^A\) labels over all microbatches, with \(A\) as large as requested
after setting the bit bounds. Clear posted dyadic denominators globally and
append an indexed secondary field if needed. Deleting the excluded labels
from output after processing full panels preserves this property. Use the
true \(\one\) order to remove disjoint cross-group inversions. Push whole
groups onto a stack with their minima and maxima. Compare the last two,
popping the inverted maximum of the earlier group and minimum of the later
group while necessary and dropping empty groups. Retest the boundary of a
new last group. The earlier boundaries remain valid after deletions. Build
\(\min\) and \(\max\) heaps with lazy cross-deletion by linear heapify,
charging \(O(w)\) per reported pair. Each remaining group is passed on
unsorted. No ordered claim is made within it. Explicit discards by the
numerical routine go directly to the correction list.

Admit these disjoint inversions until the date cap, then sort the remainder
of that date directly if it is reached. Group the admissions of the
microbatch as top escapes, ordinary, and by pressure channel (at most
\(J+1\)). Excluding top escapes, choose a largest category of size \(m\).
Ignore it for training if \(m<M/T^5\). Otherwise use the half of smallest
tags there, rounding up, all ordinary tags being bottom. Scan greedily for a
site matching. At an unblocked candidate inspect \(z\) exactly, skipping and
not blocking it if \(hz>0\). Each skip requires a numerical erasure by
cross-group order. On the others obtain a violated row by
Section~\ref{sec:B2}. If at least \(m/4\) skips were needed, pay for the
whole category by these erasures. Otherwise at least \(\Omega(m/\Delta)\)
rows are matched, hence \(n/\poly(w)\) with exponent independent of \(U\).
Give this one packet mass \(m\) and the largest tag in the chosen half even
if a different earlier clause was responsible. If the tag is invalid, at
least half the original category have invalid tags, \(i.e\). genuine
pressure escapes. Processing the cap-crossing batch completely is also
allowed. Actual gap location in the list and first marker exit on each
admission use \(O(w)\) \(\two\) comparisons and \(w^{O(1)}\) short
operations with small exponent independent of \(T\) by binary search and the
\(O(w^{2})\) memberships per site. All exact long replays cost \(n
\poly(w)\) per microbatch plus \(\poly(w)\) per numerical erasure, with
polynomial determined before asking for \(A\). No Section~\ref{sec:B2} tests
are needed on every admission.

All top escapes use a sufficiently large hidden \(D\) and \(R_0\). A light
escape at \(j\) uses \(D=t_j\), \(R_j\), as \(g<t_j/R_*\) and \(h\) does not
annihilate \(R_j\). For a heavy exit at \(r\) the earlier pressure was at
\(r-1\). Use \(D=t_{r-1}/2\) and \(R_r\), gaining \(g<D/T^8\), and only the
open fine interval between \(t_r\) and \(t_{r-1}\) may add old failures.
Thus each set meets Section~\ref{sec:A7} by Section~\ref{sec:B1}. For empty
history use all singleton markers with one top escape channel (no training).
There are \(\le 2J+1\) sets per date up to a harmless constant. The marker
statement is used on admissions, regardless of which have contributed to a
packet. By Section~\ref{sec:A7} total escapes are \(O(N/T^{.1})\). By
Section~\ref{sec:A6}, losing a factor \(O(J)\) once more in selecting the
largest category, total admissions are
\[
O(J^2 N/T^{.1})+O(J N/T^5)+O(JN/w^A)+\operatorname{poly}(w)N/U.
\]
The last polynomial is fixed before \(U\). Choose \(U\) large enough, and
\(A\) large enough for numerical replays, giving \(O(N/T^{.076})\). Hence
dates reaching the cap involve \(O(N/T^{.026})\) labels overall. Direct
\(\one\) sorting of capped dates, unscheduled labels and removed pairs is
affordable. Sort the remaining terminal groups by the independent small-task
procedure and merge corrections in linear time. None of the balancing powers
or exponents for the panel block count entered the valid packet bound.

\section{Deterministic calibration of disjoint past observations}\label{sec:C1}
We prove the calibration contract of Section~\ref{sec:B1}. The input to a
calibration is the set of disjoint pairs admitted on earlier dates.
One pass selects a smaller history. On this history we either find cuts
that pay for another pass, or obtain the representation used for the
next date. The partial coloring in Section~\ref{sec:D1} and the last argument in
Section~\ref{sec:F2.5} are independent of the contract.

We use the arguments of Korogi in \cite{korogi-pair}~\S{}\S{}7, 8 and
10--14. We state bounds with \(n\) sites up to either constant 1 or 2 and
adjust constants in normalizations. Distinguish a row \(h=e-f\) from a site
and from an edge of a graph. Its four occurrences comprise the two labels,
the two partners on a given side being distinct. Sites may occur on both
sides and in this case both occurrences count for degree purposes. The
primary history is a \emph{sublist} of the past, with no label in two rows,
normalized by \(D\) in \([4n/P,8n/P]\) dyadic, \(P=w^A\) rounded to a
dyadic, \(A\) chosen large after the calibration tolerances and before all
the derived bit bounds. Every incidence degree will be \(\le D\), every pair
of partners occurs at most once. Put \(M=nD\). We may spend \(M\) times a
fixed power of \(w\) determined independently of \(A\) over a call. As the
total number of such calls is bounded by another fixed power independent of
\(A\), this costs \(O(N)\) if \(A\) is sufficiently large. Any
\(n^{2-c}\poly(w)\) costs, for fixed \(c>0\), are separately affordable,
also with exponents depending on \(A\). Use only large enough \(n\)
throughout.

\subsection{Single-pass admission thinning}\label{sec:C1.1}

Thin once per completed date, after sorting its admitted history by
\(\two\), with persistent counters across these lists. Temperatures, gaps
etc. are used only as order keys. Build tests on each standard dyadic
interval of a date for the count of each cell in each of the sixteen
role-pair matrices and of each site role (only nonempty cells). Thus a row
participates in \(O(w)\) tests, and every prefix is the disjoint union of
\(O(w)\) intervals. Extra counts over the entire stream for each site may be
included. We use only counts of unbanned rows. At each trial the
hypothetical randomized action would keep such a row with probability
\(1/P\). For every count \(d\) processed and \(d'\) kept maintain the two
potentials
\[
(1\pm\eta)^{d'}/(1\pm \eta/P)^d,
\]
with \(\eta\) dyadic comparable with \(w^{-B}/100\). \(B\) is fixed before
\(A\). If banned, change neither count. Otherwise the two potential values
for either sign have conditional mean the old potential. Select the outcome
minimizing the sum of all potentials by considering only terms that change.
Initially the sum is \(\le n^4\), and we keep it \(\le n^5\). Indeed each
trial value is at most \(2P\) times the previous sum. Evaluate to absolute
error \(\le n^{-14}\) by exponentiation by squaring from integer counts,
using a signed floating exponent of \(O(w)\) bits and \(O(w)\) mantissa bits
with a sufficiently large constant. A relative rounding error \(n^{-40}\)
per multiplication accumulates by at most \(n^{O(1)}\) times that error
(propagate the logarithms up a repeated-squaring tree of depth \(O(w)\), or
count the \(\le O(N)\) multiplications without sharing). Ratios of separate
powers therefore work even for very small potentials. The total additive
loss is negligible. Taking logarithms for both signs gives
\[
|P d'-d|\le w^{-B}d+P^3,
\]
since the absolute remainder \(O(P w/\eta)\) fits by increasing \(A\). Even
before the end, the number of kept rows incident to a site is \(\le 2n/P\)
by summing over roles and date totals, using label disjointness and bounding
the additive terms by \(O(T P^{3})\). Thus \(\le M\) rows are kept.

Fix a constant number of dyadic values \(K_{0}=w^H\) with \(H\) chosen
independently of \(A\). For each, use separate counters for the two labels
of the trial. Partition the \(X\) sites into panels of size \(PK_{0}\). In
each panel cap the kept degree of each \(Y\) site at \(K_{0}^{2}\), and cap
the common \(Y\) count for each pair of \(X\) sites in the same panel at
\(\lceil K_{0}^{6} n/P^{2}\rceil\). Before the trial ban it if keeping
either label would exceed any cap. A filled panel-column forbids at most
\(PK_{0}\) labels. Over all such columns the number of banned rows is
\(O(MP/K_{0})\). For the second cap, when the pair \(i,i'\) fills, mark
\(i'\) forbidden at every previously selected neighbor of \(i\) and vice
versa. Do this for future neighbors too, with linked lists of filled pairs
at each site. Each \(i\) has
\(O((n/P)K_{0}^{2}/(K_{0}^{6}n/P^{2}))=O(P/K_{0}^{4})\) filled pairs, hence
\(O(MP/K_{0}^{4})\) total flags and bans. Use \(O(N)\) direct addresses,
once. Other work is \(O(MK_{0}^{2})\) to scan the corresponding column's
current members on each kept label. All possible headers for pairs in panels
cost \(O(nPK_{0})\), and panel-column tables \(O(N)\). Thus total work is
\(O(N)\) by increasing \(A\). The moment tests cost \(O(w^c)\) per admission
for a small absolute \(c\) (for example \(c\le 10\), using sorting of test
occurrences and their lists), paid by the date cap. The total lost to bans
is \(O(\sum N/K_{0})\), made \(\ll N/T^{10}\).

For a set \(S\) with \(|S|=a n\) let \(C\) count partner adjacency of any
primary sublist, with both directions included. Every chosen \(K_{0}\)
yields
\begin{equation}
{\bf1}_S^T C{\bf1}_S\le O(D|S|(1/K_{0}+K_{0}^3\sqrt a)).
\label{eq:C.2}
\end{equation}
In a panel with \(u\) of the \(X\) sites, counts \(d_j\) into the \(Y\)
sites of \(S\) satisfy \(\sum \binom{d_j}{2}\le u^{2} \lceil K_{0}^{6}
n/P^{2}\rceil\). Therefore \(\sum d_j\le|S|+O(uK_{0}^{3} \sqrt{(n|S|)}/P)\),
and we sum over panels. The raw entry bound 1 also gives \(C/D\le O(P/n)\)
entrywise. No lower bound on any rectangle is needed.

For any \(S\), the aggregate on earlier unbanned rows of gaps \(\le a\)
specified threshold of \((h1_S)^{2}\) differs from \(P\) times the
corresponding primary aggregate \emph{before permanent cuts} by
\begin{equation}
O(w^{-B} n|S|+T w P^3|S|^{2}).
\label{eq:C.3}
\end{equation}
Indeed expand into signed role-pair counts and use the sum of the absolute
counts bounded by \(O(n|S|)\). Suppose a current family has \(O(w^{2})\)
membership, parts of size \(\le n/P^{6}\) and is preserved after deleting at
most \(M w^{-B_{0}}\) primary rows in addition to the threshold restriction.
Here preserved means no incident row except one occurrence on each side.
This is stronger than mere annihilation. Sum \eqref{eq:C.3} over parts. Each
primary deletion contributes \(O(w^{2})\) with multiplicity. Consequently
the number of earlier rows with gap at most the threshold not killing all
these indicators is \(O(N/T^{10})\), by large \(B,B_{0}\), then \(A\), and
the ban bound. At zero, every history gap is positive so the assertion is
vacuous.

\subsection{Maintaining the preserved parts}\label{sec:C1.2}

A snapshot starts from the sampled rows of earlier completed dates. Within
the new date process its positive thresholds in descending order and keep
all permanent deletions. Each threshold change deletes only rows. Satisfy
the following alternative repeatedly on the current matrix \(F_{0}\) and
distinct expanding parts. Either stop with a certificate for the chart at
this threshold, or supply a disjoint batch of nonempty sets of total size
\(\ge n/\poly(w)\) and individual size \(\le n/P^{6}\). The inverse
polynomial in this lower bound must be independent of \(A\). For each
proposed set require overlap \(\le \kappa|S|\) with every old part \(S\),
\(\kappa \le 1/(1000w^{2})\). Require that the total number of incidences of
preservation violations, summed over these sets, plus the number of rows
with partners inside their union is at most \(\delta D\) times the batch
size. We can request arbitrary inverse powers of \(w\) as \(\delta\) and as
\(\kappa\), before choosing the expansion \(\alpha\). In fact the overlap
cap may be fixed as above. Sections~\ref{sec:C3}--\ref{sec:C4} give the
alternative.

Delete those violations and doubles. Refine the proposed sets first so each
remaining piece has internal undirected expansion \(\ge \alpha D\) (the
smaller side times \(\alpha D\) lower bounds each edge cut). Its graph has,
per incident row, one internal edge between the two picked sites. The
initial proposed graphs now have disjoint row sets, so splitting them does
not spoil another proposed set. Register the pieces simultaneously as roots.
Then restore expansion in the old parts and these new ones jointly, with
synchronized deletions in all graphs. A split deletes real crossing rows and
records the smaller side as a new support. Old roots always remain
preserved, irrespective of whether their internal graph still expands. Every
split at most \(\delta D\) times the smaller side is permitted. External
threshold deletions are made first, followed by restoration. A root is
recorded with its full support, and every subsequent refinement adds only a
smaller-side indicator to the span.

Here is the expansion routine, a deterministic version of
\cite{korogi-pair}~\S{}8 for undirected graphs. We give modifications to the
initialization. Use both directions of every nonloop edge with \(D\)
adjusted by a constant factor, and the flow in \cite{korogi-pair}~\S{}8.1,
low half to high, reversing the flow for the other direction. For a part of
\(h\) sites, the truncated integral routing either finds a cut with both
sides \(\ge \sigma h\) and cost \(\le \delta Ds\) for smaller side \(s\), or
gives a symmetric stochastic matrix \(Q\) of transports, filling the missing
units by \(\le O(\sigma Dh)\) artificial arcs, and using an idle loop for a
median. Each edge congestion is \(O(1/\delta)\), with the flow and its
reverse included. Take \(T_{0}=Cw^{3}\) rounds, recomputing the halves each
time. Approximate \(Q\) by a symmetric stochastic \(Q'\) with \(O(h
\poly(w))\) entries to operator error \(\le 1/(100T_{0})\) in
\(O((Dh+h^{2})\poly(w))\) time. Specifically use the degree-relative
sparsification of bipartite graphs proved in Section~\ref{sec:D1}, on the
\(h\) by \(h\) nonnegative matrix \(Q\) (a uniform degree bound suffices).
Take the average with its transpose, scale down slightly so row sums are at
most 1, round down and complete by diagonal loops. All changes from degree
adjustment have operator norm at most \(O(\eta)\), where \(\eta\) is the
inner accuracy, by symmetry and the row-sum bound. The entries of \(Q\) are
multiples of \(1/D\). We use accuracy a small enough inverse power of \(w\),
independent of \(A\). The common dyadic rounding mesh may be \(n^{-20}\).
The sparsity needed is total, so each product by a full \(h\) by \(h\)
matrix costs \(O(h^{2} \poly(w))\), including updates on both sides of a
Gram.

At a round let \(p_i\) be centered rows of the product so far of
\((I+Q')/2\), starting at \(I\), let \(\Phi=\sum \Vert p_i\Vert^{2}\) and
\(R=\sqrt{(\Phi/h)}\). Use a deterministic \(1\)-Lipschitz real coordinate
\(f\) of variance sum \(\Omega(\Phi/w^{2})\). If an \(R/10\) ball at a site
contains \(\ge h/4\) sites, distances to its center have mean square \(\ge
R^{2}\) by centering and \(\ge 1/4\) of the distances are small, which
suffices. Otherwise grow cores at arbitrary remaining points by radii in
steps \(d=R/(1000w)\). Stop when the next layer increases cardinality by at
most \(10\%\), in \(\le 100w\) steps. Remove each core and its last outer
layer. The cores are mutually separated by \(\ge d\), cover \(\ge h/1.1\)
and each has size \(<h/4\). Choose whole cores of total size between \(h/4\)
and \(h/2\) and use distance to them capped at \(d\). Distances and
comparisons only need squares. This takes \(O(h^{2}\poly(w))\). The case
\(\Phi=0\) can stop. For the sorted halves of \(f\) the sum \(\sum
Q_{ij}(f_i-f_j)^{2}\) bounds below the squared deviations from a median,
hence the centered variance. The spectral approximation transfers the
inequality up to a constant by applying it to the centered \(f\). The
midpoint identity for replacing the embedded rows therefore decreases
\(\Phi\) by \(\Omega(\Phi/w^{2})\) per round. With \(C\) large all final
entries are \(\ge 1/(2h)\). Across any set of smaller size \(s\), the lazy
product transports \(\ge s/4\) through the boundary, with mass \(\le 1\) at
any site during the walk. In each round the \(Q'\) crossing mass differs
from that of \(Q\) by \(\le s/(100T_{0})\) by testing \(1_S\). Thus actual
transports, with the artificial arcs, certify expansion \(\gamma D\),
\(\gamma\) inverse polynomial, exactly as needed in
\cite{korogi-pair}~\S{}8.2. All maintained Grams can be exact on common
dyadic grids of \(\poly(w)\) bits, initial centering also using denominator
\(h\).

Use the deterministic pruning part of \cite{korogi-pair}~\S{}\S{}8.2--8.3 in
the undirected specialization of Sections~\ref{sec:J1}--\ref{sec:J2}. Put
supply at a site for incidences of artificial pairs and lost original edges.
Use one signed push-pull flow with capacity \(B=\lceil 200(T_{0}+2)/\delta
\rceil\), threshold \(\lfloor \gamma D/40\rfloor\), and height cap of order
\(w/\delta\). Restart on loss of a sufficiently small fixed inverse
polynomial of \(Dh\) edges or of \(h/4\) vertices, choosing that fraction
before \(\sigma\). The flow balances certify expansion \(\gamma D/(2(B+1))\)
on termination, and hitting a height limit yields a thin cut of cost \(\le
\delta D\) times its smaller side, initialized separately. Height changes
and restart charges give \(O(Dh \poly(w))\) work per initialization besides
its own cost. Loss of any row is queued at each part where it occurs. For
old and new roots, \(h\le n/P^{6}\le D\), so also \(h^{2}\le Dh\). In the
temporary use on disjoint frozen sets of total size \(u\) possibly larger
than \(D\), additional quadratic costs sum to \(O(u^{2} \poly(w))\), since
\(h^{2}\le uh\), and summed \(h\) over initializations is \(u \poly(w)\) by
the same restart charges. No circulation is requested.

To see that there are few registrations even without retirement, apply the
branching argument of \cite{korogi-pair}~\S{}7 up to \((11.5)\). In a size
band \([s,2s)\), every older root meets a new one in at most \(2\kappa\)
times the size of the new one, by summing the overlap test on the old
partition. From a site carrying \(r\le w\) marks in that band use the latest
root walk for \(O(w/\alpha^{2})\) steps or until a split, then follow each
branch on its own latest registration graph. Every incident row existed at
all earlier registrations. The probability of staying together for the full
walk is \(\le 4\kappa\) by mixing, so complete splitting succeeds with
probability \(\ge.9\). On a fixed binary tree, averaging over starts, each
unbranched walk is substochastic in columns and each split gives the product
of child averages times \(O(P)\) by raw partner multiplicity. Summing tree
shapes, lengths and leaf orders gives
\[
\frac{|\bigcap_{j=1}^r S_j|}{n}\le (P\poly(w))^r\prod_{j=1}^r\frac{|S_j|}{n}.
\]
The polynomial besides \(P\) is independent of \(A\). At \(r=w\) the right
side is below \(1/n\). Thus each site meets \(O(w^{2})\) roots. At a
snapshot, distinct current expanding parts cannot strictly contain one
another by preservation and connectivity. Counting the partner at the
outside endpoint of each crossing within \(S\) gives
\cite[(11.6)]{korogi-pair},
\[
\alpha D\min(|S\setminus U|,|S\cap U|)\le|S\setminus U|\,|U|.
\]
Consequently \(|S\cap U|\le O(P/(\alpha n))|S||U|\), a small enough fraction
of both for the same branching argument at a single time across bands
(probability of no split \(O(P^{-5}/\alpha)\), even for \(O(w^{2})\) marks).
This proves Section~\ref{sec:B1}'s full intersection bound, choosing \(A\)
large. At zero, singletons alone suffice.

Summed over the fine sequence, total root size is \(O(nw^{2})\), all
smaller-side charges \(O(nw^{3})\) by halving. The preceding costs are \(O(M
\poly(w))\), and permanent cuts cost \(O(\delta Dw^{3}n)\), less than \(M
w^{-B_{0}}\) by choice of \(\delta\). At zero add all singletons with cost
\(n\). If keeping original descendant expressions for this last step, each
singleton under several roots can be repeated, or one can use the singleton
basis with the entire site set charged. The number of restarts of the chart
search after new registrations is polynomial in \(w\) independently of
\(A\), using the promised minimum batch volume.

\section{Deterministic approximation at two scales}\label{sec:C2}

We need moderately accurate row sublists, and very sparse approximations for
numerical work. The second kind need not consist of rows. All exponents are
fixed, including very small positive constants. Use ordinary dyadic
precision, charging for lengths. The following proofs also specify how to
avoid multiplying a cost per item of a primary graph by an extra polynomial
depending on the sampling exponent \(A\) of Section~\ref{sec:C1}. Here and
in related arguments a dyadic power comparable to \(n\) raised to a fixed
exponent is obtained by rounding a corresponding multiple of \(w\).

\subsection{A row Gram primitive}\label{sec:C2.1}

Suppose \(Z\) has a list of \(m\) entries each of absolute value \(\le
1/D_{1}\) with support degree at most \(D_{1}\) in rows and columns, on a
common polynomial grid, \(n^{.465}\le D_{1}\le n\) (constant factors
harmless). With \(K=n^k\) rounded, \(0<k<.0001\), one obtains a product
representation of rank \(O(n K/D_{1})\), with error in operator norm \(\le
n^{-k/12}\) and cost
\[
(m+n^{1.98}) n^{O(k)}\mathrm{poly}(w).
\]
Both factors have polynomially bounded norms and can be rounded to a common
polynomial grid. There is also a regime \(K=w^c\) for large fixed \(c\),
with error \(O(\sqrt{w} K^{-1/10})\) and cost \((m+n^{1.98})\poly(w)\). When
\(D_{1}\ge n^{.98}\) the exponent 1.98 may be decreased to 1.4. Constant
changes of the support or size bounds are absorbed by rescaling.

First note a balancing device. Partition row names, carrying their support
incidences with them, by a full binary tree. Require at every bisection
column counts and row count in a child to be half the parent count \(a\)
with error \(O(\sqrt{(a w)}+w)\). Use conditional expectations of even sign
moments of order \(2w\) normalized by \((C\sqrt{(a w)})^{2w}\) for \(a>0\).
Expected numerators are \(\le(2w a)^w\) by pairing, so a sufficiently small
accumulated numerical error is harmless. Precompute the moments up to order
\(2w\) of sums of \(l\) independent signs for \(0\le l\le n\) by binomial
recurrence. Evaluate the conditional moments with assigned partial sums to
absolute error \(n^{-12}\) by ordinary short rational arithmetic
(\(\poly(w)\) bits). Only incident lists change for a sign, and the total
count test. Thus this costs \((n+m)\poly(w)\) in any level. Iterating via
\(\sqrt(a/2+C\sqrt{(aw)}+Cw)\le \sqrt{(a/2)}+C'\sqrt{w}\) gives endpoint
upper counts \(O(a/L+w)\) for initial count \(a\) and \(L\) leaves.

Put \(T_{1}=n/D_{1}\) and \(r\approx T_{1} K\). Form \(P_{1}\) dyadic leaves
with \(r\le n/P_{1}<2r\). Retain all rows in the leaves and, at each merge
of two retained lists, keep approximately half. For row \(z_i\) define the
direct sum
\[
X_i=D_{1} z_i^T
z_i\ \oplus\ \operatorname{diag}(1_{\mathrm{support}\ z_i})\ \oplus\ (1/T_{1}).
\]
At each merge there are \(O(r)\) rows and \(O(K)\) per column. Split them
once more by the balancing device into \(L\approx \sqrt{K}\) groups, with
\(O(r/L)\) rows and \(O(K/L)\) per column. Each group sum is PSD bounded by
\(C K/L\) times the identity. For the first block, the submatrix of \(Z\)
has maximum absolute row sum \(\le 1\), column sum \(O(K/(L D_{1}))\).
Divide group sums by \(CK/L\) to obtain \(Y_j\preceq I\) summing to
\(O(L)I\).

The matrix signing device used here and later works as follows. For
\(0\preceq Y_j\preceq I\) with sum \(\le C L I\) and \(\theta\) comparable
to \(L^{-1/2}\) dyadic, maintain
\[
H_\pm=\pm\theta\sum_{\mathrm{assigned}}\sigma_j
Y_j+\theta^2\sum_{\mathrm{unassigned}}Y_j,\qquad \Phi=\operatorname{tr}\exp
H_++\operatorname{tr}\exp H_-.
\]
The initial potential is \(O(n)\). On setting one sign the average
exponential of the increment to either \(H\) is \(\le I\) by the scalar cosh
bound in an eigenbasis of \(Y_j\). Golden--Thompson gives a choice not
increasing \(\Phi\). Selecting by approximate evaluations of absolute error
\(n^{-10}\) is enough. Thus \(\Vert \sum \sigma_j Y_j\Vert \le
O(w\sqrt{L})\). In the row merge we obtain disparity \(O(wK/\sqrt{L})\le
K^{4/5}\) in \(X\), taking \(c\) sufficiently large for polylogarithmic
\(K\). Keep positive groups. The column and row caps propagate since
additive errors \(O(K^{4/5})\), resp. \(O(T_{1}K^{4/5})\), per level are
summably small in comparison with \(K\) and \(r\). With \(S\) the final list
restore the factors two level by level to get
\[
\|Z^TZ-P_{1} S^TS\|\le O(w P_{1} K^{4/5}/D_{1})=O(w K^{-1/5}).
\]
For \(\lambda\) comparable to \(K^{-1/5}\), use as answer
\[
(Z S^T)(S S^T+(\lambda/P_{1}) I)^{-1} S.
\]
Indeed the error is \(Z\) times \(\lambda(P_{1} S^T S+\lambda I)^{-1}\), of
squared operator norm \(O(wK^{-1/5})\) by the previous bound and
\(x\lambda^{2}/(x+\lambda)^{2}\le \lambda\). This also covers a matrix with
very few entries.

At a merge compute the Gram on the entering rows by summing sparse outer
products in the columns. Total cost per level \(O((m+n)K \poly(w))\).
Compute traces of positive powers in the first block of \(H\) by cyclic
permutation on that Gram with a diagonal of row coefficients, and the zeroth
trace separately. Scalar blocks can use only currently touched columns.
Taylor expansion through \(O(K+w)\) terms suffices for the exponential since
the norm is \(O(K)\) and we can afford \(n^{-20}\) errors per eigenvalue.
All denominators may be common, Taylor powers and factorials have
\(O((K+w)\poly(w))\) bits. Use Strassen's~\cite{strassen} seven products on
two-by-two blocks, giving exponent \(\log_{2}7<2.81\). With one common
denominator on each input, work on the numerators. The additions in \(O(w)\)
recursive levels add \(O(w)\) bits beyond the length bound for individual
products. The small products at all sign tests cost \(O(n r^{1.81}
n^{O(k)}\poly(w))\) since there are \(O(n/r)\) merges. The final inverse has
polynomial conditioning. One can use recursive block inversion. All
principal blocks and their Schur complements have the same positive lower
and upper eigenvalue bounds by restriction and inversion. With rounding, use
slightly looser bounds, paying a fixed polynomial factor for perturbations
of inverse and product per level. In more detail, form a first inverse
recursively, round its Schur complement, invert this recursively, then
assemble the blocks. Each recursive argument has eigenvalue bounds within
\(n^{-10}\) per depth of those of its parent once the first inverse error is
\(\le n^{-C}\) with a sufficiently large fixed \(C\). By the inverse
difference identity and triangle inequality the output error recurrence is
\(\le n^{C'}\) times the sum of the two child errors and rounding, with
fixed \(C'\). Over \(O(w)\) levels a sufficiently large multiple of
\(w^{2}\) fractional bits yields any desired inverse polynomial accuracy and
validates the induction. Use common finer grids before rounding final
factors. \(Z S^T\) uses the column cap. Rectangular products with thin
dimension \(r\) are charged by square blocking at \(O(n r^{1.81})\) up to
the same overheads. The displayed costs follow since \(r\le n^{.536}\) for
large \(n\). Nothing costs \(nD_{1}\) if only \(m\) entries are present.

\subsection{A norm selection calculation}\label{sec:C2.2}

For even \(p\), the \(p\)-th Schatten power \(\Psi(A)=\operatorname{tr}
A^p\) on a symmetric matrix has derivative \(p \operatorname{tr}(A^{p-1}
H)\) and absolute second derivative at most \(p(p-1)\Vert
A\Vert_p^{p-2}\Vert H\Vert_p^{2}\) in direction \(H\). The difference of
divided gradients at two arguments of norms \(\le z\) has dual norm
\(\le(p-1)z^{p-2}\) times their \(p\)-norm distance. These facts follow by
expansion and trace H\"{o}lder. Rectangular matrices use symmetric
dilations. Thus, given centered increments \(\Delta\) of bounded operator
norm, to build a short average of \(J\) choices consider the partial sum
\(A\) divided by the final \(J\). Choose at each step a small linear score
against \((A')^{p-1}\), \(A'\) an operator \(\eta\) approximation. One may
also approximate each \(\Delta\) to this accuracy for scoring. If the
average candidate \(\Delta\) is zero, minimizing this latter score costs, in
the true divided derivative at \(A\) of norm \(\le z\),
\[
O(p z^{p-2} n^{2/p}\eta)
\]
for \(z\le 1\), provided \(p n^{1/p}\eta \ll z\). The same estimate has an
extra \(O(w)\) factor when using a path of \(O(w)\) successive binary
mean-preserving splits, at each of which the lower approximate score is
chosen. These bounds follow from the difference estimate and \(\Vert
A'\Vert_p\le z+O(n^{1/p}\eta)\). The second order contribution over \(J\)
updates is \(\le O(p^{2} z^{p-2} n^{2/p}/J)\) when \(p n^{1/p}/J\ll z\). If
their total (including the factor \(p\) on the first derivative) is
\(o(z^p)\), induction from zero shows the final operator norm \(\le z\). Use
the bounds at \(z\) for every step, including the proof no step can exit the
ball. In particular this works with \(p\) comparable to \(w\), \(z\) inverse
polynomial in \(w\) and \(1/\eta,J\) sufficiently large fixed powers of
\(w\), or with fixed \(p\) very large and power-law savings.

\subsection{Row sublists}\label{sec:C2.3}

From a primary snapshot of \(O(M)\) rows (including after any deletions),
let \(J\) be a power of two from 1 to \(n^t\) for a fixed \(t\ll.0002\). Use
the following approximation simultaneously on all sixteen role matrices,
normalized by \(1/D\). With any requested inverse-polynomial-in\(-w\) error,
cost \((M+n^{1.9})\poly(w)\) with exponents independent of \(A,J\), one can
select a multiset of original rows at normalization \(J/(K' D)\) with \(K'\)
fixed polynomial in \(w\), having that operator error on each matrix, at
most \(O(K'D/J)\) occurrences per site and at most \(K'\) copies per
original row. The error of each matrix on vectors supported on \(n^{1-b/4}\)
sites, \(b=.0002\), is also at most \(n^{-c}\) for fixed \(c>0\). Choose for
instance \(t<b/1000\).

Bisect into \(J\) colors with the simultaneous count tests of
Section~\ref{sec:C2.1} on each role cell and vertex incidence list. At each
split the error from halving count \(d\) is \(\le n^{-2t}d+O(n^{5t})\) by
the previous \(\sqrt{(dw)}\) bound. Thus after scaling back by \(J\) each
count has error \(O(n^{-t}d+n^{6t})\) by summing the geometric terms, taking
large \(n\). Single counts give the per-color degree \(O(D/J)\). On cells of
original count \(>n^{10t}\) the error normalized by \(D\) has row and column
sums \(O(n^{-t})\). On the others the scaled original and each color
individually have bounded row and column sums with entries \(O(n^{10t}/D)\).
This gives the small-support bound since each column norm is
\(O(n^{5t}/\sqrt{D})\), using Cauchy--Schwarz on the input. On these light
cells split each color and original into \(O(w)\) binary layers. For weight
\(1/d'\) the degree is \(O(d')\), where \(d'\ge \Omega(D/n^{10t})\). If
\(d'>n\) use \(n\) and rescale. Apply Section~\ref{sec:C2.1} with \(K\) a
sufficiently large power of \(w\) to approximate each operator to any
desired inverse polynomial in \(w\). Rank per color including layers is
\(\le n^{12t}\), since \(P\) and all \(\log\) powers are \(n^{o(1)}\). Total
cost uses actual list lengths, the extra \(n^{1.4}\) term even multiplied by
\(J\) is affordable. Compute approximate differences to the original,
dropping the heavy cells of tiny error, dilate and take a direct sum over
the roles.

Use Section~\ref{sec:C2.2} with \(p\) comparable to \(w\) on these \(J\)
candidate differences. Their exact mean is zero. Take \(K'\) choices with
repetition (\(K'\) here plays the role of the number of updates of
Section~\ref{sec:C2.2}). Their approximate products and powers and all
scores are computed through thin factors by cyclic trace. At dimension
\(n^{12t}\) times polynomial logs they cost \(n^{1+O(t)}\poly(w)\) even over
all colors, with \(O(t)\) bounded for instance by \(100t\). Use common
dyadic grids and exact powers, with polynomially many bits in \(w\). The
averaged sample consists of the selected colors, with repeats. Its rank may
be full, and its Gram is PSD and annihilates the true kernel. The other
bounds hold because they hold for every color. The \(J=1\) case is
immediate.

\subsection{Sparse numerical operators with power savings}\label{sec:C2.4}

We record the stronger auxiliary routine used only \emph{after}
Section~\ref{sec:C2.3} with \(J\) of order \(n^t\). For fixed \(e>0\) and
small \(d>0\), on a list of \(m\) nonnegative entries with row and column
sums \(\le 1\) and \(O(w)\)-bit common dyadic grid, one can in deterministic
\(O((m+n^{1.996})n^e)\) obtain nonnegative dyadic approximants on the same
support (zeroing allowed) with both support degrees \(\le n^d\), absolute
sums \(\le 2\) and additive operator error \(n^{-c_{0}}\) for a fixed
\(c_{0}>0\). Take \(e<t/4\). The step is separate from the log-precision
requirement of the final chart. Constant multiples and symmetric averaging
are harmless.

\emph{Preliminary reduction.} Decompose the input into binary layers of
weight \(1/D_{1}\), truncating the nominal \(D_{1}\) to \(n\) with a
compensating external multiplier when necessary. A dyadic dimension within a
factor two may be used throughout. Reduce layers with \(D_{1}\) above a
dyadic \(d_{0}\) comparable to \(n^{.47}\) to support degree \(\le
n^{.471}\). A split on the underlying bipartite graph gives two half-graphs
by alternating on paths and even cycles with degree discrepancy at most one
at each vertex. This follows by pairing incident edges, following the
resulting trails, and alternating colors. Double weights. At nominal degree
\(d\) the actual degree is at most \(d+2\), and final row and column sums
differ from the original by \(O(1/d_{0})\). At each of \(J_{0}\approx
n^{k/100}\) selections thin a fresh copy along such a path from the original
layer to degree \(d_{0}\), choosing at each binary split the smaller
approximate linear score of Section~\ref{sec:C2.2}, with the original layer
subtracted. The \(p\) is fixed even with \(1/p<k/20000\), \(z=n^{-k/1000}\),
\(\eta=n^{-k/13}\). Approximate the dilation of every considered layer,
original and previously selected layers by Section~\ref{sec:C2.1}, using a
small enough \(k\) after \(e\). They have nominal degrees above \(n^{.465}\)
and satisfy the bounds there after fixed rescaling. For the current divided
sum \(A\) use its corresponding linear combination of approximations. The
score rule of Section~\ref{sec:C2.2} applies because each choice between two
candidates preserves its parent in mean. In fact \(w p^{2}
n^{2/p}(\eta+1/J_{0})=o(z^{2})\). Thus their average has the claimed error
\(z\). The combined inner dimension for scores is \(\le n^{.54}\), products
cost \(O(n(n^{.54})^{1.81}\poly(w))\) by square blocking and cyclic traces.
\(O(w)\) levels and \(J_{0}\) selections fit
\((m+n^{1.98})n^{O(k)}\poly(w)\). All denominators can be dyadic with common
powers of polynomial size since \(p\) is fixed. The total support of this
average per vertex is \(\le n^{.471}\). Keep lower layers unchanged.
Re-expand these preliminary outputs into bits, so \(O(w^{2})\) layers
remain. Each has support degrees \(\le n^{.471}\) and sums bounded by a
constant. We may reduce each bit's nominal degree to at most a dyadic
comparable to \(n^{.471}\) with an external multiplier \(\le 1\).

\emph{A sparse potential.} We first sparsify one such normalized layer
\(M_{1}\) in symmetric dilation, with a given linear score \(W\) on its
edges, in \(O(n^{1.993})\) work. Keep layers with nominal degree \(\le
n^{d/4}\) directly. We shall obtain \(B_{1}\) of support degree at most
\(n^{d/2}\), sums differing by \(O(n^{-d/8})\), satisfying
\begin{equation}
\begin{gathered}
\langle W,B_{1}-M_{1}\rangle\le0,\\
 \|(B_{1}-M_{1})v\|\le n^{-c_1}\|v\|\quad\text{on supports of size}\le n^{.51}.
\end{gathered}
\label{eq:C.4}
\end{equation}
Take \(u\) comparable to \(n^{.52}\), \(s\) a dyadic comparable to
\(n^\sigma\) for a fixed tiny \(\sigma \ll \min(d,.00001)\), \(l\) fixed
with \(\sigma l\ge 8\), \(q\) even with \(4/q<\sigma\). Put \(B=1/(u s)\),
\(S=B^q\). For symmetric \(A\) of absolute row sums \(\le 1\) use
\[
\Phi(A)=\sum_{j=2^i,\ 0\le i\le l} s^{-q(l-i)}\sum_{a,b}|(A^j)_{ab}|^q.
\]
For directions \(H\) with bounded absolute row and column sums,
\[
|D\Phi[H]|\le O(s)(\Phi+S),\qquad|D^2\Phi[H,H]|\le O(s^{2})(\Phi+S).
\]
Indeed multiplication by any of these bounded-sum matrices costs a constant
in entrywise \(q\)-norm by Jensen. In any differentiated product with \(j\ge
2\) a run of \(\ge j/2\) powers persists after one differentiation, and for
\(j\ge 4\) a run of \(\ge j/4\) after two. The corresponding lower power in
\(\Phi\) pays its weighted \(q\)-norm with loss \(s\) and \(s^{2}\)
respectively. Smaller degrees use the raw \(O(n^{1/q})\) bound and their
tiny weights. Apply H\"{o}lder term by term.

When \(\Phi \le S\) approximate the gradient by \(G\) so that its score on
every such \(H\) differs by \(O(n^{-3\sigma} S)\). Compute powers by
repeated multiplication by \(A\), deleting entries below \(B n^{-8\sigma}\)
in magnitude at each step. Sup error is \(O(B n^{-8\sigma})\), since all
degrees are fixed and absolute sums bounded. Thus entrywise \(q\)-error is
\(O(B n^{-7\sigma})\). For each \(j=2^i\) form
\[
Q_j=q s^{-q(l-i)}(\widehat{A^j})^{\circ(q-1)}
\]
with entrywise power. Its entrywise \(1\)-norm is \(O(n^{2/q} S/B)\). The
error in dual \(q\)-norm is \(O(n^{-7\sigma} S/B)\) times \(s^{-(l-i)}\),
using the difference of powers and H\"{o}lder. Paired with the differential
of \(A^j\) the error is \(O(n^{-6\sigma}S)\) by the same run estimate as
above. Compute the adjoint products \(A^a Q_j A^{j-1-a}\) by repeated
multiplication, deleting below \(S n^{-4\sigma}/n\) at each step. This
causes \(O(S n^{-4\sigma})\) additional score error using the sup bound and
\(\sum|H_{ij}|=O(n)\). Symmetrize the sum. The powered matrices use \(O(nu
n^{9\sigma})\) entries by total absolute sum. The adjoint products use
\(O(nu n^{6\sigma})\) by the bound on \(Q_j\). Here \(A\) has degree
\(O(n^{.471})\), hence time per gradient is \(O(n^{1+.52+.471+10\sigma})\)
up to \(\log\) factors. Thresholds, coefficients and fixed powers may be
taken on common polynomial grids. A very large constant multiplying \(w\)
bits still uses constantly many words.

Start at zero with \(J_{2}\approx n^{6\sigma}\) dyadic steps. Here \(A\) is
the sum of earlier errors divided by \(C J_{2}\), \(C\) a large constant to
give the absolute sum bound on all segments. Within a step use successive
Euler splits as above down to nominal degree comparable to \(n^{d/8}\). To
respect \(W\), keep a convex combination of at most two current candidates
with \(W\) score exactly equal to that of \(M_1\) and minimum gradient \(G\)
score. Initially \(M_{1}\) suffices. On splitting each current one, their
children form at most four candidates. Averaging each pair recovers its
parent, so the minimum does not increase. A minimizing mixture of at most
two exists by linearity and the single scalar condition, computable by
comparing individual scores and interpolating them. This does not require
multiplying many previous rational coefficients together. On reaching the
last degree round the mixing coefficient to a mesh \(O(n^{-6\sigma})\)
toward the smaller \(W\) score. Thus \(W\) does not increase. This costs
\(O(n^{-5\sigma} S)\) in gradient score by the first derivative and the
score error. The derivative on the selected discrepancy is at most
\(O(n^{-3\sigma}S)\). By Taylor the increase of \(\Phi/S\) per step is at
most
\[
O(n^{-3\sigma}/J_{2}+n^{2\sigma}/J_{2}^{2}).
\]
Use the bounds up to first contact with 1 on any segment, ruling it out
since the cumulative bound is \(o(1)\). The final average \(B_{1}\) has
degree \(O(J_{2} n^{d/8})\le n^{d/2}\) and the desired sum error. On every
principal set of size \(\le u\), the final \(A\) has absolute unit Rayleigh
quotient \(\le O(s^{-1/2^l})\) by the coordinates of \(A^{2^l}\), all
bounded by \(B\), and power means. For a unit \(v\) supported on \(\le
n^{.51}\), the output has \(1\)-norm \(O(n^{.255})\). Outside its \(u/2\)
largest entries its \(2\)-norm is \(O(n^{-.005})\). On their union with the
input support use the principal bound. This proves \eqref{eq:C.4} for a
fixed \(0<c_{1}<.001\) after undoing \(C\). Across \(J_{2}\) steps the time
is \(\le O(n^{1.993})\) by choice of \(\sigma\). To make \eqref{eq:C.4}
exact for the \(W\) score use exact arithmetic on the stated polynomial
grids for \(W\), score interpolation and final rounding.

\emph{Extending to all inputs.} Let \(A\) be the sum of any selected
discrepancies from \eqref{eq:C.4} divided by the final number of selections.
Then \(A\) still obeys the vector bound in \eqref{eq:C.4}, with degree
\(O(n^{.471})\) on its original support and bounded absolute sums. It can be
approximated to error \(n^{-c_{2}}\) for some fixed \(c_{2}>0\) by a
symmetric matrix \(A'\) of rank \(\le n^{.50}\), in \(O(n^{1.991})\) work.
To see this approximate \(A^h\) for even fixed \(h\ge 2/c_{1}\). Keep a
sparse piece \(S_i\) and accumulated thin products, starting \(S_{0}=I\).
Multiply the thin products on the left by \(A\). Multiply \(A S_i\)
\emph{exactly} by sparse multiplication and keep as \(S_{i+1}\) the entries
of magnitude \(>C_h n^{-.51}\), with \(C_h\) a constant dominating all
intermediate absolute sums. This enforces support degree \(\le n^{.51}\).
Thus
\[
\|S_{i+1}\|_F\le n^{-c_{1}}\|S_i\|_F.
\]
The exact multiplication reads \(O(n^{1+.471+.51})\) incidences. In its
omitted light part use \(O(w)\) signed binary layers, each with nominal
degree \(\ge \Omega_h(n^{.51})\) and actual degree bounded by \(O_h\) of
that nominal value. Apply Section~\ref{sec:C2.1} with a sufficiently small
\(k'\) so the full work fits \(n^{1.99}\) and the sum of all the ranks
remains \(<n^{.50}\) with slack. Append their approximations to the thin
list. This costs only inverse-polynomial operator error per step, propagated
for a fixed number of multiplications of bounded norm. Discard the remainder
with norm \(\le \sqrt{n} n^{-hc_{1}}\). Hence obtain \(L=U V^T\) of error
\(n^{-z}\) to \(A^h\), for fixed \(z>0\), with polynomial factor norms. For
\(P_{2}=U(U^TU+\xi I)^{-1}U^T\), \(\xi\) a sufficiently small inverse
polynomial, one has \(0\preceq P_{2}\preceq I\) and \(\Vert(I-P_{2})U\Vert
\le \sqrt{\xi}\). Consequently \(\Vert(I-P_{2})A^h\Vert \le 2n^{-z}\).
Spectral power means on \((I-P_{2})v\) give \(\Vert A(I-P_{2})\Vert
\le(2n^{-z})^{1/h}\), and \(P_{2} A P_{2}\) supplies \(A'\). Compute it with
slack by the inversion and multiplication method of Section~\ref{sec:C2.1}.
All sparse times thin products fit as \(.471+.50<1\).

Finally make \(J_{3}\approx n^\beta\) selections in \eqref{eq:C.4} for each
layer \(M_{1}\). Choose fixed \(0<\beta<\min(.0001,c_{2}/10,d/10)\), \(p\)
even with \(1/p<\beta/20\). At each step compute \(A'\) as above,
\(W=(A')^{p-1}\) on the support of \(M_{1}\), using thin products and
\(O(n^{.50})\) operations per entry. \(W\) is exact on a polynomial grid in
the rounded factors. Use \eqref{eq:C.4}. By Section~\ref{sec:C2.2} with
radius \(n^{-\beta/5}\), \(\eta=n^{-c_{2}}\) and nonpositive score at the
approximate gradient, the average has operator error \(\le n^{-\beta/5}\).
Total work for this last portion is below \(n^{1.996}\). The degree bound
across all layers follows from \(\beta<d/10\) and the untouched small
layers, while the total sum errors \(o(1)\) give the absolute bound 2. This
proves the numerical routine.

\subsection{Assembling the matrix}\label{sec:C2.5}

Write \(G=F_{0}^TF_{0}/D\), \(\Pi\) the sum of projections on individual
normalized current indicators. Use the actual sample Section~\ref{sec:C2.3}
with \(J\) comparable to \(n^t\). The cost of Section~\ref{sec:C2.4} on this
sample is \(O((M K'/J+n^{1.996})n^e \poly(w))\), truly subquadratic.
Approximate interactions separately before restoring signs, average with
their transposes, keep the single-role degree diagonals accurately. In
particular the degree diagonal minus the opposite interactions (including
loops) yields a symmetric \(Z\)-matrix \(H_{+}\) with nonpositive
off-diagonal entries. It has restricted error \(n^{-c}\) on inputs with
\(\le n^{1-b/4}\) sites relative to \(G\), since omitted partner entries are
\(\le 1/D\) and their normalized sums bounded. For the full signed
approximation include partner adjacency. Approximate each mean projection
using a constant-degree expanding multigraph. Start from the
Margulis--Gabber--Galil~\cite{hlw} square of side \(\lceil \sqrt{h}\rceil\)
for \(h\) sites, identify at most four copies per site and add loops to make
the lazy walk symmetric stochastic of fixed dyadic denominator. Expansion
stays bounded below since the smaller preimage size dominates the original
smaller size. Power to a sufficiently small constant times \(w\) steps,
choosing the constant to keep support degree and multiplication work \(\le
n^{d/2}\) per site. Mixing gives operator error \(n^{-\Omega(d)}\). Sum over
parts using the per-site membership bound also for the operator error, by
Cauchy--Schwarz. Thus one gets a symmetric \(H\) approximating \(G+\Pi\),
with any specified inverse polynomial in \(w\) global accuracy and power
accuracy \(n^{-c}\) on the same small supports. Both \(H_{+}\) and \(H\)
have degree \(\le n^d\) (use smaller fixed \(d\) initially), absolute row
and column sums \(O(w^{3})\), and a common dyadic grid with \(O(w)\) bits.
Pins can be added exactly. The accuracy is obtained without a global
spectral shift on local tests.

\emph{Accounting details.} In Section~\ref{sec:C2.3} the objects being
bisected are row \emph{occurrences} of a history and can be more than \(n\).
Use the same count argument on just the individual incidence and cell lists,
each of length \(\le D\le O(n)\), with no whole-history test. Their degree
guarantees already bound every resulting list length. Alternatively
precompute the scalar moments through the actual listed length \(O(M)\),
still in the primary scan allowance. In Section~\ref{sec:C2.1} one first
aggregates each position and uses its resulting entry bound. All
applications have that bound after binary layering. A constant factor in the
number of rows or columns is handled by padding.

\section{Local certificates and bounded search dimension}\label{sec:C3}

Let \(m=O(w^{2})\) be the membership bound, take \(b=.0002\), \(d\ll
b/1000\) and use \(H_{+}\) and \(H\) of Section~\ref{sec:C2}. Here
\(G=F_{0}^TF_{0}/D\) before temporary repair and \(\Pi\) uses the distinct
current parts of expansion \(\alpha D\). Let \(V=n/w^v\), with \(v\) large,
chosen later. The output of this portion is either a disjoint family for
registration or an explicitly computed starting projection of rank \(\le
n^{1.2b}\), together with fewer than \(V\) temporary sites \(U\). All
operator costs below except constructing the sample or registering a cut are
\(n^{2-c}\poly(w)\) for some \(c>0\).

\subsection{Positive certificates}\label{sec:C3.1}

Work outside an initially empty \(U\). Use \(H_{+}\) restricted to the
complement. For each old part \(S\), add a balanced binary tree with its
sites as leaves and a new variable for each internal vertex. Removed leaves
have value zero. Add linear test vectors evaluating
\[
(s_l z_l+s_r z_r)/s_a-z_a,\qquad z_{\mathrm{root}},
\]
one first test at each internal node \(a\) with children \(l,r\), with \(s\)
counting leaves, and one second test per root. These are tests of an unknown
site-and-auxiliary vector. Include the columns of \(H_{+}\) extended by
zeros. Call the dictionary of all these columns \(B\). The auxiliary
constraints are a way to test a mean with sparse updates even on overlapping
parts.

At each site \(i\) still outside \(U\) seek
\[
\begin{aligned}&
e_i\le B a+d^{\prime}+2\tau_+\mathbf1,\\
&\qquad \quad a\ge0,\;\|a\|_1\le Q_+,\quad
d^{\prime}\ge0,\;\|d^{\prime}\|_1\le1/4,\qquad \tau_+=n^{-1+b/2},
\end{aligned}
\]
where \(Q_{+}\) is a sufficiently large polynomial in \(w\). Minimize half
the squared norm of \(z=(e_i-Ba-d')_{+}\) by conditional-gradient steps.
Start at zero. Put \(x=\Vert z\Vert_\infty\). Accept the inequality if
\(x\le 2\tau_{+}\). The gap to the best vertex in the descent direction is
\[
Q_+\max(0,\max B^T z)+x/4-z_i+\|z\|^{2}.
\]
Here we used \(\langle z,Ba+d'\rangle=z_i-\Vert z\Vert^{2}\). If the gap is
\(\le x/12\) with \(x>\tau_{+}\), the vector \(u=z/x\) satisfies
\[
u\ge0,\quad u_i\ge1/6,\quad \|u\|_\infty=1,\quad
\|u\|_1\le\mathrm{poly}(w)n^{1-b/2},\quad B^T u\le2/Q_+.
\]
In particular the true mean on each old part is at most \(O(w/Q_{+})\) by
induction up the tree. Set original coordinates in \(U\) to zero. This is
the cut case.

Otherwise one can step towards a best vertex, decreasing the objective by
\(\Omega(x^{2}/\poly(w))\). The same statements hold with constant slack for
approximate tests. Take a dyadic step of order \(x/\poly(w)\) using the
known upper bound on squared norm of the direction and the \(1\)-Lipschitz
positive-part map. With objective \(f\), \(f\le \poly(w)x\) by the
\(1\)-norm bound, so there are \(O(\poly(w)/\tau_{+})\) steps by splitting
\(f\) above \(\tau_{+}\) into dyadic bands and using \(x\ge \tau_{+}\)
below. Success persists upon enlarging \(U\). Discard coefficients of
removed \(H_{+}\) columns (off-diagonal entries are nonpositive), restrict
\(d'\), and remove coordinates of those leaves while retaining their
interior variables. Each site need only be tested once.

\subsection{Extracting a cut}\label{sec:C3.2}

The next estimate treats signed witnesses too. Take \(\lambda\) a
sufficiently small inverse polynomial in \(w\). For a vector \(u\) with the
previous mass bound and a real site of absolute value \(\ge 1/6\), set
\(A(t)=\{j:|u_j|\ge t\}\) on real sites. Choose \(c>0\) small compared to
\(b\) and no larger than the exponent for restricted errors in
Section~\ref{sec:C2}. Some \(t\) among \(1/10,(1/10)\lambda^{4}\),... for a
fixed number of steps depending on \(c\) satisfies
\[
|L|\le n^{c/4}|A(t)|,\quad L=A(\lambda^4 t).
\]
Indeed size cannot increase by \(n^{c/4}\) more than \(O(1/c)\) times. All
these sets have size at most \(n^{1-b/3}\). Choose \(s\in[t/2,t]\) with
\[
|A(s-8\lambda t)\setminus A(s)|\le O(w\lambda)|A(s)|
\]
by consecutive steps of width \(8\lambda t\) and telescoping cardinalities,
taking \(\lambda \ll 1/w\). Write \(A=A(s)\), \(z=\sgn(u)1_A\). Then
\[
|z^T(G-H_+)u|\le O(n^{-c}\sqrt{|A||L|}+w^4\lambda^4 t|A|).
\]
Use the restricted error on \(L\), and absolute row sums elsewhere. In the
signed case replace \(G-H_{+}\) by \(G+\Pi-H\).

Rows with two partners in \(L\) have count \(O(|L|^{2})=n^{-\Omega(b)}D|A|\)
by the raw bound and the chosen plateau. On every other row touching \(A\)
there is at most one site per side in \(L\). When both sides have a site in
\(A\), \((hz)(hu)\ge 0\), whether the signs agree or disagree. With only one
such site the product is \(\ge-2\lambda^{4}t\), and is \(\ge \lambda t\)
unless there is a site in the strip \(A(s-8\lambda t)\setminus A\). The
doubly occupied rows have products bounded in magnitude by 16. Thus in the
positive case, using \(z^T H_{+} u\le 2|A|/Q_{+}\), the number of
preservation violations divided by \(D|A|\) is
\[
O(w\lambda+w^4\lambda^3+1/(Q_+\lambda t)+n^{-\Omega(c)}/(\lambda t)).
\]
Each old part is met in fraction \(O(w/(Q_{+}t))\) by the mean bound. Choose
\(\lambda\) and then \(Q_{+}\) so the violation and overlap budgets of
Section~\ref{sec:C1} hold with extra constant slack. All \(t\) involved are
inverse polynomials fixed before \(Q_{+}\). Add \(A\), including \(i\), to
\(U\) and store it for possible registration. The \(A\)'s are disjoint, so
one can stop at total size \(\ge V\) and \(\le 2V\) and give them to
registration. The count of partner doubles in the union is as small as
required by Section~\ref{sec:C1} \eqref{eq:C.2}, first choosing a suitable
\(K_{0}\), then \(v\). Individual sizes are below \(n/P^{6}\). These level
tests require no read of true row lists, just the nonzero entries of \(u\)
and old memberships.

If this registration does not occur, on every subset \(A\) outside \(U\) of
size \(\le n^{1-.6b}\) with \(|S\cap A|\le|S|/(10Q_{+})\) for each old part,
\begin{equation}
{\bf1}_A^T G{\bf1}_A\ge|A|/(4 Q_+).
\label{eq:C.5}
\end{equation}
To prove this, a least eigenvector of the real restriction of \(H_{+}\) to
\(A\) can be taken nonnegative by minimizing the quadratic form on absolute
values. Normalize its maximum to one, extend by zeros and true subtree
means, and test the successful inequality at its largest site. Tests at
auxiliary nodes vanish, root scores are \(\le 1/(10Q_{+})\), \(H_{+}\)
scores on \(A\) are \(\le \max(0,\lambda_{\mathrm{min}})\) and outside are
nonpositive. The extended \(1\)-norm is \(O((1+m w)|A|)\), so
\[
1\le Q_+\max(0,\lambda_{\min})+1/10+1/4+o(1).
\]
Transfer by the restricted error. This proves \eqref{eq:C.5}.

\subsection{A signed approximate inverse}\label{sec:C3.3}

Set \(H_s=H+\theta \operatorname{diag}(1_U)\), with \(\theta\) a positive
dyadic sufficiently small inverse polynomial depending on \(\alpha,m\). Seek
at each site a signed \(a\) with \(\Vert a\Vert_{1}\le Q\) such that \(\Vert
e_i-H_s a\Vert_\infty \le 2\tau\), \(\tau=n^{-1+b}\) and \(Q\ge w\) a larger
polynomial fixed below. Use the same descent without positive part or
\(d'\). The gap for residual \(z\) is \(Q\Vert H_s z\Vert_\infty-z_i+\Vert
z\Vert^{2}\). Failure gives \(u\) normalized in sup norm with \(1\)-norm
\(\le \poly(w)n^{1-b}\), \(\Vert H_s u\Vert_\infty \le 2/Q\). Apply the
preceding level argument with a new \(\lambda\) chosen after
\(Q_{+},\theta\), giving \(|L|\le n^{1-.8b}\). We claim
\begin{equation}
\sum_S\frac{|S\cap A|}{|S|}\sum_{i\in S}|u_i| \le w^{C}\big(1/Q+\lambda^4
t+n^{-c'}\big)|A|
\label{eq:C.6}
\end{equation}
for \(C\) depending on \(m,\alpha\) and absolute-sum bounds, independent of
\(Q,\lambda\) and the sampling exponent \(A\). Here \(c'>0\) is fixed. In
fact let \(e=(G+\Pi+\theta \operatorname{diag}(1_U))u\). The weighted sum
with \(e\) replacing \(u\) on the left is bounded by the right side by
testing \(|e|\) against \(\Pi 1_A\), of \(1\)-norm \(\le m|A|\) and
\(2\)-norm \(\le m\sqrt{|A|}\). Use the restricted approximation on \(L\)
and absolute sums on the complement, as before.

For one \(S\) the restriction of \(Gu\) is the internal graph Laplacian on
\(u_S\) divided by \(D\), plus exterior terms of \(1\)-norm \(\le O(P|S|
\Vert u\Vert_{1}/n)\), by summing absolute partner values at each internal
endpoint (at most two uses per such incidence). Other means besides its own
cost \(\le O(mP|S| \Vert u\Vert_{1}/(\alpha n))\) by the intersection bound
of Section~\ref{sec:C1}. The normalized Laplacian plus its own mean
projection has inverse of induced \(1\)-norm \(O(w/\alpha^{2})\). On the
centered space sum the Neumann series of the lazy walk, which contracts
there by \(1/2\) in \(1\)-norm after \(O(w/\alpha^{2})\) steps by spectral
mixing and norm conversion, and use the mean separately. Absorb the term of
size \(\theta \Vert u_S\Vert_{1}\). Multiply estimates by \(|S\cap A|/|S|\)
and sum, using \(P\) polylogarithmic and the \(1\)-norm bound on \(u\) to
absorb the exterior errors into \(n^{-c'}\). This proves \eqref{eq:C.6}.

In \(z^T H_s u\) with \(z=\sgn(u)1_A\), the mean penalty can have either
sign but costs at most \eqref{eq:C.6}. The pin term is positive, \(\ge
\theta t|U\cap A|/2\). Thus the preservation estimate of
Section~\ref{sec:C3.2} bounds both the violation fraction and the pinned
fraction by arbitrarily small inverse powers, choosing \(\lambda\) first
then \(Q\). Also \eqref{eq:C.6} is at least \((t/2)\sum_S|S\cap
A|^{2}/|S|\). Remove \(U\) and intersections above \(|S|/(10Q_{+})\) from
\(A\). The removed fraction is arbitrarily small relative to \(1/Q_{+}\),
and changed rows cost at most \(D\) per removed site. Every unviolated row
annihilates the old indicator, so the new indicator has \(G\)-energy smaller
than \eqref{eq:C.5} permits. This contradiction proves all signed tests
succeed.

Both types of descent take \(O(n^{2-b/2+O(d)}\poly(w))\) operations
together, with \(O(d)\) at most \(5d\) in the exponent. Implement by
tracking the pre-positive residual and its positive part (or signed
residual), the squared norm and dictionary scores. A step scales by a single
factor in \([0,1]\), adds sparse entries at \(i\) and the chosen columns,
then corrects scores only in incident columns. Maxima including ties and
point values can be maintained in lazy balanced trees with the same
nonnegative scaling on each subtree. Only touched nodes, initially zero
elsewhere, need storage or initialization. Auxiliary tests have constant
support and each coordinate is in \(O(m)\) of them. Use a sufficiently fine
polynomial mesh. As a reference use the exact sequence of dyadic steps
selected, allowing approximate maximizers with additive errors \(n^{-10}\).
The lazy multiplier error is at most the sum of its elementary rounding
errors. All exact coordinate magnitudes are polynomial. Residual errors
propagate by contractions and local additions, positive part is
nonexpansive, and the corresponding score and norm errors increase by at
most a polynomial times the residual and fresh rounding errors at each step.
Thus an arbitrarily accurate inverse polynomial tolerance follows using
\(O(w)\) bits with sufficiently large constants. For example test the gap
against \(x/16\), success against \(1.5\tau\), ensuring either the stated
witnesses or a descent with gap \(\ge x/32\). In the positive case one may
explicitly recompute the residual from sparse coefficients in a failing test
before using the witnesses, with this slack. In the signed case round the
final coefficient rows and recompute the residual exactly on their common
dyadic grid. Enlarging \(Q\) and the tolerance by constant factors for
rounding, obtain
\[
I=C H_s+T',\qquad \max_i\|C_i\|_1\le Q,\qquad \|T'\|_{\max}\le O(\tau).
\]
Each row of \(C\) and \(T'\) has \(\le n^{1-.99b}\) entries because the
signed test needs \(O(n^{1-b}\poly(w))\) steps. No column bound on \(C\) is
claimed.

\subsection{Recovering a thin projection without column control}\label{sec:C3.4}

Take \(p=\lceil 4w/\log_{2} w\rceil\) and
\[
\mu^T=\mathbf1^T\sum_{j=0}^p(|C|/Q)^j.
\]
Then \(\mu_i\ge 1\), \(\sum \mu_i\le 2n(p+1)\), and \(\Vert C^j v\Vert \le
Q^j\Vert \operatorname{diag}(\sqrt{\mu})v\Vert\) by absolute row sums and
Cauchy--Schwarz. Compute these weights by sparse multiplications, exactly
with \(\poly(w)\) bits. We select a list \(S\) of \(\le n^{1.1b}\) actual
unweighted rows of \(T'\) such that
\begin{equation}
\|\operatorname{diag}(\sqrt\mu)T'v\|\le.05\|v\|+n^{C'}\|Sv\|.
\label{eq:C.7}
\end{equation}
Split \(\mu\) into \(O(w)\) dyadic bands \([a,2a)\), \(l\) rows per band
with \(la\le 2n(p+1)\). Take \(R\) a power of two comparable to
\(n^{1.04b}\). Keep all if \(l\le 2R\). Otherwise distribute into \(P'\)
leaves with \(R\le l/P'<2R\) using Section~\ref{sec:C2.1}'s bisection on
size and on light columns, those with support count \(<l n^{-.10b}\) in this
band. The remaining heavy columns number \(O(n^{1-.89b})\) by row support.
Each light count per leaf is \(O(R n^{-.10b})\). Merge retained lists in the
tree and keep about half at each merge. For the entering matrix \(U'\) of
\(O(R)\) rows \(u_i\) let
\[
B=U'^T U'+\lambda I,\qquad \lambda=R/(la),\qquad Y_i=B^{-1/2}u_i^T u_i B^{-1/2}.
\]
Their sum is \(\le I\), and each norm \(\le \Vert u_i\Vert^{2}/\lambda \le
n^{-.03b}\), since \(\Vert u_i\Vert^{2}\le \Vert u_i\Vert_\infty \Vert
u_i\Vert_{1}\le n^{-1+b}\poly(w)\). Append directly summed scalar tests for
each light incidence divided by \(R n^{-.10b}\) and for the row count
divided by \(R\). Round these normalizations dyadically to constant factors.
Apply the signing device of Section~\ref{sec:C2.1} after multiplying all
matrices by a common factor comparable to \(n^{.02b}\). Their scaled norms
are \(\le 1\), and their sums have norm \(O(n^{.02b})\) by the inductive
count bounds. Thus discrepancy on all unscaled quantities is \(\le
\varepsilon=n^{-.004b}\). Light counts and total list sizes preserve their
bounds since \(w\varepsilon=o(1)\). In particular for the selected \(U''\)
we have
\[
-\varepsilon B\preceq2 U''^T U''-U'^T U'\preceq\varepsilon B.
\]
Restoring factors of two at every level, squared outputs at one level differ
from those at the preceding one by \(\le \varepsilon\) times the latter plus
\(\varepsilon P'\lambda \Vert v\Vert^{2}\). As \(P'\lambda \le 1/a\), the
sum in this band of \(\mu_i(T'_i v)^{2}\) is \(\le 4aP'\Vert
S_{\mathrm{band}}v\Vert^{2}+O(w\varepsilon)\Vert v\Vert^{2}\). Summing
proves \eqref{eq:C.7}.

The unweighted Gram of \(U'\) costs \(O(n^{2-.99b}R n^{-.10b})\) per level
on light columns. Heavy columns use rectangular multiplication in
\(O((n^{1-.89b}+R)R^{1.81}\poly(w))\) per merge, hence
\(O(n^{2-.89b}R^{.81}\poly(w)+nR^{1.81}\poly(w))\) in total up to logs. The
whitened Gram is exactly \((U'U'^T+\lambda I)^{-1}U'U'^T\), so the small
traces need no square roots. Exact rational elimination on \(O(R)\) rows
with a common entry grid gives a common denominator and numerators of \(O(R
\poly(w))\) bits by minors. Taylor expansions to \(O(n^{.02b}+w)\) terms,
recomputing small traces from scratch for each sign, fit \(n^{1+100b}\) even
using ordinary multiplication. For the light-column scalars tabulate the
trace contributions up to \(n^{-20}\) absolute error for all pairs of
assigned signed count and unassigned count bounded by \(O(R)\), within that
same small cost. Each light incidence thereafter takes only \(\poly(w)\)
work. The setup, including materializing the sparse residual, and selection
therefore take \(O(n^{2-.03b}\poly(w))\).

Let \(E\) be the spectral space of \(H_s\) for \(|\lambda|\le Q^{-2}\). The
iterated inverse identity
\[
I=\sum_{j=0}^{p-1} C^j T' H_s^j+C^p H_s^p
\]
has last term of norm \(\le \sqrt{(2n)} Q^{-p}=o(1)\) on \(E\). Apply
\eqref{eq:C.7} to \(H_s^j v\) and sum, for \(v\) in \(E\). The \(.05\)
contributions are bounded by \(.05\sum Q^{-j}\Vert v\Vert\). Since \(Q^p\)
is polynomial in \(n\), for the stack \(W\) of the rows of \(S H_s^j\),
\(0\le j<p\), we conclude \(\Vert Wv\Vert \ge n^{-C''}\Vert v\Vert\) on
\(E\). Thus the projection of \(W^T\) onto \(E\) has a right inverse of
polynomial norm. The entire \(W\) also has polynomial norm because \(\Vert
H_s\Vert^p\le \poly(n)\).

Take a dyadic \(M'\ge \Vert H_s\Vert\) polynomial in \(w\) and filter \(W^T\) by
\[
V'=(I-H_s^{2}/(M')^{2})^{\lceil C_* w(M')^{2}Q^4\rceil}W^T.
\]
On \(E\)'s complement the response is \(\le \exp(-C_*w)\), and on
\(|\lambda|\le Q^{-3}\) it is \(\ge 1-O(C_*w/Q^{2})\ge 1/2\). Therefore
every unit vector of the latter inner space is approximated within
\(n^{-30}\) by \(V'\) times a vector of norm \(\le n^{C''+2}\), by undoing
the filter on that space and using the preceding right inverse, with \(C_*\)
sufficiently large. There are \(\le n^{1.2b}\) columns. Compute an
orthonormal basis for its numerically significant column space, that is keep
squared singular values above a sufficiently small inverse polynomial to
preserve this approximation within \(n^{-12}\). No near-null inverse is
required. Use planar Jacobi rotations on the small Gram to negligible
off-diagonal error, keeping diagonals above the threshold, and normalize the
retained columns. A constant factor slack in the threshold works. Omitted
operator norm is bounded by the square root of threshold plus off-diagonal
error, retained normalized Gram differs from \(I\) by at most the error
divided by threshold. Use exact orthogonalization as a reference for these
nearly orthonormal columns. Frobenius off-diagonal squared norm of a Gram of
order \(h\) drops by a factor at most \(1-\Omega(1/h^{2})\) at each
largest-pivot exact rotation. Approximate each rotation by bisection with
ample precision as in Section~\ref{sec:B4}. One may choose the exact
orthogonal rotation within the roundoff tolerance and follow its product as
reference, keeping off-diagonal entries of the computed matrix within
arbitrarily small polynomial error. The sparse filter uses contractions. All
prescribed accuracies are fixed inverse polynomials, and the operations on
thin dimensions fit \(n^{1+100b}\poly(w)\) besides the row selection. Denote
the resulting projection by \(Z_{0}\).

For the later heat steps let \(H'=H_s+\varepsilon_{0}I\), with
\(\varepsilon_{0}\) an upper bound on the global error of \(H_s\) against
\(G+\Pi+\theta \operatorname{diag}(1_U)\). Take \(\varepsilon_{0}\)
arbitrarily small inverse polynomial in \(w\), in particular \(\ll Q^{-3}\).
Thus \(H'\) dominates that PSD matrix and exceeds it by at most
\(2\varepsilon_{0}I\). By the preceding inner space estimate and spectral
separation outside the inner space,
\begin{equation}
\|(I-Z_{0})v\|\le n^{-10}\|v\|+\mathrm{poly}(w)\sqrt{v^T H'v}.
\label{eq:C.8}
\end{equation}
All powers in this estimate are independent of \(v\) in the volume
\(V=n/w^v\), and of the primary sampling parameter \(A\). Changing
\(\varepsilon_{0}\) only changes the precision demanded in
Section~\ref{sec:C2}.

\section{From a thin starting space to a large batch or a chart}\label{sec:C4}

\subsection{Deterministic heat, truncation and leverage}\label{sec:C4.1}

Start with \(Z_{0}\) from Section~\ref{sec:C3} \eqref{eq:C.8}. It is stored
as \(L R^T\), initially two copies of the same tall orthonormal basis.
Preserve \(R^T R=I\) and \(\Vert L\Vert \le 1\) up to tiny numerical errors.
Repeatedly apply on the left a heat filter \((I-H'/M')^s\), using \(M'\) a
polynomial upper bound on \(\Vert H'\Vert\). At each step recompress on the
right by rotating to an approximate singular basis of \(L\) using the Gram
of the columns and discarding directions below singular value \(w^{-3}\),
within a factor two. Apply the same retained basis change to \(R\). This
changes the full product in operator norm by \(O(w^{-3})\) and the number of
columns becomes \(O(w^6 r)\) where \(r=\Vert L\Vert_F^{2}\) after that
operation. Use the numerical Jacobi procedure of Section~\ref{sec:C3.4}. A
contemplated row-zeroing may also be followed by recompression.

Stop on \(r\le r_*\) for a sufficiently large fixed polynomial in \(w\) to
be specified last. If the trace dropped by a quarter, repeat. Otherwise
\begin{equation}
\operatorname{tr} L^T(G+\Pi)L\le\operatorname{tr} L^T H' L\le \gamma r.
\label{eq:C.9}
\end{equation}
In fact \(\max_{0\le x\le M'} x(1-x/M')^{2s}=O(M'/s)\) and compression
cannot increase energy. Choose \(s\) polynomially large after specifying
\(\gamma\), independently of \(v\) and \(A\). If rows of squared norm \(\ge
R_{0}r/n\) carry \(\ge r/4\) of the trace, zero them, add the sites to a pin
list and repeat. Use \(R_{0}=w^{v+4}\) up to constants. Each repeat incurs a
constant-factor decrease, so there are \(O(w)\) repeats. Including \(U\),
the set \(B_{0}\) of all pins has size \(O(V)\). Tests and inequalities may
use constant slack. If not repeated and not stopped, go to the search below.

At a stop the final \emph{right} factor \(W=R\) has \(O(w^6 r_*)\) columns.
The conceptual square product \(Z=LR^T\) satisfies
\begin{equation}
\|z-Zz\|\le.01\|z\|+C_0\big(z^T(G+\Pi)z+\|z_{B_{0}}\|^{2}\big)^{1/2}.
\label{eq:C.10}
\end{equation}
Telescope the products of contractions on \(z\), starting at \eqref{eq:C.8}.
Each elementary heat step costs \(\le \sqrt{(z^T H'z/M')}\), each row
zeroing \(\le \Vert z_{B_{0}}\Vert\), and discards cost \(O(w^{-3}\Vert
z\Vert)\) each. Pick the global approximation error \(\varepsilon_{0}\) in
Section~\ref{sec:C3} small enough that the accumulated cost from its
\(2\varepsilon_{0}I\) term is within the displayed \(.01\). \(C_{0}\)
depends only on polynomial powers chosen before \(v,A\) and \(r_*\). Store
the right factor explicitly, rounded to a near-orthonormal dyadic matrix.
The bound with slack holds for vectors perpendicular to its actual columns,
by the same proof. Thin matrices can be rounded to a fine polynomial grid,
making trace error below \(n^{-10}\) on every step. Work is
\(n^{1+O(b+d)}\poly(w)\) with the constant in the exponent bounded for
example by 100. If basis changes are only nearly orthogonal, compare with
the exact orthogonal changes followed to the same accuracy, using
contraction and the bounded number of steps. One may normalize the computed
\(L\) down by \(1+n^{-10}\) to ensure norm \(\le 1\) and use its actual
dyadic entries in \eqref{eq:C.9}, with a factor two slack on \(\gamma\).

\subsection{A variable-rate search list and dot product table}\label{sec:C4.2}

We now have \(r>r_*\) and \eqref{eq:C.9}. Pick a small fixed \(a>0\) with
\(3ba<t\) and \(a<.01\), where \(t\) is the list thinning exponent of
Section~\ref{sec:C2.3}. Take \(J\) comparable to \(r^a\), dyadic, and form a
\emph{fresh} search list for \(F_{0}\) by that section. This time only the
moderately accurate list is needed. Write \(D'=K'D/J\), so degrees are
\(O(D')\) and normalized partner entries at most \(O(PJ/n)\) because any one
row occurs at most \(K'\) times. Its normalized Gram \(G_s\) satisfies
\(\operatorname{tr} L^T G_s L\le 2\gamma r\). We may request the operator
accuracy on each role matrix as small as any inverse polynomial in \(w\)
fixed before \(A\). In particular this applies to partner adjacency and to
\(G_s\) separately. The search computation uses these actual rows, while old
part expansion remains measured on primary rows.

We need many exact dot products of dyadic rows of \(L\). We use Alman and
Vassilevska Williams, \cite{aw}, Theorem 30. Pad to inner dimension \(4^m\)
just above the column upper bound \(O(w^6 r)\), so \(4^m\le r^{2}\le
n^{3b}\) for large enough \(r_*\). Clear a common denominator of \(O(w)\)
bits. In that theorem use \(L_{1}=30m\) and \(t_{1}=\lceil \zeta m\rceil\)
for a sufficiently small fixed \(\zeta>0\). Then
\(\rho=9m/(L_{1}-m+1)<1/2\), the dimension prerequisite
\(\sqrt{\binom{L_{1}}{m}} 3^{L_{1}-m}\le 2n\) holds, and the query bound is
\[
O\left(L_{1}\sum_{j\le t_{1}}9^j\binom m j\right)\le \mathrm{poly}(w)r^{a/2}
\]
by choosing \(\zeta\) small. Its preparation is \(O(\poly(w)
N/r^{c}+n10^{L_{1}})\) for some fixed \(c>0\). The last term is
\(O(n^{1.1})\) by \(b=.0002\) and the bound on \(m\). All quantities in this
use are signed integers of polynomial size. This is the individual query
version of the result. The list scan with a polynomial number in \(w\) of
probes per row therefore costs \(O(N \poly(w)/(P r^{a/2}))\), and \(r_*\)
can cover even the preparation term over all calls. Crucially \(J\)
increases with \(r\), yet grows much slower than \(\sqrt{r}\).

\subsection{Extracting disjoint cuts}\label{sec:C4.3}

In the absence of a heavy-row repeat, between squared lengths \(r/(16n)\)
and \(R_{0}r/n\) lies at least \(5r/8\). Choose a dyadic band \([b',2b')\)
carrying \(\Omega(r/w)\). Write \(u=r/b'\), so \(n/(2R_{0})\le u\le 32n\).
There are \(\Omega(u/w)\) candidate sites in the band. Delete temporarily
from the search list all rows with \(\Vert hL\Vert>\varepsilon \sqrt{b}'\),
at cost \(O(\gamma u D'/\varepsilon^{2})\) by \eqref{eq:C.9} and the fresh
approximation. This is a constant number of dot products per row. For any
candidate \(i\) let
\[
f_j=\langle L_i,L_j\rangle/\|L_i\|^{2}.
\]
Then \(f_i=1\), \(\Vert f\Vert^{2}\le 1/b'\), and \(|hf|\le \varepsilon\) on
the remaining rows. Use absolute values of \(f\) for level sets. All
comparisons with levels use exact squared norms or inner products of the
rounded rows and rational thresholds, and so include negative \(f_j\) of
large magnitude.

For any small inverse powers \(\zeta_{0},\nu>0\) to be fixed before
\(\gamma\), outside old parts of total size \(\le \nu u\) one has for
\emph{all} candidates \(i\), \(\sum_{j\in S}|f_j|\le \zeta_{0}|S|\) on each
remaining part \(S\). To prove it, for each \(S\) consider
\[
\sum_{h\ \mathrm{touching}\ S}\|hL\|^{2}/(D b')+|S|\|\overline L_S\|^{2}/b'.
\]
These sum over \(S\) to \(O(m\gamma u)\), by \eqref{eq:C.9} and membership
\(m\), on the primary graph. Exclude parts where the quantity exceeds a
sufficiently small fixed multiple of \((\alpha \zeta_{0})^{2}|S|\). The
excluded volume follows by Markov. For any site its normalized sum of
\(|f|\) over partners in the primary graph is \(\le O(\sqrt(P/(n
b')))=O(\sqrt{(P/r)})\) by Cauchy--Schwarz, bounded degree and bounded
entry. Take \(r_*\) sufficiently large. On a remaining part the absolute
differences of \(f\) along internal edges are bounded by \(\Vert
hL\Vert/\sqrt{b}'\) plus the two exterior partner magnitudes. Their sum is
therefore at most a small multiple of \(\alpha \zeta_{0} D|S|\). Integrating
the edge cuts gives the corresponding absolute deviation from the median
bound. The small signed mean, also from the displayed test, proves the
assertion. The exceptional parts need not be identified.

Search from an unused candidate \(i\) in the current working graph, making
each row a clique even when some of its sites fall below the tested level.
For \(j=J_{0},J_{0}-1,\ldots,1\) let \(A_j\) be the component of \(i\)
induced on \(|f|\ge j/(4J_{0})\). Here \(J_{0}\) is a sufficiently large
polynomial in \(w\) fixed before \(\gamma\). The components are nested and
their sizes are at most \(16J_{0}^{2}/b'\le n/P^{6}\) by increasing \(r_*\).
Stop at the first \(A_j\) for which \(\le \delta_{1}D'|A_j|\) rows touch it
without exactly one site on each side in it. Take \(\delta_{1}\) as small as
needed compared with Section~\ref{sec:C1}'s budget.

For existence use barriers \(B_j=(n/\sqrt{r})2^{-qj/J_{0}}\). At \(q=0\) all
sets lie strictly below them by \(u\le 32n\) and large \(r_*\). Increase
\(q\) to first contact \(j\). Since \(|A_{J_{0}}|\ge 1\), \(q\le O(w)\). We
have \(j>20\) by \(J_{0}\gg w\) and the slack at zero, and
\[
|A_{j-8}\setminus A_j|\le O(w/J_{0})|A_j|.
\]
For rows touching \(A_j\) round each site's level down from \(4J_{0}|f|\),
capped at \(J_{0}\). A site in such a row of level \(l\ge 1\) belongs to
\(A_l\) for \(l\le j\), and to \(A_j\) if \(l>j\). Charge a row if a partner
of an \(A_j\) occurrence has level \(\ge 1\), or two opposite levels are
positive and sum to \(\ge j-6\). For counting, cap levels also at \(j\). In
each charged case two partners lie in \(A_l,A_k\) with \(l+k\ge j-6\). Their
total count is
\[
O(D' P J J_{0}^{2}|A_j|/\sqrt r)
\]
by the raw search bound and \(B_l B_k\le O(n|A_j|/\sqrt{r})\). On an
uncharged row with one active occurrence the partner is small, so \(|hf|\le
\varepsilon\) forces at least one opposite occurrence of level \(\ge j-8\),
for \(\varepsilon \ll 1/J_{0}\). If it is not active the row hits the strip.
Multiple active occurrences on one side have already been charged. Taking
\(J_{0}\gg w/\delta_{1}\) and \(r_*\) sufficiently large proves existence.
In counting the work, a separate breadth-first scan at each level only
visits the final selected component and its incidence lists, within
\(O((1+D')J_{0}|A_j|)\) probes using time stamps.

Temporarily remove the selected component and \emph{all} incident rows from
further searches. Continue until selected volume \(m'\) reaches
\(\rho_{0}n\) or candidates are exhausted. With \(\rho_{0}\) a small fixed
inverse polynomial, \(r_*\) large enough, one has
\[
c\min(\rho_{0} n,u/w)\le m'\le2\rho_{0} n.
\]
An unused candidate with no rows is still a singleton. Rows deleted by the
initial residual test are negligible compared with \(D'm'\) when \(\gamma
\ll \delta_{1}\varepsilon^{2}\rho_{0}/w\). A later omitted row touching the
new cut was either first touched as a violation, paid at most four times, or
first touched with one role on each side. In the latter case if it also
touches another selected cut then some two partners lie in the union. Such
rows are negligible by Section~\ref{sec:C1} \eqref{eq:C.2} on that union and
the partner operator approximation to the search list, first fixing its
panel parameter, then \(\rho_{0}\), then the approximation accuracy.
Consequently the total preservation violations on the search list are
\(O(\delta_{1}D'm')\).

For each \(A_j\) transfer its squared indicator energy to the primary graph
by operator approximation, summing errors using disjointness. Nonzero
energies detect every violation except balanced doubles, which are again
bounded by Section~\ref{sec:C1} \eqref{eq:C.2} on the primary union. Delete
from each proposed cut every intersection larger than \(\kappa|S|\) with an
old part. Only exceptional parts of the uniform absolute-mean assertion can
cause this, by taking \(4J_{0}\zeta_{0}<\kappa\). Their total size \(\nu u\)
is negligible for \(\nu \ll \delta_{1}\rho_{0}/w\) by \(u\le 32n\). Changing
this many sites costs \(O(\nu u D)\) added violations. Thus
Section~\ref{sec:C1} receives a batch of volume
\(\Omega(\min(\rho_{0}n,n/(R_{0} w)))\) with all required properties. The
provisional positive cuts are ignored in this case. The choices leading to
\(\gamma\) use neither \(R_{0}\) nor \(A\), and the overlap cleanup and
permanent deletions use only primary list scans.

\section{Temporary repair, bit height and the actual chart}\label{sec:C5}

The stopping condition \eqref{eq:C.10} of Section~\ref{sec:C4} holds before
repair. Its right factor \(W\) is available as an explicit dyadic
near-isometry with polynomially many columns in \(w\). Let \(P_{0}\) be the
list of old parts, and \(\Pi_{0}\) the sum of their separate mean
projections. We need two conclusions on one and the same final sublist \(F\)
of \(F_{0}\). Write \(G=F^TF/D\) for it in this section.

\subsection{Local repair}\label{sec:C5.1}

Apply the flow of \cite[Lemma 10.1]{korogi-pair}, \S{}\S{}10.1--10.3, to
\(U=B_{0}\) in \eqref{eq:C.10}. It gives a list \(P_{1}\) of disjoint
temporary preserved parts, expansion \(\alpha_{1} D\) in \(F\), and for any
prescribed inverse polynomial \(\tau\),
\begin{equation}
\|z_{B_{0}}\|^{2}+\|(F_{0}\setminus F)z\|^{2}/D \le\tau\|z\|^{2}+C_2(z^T G z+\Pi_1[z]).
\label{eq:C.11}
\end{equation}
Here \(\Pi_i[z]=\sum_{S\in P_i}|S|\bar z_S^{2}\). We detail the hypotheses
needed in this use. The other estimate of \cite{korogi-pair}~\S{}9 giving
delocalization is not used. The only small-set input of the flow is that the
number of rows with partners in a growing set \(V'\) is a sufficiently small
inverse-polynomial fraction of \(D|V'|\) for \(|V'|\le 10|B_{0}|/\beta+1\).
This follows from Section~\ref{sec:C1} \eqref{eq:C.2}, with another
\(K_{0}\) and \(v\) large enough. For the deterministic expansion on the
frozen pieces use Section~\ref{sec:C1.2} with a fixed inverse-polynomial cut
budget. It fixes \(\alpha_{1}\) before the choices of \(\beta\) and partner
tolerance \(\theta\).

For clarity, the accounting behind the use of that flow is as follows. Start
at \(B_{0}\) with \(D\) units of supply per site and active absorption cap
\(\lceil \beta D\rceil\). Admit outside sites at this many bookings, or more
than \(\theta D\) partner incidences into the growing set or incidences in
marked rows. \(A\) non-double row touching the set either has one role on
each side (an internal edge) or a single occurrence (a stub). A sent stub
books both outside opposite sites against its \emph{one} unit until the
first of them enters, when it becomes flow to that recipient and releases
the other booking. The conversion and erasure order for repetitions is
\cite{korogi-pair}~\S{}10.1. Convert before a same-side entry makes the edge
double. Push along residual internal edges of capacity one at descending
adjacent height or send along a stub to the exterior of height zero. Absorb
first and only push nonnegative excess. At height \(H=O(w/\varepsilon ')\)
freeze a high side with neighboring boundary layers of size \(\le
\varepsilon '\) times that side. Cut all its stubs and crossing edges,
marking boundary-layer crossing rows thin. Away from those layers all
crossing edges and stubs are saturated outward. Frozen outgoing supplies and
bookings persist for accounting, even after double deletion. A lost live
unit into a new frozen side, or a live internal unit erased on becoming
double, is replaced at its recipient, restoring excess to its sender. All
thin and double rows are marked, giving an additional unit at each active
marked occurrence, including earlier marks on arrival.

At every completed step the total of absorption, excess (including frozen
balances) and unresolved shipments is \(D|B_{0}|\) plus at most five times
the number of distinct marks, by the four occurrences and at most one live
replacement. Marks are bounded by the induced partner count plus
\(O(\varepsilon 'D|V'|)\). Hence booking admissions, which have permanent
absorption, number at most \(|B_{0}|/\beta+o(|V'|)\) if tolerances have
sufficient slack. The other two admission rules cost \(o(|V'|)\) by the same
bounds, counting new partner incidences for the partner rule. This holds
through the first potential violation of \(|V'|\le 10|B_{0}|/\beta\),
proving it never occurs. The height argument of \cite[\S10.2]{korogi-pair}
gives \(O(M \poly(w))\) flow time. Each integral transfer lowers active
excess times height, and supplies, incidence changes and monotone heights
increase that quantity by \(O(HD|V'|)\) altogether. Frozen refinements cost
additionally \(O(|V'|^{2}\poly(w))\). No deletions here are permanent.

Outside the final set deleted degree is \(\le(2\theta+\lceil \beta
D\rceil/D)D\) by the partner, mark and booking rules. For remaining internal
edges, \(Q'=\sum(z_a-z_b)^{2}\le 3\Vert Fz\Vert^{2}+3\theta D\Vert
z\Vert^{2}\) since their exterior roles have partners inside. Frozen mass is
at most \(\Pi_{1}[z]+O(Q'/(\alpha_{1}^{2}D))\) by expansion. At an active
site its total supplied units, including fixed incoming supplies from frozen
senders, cover initial \(D1_{B_{0}}\) and every deleted occurrence.
Multiplying active balances by \(z_i^{2}\) bounds the resulting weighted
supplies divided by \(D\) by
\[
O\big((\beta+\theta+1/D)\|z\|^{2}+\sqrt{Q'/D}\|z\|+\|Fz\|^{2}/D\big).
\]
Indeed internal flows cost at most \(\sum|z_i^{2}-z_j^{2}|\), and a sent
active stub costs at most four times its surviving row square and the three
exterior squares, paid by partner counts and the two bookings. Bound each
lost row square by four times the sum of its occurrence squares and apply
Young's inequality, choosing \(\beta,\theta\) sufficiently small. This
yields \eqref{eq:C.11}, also for repeated roles. The size of the union of
\(P_1\) and the fraction of rows lost are \(O(V \poly(w))\) and
\(O((V/n)\poly(w))\), respectively, with the polynomial independent of
\(v\).

Thus with \(\tau\) small enough in terms of \(C_{0}\) of \eqref{eq:C.10},
and also at most \(\tau_*\) below, we have
\begin{equation}
\begin{gathered}
\|z\|^{2}\le C_1(z^TGz+\Pi_0[z]+\Pi_1[z])\quad(z\perp W),\\
 \|F_{0} z\|^{2}/D\le C_3(z^TGz+\Pi_1[z])+\tau_*\|z\|^{2}.
\end{gathered}
\label{eq:C.12}
\end{equation}
These are \cite{korogi-pair}~\((10.4),(10.5)\), with polynomial coefficients
independent of \(v,A\), even though the dimension of \(W\) may depend on
both.

\subsection{Precision and short integral null columns}\label{sec:C5.2}

We use the argument of \cite[Theorem 14.1]{korogi-pair}, with modifications
specified here. In particular \cite[Theorem 11.1]{korogi-pair} is applied
directly to the \emph{actual} \(F\) with all row weights \((2n)/D\). Its
degree bound is \(2n\) and each partner weight is \(O(P)\), as required. For
every \(x\), \(t=\Vert Fx\Vert_\infty\), it gives after removing at most
\(\varepsilon M\) rows for any fixed inverse polynomial \(\varepsilon\), a
residual graph \(J\) and the representation
\[
x=\sum_{S\in\mathcal S} 1_S b_S+A a+e,\qquad \|e\|_\infty\le 2^{\mathrm{poly}(w)}t.
\]
The integer \(A\) has polynomially many columns and polynomial row sums in
\(w\). The sets in the theorem are preserved expanding in \(J\) with
expansion \(\alpha_d D\), membership \(O(w^{2})\) and its intersection
bound. This is the existential theorem \cite{korogi-pair}~\S{}\S{}11--13. It
requires no algorithm for the sets. There is no probabilistic transfer of
their violations to \(F\). They already number at most \(\varepsilon M\).
Note that both \(P_{0}\) and \(P_{1}\) are preserved on \(J\). We explain
why this suffices, especially for choosing tolerances before \(A\) in
\(P=w^A\). Below \(m=O(w^{2})\) bounds all memberships.

In \cite{korogi-pair}~\S{}14.1 a part \(U\) of either list is small when the
raw partner bound times \(|U|\) is \(<\alpha_d D/2\). There are only
polynomially many larger parts. For any \(S\) of the theorem, either
\(S\subseteq U\) or \(|S\cap U|\le C|U||S|/n\) for \(C=\poly(w)\) by
\((11.6)\). Contained sets are whole disjoint internal components of \(U\)
in \(J\). Partition \(U\) into those and a remainder. Each edge between
blocks in its original expanding graph (\(F_{0}\) for \(P_{0}\), \(F\) for
\(P_{1}\)) is removed in forming \(J\) or in repair. Expansion bounds the
sum of all nonlargest blocks over these \(U\) by
\[
O\big(m(\varepsilon+\varepsilon'_0)n/\min(\alpha,\alpha_1)\big),\qquad
\varepsilon'_0=|F_{0}\setminus F|/M.
\]
Assign each contained \(S\) to one \(U\), subtracting \(1_U\) if it is the
largest block, so these terms have remaining support within this bound
modulo the listed indicators. Of the other \(S\), move those with \(\ge
\delta ' D|S|\) removed incidences to an exceptional support of size \(O(m
\varepsilon n/\delta ')\), where \(\delta '\le 1/(100m C_{1})\). The rest
yield only polynomially many columns. Indeed their normalized indicators
\(R\) have a Gram \(I\) plus an error of polynomial Frobenius norm by the
intersection estimate, and the matrix of inner products with normalized
small parts also has polynomial Frobenius norm. Off polynomially many
exceptional coefficient directions one has \(\Vert Rb\Vert^{2}\ge \Vert
b\Vert^{2}/2\) and the small mean sum \(\le \Vert b\Vert^{2}/(100C_{1})\).
Also \(\Vert FRb\Vert^{2}\le 4m\delta 'D\Vert b\Vert^{2}\) by counting the
removed incidences. Impose additionally \(Rb\perp W\) and orthogonality to
the larger parts, still polynomially many constraints. A nonzero remaining
\(b\) contradicts \eqref{eq:C.12}. Append the unnormalized remaining
indicators to \(A\).

Consequently, modulo \emph{only} the indicators of \(P_{0},P_{1}\), we have
\(x=Aa+v'+e\) with \(v'\) on a support \(Z\) of as small an
inverse-polynomial fraction as needed. The bound on \(|Z|/n\) involves
\(\varepsilon,\varepsilon '_{0}\), \(\alpha,\alpha_{1},\delta ',m\) but not
\(\alpha_d\) or \(P\). The following gives the rest of the support reduction
so the exact dependence on partner estimates is explicit.

For rows of \(F\) with no two partners in \(Z\), the \(v'\) terms are
differences, allowing one zero endpoint. Substitute along spanning trees on
\(Z\) and a fixed zero vertex. This replaces \(A\) by an integer \(A'\) with
row sums increased by at most \(O(n+1)\) times, error by \(O(n+1)(t+\Vert
e\Vert_\infty)\), and \(v'\) by \(Lb\) where each row of \(L\) is zero or a
coordinate unit and columns are disjoint indicators of free trees. All those
rows annihilate \(L\), hence \(\Vert FL\Vert_F^{2}\) is bounded by a
constant times the partner count in \(Z\).

We recall the elementary modal estimate \cite{korogi-pair}~(14.3)--(14.6).
For the graph \(J'=F_{0}\) or \(F\) with its corresponding parts, expansion
\(\alpha 'D\), suppose \(\Vert J'L\Vert_F^{2}\le \xi D|Z|\). Call a part
candidate when at least a \(\kappa\) fraction belongs to \(Z\), and let
\(U'\) be their union. Assume the partner incidence count on \(U'\cup Z\) is
\(\le \omega D|Z|\). For each candidate take its most frequent row \(f_S\).
The sum of squared row differences on internal edges over candidates is
\(\le O(m(\xi+\omega)D|Z|)\), by bounding the exterior nonzero roles through
partners in \(U'\). By Poincar\'{e} the number of nonmodal rows counted with
multiplicity is \(O(m(\xi+\omega)|Z|/(\alpha ')^{2})\). Accept a candidate
if \(\ge \kappa '\) times its size is still uncovered, \(\kappa '\le
\kappa\). A crossing between its covered and uncovered sites forces partners
in \(U'\) by preservation of an earlier accepted part, so expansion bounds
total repeated coverage by \(O(m\omega|Z|/(\kappa '\alpha '))\). Therefore
\[
\begin{gathered}
L=L'+\sum_{\mathrm{accepted}}1_S f_S+E,\\
|\mathrm{supprows}\ E|\le\|E\|_F^{2}\le
O\left(\frac{m(\xi+\omega)}{(\alpha')^{2}}+\frac{m(m+1)^{2}\omega}{\kappa'\alpha'}\right)|Z|,
\end{gathered}
\]
where \(L'\) is zeroed on the accepted union. Candidate sites not covered
number \(\le \kappa ' m|Z|/\kappa\). In each part the nonzero fraction of
\(L'\) is \(\le \kappa\). Hence the corresponding mean sum on \(z=L'b\),
even after further restriction, is \(\le m\kappa \Vert z\Vert^{2}\). The
coefficient on \(\xi\) is independent of \(\kappa,\kappa '\).

Apply this first to \(F,P_{1}\). By small partner counts the first error
\(E_{1}\) can have support \(\le|Z|/20\), and \(\Vert FL'\Vert_F^{2}\le
\xi_{1}D|Z|\) for any prescribed inverse polynomial \(\xi_{1}\) since
\(\Vert F\Vert^{2}\le 4D\). Choose \(\kappa_{1},\xi_{1}\) small in
\eqref{eq:C.12} to give \(\Vert F_{0}L'\Vert_F^{2}\le 2\tau_*D|Z|\). Form
old candidates with threshold \(\kappa_{0}\), union \(U_{0}\). Set aside
columns of \(L'\) with \(F\)-energy \(>\delta ''D\) times their squared
norm, whose total size is \(\le|Z|/20\) if \(\xi_{1}\ll \delta ''\). On the
other columns \(z=L'b\) satisfies \(\Vert Fz\Vert^{2}\le 4\delta ''D\Vert
z\Vert^{2}\) by disjointness. Let \(J_*\) project to eigenvalues \(\ge
1/(2C_{1})\) of \(\Pi_{0}+\Pi_{1}\). This space is in \(\ker F\). Outside
\(U_{0}\), \(u=z1_{U_{0}^c}\) satisfies \(\Vert J_*u\Vert \le
\sqrt(2C_{1}m(\kappa_{0}+\kappa_{1}))\Vert u\Vert\). Under \((I-J_*)z\perp
W\), \eqref{eq:C.12} gives \(\Vert(I-J_*)z\Vert^{2}\le 2C_{1}\Vert
Fz\Vert^{2}/D\). Hence \(\langle u,z\rangle=\Vert u\Vert^{2}\) implies
\(\Vert u\Vert^{2}<\Vert z\Vert^{2}/20\) for nonzero \(z\) with
\(\kappa_{0},\kappa_{1},\delta ''\) sufficiently small. At most dim \(W\)
nonzero remaining columns can have \(\ge 1/20\) of their sizes outside
\(U_{0}\), by taking linear combinations and disjointness. Append them
integrally to \(A'\).

Apply the modal estimate to the full \(L'\), \(F_{0},P_{0}\) (before any
restriction to columns). Its \(\xi\) term is bounded using \(2\tau_*\), so
choose \(\tau_*\) sufficiently small in terms of \(\alpha,m\) alone
\emph{before} \eqref{eq:C.12}. Take \(\kappa '_{0}\le \kappa_{0}/(100m)\).
Then the second error \(E_{0}\) has support \(\le|Z|/20\). Modulo the two
indicator lists the remainder after appending columns consists of \(E_{1}
b\), the set-aside columns, \(E_{0}\) on the other remaining columns, and
the latter columns zeroed on the second accepted union. Their total support
is \(\le(1/20+1/20+1/20+1/100+1/20)|Z|\le|Z|/2\). It need not be inside
\(Z\). The error in \(x\) from tree substitution is unaffected. The partner
bounds used here are just induced counts on sets of size
\(\le(1+m/\kappa)|Z|\). Thus a further Section~\ref{sec:C1} \eqref{eq:C.2}
suffices, choosing its \(K_{0}\) and then \(v\) large, then \(\varepsilon\)
small. These choices need not depend on \(A\) or \(\alpha_d\).

After \(O(w)\) halvings every \(x\) has a representation modulo the two
lists by polynomially many integral columns of absolute row sums \(\le
2^{\poly(w)}\) and error \(\le 2^{\poly(w)}\Vert Fx\Vert_\infty\). Here
\(A\) can depend on \(x\). For general \(x\) take a nonzero maximal minor of
\(F A\). Since its determinant is an integer of magnitude \(\ge 1\), solve
for a new coefficient vector representing \(F(x-e)\) of norm \(\le
2^{\poly(w)}\Vert Fx\Vert_\infty\) by Cramer's rule (zero at rank zero).
This gives
\[
\operatorname{dist}(x,\ker F)\le2^{\mathrm{poly}(w)}\|Fx\|.
\]
For \(x\in \ker F\) the error is zero. The nullspace of \(F A\) has spanning
integer vectors of \(\poly(w)\) bits by the same minors. Thus \(\ker F\)
modulo \(P_{0},P_{1}\) is spanned by such short integer images, taking the
union over \(x\) if needed. Its dimension is at most dim \(W\) by
\eqref{eq:C.12}, so select polynomially many of them as \(Z\). These columns
are existential only.

\subsection{Constructing the chart, and parameter order}\label{sec:C5.3}

Take the row sample Section~\ref{sec:C2.3} on the repaired \(F\), with \(J\)
comparable to \(n^t\) and operator error small compared to \(1/C_{1}\). Its
actual normalized Gram \(G'\) is PSD and kills \(\ker F\). Let \(Q\) be the
mean penalties \(\Pi_{0}+\Pi_{1}\) with each \(1/|S|\) rounded dyadically
within factor two. Then
\[
A_*=G'+Q+W W^T,\qquad Y^0=A_*^{-1} W
\]
have polynomial operator bounds in \(w\) and \(A_*\) has polynomial inverse
bound. On \(W\)'s orthogonal complement this follows from \eqref{eq:C.12},
on its span from near-orthonormality, combining the two by triangle
inequality in the \(G'+Q\) seminorm and its upper bound. Use a geometric
inverse iteration with step bounded by a dyadic upper norm bound and a
common grid of enough bits to produce \(Y\) to any prescribed
\(2^{-\poly(w)}\) accuracy. Each multiplication uses the sample list of
length \(O(MK'/J)\), indicators and the thin \(W\), so even polynomial
powers chosen after \(A\) in \(P\) are affordable. Only forming the row
sample requires the earlier accuracy.

At the threshold \(t>0\), decompose \(x/t=x_0+x_\perp\) in \(\ker F\) and
its orthogonal complement. Here \(\Vert x_\perp \Vert \le 2^{\poly(w)}\) by
the precision bound and \(Q x_\perp=0\). Every actual selected row has
\(|hx|\le t\), so \(x_\perp^T G' x_\perp \le O(n)\). Thus
\[
x_\perp=Y^0 W^T x_\perp+A_*^{-1}G'x_\perp,\qquad \|A_*^{-1}G' x_\perp
\|\le\mathrm{poly}(w)\sqrt n.
\]
For each of the integral kernel columns \(Z\), subtract its orthogonal
projection on the two lists. The remainder \(z'\) has norm \(\le
2^{\poly(w)}\), obeys \(G'z'=Qz'=0\), and is exactly \(Y^{0} W^T z'\). This
yields Section~\ref{sec:B1} after omitting the support of \(P_{1}\), taking
the union of such omissions at every threshold of the date. The omitted
volume is \(O(V \poly(w))\) with polynomial determined before \(v\), as
required. Restore \(F_{0}\) and its parts before descending to the next
threshold.

Choose marker budgets first, including \(\delta\) and \(\kappa\) in
Section~\ref{sec:C1}, hence the old expansion \(\alpha\). Fix \(b,t,d\) and
all power savings of Section~\ref{sec:C2}, then the local tolerances and
\(Q_{+},\theta,Q\). Choose the search tolerances, first partner parameter,
\(\rho_{0}\) and \(\gamma\) in Section~\ref{sec:C4}, and the heat length and
approximation accuracies. Given \(C_{0},\alpha\) choose the prescribed loss
\(\tau_*\) and repair parameters, then the modal tolerances and additional
partner parameters, then \(v\) large, \(R_{0}=w^{v+4}\). Thus \eqref{eq:C.2}
applies on all designated small volumes. The number of primary scans and
their polynomial overheads are now fixed independently of \(A\). The extra
frozen initialization cost \(O(V^{2}\poly(w))\) is paid over positive
thresholds once each, with exponents fixed before \(v\). Choose \(A\) large,
then \(r_*\), and the precision and dimension bounds, with no dependence of
the earlier list costs on them. This completes the calibration proof.

\section{Sparse nonnegative approximations for the output computation}\label{sec:D1}
We now supply the integer ordering procedure assumed in
Section~\ref{sec:B5}. Its inputs are computed additive scores of polynomial bit
length in \(w\). Even one full scan of every score on every label can
exceed the budget. We build short representations of selected prefixes,
then use two searches to assign almost all labels to small ordered
groups. The error bound counts labels and does not require the
algorithm to recognize the erroneous ones.

\begin{lemma}[Sparse approximation]\label{lem:sparsify}
Consider a listed \(h\) by \(h\) nonnegative matrix \(X\) with row and
column sums at most one. Entries are dyadics of \(O(w)\) bits. The list of
length \(M\) can have repetitions, added at a position. In
\((M+h^{2})\poly(w)\) operations we obtain a nonnegative dyadic matrix of
\(O(h w^{.4})\) entries of \(O(w)\) bits with sums \(\le 2\) and operator
error \(\le w^{-.18}\). Alternatively, for any fixed \(p\) we can request
error \(\le w^{-p}\), including relative errors of individual sums \(\le
w^{-p}\), with \(O(h \poly(w))\) entries and the same form of running time.
\end{lemma}
We give the partial coloring argument of Chen and Yin~\cite{cy} with the
word costs included.

\subsection{Partial coloring}\label{sec:D1.1}

\begin{lemma}[Partial coloring]\label{lem:coloring}
Let \(E\) nonzero rank-one PSD matrices \(A_e=c_e v_e v_e^T\) of order
\(q\le 4n\) have sum \(\le 4I\), with each \(v_e\) at most two-sparse and
coefficients and entries \(O(w)\)-bit dyadics. Suppose \(d=E/q\ge w^{.4}\),
\(E\) polynomial in \(n\). In \((E+q)^{2} \poly(w)\) work we can choose
signs \(\sigma_e\in \{0,1,-1\}\), at least \(E/10\) negative, with
\[
\|\sum_e \sigma_e A_e\|\le O(L^5/\sqrt d),\qquad L=\lceil\log_2(2w)\rceil.
\]
\end{lemma}
Let \(\beta\) dyadic between \(L^{5}/\sqrt{d}\) and twice that, \(H=\sum
\sigma_e A_e/\beta\) over terms already assigned, and after \(j\)
assignments use
\[
a_{p,j}=(1+l/L)(1+j/E),\quad p=2^l,\quad 1\le l\le L,\qquad
\Phi_j(H)=\sum_p\operatorname{tr}(H/a_{p,j})^p.
\]
At each of \(\lfloor E/4\rfloor\) steps choose the unassigned term and sign
minimizing the next potential. Assume inductively \(\Phi_j\le q\). Write
\(R_p=H/a_{p,j+1}\), \(\Psi=\sum p \operatorname{tr} R_p^p\). The threshold
increase saves \(\ge \Psi/(2E)\). For \(P_p\) the projector of \(|R_p|\) on
eigenvalues \(\ge 1-1/(8L)\), let \(s_p\) be its rank. For \(p\ge 4\) its
eigenvalues for \(|R_{p/2}|\) are \(\ge 1+1/(4L)\), so \(s_p\le q \exp(-c
p/L)\). Thus \(\sum p s_p=O(q L^{2})\) with \(p\) multiplying the summands.

For the proof only write \(A_e=b_e u_e u_e^T\) with \(\Vert u_e\Vert=1\) and
put \(\ell_{ep}=u_e^T P_p u_e\) and \(z_{ep}=u_e^T R_p^p u_e\). The sums of
\(b_e\), \(b_e\ell_{ep}\) and \(b_e z_{ep}\) over \(e\) are \(\le 4q\),
\(4s_p\) and \(4\operatorname{tr} R_p^p\) respectively. Among the unassigned
terms at least \(E/2\) satisfy
\[
b_e\le64/d,\qquad b_e\sum_p p\ell_{ep}\le L^4/d
\]
by Markov's inequality. Call them admissible for this estimate.

Fix one and one \(p\), abbreviating \(u,R,\ell,z\) and \(y=b_e/(\beta
a_{p,j+1})\). In the average of the two signs for \(\operatorname{tr}(R\pm y
uu^T)^p\) the linear term vanishes. The absolute contribution at order
\(k\ge 2\) is bounded by
\[
(p/k)y^k\sum_{r_1+\cdots+r_k=p-k,\ r_i\ge0}\prod_i|u^T R^{r_i}u|.
\]
This follows by distinguishing one of the \(k\) rank-one factors cyclically.
Split each absolute moment bound at the spectral threshold. Below it use
\((1-1/(8L))^{r_i}\), above it use \(\ell^{1-r_i/p}z^{r_i/p}\) by
H\"{o}lder. When every factor uses the low bound, summing gives at most \(C
p^{2} y^{2} \exp(-p/(16L))\) by the binomial formula since \(y\le 1/(16L)\)
for large \(w\). For a given nonempty subset of \(s\) factors above
threshold, their product is \(\le \ell^{s-1}(\ell+z)\). Sum the other
lengths geometrically at cost \(\le(8L)^{k-s}\), leaving \(\le p^{s-1}\)
choices at the fixed total length. Summing over subsets gives \(\le
k(8L+p\ell)^{k-1}(\ell+z)\) inside the displayed sum. Since
\(y(8L+p\ell)\le(512L+L^{4})/(d\beta)\le 1/2\), this portion summed over
\(k\) is at most \(2p y^{2}(8L+p\ell)(\ell+z)\).

Consequently summing the mean increases over admissible \(e\) and all \(p\) costs
\[
O\left(\frac{L^4}{d\beta^{2}}\right)(L^{3}q+\Psi)=o(q+\Psi).
\]
Here \(\sum p^{2} \exp(-p/(16L))=O(L^{3})\), and \(b_e(8L+p\ell)\le
O(L^{4}/d)\). Some term and sign thus cost \(\le(q+\Psi)/(4E)\), and after
the threshold change the net increase is at most \(q/(4E)\). This proves the
induction for the minimum, without computing the projectors. At the end
\(\Vert H\Vert \le O(q^{1/2^L})=O(1)\). Reverse all assigned signs if
needed.

To compute minima exactly maintain raw \(T=\sum \sigma_e A_e\), traces of
\(T^r\) and moments \(v_e^T T^r v_e\) through degree \(2^L\). For one
candidate the cyclic expansion including the linear term gives each new
trace by polynomial convolutions of the moments, truncating after degree
\(2^L\). Rescale traces by \((\beta a_{p,j+1})^{-p}\) for comparison. After
choosing \(T'=T+\sigma c vv^T\) generate \(T^r v,(T')^r v\) by sparse
products and update each moment via
\[
v_e^T((T')^r-T^r)v_e=\sigma c\sum_{a=0}^{r-1}(v_e^T T^a v)(v_e^T(T')^{r-1-a}v).
\]
Each scalar reads at most two entries and each step takes \((E+q)\poly(w)\).
All powers have common dyadic units determined by their degree. Clearing the
additional rational denominators in the comparisons and convolutions costs
polynomially many bits in \(w\) since degrees are \(O(w)\). No eigenvalue
calculations occur in this implementation.

\subsection{Matrix approximation}\label{sec:D1.2}

In a \(k\) by \(k\) submatrix \(Y\) let \(F\) be the diagonal of its row and
column sums, \(D\) their upward rounding to powers of four, and \(B(Y)\) the
symmetric dilation. For each edge \(ij\) of weight \(c_e\) take
\(v_e=D^{-1/2}(e_i+e_j)\) with the two indices on opposite shores. These are
dyadic, assigning zero to inverse weights at zero degrees, and the sum of
\(c_e v_e v_e^T\) is \(D^{-1/2}(F+B(Y))D^{-1/2}\le 2I\). Fix \(D_{0}\ge
w^{.4}\). While \(E>2kD_{0}\), apply Section~\ref{sec:D1.1} with the same
normalizations, multiply each weight by \(1+\sigma_e\) and delete zeros.
Errors in that normalization sum to \(O(L^{5}/\sqrt{D_{0}})\) by geometric
progress, proving inductively the upper bound \(4I\) on every sum. Thus the
change to \(F+B(Y)\) in quadratic form is bounded by \(\varepsilon F\),
\(\varepsilon=O(L^{5}/\sqrt{D_{0}})\), using \(D\le 4F\). In particular
degree changes are relatively bounded by \(\varepsilon\).

Aggregate repeated entries and pad to dyadic square side. Recursively split
into four subblocks down to entries, compressing after combining the four
reduced children with \(D_{0}=\lceil w^{10}\rceil\). At side \(k\) the
incoming support is \(O(kw^{10})\), so each depth costs
\(O(h^{2}\poly(w))\). The edge forms and degree matrices add even when
subblocks share vertices. Errors at a level thus cost at most
\(\varepsilon\) times the current global degree form, with \(O(w)\) levels.
Finally reduce once more to \(D_{0}=\lceil w^{.4}\rceil\). The total error
to \(F+B(X)\) is \(O(wL^{5}w^{-5}+L^{5}w^{-.2})\). For \(B(X)\) alone pay at
most twice this by removing the diagonal, giving the desired bound. For
arbitrary inverse \(\log\) accuracy choose sufficiently large powers at both
stages. All weights remain integer multiples of the original dyadic unit,
with bounded magnitude by the prefix error estimate. This proves the lemma,
including the version used in the calibration procedure.

\section{Sampling and compressing prefixes for additive integer keys}\label{sec:D2}

Sections~\ref{sec:D2}--\ref{sec:D4} give the integer-order subroutine of
Section~\ref{sec:B5}. For two lists of \(n \poly(w)\)-bit integers, form the
order of the \(n^{2}\) labeled sums down to groups of size \(\poly(w)\),
with at most \(N/w^A\) explicit discards and unrecognized erroneous labels
together. After erasing erroneous labels, distinct remaining groups are in
exact order. Here \(A\) is any fixed exponent chosen after the bit bound.
The algorithm is deterministic \(O(N)\) on logarithmic words. Shifting and
appending an additive tie field, for example the two indices as consecutive
binary fields, makes all integer sums distinct nonnegative strings of a
common length \(b=\poly(w)\). Leave enough leading zero bits for the triples
below. Write \(P_t(e)\) for a count of anchors with the same first \(t\) sum
bits as label \(e\), and \(m_t(e)\) for the count in the whole product. The
calculations in this section can be made with \(n\) replaced by a panel side
\(n/k\) and the same global \(w\), since \(k\) is \(\poly(w)\) and the side
logarithm is \((1-o(1))w\).

\subsection{A sample uniform over disjoint boxes}\label{sec:D2.1}

Give the two operand lists \(r\)-dimensional vectors with integer
coordinates of \(b'=\poly(w)\) bits. We use disjoint axis-parallel boxes of
their coordinatewise \emph{sums}. For density \(1/p\), \(p\) dyadic, and
\(L\) blocks per side (parameters here \(n^{o(1)}\)), there is a
deterministic sample \(S\) of labels with each site used \(\le n/p+O(L)\)
times. Its size is \(N/p+O(nL+L^{2})\). For every family of \(J\) disjoint
geometric boxes,
\begin{equation}
\sum_B\left|\,|S\cap B|-\frac{|B|}{p}\right|\le L(2b^\prime w)^{O(r)}\sqrt{JN}.
\label{eq:D.1}
\end{equation}
Counts use labels. One can also run on any fixed restrictions of the two
operands and keep \(n\) as an upper bound. Work including listing is
\[
O((N/L+nL)(2b'w)^{O(r)}+N/p).
\]
Split each axis into \(L\) nearly equal blocks, then recursively bisect
block members using balanced signs through \(\log_{2} p\) levels. Give each
leaf its binary color and take equal colors across the two axes. In each
split on \(m\) sites pair sites arbitrarily and choose opposite signs within
each pair, one free sign for a leftover. Build the list of all \(m^{2}\)
ordered vector differences and all their memberships in Cartesian products
of dyadic interval tree nodes, at most \((b'+O(1))^r\) memberships per
difference. In each cell use the signed mass, weighting differences by the
product of the two site signs. Choose independent sign variables by
conditional expectations to minimize the sum of squares of the masses. At a
fixed tuple of depths, constant contributions to the masses number \(\le
2m\), and each distinct unordered pair of sign variables occurs at most
eight times. Thus the initial expected sum over all cells is
\(O(m^{2})(b'+O(1))^r\). For an individual polynomial \(a+\sum b_i
\xi_i+\sum_{i<j}c_{ij}\xi_i\xi_j\), setting \(\xi_i=\sigma\) changes its
conditional second moment by \(2\sigma(a b_i+\sum_{j\ne i}b_j c_{ij})\). Use
adjacency lists and separate linear slots per variable in each cell. This
costs \(m^{2}(2b'w)^{O(r)}\) including sorting by cell. Disjoint boxes in
the \emph{difference} space now have total squared signed masses \(\le
m^{2}(2b'w)^{O(r)}\) by dyadic decomposition and Cauchy--Schwarz.

To transfer to sums, fix a dyadic width tuple and translate a grid uniformly
modulo each width, independently across coordinates. The probability that
two sums share a cell is a product of triangular kernels at their
displacement. This displacement is also the difference between an \(X\)
difference and a reversed \(Y\) difference. Hence the expected sum of
squares of signed \emph{product} masses in sum cells equals the expected
inner product of the two signed-difference mass arrays in translated cells
of the same width. It is \(\le m_X m_Y(2b'w)^{O(r)}\) by the previous bound.
Use the same translations across all dyadic scales, truncating the boxes to
the integer range under consideration. Uniform integer shifts from the
largest dyadic widths suffice. Every such box decomposes on every shifted
hierarchy into \((2b')^{O(r)}\) cells, treating lattice points only, by
using maximal inner intervals and the finest unit leaves. Sum the
expectation over width tuples and apply Cauchy--Schwarz within each disjoint
box. This proves the squared-mass bound for arbitrary disjoint sum boxes
with a similar factor. The translations are a proof device only.

In a fixed pair of blocks, \(1_{\mathrm{same\ color}}-1/p\) telescopes as
the sum over binary depths \(j<\log_{2} p\) of \(2^j/p\) times the two split
signs' product restricted to equal \(j\)-bit color prefixes. The sums of
\(\sqrt{(m_X m_Y)}\) over matching nodes at a depth are bounded by the
geometric mean of the two block sizes. Sum Euclidean error norms over levels
and over block pairs to obtain \(\le Ln(2b'w)^{O(r)}\). Cauchy--Schwarz
gives \eqref{eq:D.1}. Balanced leaf counts give the stated sizes and site
bound, and summing squared split sizes gives the work. This argument can
work on a fixed restricted \(U\times V\) by starting from those two lists.

\subsection{Multipliers selected by conditional expectation}\label{sec:D2.2}

Consider \(m\) explicit anchor records in disjoint groups. A query selects
one group or none, by a tuple of at most \(r\) preceding fields. These may
be a common true prefix and successive hashes of common prefixes as below.
We can also use disjoint true prefix intervals of differing depths as
groups, with no changing additional fields. For a new prefix value \(x\) of
the sum, use the hash
\[
H(x)=\operatorname{top}_a(\alpha x\bmod 2^B),
\]
where \(B\ge b+100w\) is polynomial in \(w\) and \(\alpha\) odd, \(a\le
64w\) even. For any \(\varepsilon \ge 2^{5-a/2}\) we choose \(\alpha\) so
that except on \(\varepsilon N\) queries, each selecting a group of size
\(P\) has at most \(P2^{-a/2}\) anchors therein with a different prefix
value and the same hash. In particular at \(a=64w\) there are no such false
matches on a good query, even against the entire anchor list.

Fix the low \(h\) bits of \(\alpha\) starting with one odd bit. For each
\(x\ne y\), anchor value \(y\) in the group, upper-bound hash collision by
the event that \(\alpha(x-y)\) belongs to \([-R,R)\) circularly modulo
\(2^B\), \(R=2^{B-a}\). Write \(v=\nu_{2}(x-y)\), \(j=\min(B,h+v)\). Given
the chosen bits, the distribution is uniform in its residue class modulo
\(2^j\). When \(2^j\le 2R\) the event probability is \(2^{1-a}\), otherwise
it is \(2^{j-B}\) times the indicator that the partial difference modulo
\(2^j\) lies in the same circular interval. At \(h=1\) the bound is \(\le
2^{1-a}\) because odd multiples avoid the zero coset when the spacing is
large.

For each query and each \(v\) separately sum probabilities over the
corresponding \(y\), multiply by \(2^{a/2}/P\) and cap at one. Sum over
\(v\) and queries, taking zero on missing groups. The initial score is \(\le
2^{1-a/2}N\), and the conditional expected next score is no larger by
concavity. At completion every violating query contributes \(\ge 1\).
Estimating each next score to error \(\varepsilon N/(10B)\) and taking the
lower suffices.

For a fixed \(v\), in each group classify anchors by \(y \bmod 2^{v+1}\).
Eligible queries have this residue with bit \(v\) flipped. In each such
slice, in the constant case the capped contribution is constant. Otherwise
it depends on the partial product of \(x \bmod 2^j\) by how many circular
intervals centered on the corresponding products of \(y\) contain it. Sweep
their endpoints with multiplicities. Thus this is a function bounded in
\([0,1]\) piecewise constant on \(O(m+1)\) disjoint boxes of context,
residue and partial product. One evaluates it on explicit samples by sorting
and binary searches. To apply \eqref{eq:D.1}, represent a prefix as two
operand prefixes plus one carry tested by the sum of their low suffixes. For
each new modular operation include the sum of the two separately reduced
operand products, treating the carry contribution as a fixed offset on the
corresponding case. Interval predicates on these sums split into \(O(1)\)
disjoint intervals at wraparound. Include separate coordinates for the
required carry tests of all fields. \(A\) varying-depth set of disjoint
initial prefix intervals can use one coordinate, the entire integer sum.
Thus the boxes lift to \(O(r+1)\) additive coordinates and at most
\((m+1)2^{O(r+1)}\) disjoint boxes, separated either by carry cases or by a
differing field interval. Multipliers at a given schedule step are shared by
all its groups. Estimate by \(p\) times the sum on \eqref{eq:D.1}, using new
samples for each \(v\) or bit as needed. The error per valuation is
\[
pL(2Bw)^{O(r+1)}\sqrt{(m+1)N}.
\]
Round each capped contribution down to \(O(w)\) dyadic bits after counting,
using an arbitrarily small \(n^{-C}\) mesh. All explicit arithmetic is
charged.

Two parameter choices suffice. With \(m\le N2^{-w^{.10}}\), \(r\le
O(w^{.01})\), \(\varepsilon=2^{-w^{.04}}\), take \(p\) and \(L\) powers of
two of logarithms \(\lceil w^{.03}\rceil\) and \(\lceil w^{.035}\rceil\),
respectively. The error is well below \(\varepsilon N/(20B^{2})\) per
valuation including rounding, for sufficiently large \(n\). Each call costs
\(O(N2^{-w^{.025}})\). With bounded \(r\) and \(\varepsilon=w^{-A'}\) take
\(p,L\) fixed powers of \(w\) large enough for work \(O(N/w^{D'})\) for any
requested \(D'\), then take \(m\le N/w^{P'}\) for sufficiently large \(P'\)
after all these exponents and the bit lengths. The error requirement follows
in the same way. Calls with smaller a are used only when their imposed
\(\varepsilon\) meets the displayed lower bound.

\subsection{Evaluation on words}\label{sec:D2.3}

For any fixed cut the low carry is determined by a comparison of two site
ranks (suffix versus complementary suffix), breaking ties consistently with
\(\ge\). For either putative carry the high bits of the product hash are a
sum of two high fields reduced modulo \(2^a\) and a further carry from low
product bits. Assign the putative carry to one operand before computing its
product. Again this comparison needs only site ranks. Prepare all site
results with multiword arithmetic. Exact single fields with full ranks take
\(O(1)\) words and work, including a raw next bit. For a list of \(\le
w^{.01}\) fields totaling \(O(w)\) bits, retain just the leading \(\lceil
w^{.2}\rceil\) rank bits, using ranks in the joint order with distinct
positions. Equal truncated ranks yield ambiguity on \(O(N 2^{-w^{.2}}+n)\)
labels per comparison by bucket size. Errors are charged in advance over all
possible lists used. The rank tests take \(o(w)\) bits and one shared
\(2^{o(w)}\) table gives all carries and masks. Use both putative fields,
fieldwise selection by these masks and addition with guard bits to assemble
the packed output. A list of \(O(w)\) bits uses constantly many words, never
a long address. Field boundaries can be prepared for each known schedule,
and fields crossing words use fixed shifts on adjacent words. Raw
full-length products are only evaluated offline for the \(n\) sites and the
explicit sparse lists.

\section{A prediction budget for finding the first light prefix}\label{sec:D3}

\subsection{The reference list and depth bound}\label{sec:D3.1}

Take \(H=2^{\lceil w^{.35}\rceil}\), \(\rho=2^{-\lceil 2w^{.10}\rceil}\). By
Section~\ref{sec:D2} \eqref{eq:D.1} sample the full scalar sums at density
\(\rho\) with \(L=2^{\lceil w^{.12}\rceil}\) blocks. Call these the anchors.
Store all their prefixes with multiplicity counts \(P_t\) by a trie
including every depth. This costs \(o(N)\) even with polynomial factors in
\(w\). Except on \(N2^{-\Omega(w^{.35})}\) labels simultaneously at every
depth,
\begin{equation}
.9\le P_t/(\rho m_t)\le1.1 \quad\text{if} P_t\ge\rho H/2\ \text{or}\ m_t\ge H/2.
\label{eq:D.2}
\end{equation}
Indeed there are \(O(N/H)\) such classes per depth and a bad class costs its
population \(\le 10/\rho\) times its discrepancy in \eqref{eq:D.1}. Sum over
\(b\) levels.

Choose integer \(Z\in[\rho H,2\rho H]\) avoiding large mass just below it.
By sweeping forbidden integer intervals for each trie node of anchor count
\(P\), minimize the sum of these \(P\) having \((1-2^{-w^{.15}})Z\le P<Z\).
Round the exponent up to an integer. Averaging gives \(O(b\rho
N2^{-w^{.15}})\) for this sum since \(\rho H\) is much larger than
\(2^{w^{.15}}\). By \eqref{eq:D.2} the corresponding labels are at most
\(N2^{-\Omega(w^{.15})}\). Call a prefix heavy if \(P\ge Z\). The root is
heavy, the distinct leaves are not. For a query let \(\theta\) be the last
heavy depth. The first nonheavy prefix classes are disjoint intervals, each
with at most \(3H\) members apart from inaccurate labels.

We construct for each row \(i\) an integer horizon \(r_i\) and a row of a
nonnegative matrix \(G\) of sum one or zero indexed by heavy contexts \(v\)
(prefix nodes with their depths \(t_v\)). All incidences of a nonzero row
are at \(t_v=r_i\). Do the same for columns separately. At depth \(t\) call
the label \((i,l)\) eligible for the row construction if its sum prefix is
heavy with count \(P\) and \(Y_l\) has raw \(t\)-bit prefix class size \(\le
P/(\rho H^{1/4})\). We can round the right side up by any factor at most two
determined by a dyadic bin of \(P\), using a dyadic \(H^{1/4}\) within
constants. Use opposite eligibility for the columns. Apart from
\eqref{eq:D.2}'s losses and \(O(N H^{-1/2})\) per depth, every heavy label
is eligible on one side. In fact if neither holds then the rectangle of its
two raw prefix classes has size
\(\Omega(m_t^{2}/H^{1/2})=\Omega(H^{1/2}m_t)\). Each such rectangle gives at
most two sum prefixes, so its offending labels are \(O(H^{-1/2})\) times its
size. Rectangles partition the product.

Process \(t\) in decreasing order on still unassigned rows \(U\). For each
dyadic \(P\) range, form a fresh Section~\ref{sec:D2} \eqref{eq:D.1} sample
of \(U\) times the permitted columns for that range using the same
\(\rho,L\) as above, and explicitly identify hits in the designated heavy
prefix intervals only. There are \(O(w)\) ranges, and the total number of
intervals is \(O(N/H)\) at a depth. Thus the aggregate hit count estimates
\(\rho\) times the true eligible count on \(U\) within \(O(\rho
N2^{-\Omega(w^{.35})})\). No per-row estimate is needed. Each row has
\(O(w\rho n)\) hits by the site cap, and no label occurs twice in one test.
Fix \(\eta=w^{-C}\) with \(C\) sufficiently large after \(b\) and required
\(\log\) losses and \(D\) a power of two comparable to \(\rho n \eta\).
Accept rows with \(\ge D\) hits, retaining any \(D\) as incidences and
setting their horizons to \(t\). Remove these rows from \(U\). If at least
\(\eta n/w^{2}\) were accepted then redo the test there, otherwise proceed
to the next depth. At a last test the total eligible mass before removal was
\(O(\eta N)\) by the hit bound on accepted rows and the less than \(D\) per
remaining row. Hence outside \(O(b\eta N)\) exceptions all heavy eligible
depths are covered by the corresponding horizon. These repeated tests are
polynomially many in \(w\). Sample generation, explicit labels, multiplicity
sorting and dictionary use take \(o(N)\) in total.

Prune any current context of degree below \(P/H^{1/8}\), and any row of
degree below \(D/2\) until stable. Context removals cost \(O(b\rho
N/H^{1/8})\) incidences, since the \(P\)'s across depths sum to at most
\(b\) times the number of anchors, up to an endpoint. Every row pruned loses
at least \(D/2\) this way. Thus even all labels of pruned rows are
negligible to any logarithmic power. Give pruned rows and unassigned rows
zero mass and horizon zero. On the rest give each saved incidence \(1/D\),
doubling as many of them as necessary to make row sum one. At row \(i\),
context \(v\) has \(O(P/(\rho H^{1/4}))\) witnesses since \(Y_l\) can have
at most two possible raw prefixes. Therefore if \(p_v\) is the column mass
rounded up to a power of two,
\begin{equation}
g_{iv}/p_v=O(1/(\rho H^{1/8})).
\label{eq:D.3}
\end{equation}
There are at most \(nD\) saved incidences, each with weight \(\le 2/D\).
Orient each query along the larger of the two horizons, treating the two
orientations separately. Whenever a positive-depth interval with both
endpoints \(\le \theta\) is requested, the chosen horizon covers it and its
row is nonzero except on \(O(b\eta N)+N2^{-\Omega(w^{.35})}\) possible
labels. The case \(\theta=0\) has no such intervals.

\subsection{Transfer of counts to contexts}\label{sec:D3.2}

For the row orientation consider all \(n^{3}\) triples \(X_i+Y_l+Y_j\) on
the same bit grid. A representative \((i',l')\) of each context \(v\), with
opposite index \(j\) appended, gives a cell at each depth through \(t_v\).
Write \(G_t\) for the population of triples in that cell and its radius-two
neighborhood. These sets are nested since parents halve the cell indices,
and \(1\le G_t\le n^{3}\). Define a nonnegative cost \(D_{vj}(a,b']\) for
interval \((a,b']\) as \(\log_{2}(G_a/G_{b'})\), truncating both endpoints
at \(t_v\). Intervals disjoint in depth have total cost \(\le 3w\). These
costs are not computed.

For an actual incidence \((i,l)\) at \(v\) and \(b'\le t_v\), a loss
\(\log_{2}(m_a(i,j)/m_{b'}(i,j))\ge u\) forces \(D_{vj}(a,b']\ge u/2\)
except on a fraction \(O(2^{-u/2})\) of the \(n^{3}\) triples, even
permitting the representative choice to vary. Indeed fix \(l\) and a target
sum prefix at depth \(a\) for \((i,j)\). Adding \(Y_l\) gives at most two
actual triple cells, and a representative differs by at most one. For each
of these \(O(1)\) possible representative cells, the number of descendant
representative cells with \(G_{b'}>2^{-u/2}G_a\) is at most \(5\cdot
2^{u/2}\), since all their neighborhoods lie in the enlarged parent with
multiplicity at most five. For fixed \(l\) each fine representative permits
\(O(1)\) target fine cells. Under the loss condition each target fine cell
holds \(\le m_a2^{-u}\) labels. Sum over target parents and \(l\). Weight by
the saved incidences, paying a factor \(\le 2n/D=O(1/(\rho \eta))\) on the
exception fraction. After union over all intervals and dyadic \(u\ge
w^{.9}\) this leaves total bad weight divided by \(N\) of
\(\lambda_{\mathrm{err}}\le 2^{-\Omega(w^{.9})}\). This estimate applies to
any final choices of requests and also to the column orientation.

\subsection{A compressed averaging matrix}\label{sec:D3.3}

Partition rows into \(h\) blocks of side \(\le \lceil n/h\rceil\), \(h\) a
power of two comparable to a large fixed power of \(w\). Make separate
context copies \((v,B)\) for positive mass in a block, replacing \(p_v\)
there by the maximum of the rounded local mass and \(p_v/h\). Use \(G,p\)
for the renamed quantities. Then \(\sum p\le 4n\),
\[
K=G\operatorname{diag}(p^{-1})G^T
\]
is block diagonal, nonnegative, PSD, with row sums \(\le 1\) and diagonal
entries \(\le O(h/(\rho H^{1/8}))\) by \eqref{eq:D.3}. Each copy keeps its
original costs.

In time \((nD+n)\poly(w)\) first list a substochastic symmetric
approximation to \(K\) of operator error \(\le w^{-3}\). Pad each copy's
incidence list (including repeated occurrences for doubled weights) to
length \(p_v D\), a power of two. Their summed length \(\le 4nD\). On a list
of length \(2^{b'}\), \(b'=O(w)\), average the permutations of the binary
positions given by XOR with
\[
(f(y),f(yx),\ldots,f(yx^{b'-1}))
\]
for all \(x,y\) in a binary field of size between \((1+b')w^{3}\) and twice
that, \(f\) a nonzero binary linear functional. Exhaustive construction of
the field takes \(\poly(w)\) time. In the trivial one-position case use
identity. The permutations are symmetric. For each nonconstant character,
averaging over \(y\) gives zero unless a nonzero polynomial of degree \(\le
b'-1\) vanishes at \(x\). Thus the operator error to uniform averaging is
\(\le w^{-3}\). Copying row values into lists at weight \(1/\sqrt{D}\) with
zero at blanks defines an operator \(S\) with \(S^T S\le I\), and \(K\) is
\(S^T\) times uniform list averaging times \(S\). The replacement operator
consequently gives the asserted error. Its action lists edges of weight
\(1/(D|\mathbb F|^2)\) over the chosen field \(\mathbb F\) for each nonblank
pair under a permutation, with no square roots needed.

Apply Lemma~\ref{lem:sparsify} to each block. The sum of the costs from the
\(h\) squared side lengths is \(O(h \lceil n/h\rceil^{2} \poly(w))\), with
the power independent of \(h\). The list size is \(o(N)\) even with
polynomial factors. Choose \(h\) large enough to give \(O(N)\) total cost.
We get a nonnegative \(Z'\) of \(O(nw^{.4})\) entries and row sums \(\le 2\)
with \(\Vert Z'-K\Vert \le O(w^{-.18})\).

\subsection{Prediction with one request per label}\label{sec:D3.4}

On bit positions use an interval tree splitting into \(d=\lfloor
w^{.003}\rfloor\) consecutive equal-length children up to unit rounding
(fewer children for shorter intervals). Its height \(h_*\) is constant for
fixed \(b=\poly(w)\). A request names a child interval \(I\), a dyadic \(u\)
between \(L_{0}=2^{\lfloor.996 \log_{2}w\rfloor}\) and \(2w\), and the
opposite index \(j\), implicit at a label. There are \(\poly(w)\) types
\((I,u)\), each encoded with \(O(\log w)\) bits. Set \(r=\lceil
w^{.01}\rceil\). Greedily color rows with \(r\) colors, at each step
minimizing \(\sum\) over earlier rows of the same color of \(K_{ik}\). This
costs \(O(r(n+nD))\) via accumulated masses per context and color. The
minimum is \(\le 1/r\). Split color classes into row batches of size \(\le
\lceil n/r\rceil\). There are \(\le 2r\) batches and every subset \(A\) of a
batch satisfies
\[
\sum_{i,k\in A}K_{ik}\le3|A|/r
\]
by doubling earlier interactions and adding the negligible diagonal.

At entry to a batch let \(U_{I,u}\) be the Boolean matrices of requests from
earlier batches only. A label can make at most one request ever. Produce
tests \(T=1\) if \(r\) times the corresponding entry of the rounded \(Z'U\)
is \(\ge 1/2\), zero otherwise. Outside \(E_a=O(N w^{-.33})\) records one
has simultaneously
\begin{equation}
T=1\Rightarrow r(KU)_{ij}\ge1/4,\qquad T=0\Rightarrow r(KU)_{ij}\le1.
\label{eq:D.4}
\end{equation}
Treat rows of \(Z'\) with more than \(w^{.46}\) entries by full binary
search directly, with no requests. This costs \(O((N/w^{.06})\log w)\). On
other rows round \(Z'\) down to multiples of \(2^{-\lceil 2\log_{2}
w\rceil}\). Even after multiplication by \(r\) the score change is \(o(1)\).
For each batch \(\sum_{I,u}\Vert(Z'-K)U_{I,u}\Vert_F^{2}\le O(N w^{-.36})\)
because \(\sum \Vert U\Vert_F^{2}\le N\). Summing with the \(r^{2}\) factor
over \(\le 2r\) batches proves the error count by a constant threshold.
Adaptive requests are allowed.

Store for every label only its one earlier request code (or zero), packed
across consecutive blocks of \(\lfloor w^{.48}\rfloor\) columns for each
row. For each output row of the entering batch, concatenate the packed words
of neighbors at each column block together with rounded coefficients. At
most \(O(w^{.94}\log w)=o(w)\) bits suffice. A universal table produces the
list of active tests on each column of this block, each of length at most
\(w^{.46}\) since each contributing neighbor had only one request. Output
one packed list per label, using columns' original orientation. Total table
construction costs \(n^{o(1)}\). Gathering and listing costs \(O(n
w^{.4}(1+n/w^{.48})+N)=O(N)\), as each row is treated once.

For a visited child \(I\) take budget \(B_I=\min(4w,4L_{0}+4\sum_u u
T_{I,u})\) and width \(a_I=16 B_I\). A request can be triggered if both
endpoints are heavy and \(\log_{2}(P_a/P_{b'})\ge 2B_I-2\). Use the largest
eligible dyadic \(u\le \lfloor \log_{2}(P_a/P_{b'})\rfloor-2\). It exists
and \(4u>B_I\), so \(T_{I,u}=0\). The saturated budget cannot trigger a
request. Compute tests of ratios of integer counts by shifts. Guard every
request by the zero-test condition also on erroneous answers. Under
\eqref{eq:D.2} the true population loss is \(\ge u\). Apart from exceptional
records or transfer errors the cost \(D_{vj}(I)\) is thus \(\ge u/2\).

Here is the amortization. For \(c=(j,I,u)\), let \(W_c\) be \(r\) times the
final Boolean request column, and write
\[
S=N^{-1}\sum_c u\|W_c\|_1,\qquad V=N^{-1}\sum_c u W_c^T K W_c.
\]
Expanding chronologically gives \(V\le 5S+O(w r^{2} E_a/N)\). Indeed
interactions within a batch cost \(\le 3S\) in total by the subset bound,
and with the past cost \(\le 2S\) using \eqref{eq:D.4} for each request's
zero test, allowing cost \(O(wr^{2})\) per erroneous record. Put
\(M_c=\operatorname{diag}(p^{-1})G^T W_c\). Then \(V=N^{-1}\sum_{v,c}p_v u
M_c(v)^{2}\). The same formula with the first power gives \(S\) except for
zero rows. Let \(E_r\) bound possible spurious records from horizons,
inaccurate counts and the routing errors of Section~\ref{sec:D4}. By
construction \(rE_r/N=O(1)\), choosing \(\eta\) small. Terms for
\(D_{vj}(I)<u/2\) or zero rows cost at most
\(O(wr(\lambda_{\mathrm{err}}+E_r/N))\). On all other terms Cauchy--Schwarz
and
\[
\sum_{I,u:\ D_{vj}(I)\ge u/2} u \le12 h_* w
\]
give \(S\le O(wr(\lambda_{\mathrm{err}}+E_r/N))+O(\sqrt{(h_*w V)})\). The
last displayed sum follows by dyadic summation at each level and interval
disjointness. Thus \(S=O(w)\), since \(r^{2} E_a/N=O(1)\). The request count
is \(O(Nw/(rL_{0}))=O(N/w^{.006})\). At an accurate record a positive test
is bounded by four times its final \(rKU\) value by nonnegativity. Summing
charged widths over visited intervals costs \(O(N S)=O(Nw)\) for these terms
by substochasticity. Base widths cost \(O(N h_* d L_{0})=O(Nw)\), and
inaccurate records add at most \(O(E_a h_* d w)\). These bounds hold on any
prefix of the procedure. Only \(o(w)\) bits of active tests and a node
identifier are needed to recover the width sequence at that node by a shared
table. In particular the algorithm does not loop through all possible types
per record.

\section{Routing through the two prefix tries}\label{sec:D4}

We finish the constructive proof of Section~\ref{sec:D2}'s target. In
Section~\ref{sec:D3} a spurious request from this routing was allowed only
on a sufficiently small set. The exceptional sets below are fixed by the
constructed data (including multipliers) before any adaptive search uses
them.

\subsection{First descent}\label{sec:D4.1}

Use Section~\ref{sec:D2.2} to prepare a full hash of width \(64w\) at every
depth against the entire reference list. A lookup retrieves the actual
anchor node and count on every nonexceptional query having a match, and zero
otherwise. If there are anchor collisions one arbitrary representative
suffices because a query affected would already be exceptional for this
depth. The total exception allowance is \(N2^{-\Omega(w^{.04})}\) over all
depths. Lookups use radix joins on \(O(1)\)-word keys. A batch with few
queries may pay \(O(n)\) additional overhead per join and scan the entire
anchor table, still cheap over polynomially many batches.

At a node with successive child endpoints \(t_{0},\ldots,t_l\) search for
the first with \(P<Z\) after a heavy starting prefix. Always keep an
interval with heavy left endpoint and nonheavy right endpoint on a correct
descent. Compute Section~\ref{sec:D3}'s budgets from the packed active
tests. Greedily partition consecutive fields into schedules of total width
\(\le 128w\). A single field is \(\le 64w\), so the number of schedules is
\(O(1+\sum_I a_I/w)\). Summed over the run this is \(O(N)\) by
Section~\ref{sec:D3}. All schedules, including their nodes and starting
depths and arbitrary possible sequences of widths, belong to a family of
size
\[
U=2^{O(w^{.003}\log w)}.
\]
The schedule list for a given record is emitted by a table on its \(o(w)\)
packed bits and node, with one word per schedule. The table including all
lists costs \(n^{o(1)}\).

For each possible schedule prepare the anchor classes by \emph{true}
starting prefix. At its first endpoint choose a Section~\ref{sec:D2}
multiplier of the specified width on these groups, then at each successive
endpoint in the context of the starting prefix and preceding hash fields.
Each step has \(m\le N 2^{-w^{.10}}\) and \(r\le O(w^{.01})\). Their total
cost is \(o(N)\) even over \(U\) schedules, with total exceptional queries
\(\le N2^{-\Omega(w^{.04})}\). The carry truncation errors in
Section~\ref{sec:D2.3} for all schedules have the same or smaller bound.
Neither bound depends on which schedules are eventually used.

Let \(P_i\) denote true counts at the endpoints of a given schedule and
\(Q_i\) the number of surviving anchors through hash field \(i\), starting
from a full hash lookup. Outside the exceptions,
\[
Q_0=P_0,\qquad P_i\le Q_i\le P_i+2^{-a_i/2}Q_{i-1}.
\]
True prefix nesting gives the lower bound. The upper bound is
Section~\ref{sec:D2.2} on that particular context, also valid when it is
empty. In each schedule propose the first endpoint with
\[
Q_i<Z\quad\text{or}\quad Q_i\le2^{-a_i/4}Q_{i-1}.
\]
A nonheavy starting endpoint can also be proposed. Use the earliest proposal
over all schedules, resolving a shared endpoint in favor of the preceding
schedule's ending test.

The counts and proposals are obtained in \(O(1)\) per schedule after
preparation. Sort explicit anchor tuples by full starting hash then packed
fields in order, including multiplicities. Store with each anchor all
prefix-run counts and the first proposal for each possible length of a
match, treating later fields as zero counts. This takes \(O(\rho N U
\poly(w))\) work up to negligible lower-order terms. A query's longest match
is attained by one of the two lexicographic neighbors, with matched length
determined by their first differing bit and a table of field boundaries.
Highest differing bit on \(O(1)\) words is available by a common table on
for example \(w/4\)-bit pieces. Include the case of no match at the starting
hash. Answers with the same initial match give the same run counts. Do the
joins using deterministic radix sorting of postings with schedule
identifiers and anchors per row batch and descent level. Each key has
\(O(1)\) words, so the overhead in addition to records is \(O(n+\rho NU
\poly(w))\) per batch and level. Use Section~\ref{sec:D2.3} to form each
packed query. Computing all schedules for a node even after an early
crossing fits the width charge already made.

After a field without a proposal, \(P_i\ge(1-2^{-a_i/4})Q_i\) and \(Q_i\ge
Z\). Section~\ref{sec:D3}'s choice of \(Z\) avoiding a narrow interval
implies \(P_i\ge Z\) off its exceptional labels, since \(a_i\gg w^{.15}\).
Thus at the real crossing there must be a proposal. A strictly earlier
proposal can only be the ratio test, with \(P_i\ge Z\) and \(P_{i-1}\ge
Q_{i-1}/2\), giving
\[
\log_2(P_{i-1}/P_i)\ge a_i/4-1\ge 2B_I-2.
\]
The same implication holds across a schedule boundary by the ordering of
proposals and the exact restart counts. Check the proposed child by
full-hash joins at its two endpoints. If verified, descend into that child.
If too early, make the one request of Section~\ref{sec:D3} at the end of
this row batch, recovering the true crossing directly by binary search with
full hashes. A malformed answer can finish by binary search or a bounded
default without a request, guarding every actual request by the conditions
in Section~\ref{sec:D3}. Such cases outside the early ratio event require a
hash or threshold error. In particular a wrong horizon by itself does not
affect the validation. On correct answers the ultimate heavy node and actual
next bit identify the child interval. The number of binary searches is
bounded by the requests, the \(O(N/w^{.06})\) skipped high-degree records,
and the superpolynomially small exceptional populations. Batching the
\(O(\log w)\) binary-search rounds by radix joins gives \(O(N)\) work total,
including all overheads. The set \(E_r\) required in Section~\ref{sec:D3}
can include all the preceding exceptional labels, without an extra term
depending on how many requests were made.

\subsection{Second descent}\label{sec:D4.2}

The reported names are the first nonheavy prefixes of the explicit heavy
trie. They are disjoint scalar intervals, and there are \(O(b\rho N)\)
possible names, each represented by its true prefix. Set aside missing
names, malformed output and groups with more than \(10H\) reported labels.
The latter have true group size \(\le 3H\) after excluding
Section~\ref{sec:D3}'s inaccurate records, so the total set aside is bounded
by a constant times the already allowed errors. When reasoning about an
incorrectly named group, first charge all incorrect labels individually,
then use this inequality on the correctly named portion.

Make a new Section~\ref{sec:D2} \eqref{eq:D.1} sample with \(p=w^P\) and
\(L=w^{P_L}\) rounded dyadically for large constants. Work with true keys of
this sample independently of its first descent. Build a trie of its labels
inside each first interval, storing all depths, including a formal group
root. First groups with more than \(10H\) actual sample labels necessarily
have true size \(>10H\) and can be charged as above. At each depth prepare a
single Section~\ref{sec:D2} hash of even width \(2\lceil w^{.6}\rceil\) with
the disjoint first intervals as contexts. In each remaining context there
are \(\le 10H\) anchors, so the false-match guarantee is below one. The
second parameter regime of Section~\ref{sec:D2} applies with any required
\(\varepsilon=w^{-A'}\). Choose \(P,P_L\) sufficiently large for the total
work and accuracy after multiplying by all \(b\)-dependent polynomial
factors. More explicitly choose the internal \(p,L\) for multiplier
selection first, at the desired work saving, and then \(P\) sufficiently
large to make the second reference list short enough. Its own \(P_L\) can be
made large without increasing its density term. Empty first groups use an
immediate empty-root answer.

The goal within a context is the first absent sample prefix, or a sample
leaf itself. For a query at a node of a \(d\)-ary depth partition, pack the
hashes of all its tested child endpoints on one word since \(d\le
w^{.003}\). There are only polynomially many schedules, including varying
starting depths. For every such schedule and context sort anchors by the
packed tuple, retaining representatives and node names. Equality to each
tested prefix is equivalent for a good query to a matching anchor there, and
this anchor also agrees at all preceding tested depths. Thus the longest
initial tuple match, obtained from the two neighbors in the packed order,
gives the last present cut among the tested cuts. Use an actual next bit to
name the final absent child. A full match at the bottom identifies a sample
leaf. The tree depth is \(O(1)\) and all lookups, including the final
representative, may use radix joins. Packing uses Section~\ref{sec:D2.3} and
incurs a negligible additional error. Contexts and nodes receive global
integer ranks via lexicographic traversals of their explicit tries. No query
inspects a long key letter by letter.

For any depth there are at most \(N/w^{C'}\) true prefix classes of size
\(\ge w^{C'}\). Apply Section~\ref{sec:D2} \eqref{eq:D.1} to the empty ones
(no second sample) among these and multiply by \(p\). On summing over \(b\),
their total population, with possible repetitions, is \(\le N/w^{A'}\) if
\(C'\) is chosen sufficiently large after all sampling and processing
parameters. This also covers empty relative roots of varying depths. Keep
sample leaves as singletons. Discard reported groups of size \(>2w^{C'}\),
charging their true entries to the preceding exceptions or to misassigned
labels. All retained groups have the required size, and after erasing errors
their scalar order is correct across distinct groups. Taking the internal
accuracy exponent larger by a fixed margin proves the claimed allowance
\(N/w^A\). The exponent \(C'\) is used only in size comparisons. All
substantial operations on \(b\)-bit values other than the packed tests
involved either sites alone or sample lists with savings chosen in advance.

\begin{proof}[Proof of Proposition~\ref{prop:panel}]
Use Section~\ref{sec:E1.1} for the panel loads. Clear the common denominators
of the scores posted in Section~\ref{sec:B4} and append the index fields as in
Section~\ref{sec:B5}. The preceding construction now supplies the numerical
ordering assumed there. Its accuracy exponent is chosen after the
cost of replaying one comparison is known. Reported pairs are
disjoint, so an inversion due to a numerical error can be charged to
one erasure at most once. All remaining reports fall under the bound
of Section~\ref{sec:B5}. The boundary tests use \(\one\), so every surviving
boundary separates two groups in the true order. Choose \(G\) large
enough to absorb the size bound \(2w^{C'}\). The areas of the panels
sum to at most \(N\), and Section~\ref{sec:B5} pays for sorting the corrections.
\end{proof}

\addtocontents{toc}{\protect\clearpage}
\clearpage
\renewcommand{\runningpart}{Part II \enspace Sorting the small groups}
\part{Sorting the small groups and merging the products}\label{part:small}
\section{Panels, rank groups, and reduction to tiny tasks}\label{sec:E1}
This section connects the two sorting procedures. First we assign
whole Cartesian panels to dates. After obtaining the panel lists we
must combine them without paying for a logarithmic number of merge
levels. We reduce this merge, as well as the ordering within the groups
of Proposition~\ref{prop:panel}, to a constant number of waves of
Proposition~\ref{prop:tiny}. We then describe how to schedule a wave.

Suppose a tiny solver is available for any disjoint list of tasks of size
\(\le g=\lfloor w^\lambda \rfloor\), for a fixed small \(\lambda>0\). Within
one call each task must stay in a single predetermined parent color, and
those colors must obey the load and rectangle upper estimates below. We now
state exactly how to meet these conditions. All exceptional labels in this
section can be sorted directly by \(\one\) and merged at \(O(N)\) cost.

\subsection{Panel assignment}\label{sec:E1.1}

Choose \(T,U\) dyadic for Section~\ref{sec:B5} with \(U\) large after the
learner powers. Also choose a dyadic number \(T_{1}\) of parent colors for
tiny tasks, after the absolute small exponents. Let \(L\) be a common dyadic
multiple of \(TU\) and \(T_{1}\). Finally choose \(k\) a dyadic polynomial
in \(w\) much larger than the powers above and all the requested savings and
setup costs for Section~\ref{sec:B5}. Split each axis into \(k\) equal
blocks of side \(\lfloor n/k\rfloor\), setting the leftovers and one block
on each side aside (\(O((N/k+nk)w)\) direct sorting cost). Number kept
blocks by nonzero elements of the binary field of size \(k\), found by
exhaustive polynomial search in time polynomial in \(k\). A panel is an
entire pair of blocks \(a,b\). Its color for any requested dyadic count
\(l\) dividing \(L\) is the first \(\log_{2} l\) coordinates of \(ab\). This
assigns whole panels to Section~\ref{sec:B5}\('s TU\) microbatches and their
\(T\) outer dates, and separately to \(T_{1}\) tiny colors.

Every site receives at most \(n/l\) labels of one color. For subsets \(A,B\)
of sites of the two axes,
\begin{equation}
e_c(A,B)\le|A||B|/l+(n/\sqrt k)\sqrt{|A||B|}.
\label{eq:E.1}
\end{equation}
Expand the indicated value of \(\log_{2} l\) coordinates using binary
characters. Each nontrivial character \(\chi\) lifted to the field has
\(\chi(ab)\) as a matrix with orthogonal rows of norm \(\sqrt{k}\) on the
full field. Restriction cannot increase norm, and replacing entries by
constant blocks multiplies norm by \(\lfloor n/k\rfloor\). The sum of
absolute Fourier weights is one. This proves \eqref{eq:E.1}, which survives
arbitrary deletions. The coarser date bound follows directly by its own
first coordinates.

For a Section~\ref{sec:B1} date the union of permanently omitted sites costs
\(O(N/T^{11})\) incident labels there. On light supports \(W_i\) of size
\(\le O(\rho n)\), \(\sum|W_i|=O(nw^{3})\), labels meeting one twice cost
\[
O(N\rho w^{3}/T+Nw^{3}/\sqrt k)
\]
per date by \eqref{eq:E.1}. With \(\rho=T^{-.010}\), \(T\ge w^{10000}\),
these exclusions can be sorted directly. For tiny tasks with a phase-epoch
restriction of \(S\) slots in addition to \(T_{1}\), write \(T=S T_{1}\).
Each date is contained in one color, so the same estimate holds with the
main term multiplied by \(S\) and the error term unchanged. The rank
schedule below has even smaller error. The tiny solver uses fixed
\(S=w^{O(1)}\) with small exponent, \(T_{1}\) large after \(S\). Its use of
\(\rho\) is specified in its proof. Discarding whole tasks for these
exclusions costs an additional factor at most \(g\) in population.

Section~\ref{sec:B5} now leaves internally unresolved terminal groups of
polynomial size in \(w\), each inside one panel. They inherit the \(T_{1}\)
colors. \(\one\) corrections set aside in Section~\ref{sec:B5} need only be
merged at the end, so remaining labels can provisionally form sorted lists
with holes. We next explain why a second schedule suffices for merging these
panel lists.

\subsection{Independent rank groups with a spectral upper bound}\label{sec:E1.2}

\begin{lemma}[Independent rank groups]\label{lem:rankgroups}
In \(O(N)\) time using \(\one\) and word operations, place all labels except
\(O(n^{2-.001})\) into groups, one color per whole group among \(T_{1}\), at
most \(2n/T_{1}\) labels per site per color, satisfying
\begin{equation}
e_c(A,B)\le|A||B|/T_{1}+O(n^{1-.002})\sqrt{|A||B|}.
\label{eq:E.2}
\end{equation}
Given within-group orders, even on an arbitrary subset of these labels,
\(O(N)\) further merging suffices. The coloring is independent of the panel
schedule.
\end{lemma}

Sort both axes by \(\one\) with the opposite coordinate fixed. The matrix is
increasing in rows and columns with the indexed tie rule. Split into true
rank intervals of size comparable to \(n^{1.4}\) except a last tail. To
select a rank from \(h\) sorted row lists, keep a remaining segment per
list, take a weighted median of middle labels with segment lengths as
weights, binary search its rank in all segments, and if necessary drop the
unwanted side including that pivot and adjust the rank. At least a quarter
of the remaining labels disappear, so \(O(h \poly(w))\) work suffices. Use
\(h=n\) on \(O(n^{.6})\) boundaries. Record contiguous segments on each axis
using binary searches or staircase scans.

In each interval call a row or column heavy when its segment length exceeds
\(n^{.99}\). Enlarge to all indices in the same consecutive block of size
comparable to \(n^{.38}\) on its axis. On either axis this still gives
\(O(n^{.41})\) heavy indices in the interval. The lengths are differences of
two nonincreasing endpoint arrays of variation \(\le n\) each, so blocks
straddling \(n^{.99}/2\) and \(n^{.99}\) use \(O(n^{.38+.01})\) sites. The
rest follow by volume. Remove heavy-heavy labels, \(O(n^{1.42})\) overall.
There are three categories.

\begin{itemize}
\item For the light-light labels in an interval keep one group. Remove any
grid cell of the above \(n^{.38}\) grid split by a rank boundary. Each
monotone boundary meets \(O(n^{.62})\) such cells, so the cost across
boundaries is \(O(n^{1.98})\) labels. All other light cells are whole and
uniform in group name. This gives a single \(O(n^{.62})\) by \(O(n^{.62})\)
compressed array over intervals.
\item For the heavy rows, further split their part of the interval by rank
into consecutive pieces of size at most \(\lceil n^{.99}\rceil\), full
except for tails, as separate groups. Include heavy-heavy intersections for
the selection only so all segments use the original column order. There are
\(O(n^{1.01})\) pieces overall and each uses \(O(n^{.41})\) sorted row
lists. Selection costs \(O(n^{1.42}\poly(w))\). Along each segment keep only
whole column blocks of length comparable to \(n^{.54}\), discarding also
every such block on that row meeting a heavy-heavy label. The loss is
\(O(n^{1.42+.54})\), using two partial ends per segment and the heavy-heavy
count. This gives one \(n\) by \(O(n^{.46})\) compressed array.
\item Apply the transposed construction for heavy columns.

\end{itemize}
All discarded labels are recognizable by direct \(O(N)\) sweeps. Every
resulting group has site load \(\le O(n^{.99})\) and size \(O(n^{1.4})\).
Within each compressed array of dimensions \(M\) by \(K\), smaller dimension
second, \(MK^{2}=O(n^{1.92})\). Assign colors separately on each of the
three arrays. For a color \(t\) form the \emph{expanded} centered matrix
\(A_t\) with entries \(1_{\mathrm{color}=t}-1/T_{1}\) on occupied positions
and zero elsewhere. Under independent uniform group colors, the expected
value of \(\sum_t \operatorname{tr}((A_t^T A_t)^2)\) is \(O(T_{1}
n^{4-.01})\). Indeed a rectangle term vanishes if a color variable occurs
once. Same-group adjacent corners cost \(O(n^{2} n^{.99}n)\) possibilities,
opposite corners \(O(n^{2} n^{1.4})\), including repeated indices.

Derandomize this fourth moment in the compressed array. For each pair of
compressed columns take the Gram sum \(P=\sum m_i Z_{g(i,j)}Z_{g(i,k)}\)
over common occupied rows with \(m_i\) their expansion lengths. Multiply its
squared contribution by both column expansion lengths. Here
\(Z_g=1_{\mathrm{color}(g)=t}-1/T_{1}\), \(v=(1-1/T_{1})/T_{1}\). Replace
\(Z_g^{2}\) by \(v+(1-2/T_{1})Z_g\). After any partial assignment the
polynomial is \(a+\sum b_g Z_g+\sum_{g<h} c_{gh} Z_g Z_h\), conditional
second moment \(a^{2}+v\sum b_g^{2}+v^{2}\sum c_{gh}^{2}\). Preaggregate
coefficients and keep linked incidences and initially zero linear slots as
needed. Try all \(T_{1}\) values of each group in all colors by updating
only its occurrences, then undo the trial and commit a minimizing value.
Each fixed linear or bilinear incidence is visited \(O(1)\) times per trial
and color. Sorting and all work cost \(O(T_{1}^{2}MK^{2}\poly(w))=o(N)\).
Fixed powers of \(T_{1}\) clear denominators, with constant-word counts.

The operator norm for one color is \(\le
O((T_{1}n^{4-.01})^{1/4})=O(n^{1-.002})\) after summing over the arrays.
This proves \eqref{eq:E.2}. On each axis the squared norm of the centered
load vector is \(O(n^{3-.004})\), so sites with load \(>2n/T_{1}\) number
\(O(T_{1}^{2} n^{1-.004})\) per color. Remove all incident labels of that
color, preserving the rectangle upper bound. The additional \(O(T_{1}^{3}
n^{2-.004})\) losses fit the bound. The remaining groups can be concatenated
within each heavy category by piece order, merged three ways in every
interval, then concatenated over intervals. Missing labels do not affect
these order relations.

\subsection{Merging and reduction in a constant number of waves}\label{sec:E1.3}

After solving panel terminals restrict each sorted panel list to the rank
groups by stable radix sorting by (group,panel). Within a rank group there
are at most \(k^{2}\) nonempty sorted lists. Take every \(p\)-th element
from each, \(p=\lceil k^{2}+w^{2}\rceil\). Sort all samples of the group by
\(\one\), and merge the sample sequence separately against each nonsample
source list. This costs \(O(N+(N/p)(w+k^{2}))\) over all groups, skipping
empty lists. Each open sample interval contains at most \((p-1)k^{2}\)
remaining labels, including at the extremes. It is a task inheriting the
rank-group color. Thus only two collections of disjoint tasks of size \(\le
w^G\) for fixed \(G\) are needed, panel terminals and final open intervals.
All setup and merging costs are linear.

Reduce any such collection to tasks of size \(\le g\) with a constant number
of stages, inheriting the parent colors afresh in each stage. For a group of
size \(m>g\) split into chunks of \(\le \lfloor g/2\rfloor\) and sort them
using the tiny solver. Take every \(p\)-th member of each, now \(p=\lfloor
w^{\lambda/5}\rfloor\). Directly comparison-sort the \(s\) samples at cost
\(O((m/p)\log w)=O(m)\). Divide the samples in sorted order into full
buckets of \(a=\lceil s/p\rceil\) samples plus a possible tail. We have
\(a\) at least the number \(c\) of chunks since \(s\ge m/p-c\) and \(g\gg
p^{2}\). From each full bucket assign a distinct pivot to each chunk. Remove
the original samples and augment each remaining chunk by its assigned
pivots. A chunk receives \(\le p\) pivots, so sizes fit \(g\). Sort them by
one additional tiny stage, again with disjoint labels. Classify each
nonsample by the last pivot bucket passed in its chunk, zero if none. Class
\(i\) lies between the beginning of bucket \(i\) and the end of bucket
\(i+1\), using exterior sentinels. Classes of the same parity are mutually
ordered. Its surrounding interval contains \(\le 2a\) samples, so across the
old sorted chunks it contains \(\le p(2a+c)=O(m/p)\) nonsamples. Recurse on
these classes, concatenate within parity and merge with the samples by
\(\one\). Since \(m\le w^G\) this takes a constant number of levels. At each
level all tasks of each tiny stage are known before that stage begins. Their
labels remain disjoint within the stage, and the inherited incidence and
rectangle bounds are upper bounds. Each stage can start new learners and new
calibration. This removes all logarithmic factors from comparison merging.

\section{Calendar and frequent-pair localization}\label{sec:E2}

One wave consists of disjoint lists of \(\le g=w^\lambda\) labels, each
inheriting one of \(T_{1}\) parent colors of Section~\ref{sec:E1}. We will
request \(O(N)\) oriented positive gaps in \(\poly(w)\) batches, each an
internal pair of a list, each pair \(O(1)\) times, each label \(O(g)\)
times. Use four role copies of the sites, two per label endpoint. All
observations use \(\one\) to orient and \(\two\) to compare absolute gaps.
Indices break ties as in Section~\ref{sec:B}. An oracle batch supplies its
own sorted list of distinct positive thresholds, actual gaps, of polynomial
length in \(w\). A valid answer is an exact gap bracket or equality, or an
offered \emph{upper} threshold \(s\ge g_h\). The needed additional property
is \(s\le 5g_h\) except on \(O(N/w^a)\) occurrences, with a independent of
the polynomial batch exponent. No error may give a false upper or bracket.
The later sections construct these answers.

\subsection{Repeated pairs within a batch}\label{sec:E2.1}

Let \(w^B\) bound the number of batches and lengths of lists of thresholds.
Take \(H>100(B+10)\). Group the actual \(m\) records of a batch by each of
the four two-role pairs crossing the labels using integer radix. Every group
of size at least \(w^H\) admits the following procedure. Use the answer from
the first applicable grouping. The remaining stream has codegree (number of
occurrences at any fixed pair of sites in any two specified roles) at most
\(w^J\), \(J=B+H+2\). Within one label its codegree is \(O(g)\). The light
stream need not be specified in advance.

Select the \(P=\lceil w^{H/2}\rceil\) smallest gaps per large group. In
these positions the two remaining roles form a bipartite graph of degree
\(\le C g\), because repeating an index there repeats a whole label. Choose
a matching of \(t=\lfloor P/(2Cg)\rfloor\) edges greedily. Treat the
\(P\)-prefix itself as individual sources, costing \(O(m/w^{H/2})\). Mark
sets of indices in the two free roles of size \(O((n/\sqrt t+1)\log w)\)
each, so all but an \(O(w^{-3})\) fraction of group weight (original group
sizes) have a matching edge \(f\) with both endpoints marked. On the first
side repeatedly mark a maximum incident weight site among active groups,
retiring a group at \(h=\lceil \sqrt{t}\rceil\) marked edges. With active
weight \(W\) each step gains \(\ge W(t-h)/n\) while active groups have at
most \(hW\) total remaining gains. Thus \(O(nh/t+1)\) steps suffice to halve
\(W\). Continue \(O(\log w)\) halvings. On the other side hit the \(h\)
exposed neighbors in each retired group by the same greedy argument with one
hit required. Weight buckets of total range \(O(m)\) and a nonincreasing
maximum pointer implement this within \(O(m+n)\) work, scanning each
incident list upon selection and retirement. The number of prefix incidences
is \(O(mP/w^H)\). Unhit records take their own sources.

For a remaining record \(e\) in a hit group, \(g_f\le g_e\). The two fixed
positions cancel in its signed difference from \(f\), yielding
\[
g_e-g_f=b_u-b_v
\]
with \(b\)'s differences of sites in one free role, ordered according to
their relevant signs. Each \(b\) vertex includes a marked index. There are
\(O((N/\sqrt{t}+n)\log w)=O(N w^{-H/6}+n\log w)\) possible vertices in this
batch. We only need \(|b_u-b_v|\le 2g_e\) and \(g_e\le g_f+|b_u-b_v|\).
Compare individual \(b\)'s by \(\two\) using an identical opposite site on
both labels. Sort all used vertices by \(b\). Give identical vertices the
direct source \(g_f\). For each other edge let \(I\) be the smallest dyadic
node in the sorted leaves containing both endpoints. Order the endpoints
left to right. At each pair \((I,u)\) or \((I,v)\) keep the incident edge of
minimum actual \(g\) having that \(I\) and that endpoint. Both corresponding
intervals cross the same cut, one starting at the left endpoint and one
ending at the right one. Their union covers
\([b_{\mathrm{left}},b_{\mathrm{right}}]\), and each has length at most
twice the minimum weight retained there. Thus
\[
r_e=\max(g_f,g_{\mathrm{left}},g_{\mathrm{right}})\le g_e\le5 r_e.
\]
All \(r_e\) are original gaps. The dyadic node follows from the highest
differing bit of the two ranks. Vertex construction and grouping by integer
names use radix time \(O(m+n)\), and the extra sorting and source count are
\(O(w)\) per vertex across its ancestors. The large exponent \(H\) makes
this affordable over all batches. No tree of paths in the weighted graph is
necessary.

Group by the chosen source record identifier, find the largest actual \(g\)
in each group by \(\two\) and the greatest offered threshold at most that
largest \(g\) (zero sentinel allowed). A member above this threshold has the
exact bracket following it. A member at or below it has an upper of factor
at most five. The \(O(\log w)\) binary searches per source are affordable
even for the individual sources from prefixes and from unhit groups, using
the summed volume \(O(N)\) and the vertex count bound. This proves the
oracle requirement for these records with no exceptions.

\subsection{Scheduling whole lists}\label{sec:E2.2}

Here is a deterministic balancing tool for a supplied family of disjoint
tiny tasks. Use any \(\poly(w)\) colors. Balance each site's load,
optionally separately for its parent color as well. In the use below we also
have \(K=w^{15e}\) rounded local bucket names per site, with at most \(O(g
w^{7e})\) short incidences contributed per occurrence packed together, \(e\)
small. We require that every count in every color after scheduling be at
most the count divided by the number of colors plus \(n^{.96}\), after
removing at most \(n^{1.90}\poly(w)\) labels in whole tasks. This applies to
lists of any total length \(\le N\) and more than once to nested schedules.
Running time is linear in the label volume plus \(n^{1.9}\poly(w)\) per
call.

Make consecutive physical blocks of \(n^{1.44}\) to \(2n^{1.44}\) labels
except the tail, inside them consecutive micros of \(n^{.74}\) to
\(2n^{.74}\) labels except tails, always keeping tasks whole. In a block
with unexpanded site load \(\ge n^{.82}\), call that site heavy. There are
\(O(n^{.62})\) such sites per block. Assign provisional colors to entire
micros greedily to minimize the sum, on all names of heavy sites and all
colors, of squared deviations from accumulated average. A uniform color
gives expected increase at most the sum of squared name loads of the micro.
Hence accumulated squared error in each block is at most \(n^{.74}\poly(w)\)
times its volume by maximum load, and explicit trials on heavy sites cost
\(O(n^{1.88}\poly(w))\) over micros. Apply a single cyclic shift to all
colors of each block, choosing to minimize the corresponding accumulated
error over all sites. The cross term averages to zero. The light-site
contribution to self error is at most \(n^{.82}\poly(w)\) times block
volume, so final squared error is \(O(n^{2.82}\poly(w))\). Trying shifts on
all sites costs \(O(n^{1.56}\poly(w))\). Sites violating the desired
tolerance somewhere number \(O(n^{.90}\poly(w))\). Remove all entire lists
touching them. Their total size is \(O(n^{1.90}\poly(w))\) by label
disjointness. Upper load bounds persist. Total size in a slot is controlled
by summing the individual site bounds. This proof also applies to roles,
charging each incidence on both orientations in advance if needed.

For the local bucket counts, in each micro use linked lists by heavy site.
Aggregate the short incidences by tables into \(K\) counters of \(O(\log
w)\) bits apiece for chunks of \(w^{H'}\) unexpanded records at a site,
\(H'\) a sufficiently large fixed exponent. The table acts on the
accumulator and one packed record, \(o(w)\) bits together. Unpack explicitly
only at the ends of chunks. Full chunks pay for the \(K\) outputs, while one
tail per heavy site is covered by the heavy-site loops. At the physical
block shift, aggregate by site and provisional color the same way, paying
all tails by the shift loops. Thus counts inflated by packed incidences do
not multiply the main scan cost. Parent-color loads require only the same
one original incidence per label, with separate names.

\subsection{Adaptive epoch placement}\label{sec:E2.3}

Take small fixed \(e>0\) with \(40e<.1\), \(\lambda<e/100\), and write
\(R\approx w^{4e}\) phases, \(L\approx w^{15e}\) epochs per phase. Other
small exponents are specified in Sections~\ref{sec:F1}--\ref{sec:G4}. Choose
dyadic counts up to constant factors. Schedule whole tasks to phases first.
At the beginning of each phase, using \emph{only the previous realized light
queries}, schedule its tasks among epochs. Within an epoch process parent
colors as dates. In every phase and epoch balance sites and (site,parent
color) as in Section~\ref{sec:E2.2}. Further balanced subdates and
microbatches can be made by the same method on the restricted lists, with
any fixed \(\poly(w)\) counts. In particular dates number \(T=R L T_{1}\),
and a date has \(O(n/T)\) labels per site and \(O(N/T)\) labels overall.
With \(V\) subdates and \(U\) microbatches per subdate these bounds divide
by \(V,U\) up to constants and negligible errors. Rectangle upper bounds use
just the parent color, hence lose a factor \(R L\) as in
Section~\ref{sec:E1}. No assignments split a task.

For the light stream assume nonincreasing site ceilings \(\lambda_u\),
allowed to change after each epoch in response to the realized stream.
Denote entry and exit by \(\lambda_u^-\), \(\lambda_u^+\), allowing
infinity. Set \(P=\lceil w^{2.15}\rceil\). Call an occurrence charged at
\(u\) when
\[
\lambda_u^-> g_h,\qquad \lambda_u^+\le 2^{-P}g_h.
\]
Suppose it is also designated at some site \(v\) on the same occurrence if
its \(g_h\) lies in one of at most \(w^e\) bands \([a,2^{P/4}a]\) at \(v\).
These bands may be arbitrary and chosen in hindsight. We claim the schedule
can enforce \emph{\(O(N/w^e)\) charged and designated occurrences}. The two
sites may belong to distinct labels.

The only additional resource needed in the construction is the static
phase-end tag from \(G\). On queries just realized in each phase, except for
\(o(N/w^e)\) total omissions over phases, it supplies actual gap names \(r\)
with \(g_h\le r\le 2^{P/24}g_h\) and integer order of the names. One may
omit or keep arbitrary tags at the faulty records. Use \(q=\lceil
n/w^{6e}\rceil\). For each site \(v\) in each finished phase keep one tag
from every consecutive chunk of \(q\) of its incident tags in increasing
order, including a short tail. Use integer ranks by radix. The number of
representatives per \(v\) over the entire wave is \(O(g w^{6e}+R)\le
w^{7e}\). A fixed designated band with more than \(3q\) good occurrences at
\(v\) in a single phase has a representative in \([a,2^{P/4+P/24}a]\) after
that phase, since this interval contains a complete chunk. Earlier good
occurrences cost at most \(3Rq\) per band, the crossing phase at most
\(O(ng/R)\) by site load. Summed over bands and sites this is \(O(N
w^e(w^{-2e}+g/R))=O(N/w^e)\). Thus it suffices to treat occurrences with
such a representative available before their phase starts.

If such an occurrence is charged at \(u\), the representative satisfies
\begin{equation}
2^{P/2}\lambda_u^+< r< 2^{P/3}\lambda_u^-.
\label{eq:E.5}
\end{equation}
The bounds follow from \(1/4+1/24<1/3\) and the charge definition. These
open rank intervals at \(u\) are disjoint over epochs, whether or not their
endpoints are known. If \(u\) and \(v\) are literally the same role and
site, each designated band can trigger a charge in at most one epoch by the
factor \(2^P\) drop. The total for this case is \(O(N g w^e/(RL))\). Treat
distinct roles separately, also when sites are equal on the underlying axis.

At a new phase sort all earlier representatives with copies by site,
breaking ties by IDs. Split into global chunks of size \(\lceil
n/w^{J+60}\rceil\) except the last. There are \(\poly(w)\) chunks so an ID
needs \(O_J(\log w)\) bits. For fixed \(u\) and distinct role at \(v\) any
boundary global chunk can account for at most \(O(n w^{-60}+w^J)\)
\emph{actual} light occurrences via its representatives, using the uniform
codegree bound. For \(u\) build the list of potential co-occurrences,
putting for each task position involving \(u\) all representative chunk IDs
of sites from every position in that task. Include both directions and its
own label, duplicating for the constant number of role choices if necessary.
Its length \(d_u\le O(ng w^{7e}/R)\), with sum \(O(Ng w^{7e}/R)\) in a
phase. Use \(K\approx w^{15e}\) local buckets of length \(O(d_u/K+1)\)
ordered by ID, temporarily ignoring \(\le K\) boundary IDs for this \(u\) as
specified below. Only their contributions to the balancing test are ignored.
The tasks are still scheduled. Such IDs account for \(O(K(n w^{-60}+w^J))\)
actual light occurrences per \(u\) over the phase. For any ordinal interval,
after omitting at most two more boundary global chunks, one has consecutive
whole local buckets plus at most two partial local buckets.

Balance each of these local bucket counts across the \(L\) epochs by
Section~\ref{sec:E2.2}. The potential co-occurrences are assigned along with
their original whole tasks. Hence when counting \eqref{eq:E.5} at a fixed
\(u\) over the phase, complete buckets contribute at most \(d_u/L\) plus
deviation. Partial buckets contribute \(O(d_u/K+1)\) plus deviation after
summing over epochs. Boundary global chunks use the actual codegree bound.
The count is at most a constant times
\[
d_u/L+d_u/K+1+LK n^{.96}+(L+K)(nw^{-60}+w^J).
\]
Each actual pair occurs only \(O(1)\) times. Summing over sites and phases
gives \(o(N/w^e)\), completing the bound. Only short representative IDs from
the past, never the unknown intervals themselves, enter the algorithm.

\subsection{Approximate local quantiles suffice}\label{sec:E2.4}

Read a task's \(O(g)\) site records and their lists of \(\le w^{7e}\) short
IDs, combining the IDs into one \(o(w)\)-bit string. Tables give the packed
co-occurrences for each task position. Store one ordinary incidence record
per original position per role on a list for site \(u\). A record needs
\(O(g w^{7e}\log w)=o(w^{.1})\) short bits.

In the concatenated list at \(u\) pack successive groups of \(h=\lceil
w^{.4}\rceil\) short fields, except for one possible tail. A group fits in
\(o(w)\) bits. A table sorts its \(l\le h\) fields, partitions them into
consecutive sublists of length \(\lceil l/K\rceil\) except the last, and
returns one representative per sublist, the last field weighted by its
sublist length. An initial segment of global IDs has weight error at most
\(\lceil l/K\rceil\) on this group. Write out the \(O(K)\) weighted
representatives per group. Across a phase the count is \(O(K(n+\sum_u
d_u/h))\), bounded by \(O(n \poly(w))\) plus the original phase volume. Rank
them together by \((u,ID)\) with ordinary constant-pass radix sorting. Each
initial segment at \(u\) has total weight error at most \(d_u/K+\lceil
d_u/h\rceil=O(d_u/K+1)\).

For nonzero \(d_u\) take the first ID reaching cumulative weight \(j d_u/K\)
for each \(j=1,\ldots,K-1\). Ignore those IDs, counting repeated boundaries
just once. Between consecutive distinct boundaries, or outside them at an
end, the remaining representative weight is at most \(d_u/K\). Hence each of
these at most \(K\) buckets has true length \(O(d_u/K+1)\), as required. All
\(K\) boundaries use \(O(K \log w)=o(w)\) bits together, so a table recodes
each original packed record directly by its buckets and ignore flags. This
gives the local incidence data for Section~\ref{sec:E2.2} in linear time
plus \(n^{1+o(1)}\) per phase. There is no expansion of all possible pairs
into full word records.

\section{Short relations under repeated pairs of indices}\label{sec:F1}
A single small task generates queries adaptively. Across tasks a
pair of sites in different roles can occur many times. The key point
in the relation bound below is the order of quantifiers. We fix the
size of a small task before we know the exponent controlling this
multiplicity. The relation is used to count exceptions on the realized
sequence. No part of the computation requires the future queries.

The analytic ingredient is a strengthening of the structural argument in
\cite{korogi-pair}~\S{}\S{}11--13. \begin{lemma}[Short integer
relations]\label{lem:relations}
Consider four distinct role copies of the sites, \(\le n\) per role, with
integer four-term rows \(f\) of signs \(+,+,-,-\). Let a decreasing list
start with \(O(N)\) rows, each same-side pair occurring at most
\(O(w^\kappa)\) times and every pair of two roles at most \(w^J\) times,
\(J\) fixed but arbitrarily large. For any specified small \(\zeta>0\) we
can take \(\kappa>0\) sufficiently small \emph{independently of \(J\)} so
the following holds. Throughout the decreasing sequence allow additional
deletions and peeling, altogether \(O(N/w^{2\kappa})\) rows. On the
remaining live sites there is a family of preserved sets, called markers,
refined by splitting, restriction on site removal, and addition of new
roots. There are \(\poly(w)\) sets at any snapshot, membership
\(O_{J,\kappa}(\log w)\). The sum of sizes of added roots, peeled site
counts and smaller sides of splits is \(O_{J,\kappa}(n(1+\log w)^{2})\). At
every restored snapshot \(F\) with incidence matrix \(B\) of its distinct
markers, for any \(s=\lceil w^\zeta \rceil\) specified integer vectors
\(d_j\) on the live sites of \(1\)-norm \(\le n^{4}\) with \(d_j B=0\),
there is an integer relation
\begin{equation}
\sum_{j=1}^s a_j d_j=\sum_{f\in F} k_f f,\qquad a\ne0,\qquad
\max(|a_j|,|k_f|)\le2^{w^{2+\zeta}}.
\label{eq:F.1}
\end{equation}
\end{lemma}
This is an existence statement only. It gives an error-sensitive relation,
even for \(d_j\) built from long paths. No computation on real values is
used to find the markers or their unknown coefficients.

Here and in Section~\ref{sec:F2} write \(b\) for bounds
\(w^{O(\kappa)+o(1)}\), with absolute implied exponent independent of \(J\).
Constants and powers of \(\log w\) may depend on \(J,\kappa\). Different
such bounds are allowed. Each fixed product or absolute power has the same
form. We explicitly account for operations where the number of factors is
not constant. Use weighted rows of weight \(1/(Cw^\kappa)\) so weighted
degree \(\le n\), partner weight per pair \(\le 1\). Denote \(D=w^J\), an
upper bound on weight for any pair in distinct roles. Peel sites of
unweighted degree below \(n/w^{3\kappa}\) repeatedly, including after
deletions. This costs \(O(N/w^{3\kappa})\). On live sites weighted degree is
at least \(d_{0}=n/w^{5\kappa}\) for large \(n\). We normalize by \(n\) with
at most four times as many sites. If nonempty there are at least \(d_{0}\)
live sites by the partner bound. There is no issue at an empty snapshot.

\subsection{Preserved sets and a maximum-norm inequality}\label{sec:F1.1}

Let \(L=F^T\operatorname{diag}(\text{weights})F/n\). Maintain, with \(Q=b\)
suitably large, the inequality
\begin{equation}
\|z\|_\infty\le Q\big(\|Lz\|_\infty+\|z\|_2/\sqrt n+\max_S|\bar z_S|\big).
\label{eq:F.2}
\end{equation}
The empty maximum is zero. Use splitting with expansion \(\alpha n\),
\(\alpha=w^{-10\kappa}\), discarding crossing rows at cuts of cost \(\le
\alpha n\) times the smaller side. This step is existential. The internal
graph of every preserved set has each incident row once as an edge. On such
an expanding part the lazy walk moves with probability equal to the weighted
edge divided by \(2n\), using a holding probability for the rest. The gap is
\(\ge \alpha^{2}/8\) by the elementary level-set Poincar\'{e} bound in
\cite{korogi-pair}~\S{}7. We need total variation accuracy, not pointwise
relative accuracy. After first moving from a fixed site, the conditional
site probabilities are at most \(O(D/(\alpha n))\), giving \(L^{2}\) norm
relative to uniform \(O(\sqrt{(D/\alpha)})\) up to constants. The
probability of not moving in the first half of \(t\) steps is
\(\le(1-\alpha/2)^{\lfloor t/2\rfloor}\). Thus
\(t=O(\alpha^{-2}(\log(2D)+\log(2/\alpha)+\log(2b)))\) suffices for total
variation error \(1/b\). This is itself a bound of the indicated form. In
particular this also gives contraction by \(1/2\) in \(1\)-norm on the
centered space. Singletons are trivial, and at restored times impossible on
a live site because the roles are disjoint.

Suppose \eqref{eq:F.2} fails, normalize \(\Vert z\Vert_\infty=1\). At a
maximizing site at least \(d_{0}/(C'D)\) other sites have \(|z|\ge 1/5\).
Otherwise too few incident rows can involve such another site by the
codegree cap. Each remaining row contributes to the signed coordinate of \(n
Lz\) at least \(2/5\), and all individual contributions have magnitude \(\le
4\) before weighting, a contradiction for \(Q\) sufficiently large compared
with \(n/d_{0}\). Put \(A_j=\{|z|\ge j/J_{0}\}\) for \(1\le j\le \lfloor
J_{0}/6\rfloor\) with \(J_{0}=b\) sufficiently large. Move barriers
\[
B_j=n K_0^{-1}2^{-a j/J_{0}}
\]
from \(a=0\) to first equality \(|A_j|=B_j\). Here \(K_{0}=b\) sufficiently
large after \(J_{0}\). Initially \(|A_1|\le n J_{0}^{2}/Q^{2}\) is far below
all barriers. The last level has at least \(d_{0}/(C'D)\) sites, so
\(a=O_{J,\kappa}(\log w)\). Thus \(j>20\), using \(J_{0}\gg \log w\). The
strip \(A_{j-4}\setminus A_j\) has size \(O_{J,\kappa}((\log
w)/J_{0})|A_j|\).

Take \(A=A_j\), \(\sigma=\sgn(z)1_A\), and bound \(\sum
\omega_f(f\sigma)(fz)\) from above by \(n|A|/Q\). For a row touching \(A\),
charge as special if that active site's partner belongs to \(A_1\) or if
both opposite levels are positive with sum \(\ge j-6\). Round levels down,
clipping at \(j\). Such rows weigh \(\le O(J_{0}^{2}/K_{0})n|A|\) by the
partner bound and \(B_l B_k\le O(n|A|/K_{0})\) when \(l+k\ge j-6\). On
remaining rows there is only one active site per side at most. If both sides
have one, the product is nonnegative. If only one, the product is
\(\ge-2/J_{0}\) and \(\ge 1/J_{0}\) unless a site lies in the strip. Indeed
with both opposite levels positive their absolute values total
\(<(j-4)/J_{0}\), and with one below the first level and the other outside
the strip their total is \(\le(j-3)/J_{0}\). The special products have
magnitude \(\le 16\). Thus the weight violating preservation of \(A\) is at
most
\[
O_{J,\kappa}(J_{0}/Q+(\log w)/J_{0}+J_{0}^{3}/K_{0})n|A|.
\]
Choose \(J_{0}\) then \(K_{0}\) then \(Q\) to make this \(\le \delta n|A|\),
\(\delta=w^{-10\kappa}\). For every old expanding part \(S\), \(L\) on \(S\)
is the internal weighted Laplacian divided by \(n\) plus external terms of
\(1\)-norm \(O(|S|\Vert z\Vert_{1}/n)\), by the partner bound. Consequently
the Laplacian of \(z_S\) divided by \(n\) has \(1\)-norm \(\le O(|S|/Q)\).
Inverting on the centered space by walk mixing, and using the mean bound in
the violation of \eqref{eq:F.2}, gives \(\sum_{i\in S}|z_i|\le b|S|/Q\) with
\(b\) independent of \(Q\). Therefore \(A\) meets \(S\) in as small a
fraction as needed among the reciprocals under consideration. This holds for
every earlier historical root by summation over its remaining parts, since
\(A\) has only live sites.

Delete the violations, restore expansion in \(A\) and all other parts by
splitting and peeling, and register the surviving pieces of \(A\) as new
roots. Each has size \(\ge d_{0}/D\) by degree, preservation and opposite
codegree. If none survives, all of \(A\) is charged to new peeling. Keep all
live restrictions of earlier parts, merging identical ones in the analytic
matrix. Continue until \eqref{eq:F.2} holds. Do this also after each
required deletion.

\subsection{Membership, loss and intersections}\label{sec:F1.2}

In any dyadic size band at most \(C_J=O_{J,\kappa}(1)\) roots contain one
site. Here is the argument at the first potential violation. Use the
branching proof in Section~\ref{sec:C1.2} with weighted occurrence
probabilities divided by \(2n\). For \(r\le C_J\) marks in one band, use the
above total variation mixing to error \(1/(100C_J^{2})\) and the old overlap
bound chosen at least as strong, adjusting constants for the band ratio two.
On each branch the latest root walk reaches an intersection with an earlier
root with probability at most the sum of the relative overlap and the mixing
error. The splitting probability bound follows by continuing that walk alone
after a split. Rows present at every later registration preserve earlier
original roots, even after peeling and splitting. For any \(r\) prescribed
roots,
\begin{equation}
\frac{|\bigcap_{j=1}^r S_j|}{n}\le (Cr(t+1))^r\prod_{j=1}^r\frac{|S_j|}{n}.
\label{eq:F.3}
\end{equation}
Indeed for a fixed branching tree, walks without splits have column sums
\(\le 1\), and at a split the averaged child product is bounded by a
constant times the two child averages by weight \(\le 1\) per pair of
partners. Sum over ordered binary trees, leaf permutations, and lengths
before splits. Divide by the constant success probability. By making \(Q\)
large, individual sizes \(\le n J_{0}^{2}/Q^{2}\) make this bound \(\le
w^{-\kappa r}\). Although \(C_J\) may depend heavily on \(J\), the factor
outside the \(r\)-th power need only absorb the constant \(r\le C_J\), not
\(w^J\).

If \(C_J\) marks ever meet for the first time at a live site, each of its
incident rows sends at least half the marks to one of two opposite
endpoints. By pigeonhole a fixed subset of \(\lfloor C_J/2\rfloor\) marks
meets at \(\ge d_{0}/(2^{C_J+1}D)\) sites since each such endpoint carries
weight \(\le D\). This contradicts \eqref{eq:F.3} for \(C_J\) large enough
after \(J,\kappa\). There are only \(O_{J,\kappa}(\log w)\) size bands since
roots have size \(\ge d_{0}/D\). This bounds memberships even over time.
Each smaller-side split charges a site \(O_{J,\kappa}(\log w)\) times per
membership. Below \(d_{0}/D\) the part must lose all its sites by peeling or
fall below minimum degree. In particular if it falls below that size, peel
before splitting further. Splits during initial formation of \(A\) carry the
same charge for every site of \(A\), paid by the new memberships or new
peelings. This also proves termination. Total unweighted cost besides
peeling is
\[
O_{J,\kappa}(N w^\kappa(\delta+\alpha)(1+\log w)^2).
\]
This gives the promised loss and support totals.

At a restored snapshot every current part is preserved and expanding.
Distinct parts cannot properly contain one another by connectivity as in
Section~\ref{sec:C1}. Thus the current pairwise intersection is bounded by
\(|S||U|/(\alpha n)\) via \cite[(11.6)]{korogi-pair}. Take \(Q\) large
enough that the relative overlaps allow the same branching proof with
\(O_{J,\kappa}(\log w)\) marks on arbitrary current parts at the one
snapshot. For larger \(r\) the intersection is empty. In particular
\eqref{eq:F.3} holds across all sizes with a base \(b\). There are at most
\(\poly(w)\) distinct current parts by membership and \(d_{0}/D\).

\subsection{Linear estimates and an integral interpolation}\label{sec:F1.3}

Let \(R\) have columns \(1_S/\sqrt{|S|}\). By membership and intersections
\(R^T R=I+E\), with operator norm of \(R\) at most \(\sqrt{\text{maximum
membership}}\), \(\Vert E\Vert_F\le b\), and row \(E_S\) of norm \(\le
b\sqrt{(|S|/n)}\). Let \(G\) project in column coordinates to Gram
eigenvalues \(\ge 1/2\), \(K=\operatorname{im}(RG)\), \(P_K\) the orthogonal
projection, \(B_K=G(R^T R)^+G\). The complementary rank is \(\le 4\Vert
E\Vert_F^{2}\). On that complement \(E\) has inverse norm \(\le 2\), so for
\(z\perp K\),
\[
\max_S|\bar z_S|\le b\|z\|/\sqrt n.
\]
Indeed \(R^T z\) lies in the complement and use the row bound on \(E\). The
same argument on \((I-G)a\) and the identity \(B_K=G-E B_K\) show that
\(RB_K\) maps vectors with \(|a_S|\le \sqrt{|S|}\) to sup norm \(\le b\).
The conclusion holds for Hilbert-valued rows as well, by taking scalar
projections.

Let \(V\perp K\) be the spectral space in \(K^\perp\) for eigenvalues of
\(L\) at most \(1/(2Q)\), including zero, and \(H=(K+V)^\perp\). For a unit
vector in \(V\) maximizing a coordinate magnitude \(x\), \(Lz\in V\) and
\(\Vert Lz\Vert_\infty \le x/(2Q)\), so \eqref{eq:F.2} gives \(x\le
b/\sqrt{n}\). Hence dim \(V\le b\). All three projections have maximum-row
absolute sums \(\le b\), using \(P_K=RB_K R^T\) and the row lengths for
\(P_V\). The operator \(L_H^{-1}P_H\) has norm \(\le 2Q\) and maximum-row
sum \(\le b\) by \eqref{eq:F.2} on its output and the preceding mean
estimate. The restriction of \(R\) from \(\operatorname{im} G\) to \(K\) has
inverse norm \(\le \sqrt 2\).

Finally there are integer matrices \(A,E_{0}\) with row absolute sums \(\le b\) and
\begin{equation}
A B=I-E_{0},\qquad E_{0}\text{ zero off a set of}\le b\text{ columns}.
\label{eq:F.4}
\end{equation}
Use the interpolation proof of Section~\ref{sec:B3}. Probabilities \(|S|/(8n
m)\) for \(m\) the membership cap may be rounded down within a factor two to
multiples of the reciprocal of a polynomial in \(w\), since \(|S|\ge
d_{0}/D\). This multiplies each letter estimate by at most two. The required
tuple length is \(\le b\) by \eqref{eq:F.3}. Each tuple letter is realizable
by \(\poly(w)\) copies, so the \(\log\) of the tuple space is \(\le b\) as
well. Both the number of selected types and the length of their paths in the
elementary ball-growth argument of Section~\ref{sec:A7} are therefore \(\le
b\). The blank letter contributes zero. This proves \eqref{eq:F.4} with the
needed uniform exponent.

\section{Short integer relations by finite smoothing and two eliminations}\label{sec:F2}

Use the notation and linear estimates of Section~\ref{sec:F1}. All the
distributions in this proof are finite, used for existence only. We need the
generator count and coefficient bit lengths nearly quadratic in \(w\), with
no power depending on \(J\). The proof first obtains a simultaneous integral
representation for every site, then eliminates its extra generators by using
both the row relations and the low-dimensional spectral subspace. No
estimate on entropy derivatives is required.

\subsection{Finite polynomial identity}\label{sec:F2.1}

Use independent formal variables \(u_i\) on the live sites, with an ordered
coefficient tensor at degree \(k\) (symmetrized by averaging over
permutations when required). For an output vector consider two bounds on the
matrix whose columns are input tuples:
\[
\text{(I)}\quad\|C_k\|\le b^k n^{-(k-1)/2},\qquad \text{(II)}\quad
\max_i\|(C_k)_{i,\cdot}\|_2\le b^k n^{-k/2}.
\]
We use the formal argument of \cite{korogi-pair}~\S{}12 and record the
details needed to change all \(\log\) factors to the small bounds and to
truncate by total degree. A type (II) vector on the sites has (I), up to a
constant. Coordinate products of two (II) terms have (II). An (I) times an
(II) has (I) by first contracting a unit input on the (I) indices, then
applying the row estimate on each remaining block. \(P_V\) takes (I) to
(II). For ordered distinct sets \(S_{1},\ldots,S_r\) the columns on the
sites \(\prod 1_{S_j}/\sqrt{|S_j|}\) form an operator of norm \(\le b^r
n^{-(r-1)/2}\), by \eqref{eq:F.3} of Section~\ref{sec:F1} on column lengths
and at most \(m^r\) nonzeros per row. Restricting outputs to \(S\) and
excluding \(S\) from the list improves this to \(b^r \sqrt{|S|} n^{-r/2}\)
by the extra intersection. Also, at each occurrence of \(i\) in row \(f\)
let \(j\) be its partner. For an (I) term \(v_j\) and an occurrence-wise
(II) term \(h_{if}\), the site vector
\[
n^{-1}\sum_{f\ni i}\omega_f v_j h_{if}
\]
has (II), where \(\omega_f\) is the weight. Indeed contract a unit tensor on
the indices of \(v\), obtaining vectors \(d_j\) whose squared lengths sum to
at most the squared (I) bound. The remaining contraction uses the (II) bound
times \((\sum \Vert d_j\Vert^{2}/n)^{1/2}\) by the partner cap and degree.
This includes the case \(h=1\). If \(v=1\) average (II) directly.

Let \(Y=1+u\). With \(a\in \operatorname{im} G\), \(d\perp K\)
coefficientwise, both without constant terms, set
\[
g_S=1+a_S/\sqrt{|S|},\quad G_i=\prod_{S\ni i} g_S,\qquad \widetilde Y_i=G_i(1+d_i).
\]
Write \(\Phi_f(Y)=Y_iY_j-Y_kY_l\) in fixed row order, \(E(Y)=F^T
\operatorname{diag}(\omega)\Phi(Y)/n\), \(r_i=E_i(\widetilde Y)/\widetilde
Y_i\). Determine \(a,d\) by
\[
(P_K+P_V)(\widetilde Y-1)=(P_K+P_V)u,\qquad P_H r=0.
\]
For an occurrence use \(i,j\) on its own side. Preservation gives \(G_i G_j=G_k G_l\) and
\begin{equation}
r_i=n^{-1}\sum_{f\ni i}\omega_f G_j \left(1+d_j-\frac{(1+d_k)(1+d_l)}{1+d_i}\right).
\label{eq:F.5}
\end{equation}
The linear terms of the equations are \(Ra+P_Vd\) and \(L P_H d\), uniquely
invertible by Section~\ref{sec:F1}. Coefficients at degree one satisfy
\(Ra=P_K u\), \(d=P_V u\). At all positive degrees \(a\), \(G_i-1\) as a
site array and \(\widetilde Y-1\) have (I), while \(d\) and \(r\) have (II).
Also for \(i\in S\),
\[
W_{i,S}=(G_i/g_S)(1+d_i)-1
\]
has matrix norm \(\le b^k \sqrt{|S|} n^{-k/2}\) at degree \(k\). Indeed use
the ordered distinct-set operator on the tensor product of the corresponding
coefficients of \(a\) and multiply by \(d\) using the row bound. On \(S\)
use the restricted operator and at most \(|S|\) rows of \(d\). At degree
\(k\ge 2\) the nonlinear part of \eqref{eq:F.5} has (II) by partner
averaging. \(G_j\) at degree \(k\) cannot occur since the parentheses have
zero constant term. In the first equation use the bounded inverse of \(R\)
and the projection \(P_V\), in the second use the maximum-row sum bound on
\(L_H^{-1}P_H\), and add back the linear terms. This proves the induction.
The base \(b\) may be fixed uniformly. A nonlinear operation with \(f\ge 2\)
children costs at most a small factor to power \(O(f)\), including choices
in the geometric expansion. In the resulting ordered trees there are \(k\)
leaves and at most \(2k-2\) edges, with \(2^{O(k)}\) shapes. There is no
factor \(w^J\) or \(n\) per level.

Put \(D_{0}=Y-\widetilde Y\in H\), \(E_{1}=E(Y)\), and
\[
\mathcal B(v,z)=F^T\operatorname{diag}(\omega)(v_i z_j-v_k z_l)_{f}/n
\]
with fixed orders on both sides. Its matrix on the tensor product has
bounded absolute row sums and column sums \(O(1/n)\) by the partner cap, so
it takes two (I) terms to (I). Direct expansion gives
\[
E_{1}=LD_{0}+\mathcal B(D_{0},u)+\mathcal B(\widetilde Y-1,D_{0})+r+(\widetilde Y-1)r.
\]
Also \(\sum_{i\in S}\widetilde Y_i r_i=0\) by preservation. Cancelling
\(g_S\) shows \(\bar r_S=-|S|^{-1}\sum_{i\in S} W_{i,S}r_i\). Define
\(\Psi=(L_H^{-1}P_H,P_V)\) vertically stacked, and let
\[
\begin{aligned}&
\mathcal T(v,z)=-\Psi(\mathcal B(v,u)+\mathcal B(\widetilde Y-1,v)+(\widetilde Y-1)z)\\
&\qquad +(0,RB_K c(z)),\quad c_S(z)=-|S|^{-1/2}\sum_{i\in S} W_{i,S} z_i.
\end{aligned}
\]
Then \((D_{0},r)=\Psi E_{1}+\mathcal{T}(D_{0},r)\). The operator raises
degree at least one, preserving the paired bounds \((I),(II)\). For the last
term use the \(W\) operator bound and the Frobenius bound on the rows of
\(z\) in \(S\). After dividing by \(\sqrt{|S|}\) the input \(c_S\) has row
norm \(\le \sqrt{|S|}\) times the (II) bound. Section~\ref{sec:F1}\('s
RB_K\) estimate gives the assertion.

Choose \(q_{0}=\lceil C_q w\rceil\) with \(C_q\) a sufficiently large
absolute constant and truncate \(a,d\) below \(q_{0}\). Form the products
defining \(\widetilde Y\) with these truncated series. For the matrix
multiplying \(E_{1}\) use the first component of
\[
\left[\sum_{j=0}^{q_{0}-1}\mathcal T^j\Psi\right]_{\text{total degree}<q_{0}}.
\]
Denote it by \(A_{0}\). Then exactly
\begin{equation}
Y-\widetilde Y=A_{0} E_{1}+N_{0}.
\label{eq:F.6}
\end{equation}
Here \(N_{0}\) vanishes below \(q_{0}\) and satisfies (I) through its full
degree \(O((m+2)q_{0})\). Indeed \(E_{1}=Lu+\mathcal{B}(u,u)\), so \(\Psi
E_{1}\) obeys the paired estimates separately at its two degrees. Keeping
paths of increments whose sum is below \(q_{0}\) in \(\mathcal{T}^j\)
preserves the estimates when applied to either homogeneous term, even at the
cutoff, by the positive increments and \(\le 2^{O(k)}\) compositions at
degree \(k\). The finite product \(\widetilde Y\) obeys the same coefficient
bounds above \(q_{0}\) by its product rule. This proves \eqref{eq:F.6} by
subtraction. Each output row of \(A_{0}\) has total absolute sum of
coefficients \(\le 2^{w^{2} b}\). Indeed the matrices of projections and
inverses in \(\mathcal{T}\) have entries bounded by \(n^{O(1)}\), and its
degree \(k\) term has absolute coefficient sums \(\le n^{O(k+1)}
b^{O(k+1)}\) by the preceding matrix bounds and counting input tuples and
intermediate coordinates. Products with total increment \(<q_{0}\) and \(\le
q_{0}\) factors have the claimed bound. The truncation by \emph{total}
degree ensures linear rather than quadratic dependence on \(q_{0}\) in the
maximum degree.

\subsection{Finite smoothing on the integer site lattice}\label{sec:F2.2}

Use the group of integral vectors on the live sites, with point masses
\(T_i\) at the unit vectors. Products of measures denote convolution. Let
\(M\) be the uniform average of \(T_i\) over all \(l\) live sites and
\(\nu_S\) their average in \(S\). Let \(W\) be the distribution of
\[
\sum_{f\in F} k_f f
\]
for independent integer coefficients uniform on \([0,U]\), \(U=\lceil
2^{w^{2} b_U}\rceil\) sufficiently large of the indicated form. A
translation by any \(f\) changes \(W\) in \(1\)-norm by at most \(2/(U+1)\).
In particular this bound applies to the difference of its translates by the
two label vectors of \(f\).

Choose any desired small tolerance \(\varepsilon\) with \(1/\varepsilon\) of
the form \(b\) in Section~\ref{sec:F1}. For a common \(p\le w b_P\) and
\(m_i\) memberships at site \(i\) we will have
\begin{equation}
\left\| W^{m+2} M^p T_i-W^{m+2} M^{p+1-m_i}\prod_{S\ni i}\nu_S\right\|_1\le\varepsilon.
\label{eq:F.7}
\end{equation}
Here \(m\) bounds membership. Formally use \(Y_i=T_i/M\), clearing
sufficient copies of \(M\) before evaluation. No convolution inverse is
used. For a degree-\(k\) scalar coefficient tensor \(c\) evaluated with
\(L\) copies of \(M\), \(L\ge k\), the density of the signed measure against
\(M^L\) has \(2\)-norm bounded by
\[
l^{k/2}\binom{L}{k}^{-1/2}\|c\|_2.
\]
Indeed for a test function of second moment one on the sum of \(L\)
independent uniform site draws, project in the site product space onto
functions centered on each of \(k\) specified positions and averaged
elsewhere. Different position sets give orthogonal ranges and the
projections have equal norm by symmetry, hence squared norm at most the
reciprocal binomial. Their entries are just the test integrals with \(k\)
centered factors \(T_i-M\). Cauchy--Schwarz and duality yield the estimate,
also bounding the \(1\)-norm.

Thus with \(L\) a sufficiently large multiple of \(w\) by a factor of the
form \(b\), each (II) term has \(1\)-norm \(\le(C b\sqrt{(k/L)})^k\), and
(I) at a specified site costs an additional \(\sqrt{n}\). For the degrees
\(k\le C(m+3)q_{0}\) that are needed, make the base \(\le 1/4\). The sum at
positive degrees of (II) bounds is \(\le C'b/\sqrt{L}\). For degrees \(\ge
q_{0}\) with (I) the sum is \(\le n^{-20}\) by taking \(C_q\) large in
Section~\ref{sec:F2.1}. All claims also apply after increasing \(L\). In
\eqref{eq:F.6} the smoothed \(A_{0} E_{1}\) term has \(1\)-norm \(\le
n^{-20}\), since after clearing two copies of \(M\) in \(\Phi\) the two
labels differ by a row \(f\), and after convolution with \(W\) the preceding
translation estimate pays even the absolute coefficient bound of \(A_{0}\)
and a factor 2 per extra centered term. Take \(b_U\) sufficiently large.
Thus \eqref{eq:F.6} gives a smoothed error \(\le 2n^{-20}\).

Set \(H_S=1+|S|^{-1}\sum_{i\in S}W_{i,S}\). Its positive terms have (II) by
the restricted matrix bound. Let \(B_S\) be the truncation to total degree
\(<q_{0}\) of \(\sum_{j<q_{0}}(1-H_S)^j\), with (II) in positive degrees by
the product rule and at most \(2^k\) compositions at degree \(k\). Then
\(1-H_SB_S\) has only high degrees \(\ge q_{0}\) with (II). Put
\(U_S=\nu_S/M\) formally. Use
\[
g_S-U_S B_S=(g_SH_S-U_S)B_S+g_S(1-H_SB_S).
\]
The first parenthesis averages over \(S\) the errors of \eqref{eq:F.6} with
the opposite sign. Allocate \(L\) copies of \(M\) and one \(W\) to it, and
\(L\) more copies of \(M\) to \(B_S\). Their product is tiny in \(1\)-norm.
The second term has only high degrees with (I), hence is tiny too.
Consequently the cost in \(1\)-norm of replacing \(g_S\) by \(U_S\) after
multiplying by \(W M^{2L}\) is \(O(b/\sqrt{L}+n^{-20})\), using also the
positive-degree bound for \(B_S\). The cost of replacing \(1+d_i\) by 1 is
bounded in the same way. Give each of these factors an independent \(W
M^{2L}\). Their smoothed \(1\)-norms are at most
\(1+O(b/\sqrt{L}+n^{-20})\), so telescoping these replacements in the
defining product for the truncated approximation costs \(\le \varepsilon/2\)
on enlarging \(L\) suitably. Taking \(p+1=2(m+2)L\), apply \eqref{eq:F.6}
once more on this common smoothing to obtain \eqref{eq:F.7}.

\subsection{One common tuple graph}\label{sec:F2.3}

Put \(D_i=e_i^T-\sum_{S\ni i} A_S\), where \(A_S\) is the row in
Section~\ref{sec:F1} \eqref{eq:F.4}. Thus \(D_i B=B_i E_{0}\), supported on
the \(\le b\) exceptional letters, and \(\Vert D_i\Vert_{1}\le b\). We
produce a common distribution \(Q\) with
\begin{equation}
\|Q\,T(D_i)-Q\|_1\le1/4\qquad\text{for every}i,
\label{eq:F.8}
\end{equation}
where \(T(v)\) denotes point translation by \(v\). Start from
\(W^{m+2}M^{p+b(m+1)}\) with \(b\) an integer upper bound for the lengths of
the \(D_i\). Apply \eqref{eq:F.7} to the positive and negative terms of
\(D_i\) separately. In one of the two lists replace one point translation at
a time by its marker draws, changing the \(M\) exponent by \(1-m_j\). The
initial spare copies cover every loss, so the same \(W^{m+2}\) may be used
throughout by the triangle inequality. The error is \(\le b \varepsilon\) on
each side. The resulting convolution powers agree on all nonexceptional
letters. For \(M\) and each exceptional \(\nu_S\) add independently a
uniformly random number of copies from 0 through \(L'\) to the initial
distribution, giving \(Q\). The mismatched exponents now cost \(\le 2\)
times their total absolute discrepancy divided by \(L'+1\), by comparing
shifted uniform intervals. This discrepancy is \(\le 2b(m+1)\). Choose
\(\varepsilon\) small and \(L'\) of the form \(b\) large. Translating by the
negative of the second point translation proves \eqref{eq:F.8}.

The draws other than \(W\) in \(Q\) are functions of a uniform tuple from a
space of size \(U_{0}\) with \(\log_{2} U_{0}\le w^{2} b\). To see this,
prepare all potentially used draws, ignoring unused entries. Their count is
\(\le w b\) and their alphabets have \(O(w)\) bits each, including the
independent lengths. Couple \(Q\) and its translate by \(D_i\) to agree with
probability \(\ge 7/8\) and lift the coupling to their draws. On agreement
this gives a subcoupling of tuples, each marginal entry \(\le 1/U_{0}\),
with differences of their tuple values equal to \(D_i\) modulo an integral
sum of rows of \(F\) with individual coefficients of size \(\le(m+2)U\). The
\(W\) variables themselves are \emph{not} part of the tuple alphabet. Greedy
selection gives a matching of size \(\ge 7U_{0}/16\) between two copies.
This is available for each \(i\), without needing independence between
different \(i\).

On identifying the two copies, retain a new type \(i\) only if every
matching edge has old distance greater than \(2L''+1\), \(L''=\lceil
4\log_{2}(2U_{0})\rceil\). Add its entire matching when retained. Exactly
the ball growth proof of Section~\ref{sec:A7} gives \(O(\log(2U_{0}))\)
retained types. Otherwise some edge has a path of length \(O(\log(2U_{0}))\)
of retained edges, allowing either orientation. Subtracting tuple values
along it expresses \(D_i\) as a signed sum of that many retained \(D_j\)
plus a combination of \(F\) with coefficients \(\le 2^{w^{2} b}\). The empty
path is allowed. Thus with \(B\) the marker matrix there is an
\emph{integral matrix identity}
\begin{equation}
\begin{gathered}
I=B A+C Z+E F,\\
 r=\#\mathrm{columns}(C)\le w^{2} b,\quad \max_i\|C_i\|_1\le w^{2} b,\quad
\max|E_{ij}|\le2^{w^{2} b}.
\end{gathered}
\label{eq:F.9}
\end{equation}
Here \(Z\) has the selected \(D_j\) as its rows. This is stronger than a
statement about the values at one fixed input.

\subsection{Elimination with few large rows}\label{sec:F2.4}

Stack the requested \(d_j\) in a matrix \(D'\) with \(s\) rows, \(D'B=0\).
On the nullspace of \(F C\) the map \(D'C\) has rank \(\le \dim V\le b\).
Indeed \(Cx\) is then in \(\ker F\subseteq K+V\), and \(D'\) kills \(K\).
Hence the rows of \(D'C\) enlarge the span of \(F C\) by at most \(b\).
Choose \(\kappa\) so small that \(s>b\). Retain independent rows of \(F C\)
spanning its row space, then add independent rows of \(D'C\) until reaching
a first dependent row of the latter. Clearing a maximal nonzero minor gives
integers with
\[
a^T D'C=v^T F C,\qquad a\ne0.
\]
The zero-rank case uses coefficient one. In any such minor every \(F C\) row
has \(1\)-norm \(\le 4w^{2} b\). At most \(s\) rows of \(D'C\) have to be
bounded by \(n^{4}w^{2} b\). By Hadamard the \(\log\) of each coefficient is
\[
O(r\log(2w b)+s w)\le w^{2} b'
\]
for the stipulated small \(\zeta\) (take \(\zeta<1/10\)). Charging the
\(n^{4}\) factor on every row of a minor would lose a power of \(w\). Now
\((a^T D'-v^T F)\) kills both \(B\) and \(C\), so \eqref{eq:F.9} gives
\[
a^T D'=\big[v^T+(a^T D'-v^T F)E\big] F.
\]
The sizes and absolute coefficient sums cost at most \(2^{w^{2} b''}\), as
there are \(O(n^{2})\) rows. All new factors are fixed powers of the small
bounds, or powers of \(\log w\) with constant exponents independent of
\(J\). Taking \(\kappa\) small after \(\zeta\) gives \eqref{eq:F.1}. This
proof replaces the entropy argument with finite smoothing and two elementary
rank calculations.

\subsection{Ordinary bit heights for calibration and gap queries}\label{sec:F2.5}

This also gives an independent proof of the existential assertion used from
\cite[Theorem 11.1]{korogi-pair}. For this version take any four-role system
on \(O(n)\) sites, the partners distinct, allowing the same site to occur on
both sides. The degree is \(\le n\) in weights and the weight of any pair of
partners is \(\le w^a\) for a fixed \(a\). The row count is polynomial in
\(n\). Given any inverse-polynomial-in\(-w\) deletion tolerance, scale down
weights by \(w^a\), demand a correspondingly smaller tolerance, and apply
the following changes to Section~\ref{sec:F1}. No minimum degree or crossing
bound is needed. Do not peel any sites. Use all \(\poly(w)\) factors in
place of the small \(b\) factors. Choose splitting and violation tolerances
inverse-polynomially small enough to pay \(O(n w^{3})\) support charges,
allowing for the rescaling. A singleton is expanding automatically. Start a
part even at an isolated site when required.

In the moving barrier proof use all levels \(j=1,\ldots,J_{0}\), so
\(|A_{J_{0}}|\ge 1\) gives \(a=O(w)\) for the barrier parameter. Take
\(J_{0}\gg w\), paying \(O(w/J_{0})\) in place of \(O((\log w)/J_{0})\).
Mixing takes \(O(w/\alpha^{2})\) by spectral contraction from any point.
Choose \(Q\) large enough that the overlap and size are at most the inverse
polylogarithms required for branching with \(r\le w\) in one historical size
band and \(r\le O(w^{2})\) on a snapshot. In the first case \eqref{eq:F.3}
is below \(1/n\) at \(r=w\), so no site can belong to that many roots of one
band. With \(O(w)\) bands and \(O(w)\) halvings per site membership, the
asserted support and deletion bounds follow. The current intersection proof
is unchanged, using that every expanded set has size at most \(n\) divided
by an arbitrarily large prescribed polynomial relative to \(1/\alpha\). The
successive linear bounds and the interpolation use ordinary \(\poly(w)\)
factors. Letters need \(O(w)\) bits even at size-one sets. Where an
occurrence contributes to both sides, \eqref{eq:F.5} is a sum over
\emph{occurrences} with the other side in each summand, so the two
contributions cancel correctly. All norm estimates survive counting with
this multiplicity. The formal identity and finite smoothing through
\eqref{eq:F.9} now have polynomial logarithmic heights, with no special
bound on their exponents.

For the remaining row matrix \(J\) the resulting \eqref{eq:F.9} reads \(I=B
A+C Z+E J\). \(B\) is a marker family of expansion an inverse-polynomial
fraction of \(n\), membership \(O(w^{2})\) and the stated intersections.
\(C\) is integral with \(\poly(w)\) columns and \(\poly(w)\) row \(1\)-norm,
and \(E\) has entries of at most \(\poly(w)\) bits. Evaluating at any real
\(x\) proves the needed representation with error \(\le 2^{\poly(w)}\Vert
Jx\Vert_\infty\), simultaneously for all \(x\). Thus the use of
\cite[Theorem 11.1]{korogi-pair} in Section~\ref{sec:C5} and
Section~\ref{sec:G1} can be discharged here. This ordinary version uses the
elementary branching, interpolation and ball estimates but no algorithmic
calibration theorem. In particular there is no logical cycle.

\section{Localizing the exceptional large gaps to few bands per site}\label{sec:F3}

Here we apply Section~\ref{sec:F1} \eqref{eq:F.1} to the entire
\emph{realized} light stream of Section~\ref{sec:E2}. There is no
requirement to compute its future rows or any of the bands below. Write
\(z\) for the unknown site values on the role copies, so that \(g_h=h z>0\).
Use \(\zeta<e/20\) and choose \(\kappa\) for Section~\ref{sec:F1}, then
\(\lambda\) sufficiently small after \(\kappa,e\). This choice of
\(\zeta,\kappa\) may differ from the one used for the old-query
construction. All six role multiplicities are \(\le w^J\) and the two
partner multiplicities are \(O(w^\lambda)\).

\subsection{Designation by intervals of bounded multiplicative width}\label{sec:F3.1}

Remove occurrences in nonincreasing order of \(g_h\) one at a time,
restoring Section~\ref{sec:F1} in between. Skip any extra deletions and
peelings of rows in that process, costing \(O(N/w^{2\kappa})\). Record the
support changes of markers, charging each peeled site, the size of a new
root, and the smaller side of a split. The initial restoration provides
starting markers. An end marker extended by zero to sites alive at an
earlier snapshot is a combination of those earlier indicators and
coordinates supported on the subsequently charged sites, by subtraction at a
split. This assertion does not require expansion at intermediate unrecorded
moments.

Greedily group successive ordinary deletions with their restorations into
windows of charged size \(\le \rho n\), \(\rho=w^{-e/4}\), treating a single
heavier step as a separate window. There are \(O(w^{e/4}(1+\log w)^{2})\)
windows by Section~\ref{sec:F1}. Heavy steps account for only one ordinary
row each. In an ordinary window let \(W\) be the support union. Omit any
rows with two partners in \(W\). The total affected is
\[
O(w^\lambda\sum|W|^{2})\le O(Nw^{\lambda-e/4}(1+\log w)^{2})
\]
by the original label multiplicities. Let \(m\) be the maximum gap still
present at window end, zero if empty. Every ordinary row in the window has
\(g_h\ge m\). If \(m>0\), use the band \([m,2^{P/12}m]\) at every site for
those rows within it, \(P=\lceil w^{2.15}\rceil\).

For the other rows in this window use a graph on \(W\) plus an origin. A row
gives the edge of the difference of its two marked sites, using the origin
on a side without a mark. This works since there is at most one mark per
label. Give it weight \(g_h\). Take a minimum spanning forest. This is only
an analytical selection. For each edge \(h\) let \(t_h\) be the signed sum
of the original rows along the forest path with the same boundary, zero for
a loop. Then \(t_h\) agrees with \(h\) on \(W\) and satisfies \(|t_h
z|\le(4n+1)g_h\) since all path weights are \(\le g_h\). Integrating on each
tree gives vertex prices with \(p_{\mathrm{origin}}=0\) such that \(t_h z\)
is the corresponding price difference.

The row \(d_h=h-t_h\) vanishes on \(W\), hence is supported on sites alive
at the end, has \(1\)-norm \(\le n^{4}\), and annihilates the end markers by
the support observation. All rows used annihilated every start marker. For
the rows with \(|d_h z|\ge g_h/2\), greedily choose a smallest remaining
gap, covering all gaps up to \(2^{P/12}\) times it, and iterate. Fewer than
\(\lceil w^\zeta \rceil\) choices suffice. Otherwise apply
Section~\ref{sec:F1} \eqref{eq:F.1} at the end to the corresponding \(d_h\),
and use the largest chosen gap with nonzero integer coefficient \(a_h\). Its
term has magnitude \(\ge g_h/2\), whereas all the smaller chosen terms
together cost
\[
O(w^\zeta n 2^{w^{2+\zeta}}2^{-P/12}g_h)=o(g_h).
\]
The right side of that identity evaluated at \(z\) costs \(O(N
2^{w^{2+\zeta}}m)=o(g_h)\), since the chosen gaps exceed \(2^{P/12}m\). This
is impossible. Put these bands also at every site.

For all remaining rows, \(g_h/2<|p_u-p_v|<3g_h/2\). An origin edge needs
only one band at its other vertex. Otherwise recursively bisect \(W\) in
price order by index medians down to depth \(\lceil(J+10)\log_{2} w\rceil\),
stopping earlier at singletons. At a split put at every vertex a band
determined by its nonzero distance to the median price. If an edge is
separated there, at least one endpoint has distance \(d\) between half and
all of the price difference, so the band \([2d/3,4d]\) at that endpoint
contains \(g_h\). Remaining leaves have size \(\le 1+O(n/w^{J+10})\). By the
two-role cap, unresolved edges cost \(O(N/w^9)\) per window for large \(n\),
even with arbitrary price ties and several forest components. All per-vertex
bands, including those present at every site, number at most
\[
O\big(w^{e/4}(1+\log w)^{2}(w^\zeta+(J+10)\log w)\big)\le w^e.
\]
They have ratios at most \(2^{P/4}\), so enlarge if needed. Thus all light
rows outside \(O(N/w^{a_0})\) occurrences are designated at some incident
role, with \(a_{0}\) any sufficiently small constant below
\(\min(2\kappa,e/5)\). An offline graph or support choice here involves no
algorithmic charge and gives no access to values.

\subsection{Old ceilings retained within short lists}\label{sec:F3.2}

The following subroutine is algorithmic. Take \(b=\lceil n/w^\delta
\rceil\), \(\delta>25e\), chosen after the structural parameter for old
queries (specified in \(G\)). Each role site \(u\) has a nonincreasing
ceiling \(\lambda_u\) starting at infinity. At a calendar epoch entry
retain:
\begin{itemize}
\item at each finite \(\lambda_u\), \(b\) incident rows of gap \(\le
\lambda_u\) with all their endpoints \(v\) satisfying \(\lambda_v\le
\lambda_u\),
\item every past light row \(h\) with \(g_h<\max_{u\in h} \lambda_u\).

\end{itemize}
Deduplicate the chosen occurrences, not their values. At epoch end rebuild
on their union with the new light rows. Let \(d_u=b+\lceil d(u)/256\rceil\)
for this rebuild, where \(d(u)\) is the initial degree. At a live vertex
take the \(2d_u\)-th smallest gap of its live incident list at the most
recent local construction, infinity if shorter. Keep those \(2d_u\)
witnesses (or the shorter list), deleting from it when rows disappear and
rebuilding it when \(d_u\) of its entries have disappeared. Call the
maintained threshold \(\tau_u\). The live priority is
\(\min(\tau_u,\lambda_u^{\mathrm{old}})\). Repeatedly remove a site of
maximum priority and its remaining incident rows, setting its new ceiling to
the running minimum of removed priorities up to and including that site.
Recomputing a short order statistic uses deterministic linear selection. A
site needs \(O(1)\) rebuilds by \(d_u\), priority changes only then or at
deletion. Heaps with \(\two\) comparisons, timestamps and linked incidences
give time \(O(m+n\poly(w))\) for \(m\) input rows.

Each new ceiling is at most its old value by clipping. At the first
attainment of a finite running minimum \(a\), immediately before removing
this maximizing site, each live site has at least \(b\) live incident rows
of gap \(\le a\). If its \(\tau \le a\) this follows from its current
witnesses. Otherwise its old ceiling is \(\le a\). Its old witnesses are
still present since all their endpoints had old ceilings \(\le a\), and
every earlier removal had priority \(>a\). The endpoints then live receive
new ceilings \(\le a\). Copy witnesses at the first attainment of each
site's eventual new ceiling by replaying the fixed tie-breaking removals.
The desired times are known from the first run. Per finite site copy just
\(b\) remaining live witnesses by direct list access. Each required
uncovered row has a first removed endpoint \(u\) with largest new ceiling.
Fewer than \(2d_u\) incident rows assigned there have gap strictly below
that ceiling, since it does not exceed \(\tau_u\). Old uncovered records not
stored earlier cannot newly arise. Consequently if the input has \(m\) rows
the retained size is \(\le 12nb+O(n)+m/32\) by summing the \(2d_u\) and the
\(b\) witnesses.

Repeat the same rebuild with no arrivals \(O(\log w)\) times if necessary,
until size is \(O(nb)\). This costs \(O(m+nb \log w+n \poly(w))\) per epoch
by the geometric recurrence, fitting \(O(N)\) overall because the number of
epochs is \(R L\le O(w^{19e})\) and \(\delta>25e\). Use the final exit
ceilings in Section~\ref{sec:E2}. The same rebuild supplies the static
phase-end lists for Section~\ref{sec:E2}, since all previous realized light
occurrences are either covered by these exit ceilings or among the \(O(nb)\)
individually stored uncovered rows. For phase-end tagging only, it is also
permissible to run a separate rebuild with initially infinite ceilings on
the phase's realized light list alone.

\subsection{Fresh peeling and width failures}\label{sec:F3.3}

A newly requested light row is old-covered if \(g_h\ge \max_{u\in h}
\lambda_u^-\) and fresh otherwise. On the latter rows of each actual batch,
in a pass with \(m\) rows, peel as above with no old clipping,
\(d_u=\operatorname{ceil}((d(u)+m/(4n))/256)\), \(d=\lceil
m/(1024n)\rceil\). For the earliest removed site \(v\) of a row take
\(\ell_h\) equal to \(v\)'s running minimum. If infinite or greater than
\(g_h\) discard the row \emph{from this pass}. Fewer than \(\sum 2d_u\le
10m/256+8n\) are discarded. Repeat on discarded rows until \(m<N/w^C\) for a
sufficiently large fixed \(C\) after the batch count. Solve that last list
by direct binary search with \(\two\). This is affordable globally. For
every retained fresh row, \(\ell_h\) is an actual gap, \(\le g_h\). At every
incident site \(u\) there were at least \(d_u\) actual rows of that pass
with gaps \(\le \ell_h\) when \(\ell_h\) was first attained, since all
endpoints of \(h\) were then live. Each site has degree \(\le 256 d_u\) in
the pass. The passes are logarithmic in \(w\) in number and geometric in
volume. They give the additional low-dimensional representations in \(G\).

Call a fresh occurrence wide if \(g_h>2^P \ell_h\), and choose an incident
site \(u\) with \(\lambda_u^->g_h\). If \(\lambda_u^+>\ell_h\), all its
above witnesses at \(u\) are retained at epoch exit since their gaps are
strictly below that final ceiling. For a fixed \(u\), pass and batch, even
one such wide occurrence accounts for \(d_u\) retained rows against at most
\(256d_u\) charges. Witness counts at other sites cost a factor four, and
over passes one may lose \(O(\log w)\), since even within one batch the
passes use the actual rows. Distinct batches count distinct occurrences.
Thus the total with \(\lambda_u^+>\ell_h\) is \(O(RLnb\log w)=o(N/w^e)\).
Otherwise \(\lambda_u^+\le \ell_h<2^{-P}g_h\), so Section~\ref{sec:E2}
applies with the post hoc designation of Section~\ref{sec:F3.1}, using the
static tags of Section~\ref{sec:G2}. The number of wide occurrences is
\(O(N/w^{a_0})\) after decreasing \(a_{0}\) if needed. This bound is
independent of the exponent \(B\) controlling the number of batches. Wide
occurrences need not be recognizable.

\section{Computing representations in one scan}\label{sec:G1}
We turn the structural estimates of Sections~\ref{sec:F1}--\ref{sec:F3} into
a procedure on
records. The information retained for a threshold consists of indices
and computed integer data. The procedure first locates records to a
coarse scale, and then uses a second classification and exact checks to
obtain the guarantee of Proposition~\ref{prop:gaps}.

A record \(h\) has one site in each of four distinct role copies, \(h
z=g_h>0\), with signs \(+,+,-,-\). We may absorb signs into role values. All
six pair counts are \(\le D=w^J\) and degree \(\le nD\). Here and for the
other \(G\) lemmas \(\poly(w)\) may have arbitrarily high fixed exponent,
except for the explicit exponents on bit lengths of \emph{packed} tests.

\subsection{Snapshots}\label{sec:G1.1}

For the old case in Section~\ref{sec:F3}, put \(U_s=\{i:\lambda_i\le s\}\),
\(s\) any finite current ceiling. Take \(F_s\) the union without duplication
of the \(b\) designated witnesses of each of these sites. They use only
\(U_s\) and give \(\min\) degree \(b\). For fresh retained records of one
pass use the sets of sites live at first attainments of finite running
minima in the pass. In both cases order sites by decreasing ceiling, using
the attained minimum at their removal as ceiling in the fresh case. Ignore
infinite sites. Use \(d=b\) for old, \(d\) as in Section~\ref{sec:F3.3} for
fresh. A run of equal ceilings larger than \(d/(10D)\) constitutes a group
by itself. Greedily pack remaining consecutive runs to size at most
\(d/(5D)\) without skipping a larger run. There are \(O(R)\) groups,
\(R=1+\lceil nD/d\rceil\), by adding sizes of adjacent groups. The snapshot
\(U_s\) for a group is the one starting at its last run, with ceiling \(s\).

For each earlier \(i\) of a group there is a witness of gap \(\le
\lambda_i\) involving \(i\) whose three other sites belong to \(U_s\).
Indeed at first attainment (or in its old list) there were \(\ge d\)
candidates at \(i\), and \(\le D d/(5D)\) could meet the intervening sites.
Find one by a scan of its own list. Use its other three terms as proxy for
\(z_i\), with error \(\le \lambda_i\). Every retained query \(h\) uses the
group of its earliest site, thus its lower key \(\ell=\max_{i\in
h}\lambda_i\) lies in \([s,g_h]\) and its other sites use \(U_s\) or such
proxies.

In the fresh case replay peeling with known snapshot times. At a snapshot
copy \(d'=\lceil d/(100R^{2})\rceil\) then-live witnesses at each site of
\(U_s\), deduplicating by occurrence, for \(F_s\). Their gap bounds and
\(\min\) degree \(d'\) hold as required. The total cost is \(O(m+n
\poly(w))\) by the list access of Section~\ref{sec:F3} and \(n R
d'=O(m+nR)\). For fresh groups the next calculation can be done on each
\(F_s\) independently. For the old case we explain how to compute all
matrices together without repeated scans. In what follows \(b_{0}\) is the
snapshot minimum degree lower bound \(d'\) or \(b\), always \(\ge
n/\poly(w)\).

\subsection{Short compression}\label{sec:G1.2}

Choose \(\le q=n^{.60}\) anchor sites, also called symbols, and a
site-by-anchor integer matrix \(L\) with identity rows at anchors. Every
\(z_i-L_i z_{\mathrm{anc}}\) is a signed sum of \(O(1)\) witnesses with
bounded integer coefficients, where \(z_{\mathrm{anc}}\) is the restriction
of \(z\). Rows \(L_i\) also have bounded \(1\)-norm. For the old case the
construction is shared. Each relation at \(i\) uses only \(F_{\lambda_i}\)
and anchors of ceiling \(\le \lambda_i\). Thus the identity and error
properties restrict to each needed snapshot.

Keep \(\lfloor n^{.98}\rfloor\) witnesses per site, using its own choices in
the old case. Work on clusters, initially singletons, each represented by
one of its sites. Each member has an expression in its center, previously
named anchors and errors, including only centers and anchors of no greater
ceiling in the old case. Freeze each cluster of size \(>n^{.55}\) making its
center an anchor. Frozen clusters persist. In one round, on the unfrozen
centers, name the three roles other than the center's \(a,b,c\) in some
order. At each of \(\lceil n^{.005}\rceil\) stages choose for every
requesting center a witness with \(a,b\) newly or previously named anchors.
The target is the preceding-round center of \(c\). If frozen, schedule
attachment to it and end the request. Otherwise exclude that target at later
stages of this round. There are \(\ge n^{.98}/2\) choices left at each stage
since \(\le \lceil n^{.005}\rceil Dn^{.55}\) were excluded.

To do this, take a sites greedily maximizing newly exposed distinct \(b\)
sites summed over active requests. Retire a request when \(\lceil
n^{.49}\rceil\) distinct \(b\) have appeared. With \(t\) active requests
there is an \(a\) gaining \(\Omega(t n^{-.02}/D)\) distinct pairs of request
and \(b\), since previously exposed \(b\) cost \(\le D \lceil
n^{.49}\rceil\) candidates per request. Overshoot at retirement is \(\le
D\). Grouping by halvings of \(t\) gives \(O(D n^{.51} \log n)\) sites. Now
hit the exposed \(b\) sets greedily with \(O(n^{.51} \log n)\) sites. Store
a witnessing triple for each hit. Incidences, deduplicated counts and
priority updates by sorted lists and heaps take \(O(n^{1.98} \poly(w))\) per
stage, by visiting each triple constantly often. The constant number of
possible role assignments can be processed separately.

Hit all remaining target lists of distinct unfrozen centers by \(O(r \log
n/n^{.005})\) targets if \(r\) centers were unfrozen at round start. Keep
these targets, canceling any scheduled attachment of the targets themselves.
Attach every other unfrozen center to one selected or frozen target. Each
uses only the preceding round expression at \(c\). The center of \(c\) has
ceiling at most that of \(c\), itself at most the requesting center's
ceiling, as are \(a,b\). Thus induction gives the asserted expressions. In a
constant number of rounds \(\le n^{.55}\) centers remain and are made
anchors, with \(O(n^{.45})\) total frozen centers and \(O(n^{.545})\) or
fewer stage selections. Reset all anchor rows to identity. The total cost
beyond input scans is \(O(n^{1.99})\).

For each snapshot take \(G=(F_s L)^T F_s L\) and \(J'=L^TL\) on its included
sites and anchors. Old occurrences are added to \(G\) at their first
requested snapshot in increasing \(s\), by the minimum ceiling among the
sites actually selecting them, then use prefix sums of matrices with zeros
on excluded anchors. The choice of snapshot is tabulated per site after
sorting the ceilings once. Each occurrence takes constant work since \(L\)
has bounded row support. \(J'\) can even be formed by scanning sites per
snapshot. Entries have \(O(w)\) bits. This costs \(O(nb+n^{1.99} \poly(w))\)
for the old family and \(O(m+n^{1.99} \poly(w))\) for a fresh pass.

\subsection{Spectral calculations at ordinary polynomial-in-w precision}\label{sec:G1.3}

Write \(F=F_s\) in a snapshot. We give a short precision argument. Apply
\cite[Theorem 11.1]{korogi-pair} to these roles on \(4n\) sites (pad by
zeros), scaling weights by \(1/D\) and choosing deletion tolerance such that
fewer than \(b_{0}^{2}/(100D)\) original rows disappear. At most
\(b_{0}/(4D)\) sites have fewer than \(b_{0}/2\) surviving incidents. Every
preserved set containing any other site has size \(\ge b_{0}/(2D)\), by
preservation and the full two-role cap. There are \(\poly(w)\) such sets by
the membership bound of \cite[Theorem 11.1]{korogi-pair}. At a low-survival
site substitute a single original row with the other three sites good,
available by the two-role cap. Hence every site vector \(x\) admits
\(x=Aa+e\) with \(A\) integral of \(\poly(w)\) columns of \(\poly(w)\)-bit
entries, and \(\Vert e\Vert_\infty \le 2^{\poly(w)}\Vert Fx\Vert_\infty\).
The argument by maximal minors of \(FA\) in Section~\ref{sec:C5} gives
distance to \(\ker F\) at most \(2^{\poly(w)}\Vert Fx\Vert\), and spanning
integral kernel vectors of \(\poly(w)\) bits.

For the degree diagonal \(J_{0}\) on \(U_s\), the squared Frobenius norm of
\(J_{0}^{-1/2}F^T F J_{0}^{-1/2}-I\) is \(\le 12nD/b_{0}\). Indeed for each
row the raw off-diagonal absolute sum is at most three times its degree and
individual entries at most \(D\). Thus outside a subspace of codimension
\(r_{0}=\lceil 48nD/b_{0}\rceil\), \(\Vert Fx\Vert^{2}\ge(b_{0}/2)\Vert
x\Vert^{2}\), in the sense that the inequality holds on a subspace of at
least that dimension after subtracting \(r_{0}\). Consequently \(G\) has at
most \(r_{0}\) generalized eigenvalues below \(b_{0}/2\) with respect to
\(J'\). The kernel of \(F\) is in range \(L\) by the error identities. For a
vector \(y\) orthogonal to \(\ker G\) the distance from \(Ly\) to \(\ker F\)
is \(\ge \Vert y\Vert\) by restriction to anchors. Hence the smallest
positive eigenvalue of \(G\) is \(\ge 2^{-S}\), \(S=\poly(w)\), and \(\ker
G\) has an integral basis of \(S\)-bit entries by restriction. Its
orthogonal projector \(\Pi\) has a common denominator of at most
\(S_{1}=\poly(w)\) bits by the Gram inverse on \(\le r_{0}\) columns.

All needed inverses of \(q\) by \(q\) rational positive definite matrices of
norm and inverse norm \(\le 2^{\poly(w)}\) are computable to
\(2^{-\poly(w)}\) accuracy in \(q^{3} \poly(w)\) time. Scale by a dyadic
\(H\) above the norm, and sum \(2^j\) powers of \(I-M/H\) by doubling,
\(j=\poly(w)\), then divide by \(H\). The tail is bounded by \(\exp(-2^j
\lambda_{\mathrm{min}}/H)/\lambda_{\mathrm{min}}\) and each exact
intermediate norm is \(\le 2^{\poly(w)}\). The product difference estimate
over \(\poly(w)\) successive operations requires only polynomially many
guard bits in \(w\). Approximate \(\tau(G+\tau I)^{-1}\) with
\(\tau=2^{-10(S+S_{1}+1)}\), recovering \(\Pi\) by rational reconstruction
entrywise since the regularization error is \(\le \tau 2^S\). Invert
\(G+\Pi\) and subtract \(\Pi\) for \(G^+\). Exact independent kernel vectors
can be selected from \(\Pi\) by tests on at most \(r_{0}+1\) columns and
clearing denominators.

\subsection{Uniform small-error dictionary}\label{sec:G1.4}

An integer dictionary of \(q\) symbols, each a vector of \(\poly(w)\)
coordinates of \(\poly(w)\) bits, will express every site up to error \(K
s\) for some unknown common real coefficients, \(K=\poly(w)\). Symbols can
also denote different rows at the same anchors in later constructions. Only
\(O(1)\) signed symbols are required per site.

Decompose \(z=z_{0}+z_{1}\) in \(\ker F\) and its orthogonal complement, and
put \(y\) equal to the anchor restriction of \(z_{1}\). Then \(\Vert y\Vert
\le 2^{S'}s\) with \(S'=\poly(w)\) by Section~\ref{sec:G1.3}, \(\Vert
z_{1}-Ly\Vert_\infty \le O(s)\) by Section~\ref{sec:G1.2}, and \(y^T G y\le
O(|F|s^{2})\). Include exact kernel columns on anchors. For the bounded part
take
\[
Q=((J'+G/b_{0})^{-1}J')^{T},\qquad T=\lceil 100(S'+10w)(r_{0}+1)\rceil
\]
where the superscript here denotes a power. It is similar by \(J'^{1/2}\) to
a symmetric contraction, with norm \(\le O(\sqrt{n})\) since \(I\le J'\le
O(n)I\). Generalized eigenvalues \(\ge b_{0}/2\) contribute at most
\(O(\sqrt{n})(2/3)^T\). Compute \(Q\) to \(2^{-T/3}\) accuracy by
Section~\ref{sec:G1.3}. Iteratively take a column of greatest distance to
preceding span until that distance is \(\le u=2^{-2S'-10w}\). There are
\(\le r_{0}\) choices. Otherwise their volume exceeds \(u^{r_{0}+1}\) but is
bounded by \(O(\sqrt{n})^{r_{0}}\cdot 2\cdot 2^{-T/3}\) using the rank
\(r_0\) approximation. Gram minors give exact comparisons using \(\poly(w)\)
bits and cost \(q^{2} \poly(w)\). Keep the actual dyadic selected columns
cleared of denominators. The projection error of \(Q\) onto their span is
\(\le 2^{-T/3}+\sqrt{q} u\).

The component of \(y\) on generalized eigenvalues \(\le b_{0}/T\) is \(Q\)
times a vector of norm \(\le O(\sqrt{n})\Vert y\Vert\), hence approximated
within \(s/n\) on anchors. The remaining component \(y'\) satisfies
\[
\|Ly'\|^{2}\le(T/b_{0})y^T G y\le n\,\mathrm{poly}(w)s^{2}.
\]
The rows of the resulting integer site matrix \(U=L Z\) therefore give a
common \(\theta\) with \(\Vert z-U\theta \Vert^{2}\le n \poly(w)s^{2}\). The
symbols are the rows of \(Z\).

For each site \(i\) take \(d_{1}=\lceil n/w^M\rceil\) incident rows, using
only its designated list in the old case. The fixed \(M\) may be as large as
needed after the bit costs, with \(d_{1}\le b_{0}\). Form the signed partner
prediction \(c_j\) on each such row by solving for \(z_i\) and using \(U\)
on the other sites. Take a row of leverage \(\le(\dim \theta+1)/d_{1}\)
among \((c_j,1)\), possible by the trace identity. Computing the Gram
matrix, an independent column subset and evaluating each leverage uses
\(d_{1} \poly(w)\) time with exponent independent of \(M\) since the Gram
entries gain \(O(w)\) bits. Choose \(M\) large enough to pay this across all
snapshots, batches and passes from \(O(N)\). We have
\[
\sum_j|c_j \theta-z_i|^{2} \le 4 d_{1} s^{2}+4D\|z-U\theta \|^{2}.
\]
Cauchy in the Gram metric shows the selected squared error is bounded by its
leverage times this sum, giving the desired uniform bound \(K s\). Replacing
simultaneously preserves bounded symbol count. Substituting the proxies in
Section~\ref{sec:G1.1} gives for each query \(h\) a sum \(a_h\) of \(O(1)\)
signed symbols and
\begin{equation}
|g_h-a_h \theta|\le K\ell_h,\qquad s\le\ell_h\le g_h.
\label{eq:G.6}
\end{equation}
Here and below increase \(K\) as necessary by fixed factors. This
representation is prepared once per snapshot. Lower keys can subsequently be
increased up to \(g_h\) in \eqref{eq:G.6}. No coordinates of \(\theta\) are
computed.

\section{Locating old records without knowing the preserved sets}\label{sec:G2}

Use a first choice \(\zeta<.0005\) and obtain \(\kappa\) from
Section~\ref{sec:F1}. Choose \(0<\delta<\kappa/5\) in \(b=\lceil n/w^\delta
\rceil\), then \(e\) with \(\delta>25e\), a second \(\zeta,\kappa\) for
Section~\ref{sec:F3}, finally \(\lambda\) smaller than both \(\kappa\) and
\(e/100\) with further restrictions below. Exponents \(J,B\) can be
arbitrarily large fixed constants. All statements are asymptotic, with
constructions for bounded initial \(n\) by direct sorting.

\subsection{A coloring that need not be found}\label{sec:G2.1}

Fix an old snapshot \(F=F_s\) of Section~\ref{sec:G1}. There exists a
coloring of all its sites with \(\le C=\lceil 2^{w^\zeta}\rceil\) colors
with the following property. For any \(r=\lceil w^\zeta \rceil\) differences
\(d_j=e_{u_j}-e_{v_j}\) of equal-color sites, there is a relation
\begin{equation}
\sum a_j d_j=\sum_{f\in F} c_f f,\qquad a\ne0,\qquad a_j,c_f\in\mathbb
Z,\quad|a_j|,|c_f|\le H=2^{w^{2+2\zeta}}.
\label{eq:G.7}
\end{equation}
Apply Section~\ref{sec:F1} to this snapshot alone. At most \(O(n
w^{\delta-2\kappa})\) sites disappear since every original site has \(b\)
incidents. Survivors are classified by their membership vectors, with at
most \(2^{O_{J,\kappa}((\log w)^{2})}\) choices by Section~\ref{sec:F1}. A
removed site can be expressed by a bounded signed sum of survivor variables
and specified original price variables modulo a bounded signed sum of \(F\).
We detail this extension because any deletion charged separately for every
old query batch would be too costly.

If \(m'\) unresolved sites remain, at a given one fewer than \(b/10\) rows
have an unresolved partner by \(m' w^\lambda=o(b)\). Those with \(\ge b/3\)
rows having both opposite endpoints unresolved number \(O((m')^{2}
w^\lambda/b)\) by counting opposite pairs. Leave them for the next round. At
each other site use one row with resolved partner and at most one unresolved
opposite endpoint. If the other terms cannot all be resolved at once, there
are at least \(b/(2D)\) distinct unresolved choices in the opposite roles by
the two-role cap. Greedy hitting uses \(O((nD/b)\log n)\) specified price
variables to meet all these requests. These remain formal original site
variables even if subsequently resolved. Substitute preceding expansions of
all resolved sites. The recursion for \(m'w^\lambda/b\) shrinks
quadratically from \(w^{-2\kappa+2\delta+\lambda+o(1)}\), hence in
constantly many rounds depending on \(J\) it reaches \(m'<b/(4D)\), when a
row with all other sites resolved exists everywhere. Classify by the
resulting signed list of survivor patterns and price identities. There are
\(\le C\) choices. Equal-color differences cancel the letters and give
bounded signed combinations on survivors annihilating the markers, modulo
bounded sums of \(F\). Apply Section~\ref{sec:F1} \eqref{eq:F.1} and
substitute, obtaining \eqref{eq:G.7}.

\subsection{Testing short relations}\label{sec:G2.2}

For a list of \(\le r\) site differences form \(M\) with rows \(d_j L\). Use
rational LLL~\cite{lll} with the inner product given by the positive
definite matrix
\[
I+M(G^++ A\Pi)M^T,
\]
where \(\Pi\) is the exact kernel projector of Section~\ref{sec:G1} and
\(A\) a power of two of polynomial bit length in \(w\), chosen below. Use
symmetric entry approximations to \(G^+\) accurate enough to perturb the
displayed small matrix by operator norm \(<1/10\), possible by
Section~\ref{sec:G1}. Forming the entries needs boundedly many matrix
accesses per pair. Exact LLL on this rational Gram matrix costs \(\poly(w)\)
by the standard inner-product algorithm or by its determinant bounds after
clearing denominators.

Accept reduced basis vectors of norm \(\le U=2^{3r}n^{5}H\), requiring
nonzero last coordinate. If \eqref{eq:G.7} holds with nonzero last
coordinate, the witness annihilates \(M\Pi\) on the left and has \((MG^+
M^T)\)-seminorm \(\le \Vert c\Vert\) by the projection onto range \(FL\).
Its perturbed length is \(\le O(n H)\) since \(F\) has \(O(N)\) rows. In the
LLL basis let \(i\) be the last index used by the witness. Its
orthogonalized basis length at \(i\) is at most the witness length. With
reduction parameter \(3/4\), size reduction and Lov\'{a}sz inequalities give
lengths \(\le 2^{O(r)}\) times this bound for all basis vectors through
\(i\) (a factor of \(2^{r+1}\) suffices). Some such vector has nonzero last
coordinate. It is essential to test all of them.

Conversely every accepted \(a\) has \(\Vert a\Vert \le 2U\). A nonzero
coordinate of \(a^T M\Pi\) is at least \(2^{-S_{1}}\) by
Section~\ref{sec:G1}, so choose \(A>10 U^{2} 2^{2S_{1}}\) to force exact
annihilation. By Cauchy in the \(G\) metric and \(\Vert F
Lz_{\mathrm{anc}}\Vert \le O(ns)\), then by the error identities of
Section~\ref{sec:G1},
\begin{equation}
|\sum a_j d_j z| \le O((n+\sqrt r)U)s \le H' s,\qquad H'=2^{w^{2+3\zeta}}.
\label{eq:G.8}
\end{equation}
Thus acceptance is sound even for unrelated colors.

\subsection{Recovering coordinates}\label{sec:G2.3}

A node of a search tree carries an ordered list \(D'\) of fewer than \(r\)
differences. Start empty. Scan anchors greedily, maintaining
representatives. For each new \(i\) and each representative \(j\), try
\(D'\) followed by \(e_i-e_j\) by Section~\ref{sec:G2.2}. A success means
\[
z_i=z_j+A_i\theta+\epsilon_i,\qquad \theta=(d z:d\in D'),\quad|\epsilon_i|\le H's.
\]
The numerators and common denominator of each individual row \(A_i\) have
\(\le w^{2+3\zeta}+1\) bits. A new representative is added when no test
succeeds, with zero \(A_i\). Stop with success if \(\le C\) representatives
suffice. Upon reaching \(C+1\) representatives branch on all pairs,
appending that difference to \(D'\) and restarting the scan. Truncate
branches reaching length \(r\).

A branch always choosing equal colors when it branches cannot reach length
\(r\). Its previous differences have no relation of height \(H\) by
induction. A new relation with last coefficient nonzero would have been
detected when the later of the two representatives was added, a
contradiction. Now apply \eqref{eq:G.7}. Any successful branch gives
\eqref{eq:G.8} and suffices. Total work is \(\le(C+1)^{2r+O(1)} n
\poly(w)=n^{1+o(1)}\) per snapshot after the matrix calculation.

For each old-covered \(h\) substitute its proxies, \(L\) rows, and the
expressions at anchors. Split records for a snapshot by the constant-length
list of signed representative IDs. There are \(n^{o(1)}\) lists. In one such
list the common representative contribution is an extra unknown coordinate
with coefficient one. Thus for some common \(\theta '\) of length \(\le
r+1\) we have
\begin{equation}
|g_h-a'_h\theta'|\le 2^{w^{2+4\zeta}}\ell_h.
\label{eq:G.9}
\end{equation}
The \(a'_h\) are bounded signed sums of the rational symbols with that
constant coordinate. Single-row clearing uses \(\le w^{2+4\zeta}\) bits. No
bound on \(\theta '\) is assumed.

\subsection{Rank tags}\label{sec:G2.4}

Let \(M=2^{w^{2+10\zeta}}\), \(M_{1}=M^{10}\). Every rational row in the
span of a subset of rows in \eqref{eq:G.9} has a representation on \(\le
r+1\) of them with coefficients of magnitude \(\le M\). This follows by
clearing \emph{individual} rows, using minors, and restoring scales. A basis
of integral linear tests for span membership uses \(\le w^{2+8\zeta}\) bits
per entry by the same minors. The result of a test on a row, if nonzero, has
magnitude \(\ge 2^{-w^{2+5\zeta}}\) by its denominator. Evaluate the test
separately on each symbol, multiply by \(2^{\lceil w^{2+6\zeta}\rceil}\) and
round there to integers. Compare the signed sum with both signs of a fixed
integer larger than the total rounding error, to distinguish zero exactly.
The resulting scalars have \(\le w^{2+10\zeta}\) bits. The \(O((r+2)^{2})\)
simultaneous tests needed at \(\le r+2\) checkpoints fit
Section~\ref{sec:G3} using one and the same list of symbols. Only
\(n^{o(1)}\) menus are needed.

On one list of \(m\) records take \(T'=\lceil w^L\rceil\) equal-sized
consecutive dates in nondecreasing \(\ell\) order, by radix ranks of the
\(O(n)\) ceiling keys. Take \(L\) arbitrarily large after the intended
losses and other batch exponents. Sort the previously recorded examples by
actual \(g\) and retain a basis at successive rank increases. For a new row
choose the first checkpoint whose span contains it, including the zero span
at value 0 and an infinity sentinel for failure. Give the provisional tag
\(U=\max(\ell,s_j)\) for the selected checkpoint of value \(s_j\). By
\eqref{eq:G.9}, \(\ell \le g\) and the coefficient bound we always have
\(g\le M_{1} U\). At a date record a row of smallest actual \(g\) at each
chosen checkpoint, independent of the \(\max\) with \(\ell\). Ties of
checkpoints may be grouped at their true \(g\).

A date with any \(U>M_{1}^{2}g\) provides a recorded \(f\) whose row is
independent of all earlier recorded rows with \(g\le M_{1} g_f\), since its
selected \(s_j>M_{1}^{2}g_f\). Dates with such \(f\) satisfying \(g_f\le M
\ell_f\) number \(\le r+1\). Each has all earlier such \(f\) within its
threshold by date order. On the other such \(f\), \eqref{eq:G.9} gives
\(|a'_f \theta '|\) between \(g_f/2\) and \(2g_f\). In increasing \(g\)
order on this subset, at every rank increase start a new band. Each
subsequent row up to the next increase has \(g\) within factor \(4(r+1)M\le
M_{1}\) of the starting one, by expressing it on earlier rows. Thus there
are at most \(r+1\) bands, each allowing \(\le r+1\) of these dates by
independence. This bounds the bad dates regardless of how many distinct
ceiling keys were present.

Freeze the final rank filtration. Adding examples cannot increase the first
sufficient value, so there are at most \(E=O((r+2)^{2}(1+m/T'))\) rows with
\(U>M_{1}^{2}g\). Discard sentinel outputs. For each remaining checkpoint,
among rows using it with \(s_j>\ell\) discard the \(E\) smallest actual
\(g\) (or all if fewer). This removes all overestimates greater than the
stated factor, since \(s_j\) is fixed on that sublist. Rows using \(\ell\)
do not overestimate. Thus within each surviving tag the ratio of largest to
smallest \(g\) is \(\le M_{1}^{3}<2^{P/24}\). The total explicitly discarded
over all lists is \(O(N/w^A+n^{o(1)})\) for any prescribed \(A\) after
increasing \(L\). Grouping and selection cost \(O(m)\) plus additive
\(n^{1+o(1)}\) over all lists, besides Section~\ref{sec:G3} preprocessing.
Keys consist of ceiling ranks, checkpoint and group identifiers of \(O(w)\)
bits, so sorting and grouping are by constant-pass radix with \(O(n)\)
overhead per list. Earlier recorded examples number \(\poly(w)\) per list
and can be processed even by ordinary exact rational arithmetic on their
known coefficients.

For static phase-end tags in Section~\ref{sec:E2} take actual maxima by tag
and sort these \(O(n^{1+o(1)})\) names by \(\two\). Previously uncovered
rows can be omitted since each phase costs \(O(nb)\) of these by
Section~\ref{sec:F3}. On old online queries solve explicit omissions by
direct binary search. Use the maximum of \(\ell\) and the actual minimum by
tag as lower key in Section~\ref{sec:G1} \eqref{eq:G.6}, now satisfying
\(g_h\le 2^{P/24}\ell_h\). The high accuracy dictionary in
Section~\ref{sec:G1} is still used for response error. Equation
\eqref{eq:G.9} alone does not give small enough absolute error. This
construction uses \(O(nb+n^{1.99}\poly(w))\) once per epoch for the witness
structures, then \(O(m+n^{1.9+o(1)})\) per old query batch. The scans
preparing each projection menu apply to \(q\) symbols, not \(m\) query
records.

\section{Simultaneous signs of short lists of known symbols}\label{sec:G3}

For a dictionary of \(q\le O(n^{.60})\) integer symbols, each with \(k\le
O(w^{.04})\) scalar entries of \(\le w^{2.3}\) bits each, prepare
\(n^{1.8+o(1)}\) data and work to answer the signs (including exact zero) of
the \(k\) entries of a bounded-length signed sum in constant word
operations. The symbol indices must be the same across the \(k\) entries.
Any \(n^{o(1)}\) prescribed menus are allowed, separately prepared. Integer
scalars here are constructed from ordinary words, never from measurement of
a real input.

Use raw signed radix digits at each scalar (sign held fixed across digits of
a symbol), with width \(b=\lceil w^{1.5}\rceil\), padded high and one
outgoing position. For total raw digit \(r_t\) choose carry \(d_t\) by
approximating \(r_t/2^b\) using only a sufficiently large constant number of
high bits per signed digit then rounding to nearest. The approximation error
is \(<.05\). Thus corrected digits
\[
u_t=r_t-2^b d_t+d_{t-1}
\]
have magnitude below \(.60\) times the radix. Set the first incoming carry
to zero and append the last outgoing carry as the high position. This is an
exact identity. If any corrected digit is nonzero, the highest one has the
true sign since the whole tail is below \(.61\) of its unit. All carries are
bounded integers and their high-bit inputs, over \(O(w^{.84})\) positions,
occupy \(o(w)\) bits, allowing a direct table. Make the entire vector of
corrections one more symbol with \(n^{o(1)}\) possible identities. Thus the
query is now a signed sum \(U\) of digit vectors of bounded length in
symbols, using the enlarged dictionary. The number of positions per scalar
is \(O(w^{.8})\).

Use trees of branching \(\lceil w^{.05}\rceil\) on the digit positions of
each scalar, descending to the highest nonzero child of one node per scalar
at a time. Every simultaneous list of these nodes uses \(o(w)\) bits of
choices, so all \(n^{o(1)}\) variants can be prepared. To test each child
interval \(I\) use
\[
G_I(i,j)=\langle u_i[I],u_j[I]\rangle,\qquad
y_{i,I}=\sum_{\text{occurring}j}\mathrm{sign}_j G_I(i,j)
\]
where \(u_i\) are the raw symbol vectors including the correction symbol.
The interval is zero iff \(y_{i,I}=0\) for all occurring \(i\), by taking
their signed sum to obtain \(\Vert U[I]\Vert^{2}\). This projection is what
limits the index count in the tables.

For a fixed \(i\) the list of \(O(w^{.09})\) values \(G_I(i,j)\) indexed by
variable \(j\) consists of signed scalars of \(O(w^{1.5})\) bits. Use the
same carry construction with width \(\lceil w^{.75}\rceil\) for each of
these, giving \(O(w^{.84})\) positions total. The resulting correction is
again one symbol of \(n^{o(1)}\) possibilities. Test each resulting vector
of corrected digits for zero by its sum of squares. All signed cross
products of the constituent digit vectors summed in each interval can be
retrieved in one packed array per pair \(j,j'\), with \(i\) fixed. Each
entry costs \(O(w^{.75}+\log w)\) bits with signs and fixed guards, for
total \(o(w)\) bits per array, including all child tests. Add the bounded
number of arrays and read zero masks by direct tables. There are at most
three free original symbol names \(i,j,j'\) in each lookup. This also covers
the computations with one or two correction symbols. The number of lookups
is bounded as the list of query symbols is bounded. The intersection of the
masks and the choice of high child at every scalar use only \(o(w)\)-bit
descriptors. Tree depth is constant.

For the final selected outer digit at each scalar, its \(O(w^{1.5})\)-bit
signed sum is evaluated for sign similarly with the second width. At this
point use direct sums of squares of its corrected subdigits on each
candidate child, without the projection by \(i\). The alphabets again
include the prescribed corrections. With branching \(\lceil w^{.05}\rceil\),
even the entire array of sums has \(o(w)\) bits and the tree has constant
depth. At the terminal subdigit all raw contributions fit in \(o(w)\) bits
together and are summed by table. Dominance justifies both sign steps,
including outgoing positions. All enumeration and all arithmetic building
the tables use \(n^{1.8+o(1)}\) time and space, since \(\poly(w)\) factors,
small menus and corrections multiply a maximum of \(O(q^{3})\) entries.
Every address requires \(O(w)\) bits. In particular no word operation in a
query can access arbitrary bits of an unbounded integer in constant cost.

\section{The adaptive gap oracle}\label{sec:G4}

Combine Section~\ref{sec:E2} and Section~\ref{sec:F3} with
Sections~\ref{sec:G1}--\ref{sec:G3}. We use only \(\two\) on actual gap
names and \(\one\) orientation. After handling the frequent pairs and
explicit exceptions, each light \(h\) has a named \(\ell_h\le g_h\) and
satisfies Section~\ref{sec:G1} \eqref{eq:G.6} in a group with common
\(\theta\). The number of groups is \(\poly(w)\) since for the old queries
we combine the short-coordinate lists back into their original snapshot. All
lower names together number at most \(n^{1+o(1)}\) per batch. They are
sorted against the offered thresholds by \(\two\). Except on
\(O(N/w^{a_{0}})\) occurrences altogether we have \(g_h\le 2^P \ell_h\) by
Section~\ref{sec:G2} and Section~\ref{sec:F3}. Here \(a_{0}\) can be chosen
independent of the exponent \(B\) on batch lengths and count, with the small
\(\lambda\) taken sufficiently small.

\subsection{From bounded bit width to a polynomial ratio}\label{sec:G4.1}

Subdivide by the first offered positive threshold \(s_{0}\ge \ell_h\). If
absent the answer is exact. In every subgroup of \(m\) rows remove the
\(\lfloor w^{-\beta}m\rfloor\) largest actual gaps for direct binary search,
\(\beta=a_{0}/3\). If the remaining maximum exceeds \(2^P s_{0}\), then more
than \(w^{-\beta}m\) original gaps were wide, so all such bad subgroups
together cost \(O(N/w^{a_{0}-\beta})\). Do not identify them. Use
independent states for every subgroup and threshold to avoid propagating
their corruption.

For each \(s\ge s_{0}\) of this subgroup keep an independent central-cut
learner for \(y=\theta/s\). Write \(K\) for an integral common polynomial
bound in \eqref{eq:G.6}, \(R=4K+20\), \(H=2^P+K+10\). Its duties are
\[
\begin{gathered}
a_h y\le K+2\quad(g_h\le s),\\
 a_h y\ge K+6\quad(g_h\ge R s),\\
|a_h y|\le H\quad(\text{all}).
\end{gathered}
\]
On good groups these have slack \(\ge 1\) by \eqref{eq:G.6}. The dimension
and bit length of coefficients are \(\poly(w)\). By integer minors the
tightened feasible system has a point of size \(2^{\poly(w)}\) (split free
coordinates, take a basic solution on independent tight equalities). Thus
the original system has a ball of radius \(2^{-\poly(w)}\) in a known
\(2^{\poly(w)}\) ball. Use the finite central cuts of Section~\ref{sec:A5},
with bound \(k=\poly(w)\) on a valid path. On any invalid continuation cap
all arithmetic, resetting the posting if necessary.

For each posted center and symbol compute its scalar score rounded so that
the total rounding error per query is below \(.01\). Work on a fixed dyadic
grid. Retain residues modulo a power of two \(Q>128(C+1)H\) within factor
two of that bound, where \(C\) bounds the symbol count. This costs at most
\(P+O(1)\le w^{2.2}\) bits. Choose an integer shift \(dQ\) by the top
constant bits of the residues, giving a signed sum of magnitude \(\le.6Q\).
If the full raw score has magnitude \(\le H\) then the resulting value is
its correct rounded lift. Declare large if this lift exceeds \(K+4\). All
constantly many \(d\) can be tested by Section~\ref{sec:G3} with one added
constant symbol, and the appropriate result chosen by a table. Use these
predictions on a constant-height tree over the ordered thresholds with
branching \(w^{.01}\). At each node test every boundary, descending to an
interval with left large and right small, always available because the outer
endpoints have those answers. Zero and infinity are exact sentinels.
Thresholds strictly below \(s_{0}\) are known large in the sense \(g_h>s\).
This works even with nonmonotone predictions. Preprocessing all menus of a
posting costs \(n^{1.8+o(1)}\), and queries then cost \(O(1)\).

Use \(\two\) at the two final neighbors. Return equality or a verified open
bracket if possible. If the left boundary \(s\) has \(g_h<s\), directly
binary search this row and report a complaint with bottom tag. If the right
boundary \(s\) has \(g_h>s\), retain it as a verified lower name and report
a complaint with tag \(-g_h\). For the latter only \(g_h\ge Rs\) is charged
as a valid complaint. When a complaint is used for a cut, recompute the full
score. If its magnitude exceeds \(H\), use the amplitude inequality,
otherwise the threshold error violates the first or second corresponding
duty by the rounding guarantee. No ratio is tested. Even an unconditional
amplitude complaint may keep the conservative \(-g_h\) tag. The common
hidden cutoff at a threshold is \(-Rs\).

In each subgroup use \(T'=\lceil w^L\rceil\) consecutive subrounds of at
most \(M=\lceil m/T'\rceil\) rows. For each disputed threshold in a subround
choose the complaint at rank \(\lceil \varepsilon x\rceil\) from the
smallest tags of its \(x\) disputes, \(\varepsilon=w^{-\beta}\), by linear
selection. Use its cut and tag with mass \(x\) in Section~\ref{sec:A6}'s
first rule. An inadmissible tag covers fewer than \(\varepsilon x\)
individually valid disputes. Thus on each good learner the individual valid
mass totals at most
\[
2\varepsilon\sum x+O(k^{2}M/\varepsilon).
\]
Choose \(L\) sufficiently large after \(B\), the number of subgroups per
batch and all learner bounds. The additive terms sum to
\(O(N/w^\beta+\poly(w))\) by \(M\le m/T'+1\) and the fixed polynomial number
of thresholds. Terms for empty subrounds do not require scanning the query
list. Charging all bad subgroups, the total number of left disputes
requiring binary search and of lower names with \(g_h>Rs\) is
\(O(N/w^\beta)\). Every lower name is strictly below its gap by actual
comparison.

\subsection{From polynomial ratio to a constant}\label{sec:G4.2}

Every remaining group satisfies the multiplicity bound in
Section~\ref{sec:E2}. Group the lower answers by batch and threshold \(s\).
Remove the \(\lfloor w^{-\beta/3}m\rfloor\) largest gaps of each such list
for binary search. Groups still having a gap above \(Rs\) have aggregate
size \(O(N/w^{2\beta/3})\). Again we do not recognize them. Further peel
sites of degree \(<\lceil n/w^{D'}\rceil\) and all their incident rows, for
a sufficiently large fixed exponent \(D'\) after the group count. Use binary
search on removed rows, altogether \(O(N/w^\beta+n \poly(w))\) by charging
each site once per group. This peeling by queues and incidence lists is
linear. On a nonempty remainder take \(H\) the actual maximum \(g\) by
\(\two\). Keep only thresholds \(s<\tau_j\le H\), with the next actual
threshold \(>H\) as an exact sentinel if present. The maximum satisfies
\(H\le Rs\) except for the bad groups.

Apply the short compression and spectral computation of
Sections~\ref{sec:G1.2}--\ref{sec:G1.3} on the remaining \(F\), with common
scale \(H\) and \(b_{0}=\lceil n/w^{D'}\rceil\). Put \(A=FL\), \(G=A^T A\)
and \(\theta\) the anchor values. With \(W\) consisting of the site errors
\((z_i-L_i \theta)\) and the additional truth values \(\tau_j\), we have
\[
g_h=a_h \theta+b_h W,\quad \tau_j=e_j W,\quad \|W\|_\infty\le O(H),\quad
\|A\theta \|_\infty\le O(H).
\]
Here \(a_h,b_h\) are the original bounded-support integer rows of \(FL,F\)
with zeros on additional coordinates. No real entries are evaluated. There
are \(q\le n^{.60}\) anchors and \(p=O(n+\poly(w))\) witness coordinates.

Take powers of two within factor two of \(L_{0}=n^{.08}\),
\(R_{0}=n^{.03}\), \(M=n^{1.25}\), \(b=n^{.01}\). Process consecutive macros
of at most \(M\) rows and minis within them of at most \(b\) rows, with only
short tails. Start integer vectors \(Z,Y\) at zero. Freeze \(Z\) within a
macro, \(Y\) within a mini, and score
\[
\widehat g_h=L_{0} a_h G^+Z+b_h Y,\qquad \widehat\tau_j=e_j Y
\]
with \(G^+\) rounded to dyadic entry precision \(\le n^{-12}\). The integer
vectors change as follows. Find the first threshold prediction \(\ge\) the
row prediction, in index order. Its predecessor has smaller prediction. Use
exterior sentinels as needed. Check the two real neighbors by \(\two\). For
a reversed predicted order, choose one such boundary \(j\) and set
\[
\sigma=\mathrm{sign}(g_h-\tau_j),\quad u_h=\sigma a_h^T,\quad v_h=\sigma(b_h-e_j)^T.
\]
No updates are made for correct brackets or equality. Add the sum of \(v_h\)
to \(Y\) at mini end, and of \(u_h\) to \(Z\) at macro end. Tasks do not
constrain this step.

Every unrounded \(a_h G^+Z\) has magnitude \(O(N)\) since \(A G^+ A^T\) is a
projection and \(Z\) is a sum of signed rows. Thus all intended scores have
polynomial magnitude, with rounding error \(O(L_{0} N n^{-12})\) by bounded
row sums. Compute \(G^+\) to this accuracy once by Section~\ref{sec:G1},
retaining its fixed-point residue modulo a power of two \(\ge n^{12}\) in
real units. Ordinary integer multiplication on the fixed-point numerators by
\(Z\) and by the sparse integer rows, then centered reduction, recovers the
rounded scores since they are in range. All such numbers use \(O(w)\) bits
regardless of individual inverse magnitudes. Each macro uses one \(q^{2}\)
modular product at cost \(O(n^{1.2})\), for \(O(n^{1.95})\) total per group
since \(m\le O(N)\). Sort each mini's scores with the \(\poly(w)\)
thresholds by radix of base comparable to \(b\), row first on ties. Suffix
minima of threshold indices give the required first index even for
nonmonotone predictions. This takes \(O(m+n^{.01})\) per group as \(b\)
dominates \(\poly(w)\). The matrix and sparse preparation by
Section~\ref{sec:G1} costs \(O(m+n^{1.99} \poly(w))\).

For all chosen updates consider the potential
\[
L_{0}\|Z-(R_{0}/L_{0})G\theta/H\|_{G^+}^{2}+\|Y-R_{0} W/H\|^{2}.
\]
Its initial value is \(O(mR_{0}^{2}/L_{0}+pR_{0}^{2})\). Since every \(u_h\)
is in the range of \(G\), the linear terms of a selected error sum to \(\le
O(1)-2R_{0}|g_h-\tau_j|/H\) by predicted order and the rounding bound.
Witness squared increments sum to \(O(bm)\) by Cauchy and bounded support,
even when the same threshold recurs. The anchor increments cost at most
\(L_{0} M\) times the sum of diagonal leverages \(a_h G^+ a_h^T\), hence at
most \(L_{0} M q\). Therefore
\[
\begin{aligned}&
\sum_{\mathrm{updates}}|g_h-\tau_j|/H \\
&\qquad \le O(m R_{0}/L_{0}+pR_{0}+bm/R_{0}+L_{0} M q/R_{0}+m/R_{0})=O(n^{1.98}).
\end{aligned}
\]
In a good group this leaves at most \(O(n^{1.98}R)\) errors of magnitude
above \(s/2\). The exponent in \(R=\poly(w)\) is immaterial.

When \(g_h<\tau_j\) return \(\tau_j\) as upper, which is \(\le 2g_h\)
outside this error bound. For the opposite errors \(g_h>\tau_j\), group by
\(j\) and binary search the largest \(\lceil n^{1.99}\rceil\) gaps of each
sublist (or all if shorter). In a good group every remaining sublist has
maximum \(H'\le 2\tau_j\) since any larger values would have been in the
error bound and they form an upper segment. Find the greatest offered
threshold \(t\le H'\). Each remaining gap larger than \(t\) has its exact
bracket after \(t\). For the others return \(t\), necessarily \(\ge g_h\) by
\(\two\) and \(\le 2\tau_j<2g_h\) in good groups. This preserves the upper
guarantee even in bad groups.

\subsection{Interface}\label{sec:G4.3}

Together with Section~\ref{sec:E2.1}, for every query the answer is an exact
bracket or equality, or an actual offered upper \(u\ge g_h\), with \(u\le
5g_h\) except on \(O(N/w^a)\) occurrences for a fixed \(a>0\), for example
\(\beta/4\). This \(a\) is independent of \(B\). All explicit omitted
records and left disputes cost \(O(N)\) even with \(O(\log w)\) binary
search each. Main scans are linear in summed volume by Section~\ref{sec:F3},
Section~\ref{sec:G1} and the epoch bound. The additive preprocessing costs
\(n^{1.99} \poly(w)+n^{1.8+o(1)}\) per group, per batch, per menu or posting
as applicable, are subquadratic in aggregate. Work allocating keyed arrays
on actual records is by timestamps and constant-pass radix with \(O(n)\)
additive time, except for the smaller explicitly specified mini radix. All
unknown widths, price ratios, band locations, and true classifier
coordinates are used only to prove these guarantees.

\begin{proof}[Proof of Proposition~\ref{prop:gaps}]
Use Section~\ref{sec:E2.1} for requests involving frequent pairs and the
preceding procedure on the remainder. Both procedures return actual
threshold names or exact positions. Testing a proposed upper threshold
with \(\two\) is sufficient for validity. The exceptional set in
Section~\ref{sec:G4.3} affects only its approximation factor. The costs there
are summed over the calendar of a whole wave.
\end{proof}

\section{Schedules and comparisons for small groups}\label{sec:H1}
We prove Proposition~\ref{prop:tiny}. Each task is processed by
insertion, with a direct comparison at every proposed boundary.
The position of a gap among the thresholds determines which prediction
to consult and which report to issue. There are two separate costs
to bound, the work on successful insertions and the direct sorting
of tasks stopped by a failed check.

We now solve one wave of disjoint tasks of at most \(g=\lfloor w^\lambda
\rfloor\) labels, with Section~\ref{sec:E1} parent colors. Let \(d_h=h x>0\)
be the actual perturbed gap of a comparison of distinct labels with
\(h=e-f\) oriented by \(\one\). Each task can stop with one complaint.
Directly sort a stopped task by \(\one\). We prove their total cost is
linear, and use the checks below to ensure that every unstopped task has
exact order.

\subsection{Dates}\label{sec:H1.1}

Schedule by Section~\ref{sec:E2}, using \(S=R_{\mathrm{ph}}
L_{\mathrm{ep}}=O(w^{19e})\) slots and \(T=S T_{1}\) outer dates, \(T_{1}\)
chosen sufficiently large to give \(T\ge w^{10000}\). Within each date, form
\(V\) subdates and \(U\) microbatches per subdate by Section~\ref{sec:E2},
with \(V\) chosen large after the bounds from outer calibration, \(U\) last.
Loads per microbatch are \(\le M=O(N/(TVU))\) and \(\le \Delta=O(n/(TVU))\)
per site, using fixed upper caps of these sizes. The forecasts are frozen
while a microbatch is being processed. Subsets of tasks may always be
dropped for direct solution. No price or pressure state of \(H\) is copied
between subdates.

Admit all \emph{ordinary} complaints up to \(\lceil N/T^{1.05}\rceil\) per
date, processing the cap-crossing microbatch completely. Beyond it, sort
remaining tasks of this date by \(\one\). Only ordinary admissions are used
in Section~\ref{sec:B1}. Apply the calibration of Section~\ref{sec:B1} and
\(C\) at the start of each date to earlier admissions, using
\(\rho=T^{-.022}\). Hence there are \(J\le T^{.03}\) coarse steps. Exclude
entire tasks touching an omitted site or with a label meeting a light
support twice. This costs \(O(N)\) including direct sorts, since
Section~\ref{sec:E1} gives \(O(N(T^{-10}+S\rho w^{3}+T w^{3}/\sqrt{k}))\)
such labels over panel dates and a smaller last term on rank groups, before
the factor \(g\) for tasks. Empty history gives only top marker exits. In a
nonempty history let \(t_{0}\) be its maximum gap and \(t_{0}>\ldots>t_J=0\)
its coarsened thresholds with nested marker spans \(R_t\). In this section
the original marker tests, including for the history, are used.

Freeze these through the date. At subdate start include all coarse ends and
add fine thresholds from the earlier admissions of this same date, so every
open bin contains at most \(N/V^6\) of them. There are \(O(V^6+J)\)
thresholds, with equality explicitly separated. Use a balanced
order-statistic tree and ranks as in Section~\ref{sec:B1}. The bounds do not
require a scan of the earlier records on every subdate. Let \(R\) be a
dyadic power at least 10 \(\max(V^8,T^8,5)\) and within factor two of that
requirement.

\subsection{Eligible charts}\label{sec:H1.2}

The top region \((t_{0},\infty)\) is eligible for \(h\) annihilating
\(R_{t_{0}}\). Each other region \((L,H]\) is a coarse step. A heavy one is
eligible for \(h\) annihilating \(R_L\), and a light one for \(h\)
annihilating \(R_H\). In the top region put \(L=t_{0}\). Use \(W\) of the
region in a light step, empty otherwise. Write \(v(e)\) for the unique site
of \(e\) in \(W\) or an origin 0. At any positive threshold \(s\) in the
region or its lower end use its \(L\)-chart. If \(L>0\), on all eligible
\(h\),
\begin{equation}
d_h=h Z a+L h(y+u)+p_{v(e)}-p_{v(f)},\qquad \|u\|\le K\sqrt n.
\label{eq:H.10}
\end{equation}
This is Section~\ref{sec:B1} at \(L\) evaluated on \(h\). The marker term
reduces to a price difference by eligibility and the support property. On a
light region with \(L=0\) only the price difference remains, since the
singleton indicators at zero span everything. There is no nontrivial
eligible \(h\) in a heavy region with \(L=0\). These are identities for
existence, not accessible real operations.

For every open bin \((b,a)\) of a region issue the following fields in order
while traversing bins from large to small:
\begin{itemize}
\item a price rank for this bin in binary, most significant bit first,
\item a demand at \(b\) if \(b>0\),
\item a pressure at \(b\) if \(b>0\).

\end{itemize}
There is no initial pressure at infinity. Thus a finite upper end \(a\) has
its pressure immediately before the bin. At a shared coarse end the pressure
is always the one from the region above, so all \(h\) eligible to pass to
the next region are covered, and a light marker exit there is covered too.
Each field is additive in two sites. Denote total digit count by \(D\),
using fixed-length padded price bits. It is \(\poly(w)\) independently of
\(U\). Choose dyadic \(\eta>0\) with \(\eta^{-1}=\poly(w)\) and
\(\eta<1/(10^7(g+1)(D+1)^3)\), using an upper bound on \(D\). Let \(A=64
R^{2}\).

For a pressure or demand at \(s\) use the affine score \(h(Y_L a'+u')\) plus
a price difference, omitting unneeded terms, with a local ball of radius
\(\poly(w)\sqrt{n}\). These are separate learners. Both have weak duties on
all eligible \(d_h\le s\). Pressure has strict duties for \(s/R\le d_h\le
s\) and demand for \(s<d_h\le R s\). A weakly valid difference lies in
\([-\eta,A]\). A strict success lies in \([1,A]\). Use conservative tags
\(-d_h\) for pressure strict tests on \(d_h\le s\), with hidden cutoff
\(-s/R\), and \(d_h\) for strict demand tests on \(d_h>s\), with cutoff \(R
s\). Weak failures have bottom tag. Use only the comparison of two tags.

We verify Section~\ref{sec:A1} with constant scale 1. A true possible score
in \eqref{eq:H.10} is \(8R d_h/s\), bounded by \(8R^{2}\) on all required
pairs, and \(\ge 8\) on strict pairs. The local bound follows from \(L/s\le
1\). Freeze the scaled \(y,u\) to small dyadic error per site, say
\(\eta/100\), using their magnitude bounds in Section~\ref{sec:B1} and
enlarging the local ball. Keep the coefficients on \(Z\) as unknowns and
free prices on \(W\). Tighten each inequality by \(\eta/2\). Eliminate
prices by simple cycles, taking an origin as in Section~\ref{sec:B3}. A
common denominator of \(\poly(w)\) bits suffices for all cycle constants
since the approximations use one grid. \(Z\) is integral and has
\(\poly(w)\) columns. Thus a feasible solution with all global and price
magnitudes at most \(2^{\poly(w)}\) exists by minors and shortest paths as
in Section~\ref{sec:B3}. These height bounds are independent of the accuracy
requested in \(Y_L\). Convert to \(Y_L\) using Section~\ref{sec:B1},
including the \(y\) component, while retaining the rounded local vector.
Modulo \(R_L\) the new pointwise error can be made \(<\eta/20\). The lost
marker contribution can be restored by prices by eligibility, of bounded
magnitude by the bounded-image argument of Section~\ref{sec:B3} or by
solving the difference constraints again. This gives a global interior ball
of radius \(2^{-\poly(w)}\) with margin \(\eta/4\) using fixed locals and
prices. Price-only numerical cases \(L=0\) use the same difference
constraints directly. Put \(G_h\) a dyadic of order \(10^4/\eta\) in \(A\).
For any matching on original sites the local rows have polynomial operator
norm because each has bounded support. All price endpoints form a matching
away from the origin, ignoring cancellations. Thus \(A\) applies at each of
these learners with polynomial bounds fixed before \(U\).

\subsection{Price ranks and few exceptional bins}\label{sec:H1.3}

The rank learner for \((b,a)\) has only prices at 0 and \(W\). Weak validity
on eligible \(d_h\le b\) means a nondecreasing price, strict success on
eligible \(d_h>b\) means a strictly increasing price. There is a hidden
choice of exceptional bins, at most \(\poly(w)\) per region with exponent
fixed \emph{before \(V\)}, such that for all these learners the weak duties
and the following strict duties are simultaneously feasible. On a
nonexceptional bin require strictness only up to \(d_h\le a/R\),
interpreting infinity literally. On an exceptional bin require none. The
strict tag is \(d_h\) with hidden cutoff \(a/R\) or \(b\) respectively. The
weak tag is bottom.

For \(L>0\) append the integer column obtained by rounding \(y\) pointwise
to \(Z\), with coefficient \(L\). Absorb the error in \(u\). This only
changes \(K\) by a constant and preserves the \(\poly(w)\) height bound. Use
all possible integer rows \(c\) of length the resulting column count \(k\),
height \(\le B=4(2n+1)\max(1,\Vert Z\Vert_{\mathrm{max}})\). The positive
absolute values \(|ca|\), with \(a\) the fixed vector of coefficients of
\eqref{eq:H.10} after appending the column, lie in \(\poly(w)\) dyadic
bands. Indeed an increasing subsequence separated by factors
\((2kB+2)^{3k+3}\) has length \(\le k\) since a minimal integer dependence
by minors of \(k\) columns would contradict its largest term. Greedy
covering proves this claim, as \(\log B\) and \(k\) have bounds fixed before
\(V\). Enlarge the bands by a factor \(C n^{3}(K+1)\) both ways and include
\([L,C n^{3}(K+1)L]\) in their union, called \(G\). It is still covered by
\(\poly(w)\) dyadic bands with bounds independent of \(V\). For \(L=0\) take
\(G\) empty.

Call a bin exceptional when \((b,a/R]\) meets \(G\). The nonempty shortened
intervals for distinct bins are separated by at least \(R\), so the asserted
count follows. On a nonexceptional bin form the directed graph from \(v(f)\)
to \(v(e)\) on all requested pairs, with weight zero for weak, one for the
stated strict duties. On a simple directed cycle containing a strict edge
let \(m\) denote its maximum \(d_h\). Then \(b<m\le a/R\) and summing
\eqref{eq:H.10} cancels prices. If \(L=0\) this contradicts positive gaps.
Otherwise the sum is between \(m\) and \((2n+1)m\), within
\(O(n^{3/2}(K+1)L)\) of a listed integer linear combination. Since \(m>L\),
it belongs to \(G\), whether this combination is zero or not. This too is
impossible. Thus within each strongly connected component all required edges
are weak. Topological numbering in \([0,2n]\) realizes the requested order
after contraction. This also holds for only weak duties on exceptional bins.

Choose a dyadic \(\delta_{0}\) in \([1/(20(2n+1)),1/(10(2n+1))]\). For the
post, choose a common shift in \([0,1)\) keeping every shifted price \(\ge
\delta_{0}\) away from an integer, by a sorted scan of breakpoints on the
circle, with dyadic approximation and slack. Floor, and compress to ranks
preserving all equalities and inequalities. For a rank difference reversing
a weak duty the unrounded oriented difference is \(\le-2\delta_{0}\), so use
the affine inequality with lower bound \(-\delta_{0}\). A strict miss has
unrounded difference \(\le 1\), so use lower bound 2. The comparator at four
times the feasible integer ranks has slack on both, after translating the
origin to zero. Section~\ref{sec:A1} applies with \(G_h\) a dyadic between
\(10^5 n\) and \(2\cdot 10^5 n\), and there are no local blocks to scale.
\(A\) self-loop requesting strictness may be a false duty, covered by the
tag rule. The first differing rank bit determines the outcome, without
requiring later bits of a larger rank to increase. To issue these bits add
the origin bit once, plus at a site of \(W\) its bit minus the origin bit.
The constant is assigned to one axis. Labels have at most one \(W\) site.

In Section~\ref{sec:H3} there is also a mode giving constant ranks with
every weak duty automatically satisfied. It does not train prices. The price
magnitude used for rank digits costs \(O(w)\) bits even if posted raw prices
have more.

\subsection{Which decisions are protected}\label{sec:H1.4}

With exact gap information use the following rule on a true oriented
comparison \(h\). A mismatch with \(R_{t_{0}}\) is a top escape. Otherwise
locate the first mismatch with the descending marker spaces. On a heavy
\(H\to L\) mismatch and \(d_h\le H\) stop after pressure at \(H\). On a
light mismatch and \(d_h\le L\) stop after pressure at \(L\). These are
marker stops. Otherwise, at exact equality stop after that pressure. In an
open bin \((b,a)\), consider the prefix through upper pressure at a if
finite, then the bin price and demand at \(b\) if present. There is no need
to look at pressure \(b\). Every field of the prefix through a pressure is
weakly eligible. Indeed the earlier thresholds are \(\ge d_h\), and a heavy
step testing a new marker would have caused a stop before any of its fields,
while a light step requires only the preceding markers through its last
pressure. The same holds when \(d_h>H\) at an eventual heavy mismatch or
\(d_h>L\) at a light mismatch, since the open bin used is earlier or still
eligible.

On a direct query Section~\ref{sec:G4} might instead supply a named upper
\(s\ge d_h\). Use a top escape whenever applicable. Respect an earlier or
coinciding marker stop. Otherwise shorten the inspection to the prefix
through pressure \(s\). All these fields are again weakly eligible. A
complaint at such a shortened stop is called \emph{special}. An exact
bracket, ordinary marker stop, or a complaint obtained indirectly on a
different pair uses the exact rule, counted as ordinary. In particular an
indirect complaint does not assume any ratio guarantee on that pair. Exact
location on an ordinary complaint may use binary search by \(\two\), charged
to the admission cap.

Absent any weak defect in the prefix, a strict pressure success at its
stopping point protects the pair. For the open bin, absent earlier weak
defects, protection also follows from a positive bin price, or a tied price
followed by a strict demand success. Formally a protecting digit has gain in
\([1,A]\) for its true orientation, with every earlier numerical gain in
\([-\eta,A]\) until that digit. An earlier weak positive rank difference may
itself be used at its first differing bit. A negative current bin price does
not give a lower demand duty in the feedback. Earlier positive gains that
are not needed may be ignored if still weak. Section~\ref{sec:H2}
establishes why a protected pair cannot be a complaint without an earlier
weak failure on a consulted pair of its task.

\section{Batched arithmetic and a checked circular insertion}\label{sec:H2}

\subsection{Word-batched products from Alman--Vassilevska Williams}\label{sec:H2.1}

\begin{lemma}[Batched integer products]\label{lem:batch}
For fixed \(A',C>0\) take \(\le w^C\) products of integer matrices of
dimensions \(n\) by \(d\) and \(d\) by \(n\), \(d\le w^C\), entries of
\(O(\log w)\) bits. Any \(m\le O(N)\) requests \((i,j,\text{menu})\) for
\(\le w^{.1}\) products at the \emph{same pair} of indices cost
\(O(m+N/w^{A'})\) deterministic word time and space, allowing repeated
requests and arbitrary changes of the arrays between batches. There is no
online dependence within the request list.
\end{lemma}

For use of Theorem 30 and Lemmas 27--29 of Alman and Vassilevska Williams,
\cite{aw}, take \(4^p\) comparable to \(w^{\max(C,1)}\), rounding up, and
pad the inner dimension. Choose \(\theta>0\) so small that
\[
\sum_{j=0}^{t}\binom pj9^j\le w^{.05},\quad t=\lceil\theta p\rceil.
\]
This follows from the binomial bound with \(p=O_C(\log w)\). Choose
\(L=\lceil cp\rceil\), \(c>10\) so large that \(\rho^t\le w^{-(A'+C+10)}\),
\(\rho=9p/(L-p+1)\). Take \(K=\binom{L}{p}\), \(s=3^{L-p}\). Choose
\(b=\lceil w^H\rceil\) with \(H\) large enough that \(b\ge \sqrt{K} s\) and
\(10^L/b\le w^{-(A'+C+10)}\). All block parameters are \(\poly(w)\).

Prepare every product on \(b\) by \(b\) blocks of outer indices, at cost per block
\[
O\left(Lp\frac{\rho^t}{1-\rho} b^{2}+\frac{b\,10^L}{\sqrt K\,s}\right).
\]
The theorem applies directly with size \(b\), as data magnitudes are
polynomial in \(w\) and hence in \(b\). The source construction uses \(\le
2w^{.05}\) probes of values with \(O(\log w)\) bits for one local query,
then sums and products. Probe addresses are data-independent by the
enumeration of leaf encodings and box tries in its proof. The trie layout,
probe list and arithmetic pattern can be made once in \(\poly(w)\) work for
every local pair. Give each block canonical local addresses. The length
\(S\) of data over all its products is \(O(b^{2}/w^{A'+6})\). No full
\(n^{2}\) pointer table is initialized for each product.

Group requests by outer block pair by constant-pass radix with \(O(m+n)\)
work. Make chunks of \(\le b^{2}\) requests and reuse or copy the block's
local data per chunk. Total \(S\) over chunks is \(O((N+m)/w^{A'+6})\). In
one chunk each source value emits a record addressed by local number. For a
query issue the probe records with slots and local query number by direct
tabulation of its local menu and indices. Sort by address with sources
first, propagate each last source value, sort back by query and slot,
removing sources. Every record now has \(O(\log w)\) bits. For \(h\) queries
this packed work costs
\[
O\big(w^{.1}(1+(S+h w^{.15})/w^{.8})\big)
\]
besides scans. Use packed buffers with \(\lfloor w^{.8}\rfloor\) slots per
word and radix of size comparable to \(w^{.1}\). A table stably partitions
one packed word for one radix digit. Read its output once per bucket and
concatenate the corresponding packed sequences in input order, by shifts
across partial words at buffer ends. There are constantly many radix passes.
Even an empty bucket costs just one operation per packed input word, giving
the stated bound. Propagation uses inside-word prefix tables and scanning
boundaries. Use common-length padding per menu and assemble or unpack by
shifts and masks in \(O(1)\) per query. Even the complete reply string and
menu use \(o(w)\) bits and can be evaluated by a table. All tables cost
\(n^{o(1)}\). The chunk count is \(O((N+m)/b^{2})\), so the additive term
fits after choosing the block exponent. This proves the claim including
short batches. Larger constant multiples of the number of sites use separate
arrays.

\subsection{Prefix operations}\label{sec:H2.2}

The first failing marker test of Section~\ref{sec:H1} can be found in
constant batched time. At each coarse endpoint replace membership in part
IDs by the histograms of IDs modulo each of \(w^6+O(1)\) distinct small
primes, all of size \(\poly(w)\). Across four sites there are \(O(w^{2})\)
IDs there, with \(O(w)\) bits apiece, so some prime separates all distinct
IDs (each of \(O(w^4)\) differences has \(O(w)\) prime factors). Equality of
the two label sums of histograms is therefore equivalent to annihilation of
the part indicators. Summed squares of the differences over any interval of
endpoints are sums of sixteen pair products on site data. In a
\(w^{.05}\)-ary tree the child intervals are one menu. Take the first with
nonzero sum, down the constant-height tree. All matrices, prime histograms
and menus have polynomial length in \(w\). The rank lookup or shortened stop
and marker check together thus use \(O(1)\) per query plus the additive
costs of Section~\ref{sec:H2.1} and Section~\ref{sec:G4}.

Fix a common site mesh of step \(1/B\) where \(B\) is a power of two with
\(1/B<\eta/100\) and polynomial in \(w\). Round the numerical digits per
site to this mesh. Use price bits exactly. Take a power of two
\(Q>256(A+2)\) within a factor two, and view every rounded coordinate on the
circle of length \(Q\). Raw site magnitudes can be huge. Also store their
scaled integers modulo a second power of two greater than \(100D(BQ)^{2}\)
within a factor two. This modulus is divisible by \(BQ\). On a weakly valid
prefix the sum of squares of scaled rounded differences on any subinterval
is obtained \emph{exactly} by expanding the sixteen products modulo the
second modulus and reducing the result to the nonnegative representative.
Indeed the sum is bounded strictly below this modulus. This includes the
individual rank bits of every weakly valid price even if a later bit
decreases. Use Section~\ref{sec:H2.1} for each list of children, intersected
with the authorized prefix, since all choices are \(\poly(w)\). No promise
is used on an ineligible suffix.

A split of tolerance \(a_0\) seeks the first substantial difference for a
true oriented comparison in the following sense. Starting with its weak
prefix, descend to the first child meeting the threshold
\[
\sum_{j\in I}(\text{rounded difference at digit } j)^2 \ \ge\ a_0^2 |I|/D
\]
on nonempty intervals, first checking the root by this same rule. Every
qualifying node has a qualifying child. Every skipped interval, including a
skipped root, has all differences \(<a_0\) in magnitude, and a selected
digit has magnitude \(\ge a_0/\sqrt{D}\). For an ordinary open bin only, if
the prefix yielded nothing, try its current price by the first differing
rank bit, then only on a tie its demand when present. Read the latter
directly by its centered residue, selecting it for magnitude \(\ge
a_0/(2(D+1))\). On any selection check the directed centered residue is in
\([a_0/(2(D+1)),A+1]\). If none or the check fails, stop the task with this
direct complaint. Malformed outputs are treated likewise. A top escape is
immediate. Otherwise the split is accepted.

Unless a consulted weak duty fails, each accepted split is a short positive
arc, with earlier circular distances \(<a_0\). A protected comparison in
Section~\ref{sec:H1} cannot complain directly. The rounded strict gain is
\(\ge 1-\eta/10\), any weak numerical drop is at most \(2\eta\), a weak
positive rank gain is first witnessed by its first differing bit, and the
two tolerances below have threshold \(>2\eta\). A bounded strict lower
demand would be read correctly if reached. A large unbounded demand may wrap
and be accepted spuriously. Its positive short arc is nevertheless genuine
on the circle. No weak test is imposed on this last demand. These
implications use rounded differences only through the witness. A weak
failure on a different pair of the task is handled by Section~\ref{sec:H3}.

\subsection{Circular insertion}\label{sec:H2.3}

Within one task keep a prefix \(x_{1}<\ldots<x_s\) in its true order
(letters here denote labels). For each current adjacency store a checked
split \(p_i\) at tolerance \(\delta=1/(1000(g+1)(D+1))\). A direct complaint
always stops. For an insertion \(z\) descend the binary tree whose split on
each range is an index minimizing \(p_i\) between consecutive leaves in that
range, breaking ties by index. At the split \(i\), let \(c\) be the short
directed arc from \(x_i\) to \(x_{i+1}\) at digit \(p_i\). Go left when the
centered displacement of \(z\) from \(x_i\) is at most \(c/2\), otherwise
right. No estimate of \(z\) on other digits at this node is required.

If the reached leaf is \(x_j\) and \(z>x_j\) by \(\one\), find a checked
split \(p^{*}\) for \(z-x_j\) at tolerance \(\theta=1/10\). Take the largest
\(r\ge j\) with \(p_i>p^{*}\) for \(j\le i<r\). Try inserting \(z\)
immediately after \(x_r\) by checking the adjacent true order with \(\one\).
If that fails, report an \emph{indirect} complaint as follows.
\begin{itemize}
\item If \(z<x_r\) report \((x_r,z)\). Before \(p^{*}\) the circular
distances on this pair are \(\le \theta+g\delta\) by traveling from \(z\)
through \(x_j\) to \(x_r\). At \(p^{*}\) the oriented displacement of \(z\)
from \(x_r\) lies between \(\theta/(2(D+1))-g\delta\) and \(A+1+g\delta\).
The lower bound exceeds \(2\eta\). No protection is possible for \(x_r-z\).
An earlier protecting difference would be large, and at \(p^{*}\) a
protected lift would have to be \(\ge-2\eta\) after rounding.
\item If \(r<s\) and \(z>x_{r+1}\), take \(i\) minimizing \(p_i\) with the
same tie rule on \([j,r]\). This was the divergence between leaves \(x_j\)
and \(x_{r+1}\), and the descent went left there. We have \(p_i\le p_r\le
p^{*}\). Report \((z,x_{i+1})\). Every earlier distance between them is
\(\le \theta+g\delta\) by traveling through \(x_j\). If protected, the short
displacement of \(z\) from \(x_{i+1}\) at \(p_i\) must therefore be between
\(-2\eta\) and \(A+1\). Adding the positive checked adjacent arc \(c\) gives
a centered displacement of \(z\) from \(x_i\) greater than \(c/2\) (since
\(c>4\eta\)) and less than \(Q/2\). This contradicts the left decision.

\end{itemize}
When \(z<x_j\) take the reflected search to the left, with right and left
interchanged in the report rules. In the divergence case the descent went
right. Protection for \(x_i-z\) would imply the centered displacement of
\(z\) from \(x_i\) at \(p_i\) lies in \([-A-1,2\eta]\), hence \(\le c/2\).
In the other failure the oriented short sum through \(x_j\) has the same
lower bound with signs reversed. These cases do not presume any real-line
lift for the other adjacency arcs. A protecting witness through digit \(t\)
on the reported pair suffices to require the bounded directed displacement
at all digits through \(t\), with rank fields understood up to the first
differing bit. A promised witness before the indicated digit is ruled out by
\(\theta+g\delta<1/2\). Thus either some needed weak duty in this task
failed or the reported pair has no such protection.

On success compute splits only for the at most two new adjacencies, caching
the rest. Start a nonempty task with its first label. True order is
invariant by the two explicit boundary checks. Each insertion uses
constantly many direct split queries and comparisons, and each actual pair
is queried \(O(1)\) times since a lost adjacency cannot return. The task's
permutation, local leaf names, split indices, circular values at these
positions, paths and choices all use \(O(g \log w)=o(w)\) bits. Keep the
actual label references separately in local input order. For each site
prepare every menu of \(\le g\) digit positions and their values modulo
\(Q\) on the mesh, \(n^{1+o(1)}\) work per posting since \(D=\poly(w)\). Two
lookups give all values of the new label in a descent. Tree construction,
descent, search, and index updates on local names are table functions on
\(o(w)\) bits, with only the two new stored endpoints per split fetched
explicitly. Thus there is no \(g\) factor on successful insertions.

Synchronize the insertion numbers across tasks of a microbatch, listing each
task only for the positions it has. Each number requires constant many
batched rounds as in Sections~\ref{sec:H2.1}--\ref{sec:H2.2} and
Section~\ref{sec:G4}. The total batch count is \(\poly(w)\) and the total
query volume \(O(N)\). Even on stopped tasks this holds. Directly sorting
stopped tasks and training on them are charged separately. Choose \(A'\) of
Section~\ref{sec:H2.1} after the round count. This accounts for all
numerical costs.

\section{Counting the reports from failed insertions}\label{sec:H3}

\subsection{Routing}\label{sec:H3.1}

At the start of each subdate reset each bin's ordinary reported mass \(Q_b\)
and the mass \(L_b\) on which its posted rank strictly reversed. Before a
microbatch use constant ranks for that bin exactly when \(L_b>.01 Q_b\).
Otherwise use the active post. Update the two counts on ordinary open-bin
complaints in this microbatch regardless of their eventual training use. All
pressure and demand posts, and all active ranks, use independent
Section~\ref{sec:A1} learners with the single-cutoff rule
Section~\ref{sec:A6}.

Use one complaint at most per stopped task, as specified by
Section~\ref{sec:H2}. Top marker escapes have no training. A direct special
has just a pressure designation at its named upper. Ordinary marker stops
and equality have just their prescribed pressure. In an ordinary open bin
positive current rank gain goes in a separate \emph{mandatory weak} list.
Sections~\ref{sec:H1}--\ref{sec:H2} imply there must be some weak failure
either for that comparison or during its task. For every other ordinary open
complaint designate
\begin{itemize}
\item upper pressure if a finite,
\item strict price if in active mode,
\item lower demand if \(b>0\) and the posted rank difference is zero.

\end{itemize}
In particular a strict price reversal never forces a lower demand failure.
If all weak duties pass, every designated learner fails its strict numerical
test at its present posting. This is an observed failure, whether or not the
hidden tag makes the duty applicable. An outlier tag need not be recognized
or checked for applicability. Cases with an empty designation set are
included as ordinary complaints and in \(Q_b\). They may occur in constant
mode with infinite upper and zero lower endpoints, which is vacuous for
nonempty outer history.

\subsection{Obtaining actual matched packets}\label{sec:H3.2}

Use \(\varepsilon=T^{-12}\) and ignore for training any list shorter than
\(M/w^Z\), taking the fixed power \(Z\) after \(T,V\) and the number of
learners so that the total individual ignored mass over all microbatches is
\(O(\varepsilon N)\). Combine ordinary and special strict designations of
the same learner. Apply the same short-list rule to the mandatory weak list.
In each other nonempty list of size \(x\) select the \(\lceil \varepsilon
x\rceil\) smallest designated tags by linear selection. For mandatory weak
use any such number of elements. In that prefix choose a maximal matching by
disjointness of \emph{all sites of the stopped task}. A selected task blocks
at most \(O(g\Delta)\) tasks, so there are \(\Omega(\varepsilon
x/(g\Delta))\ge n/\poly(w)\) matched representatives with exponent
independent of \(U\). Testing and marking a task uses \(O(g)\) work at worst
and can be charged to the repair of these stopped tasks, across at most
three lists per complaint.

Only on matched representatives replay the consultations with all stored
shortened prefixes and check all required weak tests in full arithmetic,
including the weak prefix on the complained pair. All ordinal decisions in
this replay can be stored as query references. Any failing weak duty gives a
valid bottom row on its own learner, possibly involving a different pair in
that same task. The matching still holds. If no weak duty fails, each
designation on this representative supplies the stated actual violation.
This conclusion uses no inferred lower ratio at a special stop. A positive
current rank on an ordinary open complaint therefore always gives a weak
failure on replay.

If in any one processed list at least half the representatives have weak
failures, including the mandatory case, choose one most frequent such
learner and use that matching alone as an update of bottom tag and
artificial mass \(M\) for this entire microbatch. Do not train any other
state then. Otherwise train separately on the remaining matched
representatives of each processed list, using its full length \(x\) as
packet mass and the maximum tag of the selected prefix. Every such packet
has \(n/\poly(w)\) representatives losing at most the polynomial number of
learners, fixed before \(U\). If its packet tag exceeds the hidden cutoff,
fewer than \(\varepsilon x\) individual designations on that list are
inliers. One can inspect all lists before advancing any learner. Matched
replays have total cost \(n \poly(w)\) per microbatch and learners have
\(n^{1+o(1)}\poly(w)\) cost there. The polynomial horizons \(k\) for
Section~\ref{sec:A1}, including all matching losses, are independent of
\(U\).

Let \(B_w\) be total artificial override mass. By Section~\ref{sec:A6},
summed over the learners and subdates, the individual inlier designations
outside overrides plus \(B_w\) cost at most
\[
O(\varepsilon(B_w+3N))+\mathrm{poly}(w)\,N/U.
\]
Indeed bottom mass is entirely admissible, and the term \(\varepsilon x\)
for individual inliers on inadmissible packets is included here. All
coefficients in the last term are fixed before \(U\). Take \(U\)
sufficiently large. Thus \(B_w=O(\varepsilon N)\), and including ignored
lists, overrides, and mandatory weak complaints, all actual inlier costs are
\(O(\varepsilon N)\). The extra losses of one \(M\) per bin per subdate
below are absorbed by the same choice of \(U\). A special which is not an
inlier must have upper \(s>R d_h\). Hence by Section~\ref{sec:G4},
\begin{equation}
Q_{\mathrm{special}}=O(\varepsilon N+N/w^a).
\label{eq:H.11}
\end{equation}
The ordinary calibration never includes these special stops. \(A\)
Section~\ref{sec:G4} exception is neither identified nor subjected to
individual long computations.

\subsection{Ordinary escapes}\label{sec:H3.3}

For fixed bin in a subdate, write \(Q_{\mathrm{act}}\) for ordinary mass
during active posts. There are at most \(M\) reports per microbatch. Since
constant mode cannot reverse, at every prefix \(L_b\le.01Q_b+M\). Just
before any constant-mode step, \(Q_b<100 L_b\le 100 Q_{\mathrm{act}}\).
Using the last such step gives \(Q_b\le 101 Q_{\mathrm{act}}+M\). For a
nonexceptional bin each active nonpositive-price complaint is an inlier of
upper pressure when \(d_h>a/R\) or of price when \(d_h\le a/R\), with
infinity convention. Positive prices are in the mandatory case. Thus all
nonexceptional open-bin complaints together number \(O(\varepsilon N)\). In
exceptional bins dispose of reversals at cost at most
\(.01Q_{\mathrm{ord}}+O(\varepsilon N)\), where \(Q_{\mathrm{ord}}\) is
total ordinary mass. All remaining open complaints, after disposing of
inlier and mandatory weak costs, have
\begin{equation}
R b<d_h\le a/R.
\label{eq:H.12}
\end{equation}
Here a lower zero and infinite upper omit their tests. Equality complaints
with their exact pressure are all inliers. No comparison of \(d_h\) to a
scaled threshold has been made.

Marker stops outside the inlier costs, together with top escapes, obey
Section~\ref{sec:A7} on outer dates. For top use a hidden upper \(D'\)
sufficiently large compared to all gaps and the linear map of top marker
tests. For a heavy exit \(H\to L\) use \(D'=H/2\) and the map at \(L\). The
older rows not covered at \(L\) among those below \(D'\) number at most
\(N/T^6\) since a heavy step is a single original step. For a light exit use
\(D'=L\) and the map at \(L\). Only positive endpoints occur. Each map
distinguishes all its reported rows and kills all earlier ones below \(D'\)
except for \(\le N/T^4\) by Section~\ref{sec:B1}. Each current gap is \(\le
D'/T^8\) by \(R\). There are \(\le T^{.05}\) destinations per date, so
Section~\ref{sec:A7} gives \(O(N/T^{.1})\) such complaints overall.

In each individual outer date apply Section~\ref{sec:A7} a second time over
\(V\) subdates, with the same \(N,n\) upper bounds. For the exceptional bins
of \eqref{eq:H.12} there are \(\le V^{.05}\) destinations by
Section~\ref{sec:H1.3}, choosing \(V\) sufficiently large after that
polynomial and \(J\). Take \(D'=a/2\) for finite \(a\), otherwise a
sufficiently large number. Earlier same-date admissions below \(D'\) but
above \(b\) number \(\le N/V^6\) in this subdate's bin. For \(b>0\) use the
linear map \(x/(R b)\), with values \(\le 1/R\) on older \(d_h\le b\) and
\(>1\) on all these new complaints. For \(b=0\) there are no old rows left
below this bound and one can multiply \(x\) by a sufficiently large
constant. The approximate version of Section~\ref{sec:A7} applies since
\(R\ge 10V^8\). Hence such reports total \(O(N/V^{.1})\) per outer date.
Take \(V\) large enough also so \(T/V^{.1}\le T^{-.1}\).

Combining these bounds and absorbing \(.01Q_{\mathrm{ord}}\) gives
\begin{equation}
Q_{\mathrm{ord}}=O(N/T^{.1}).
\label{eq:H.13}
\end{equation}
Capped dates have total volume \(O(N/T^{.05})\). Late direct sorting there
costs \(O(N)\) even at \(O(w)\) per label. Charges using the ordinary
admission cap alone may cost \(O(w^c)\) per admission for small absolute
\(c\) since \(T\ge w^{10000}\). This includes marker membership checks on
the original lists, bracket searches, order-statistic insertion, and the
thinning scans of the calibration procedure in Section~\ref{sec:C1}. The
\(O(g \log w)\) charge per stopped task for sorting and matching fits
\eqref{eq:H.11}--\eqref{eq:H.13} by taking \(\lambda<a/10\). The stopping
rules work at every prefix, so no decision depends on a future exhaustion of
a cap. All remaining tasks have been explicitly sorted by
Section~\ref{sec:H2}. Together with Section~\ref{sec:E1}, this completes the
reduction to an explicit list of all \(N\) labels.

\begin{proof}[Proof of Proposition~\ref{prop:tiny}]
Induct on the insertions in each task. A successful check in
Section~\ref{sec:H2.3} places the new label between its true neighbors, preserving
the sorted order. A stop sends the entire task to direct sorting once.
The preceding count bounds the cost of these stops, including those
caused by the exceptional upper thresholds in
Proposition~\ref{prop:gaps}. The remaining insertion costs are those of
Section~\ref{sec:H2}. Thus all tasks finish in the claimed total time.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\renewcommand{\runningpart}{Auxiliary results and time bounds}
\section{An integer dot-product tradeoff}\label{sec:I}

We give the version used in Sections~\ref{sec:C4} and~\ref{sec:H2}. This is
the Sch\"{o}nhage tensor and box argument of Alman and Vassilevska Williams
(\cite{aw}, Theorem \(30\)). In particular it uses a data-independent access
pattern, with no factor for sorting a list of all potential output entries.

\begin{lemma}[Individual integer dot products]\label{lem:dot}
Take \(L\ge 10m\), \(D=4^m\), \(K=\binom{L}{m}\), \(s=3^{L-m}\), \(b\ge
\sqrt{K} s\). Multiply a \(b\) by \(D\) matrix by a \(D\) by \(b\) matrix
with integer entries of magnitude \(b^{O(1)}\). For any \(t\) from 0 through
\(m\) and \(\rho=9m/(L-m+1)\) the preprocessing takes
\[
O(Lm\rho^t b^{2}/(1-\rho)+ b\,10^L/(\sqrt K s))
\]
time and space and a subsequent dot product needs at most
\[
2\sum_{d=0}^t\binom m d9^d
\]
probes and \(O(L)\) operations per probe. Operands, indices and results have
\(O(\log b)\) bits. In Section~\ref{sec:H2} the probe pattern is precomputed
for each local output name and the entire list of retrieved data is decoded
by table in a word.
\end{lemma}
\begin{proof}
On one level use the two alphabets
\[
 (x_1,x_2,x_3,p_{11},p_{12},p_{21},p_{22}),\qquad
 (y_1,y_2,y_3,q_{11},q_{12},q_{21},q_{22}).
\]
 Extend the 2 by 2 \(p\)-array with a zero last column and a last row making
column sums zero, and \(q\) with a zero last row and last column making row
sums zero. Call the results \(P,Q\). Use ten encoded products
\[
T_{ij}=(x_i+P_{ij})(y_j+Q_{ij})\quad(1\le i,j\le3),\qquad T_0=-\big(\sum
x_i\big)\big(\sum y_j\big).
\]
Their sum is the four-term dot product of \(p,q\) by cancellation. An outer
output \((i,j)\) takes only \(T_{ij}\), which is \(x_i y_j\) plus terms with
at least one inner input (\(p\) or \(q\)). An inner output takes the sum of
all ten.

Tensor \(L\) times. Store inputs only on strings with exactly \(m\) inner
letters. At a specified output with inner set \(S\) of size \(m\), all those
positions take two matched inner inputs, so no outer position can use an
error term on either side. For each \(S\) one gets an independent \(s\) by
\(D\) times \(D\) by \(s\) product. Assign distinct \(S\)'s to all pairs of
\(s\)-blocks in a tile of \(\lfloor \sqrt{K}\rfloor\) row blocks and that
many column blocks. Pad to whole tiles. Repeat this assignment identically
for every tile. Hence the left encoding of a row band can be shared across
all column bands, and conversely. Applying the fixed \(7-to-10\) linear
transforms to each string position in succession costs \(O(10^L)\) per band
by a geometric series, including preparing zeros. Each output is a sum of
leaf products with outer letters fixed and inner letters arbitrary. Define a
leaf's order to be \(m\) minus its zero-letter count. Its value is the
product of the two corresponding encoded entries. Those entries are signed
sums with coefficients \(0,\pm 1\), so even sums of \(10^L\) products fit
the stated bit bound.

For an output probe all its leaves of order below \(t\) directly. For the
rest read positions of \(S\) from high to low until \(t\) nonzero letters
have appeared. Specify their positions and values, force all other higher
positions in \(S\) to zero, and put stars at the remaining lower \(S\)
positions. A star allows any of the ten terms. Thus the high-order leaves
are partitioned into \(\binom{m}{t}9^t\) boxes. This also works for \(t=0\).
Precompute for a tile all boxes with stars below all zero letters and with
at most \(m-t\) stars and zeros together. Expand the highest star in ten
ways, always into boxes of the same family with one fewer star. \(A\)
zero-star box is a leaf. Hence dynamic programming in increasing star count
gives every required sum. For \(f\) positions that are either stars or zeros
there are \((f+1)\binom{L}{f}9^{L-f}\) boxes. At \(f=m\) the count without
the factor \(f+1\) is \(K s^{2}\), and moving down by one multiplies this
last expression by at most \(\rho\). There are \(O(b^{2}/(K s^{2}))\) tiles.
Enumerating boxes, locating them by strings of length \(L\) in a trie, and
reading products in the query takes \(O(L)\) per box or direct leaf. These
counts give both budgets. The same trie's layout, all leaf positions and the
query arithmetic pattern are determined entirely by the integer sizes.
\end{proof}

\section{Graph maintenance and parameter choices}\label{sec:J}

We give the specialized details of the combinatorial steps used from Korogi
\cite{korogi-pair}~\S{}\S{}7--8. Here all rows are records with integer
indices. In an undirected graph of a preserved set \(D\) is an integer upper
bound on incidence degree. A row can create one edge in each of several
graphs. Ignore loops when cutting. Expansion \(aD\) means every cut of
smaller side \(s\) has at least aDs edges across. Put \(T=Cw^{3}\) for the
initialization in Section~\ref{sec:C1}. All local constants below depend on
\(T,w,1/\delta\), not the exponent of \(D=n/\poly(w)\). The graph with one
vertex is always certified.

\subsection{Initialization, routing and the augmented expansion}\label{sec:J1}

On one part of \(h\) sites with \(h>1\) take lower and upper halves of the
supplied ordering. Give \(D\) units of supply at each lower site and \(D\)
units of demand at each upper one. Attach a source and sink using terminal
capacities \(D\). Put capacity \(A=\lceil 20/\delta \rceil\) in each
direction of any ordinary edge. Run shortest augmenting paths to distance
\(R=\lceil 200A/\sigma \rceil+10\). The parameter \(\sigma\) is a
sufficiently small inverse power fixed below. Each BFS phase uses its
layers. Push a full bottleneck along each path to the sink, deleting
saturated arcs and dead ends under backtracking. The reverse arcs created
cannot contribute to any remaining shortest path in this layering. Charge
probes either to discarded arcs or \(O(R)\) per saturation. A blocking phase
advances the distance, so \(R\) such phases cost \(O(R^{2}Dh)\), even with
small parts.

If shortfall exceeds \(\sigma Dh\), more than \(\sigma h\) sites have unused
capacity at either end. In the final BFS consider cuts at distance levels
from 1 to \(R-2\). Each has at least \(\sigma h\) internal sites on either
side. An arc with positive residual capacity crosses forward in at most one
cut. Thus some level has residual capacity of internal arcs going out at
most \(\sigma Dh\), since the sum is \(\le 2ADh\). Use this level. If the
smaller size is \(s\), original outgoing capacity is at most residual
outgoing capacity plus net flow leaving that side, \(\le \sigma Dh+Ds\le
2Ds\). The cut has at most \(\delta Ds\) edges. Both new parts can start
afresh. This applies to the undirected case by representing each edge with
two directed arcs and using net flows.

Otherwise complete the missing transports by \(\le \sigma Dh\) artificial
pairs. Pair incoming and outgoing units at intermediate vertices, extracting
paths from the source to the sink, and drop unused cycles, in \(O(ADh)\)
time. Reverse all transports too, keeping one lazy median when needed. This
supplies the symmetric stochastic \(Q\) of Section~\ref{sec:C1}. In each
round any directed traversal of an ordinary edge has at most \(2A\) units.
The stored approximate \(Q'\) uses a dyadic grid. The Section~\ref{sec:C1}
argument shows that after \(T\) successful rounds the product transports at
least \(s/4\) across any cut of smaller size \(s\). Here is the accounting
for that implication. Send mass initially one on one side and zero
elsewhere, through the lazy factors, read from left to right. Mass never
exceeds one. Total crossing is upper bounded by the sum over factors of
their whole crossing weights, which differ from the \(Q\) weights after
making both lazy by \(\le s/(100T)\) per factor by the quadratic test on the
smaller side. Counting paths of the actual transports gives at least
\(\gamma Ds\) edges of the original plus artificial graph across this cut,
with \(\gamma=1/(20AT)\). Over all rounds at most \(\sigma DhT\) artificial
pairs occur, at most \(DT\) incidences of them at each site.

\subsection{Maintaining one surviving part}\label{sec:J2}

For this undirected specialization use just one flow. Let \(a_v\) count the
incidences at \(v\) of artificial edges and all ordinary edges lost since
certification, including edges to parts removed since then. Put \(B=\lceil
200(T+2)/\delta \rceil\), \(c=\lfloor \gamma D/40\rfloor \ge 1\). On each
remaining edge allow signed flow between \(-B\) and \(B\). Excess \(e_v\) is
\(a_v\) plus net inflow. Initially flows are zero. Cancel flow upon deleting
an edge and update the affected endpoints. On removal of a set of vertices
we need only the changes at the survivors.

Keep integer heights \(l_v\) between \(-H\) and \(H\) with \(H\) a
sufficiently large multiple of \(w/\delta\), starting at zero, so \(l_i\le
l_j+1\) on every residual arc \(ij\). When \(e_i>2c\), send
\(\min(e_i-c,\text{residual capacity})\) along an arc one level down. If
none, increase height by one when allowed. At \(e_i<-2c\) use the reversed
rule, pulling flow with the same bound on the change, or decreasing height.
The invariant persists even upon creating a reverse arc. A blocked vertex is
rechecked whenever its height, its excess or its admissible arc list
changes. Run until no transfer or height change is possible.

Charge the operations during any single initialization as follows. Let \(L\)
be total absolute external change to excesses, including the initial
supplies. Denote \(S_{0}=\sum|e_i|\), \(S_{1}=\sum(|e_i|-c)_+\). A transfer
increases neither, since its sending or pulling endpoint stops at magnitude
at least \(c\) with sign unchanged. Total cancellation of opposite signs is
\(\le L/2\) by \(S_{0}\). Also the total increases of \(\min(c,|e_i|)\) on
passive endpoints in transfers are at most \(L\) by \(S_{1}\). Any such
increase is at most the drop in \(S_{1}\), with cancellation only helping.
The same increases through external changes cost \(\le L\). Thus \(O(L/c)\)
distinct vertices ever change height. Two successive opposite directions of
height change at the same vertex require cancellation or external movement
of at least \(c\), because the active transfer direction alone never moves
through the interval \([-c,c]\). Hence there are \(O(HL/c)\) total height
changes. Dropping vertices never increases \(S_{0}\) or \(S_{1}\) and each
vertex is dropped at most once. Each unit transferred decreases \(\sum e_v
l_v\) by one. Individual excess magnitudes are \(O((T+B+1)D)\), and
\(L=O((T+B+1)Dh)\). External changes, drops and relabelings can therefore
pay only \(Dh \poly(w)\) unit transfers in all. Integrality bounds the
number of operations. Admissible outgoing and incoming list memberships are
updated in constant time per changed edge by cross-links, with \(O(D)\)
scans per relabel, and height counts and lists locate cuts without
rescanning the whole part.

Reinitialize the remaining graph after losing more than \(h/4\) sites or
more than \(\sigma ' Dh\) ordinary edges. Edges discarded internally to the
dropped part need not count, while crossing edges must count. Check losses
before doing further maintenance. Up to a restart,
\[
L=O((\sigma T+(B+1)\sigma')Dh).
\]
Choose \(\sigma '\), then \(\sigma\) so small that fewer than \(h/4\) sites
ever change height. This is possible since \(c/D\ge \gamma/80\) for large
\(n\). If excess at \(H\) remains above \(2c\), take a threshold in the
upper half of the positive heights with high side \(S\) and the two incident
height layers totaling \(\le(\delta/16)|S|\). Such a level exists by growth
of the height tails over disjoint two-step intervals, since \(H\) is
sufficiently large and \(h\le 2n\). This side has at most \(h/4\) sites and
is a smaller side. All its outgoing edges across the cut, except those
meeting these boundary layers, have full flow outward by residual
feasibility. Since \(\sum_{v\in S}e_v\ge-2c|S|\) and \(a_v\le(T+1)D\), the
crossing edge count is at most
\[
((T+2)/B+2\delta/16) D|S|\le\delta D|S|.
\]
For a blockage at negative height apply the same proof negating flows,
supplies and heights. Split off \(S\) and initialize it afresh. Otherwise
all excesses have size \(\le 2c\). For any smaller \(U\) of the surviving
part, apply augmented expansion at the initial certification to \(U\), where
it was still a smaller side. Missing crossing edges there number at most
\(\sum_{v\in U} a_v\le 2c|U|+B\) times the current crossing count. Hence the
present expansion is \(\ge \gamma D/(2(B+1))\). This proves the promised
certificate with one signed flow.

An initialization can fail by a cut of smaller size \(\ge \sigma h\), in
which case its own work can be paid by that smaller side. For a certified
part charge initialization and maintenance to its original start, to a cut
piece that created it, or to the losses or cuts justifying its latest
restart. The sum of smaller sides is \(\le w\) times initial total size by
halving, and any original real edge can be lost only once in that graph.
Restart losses in number of vertices are charged to the pieces removed. Thus
the sum of \(h\) over initializations is bounded by \(\poly(w)\) times the
total initial size, and the square costs obey the bounds used in
Section~\ref{sec:C1}. A crossing row is deleted in every responsible graph,
updating queues by its list of occurrences. A part with a pending update has
no need for a current expansion certificate until that queue clears. When
deleting a row shared between two graphs created at different times one uses
the still present row in each. The bounds charge actual incidences, with
multiplicity. In particular no source of shared deletions has to be fixed in
advance. No fractional flow or approximate decision on real input occurs.

\subsection{Branches under preserved rows}\label{sec:J3}

Preservation here means exactly one occurrence on each side or none. For two
preserved parts \(S,U\), an internal edge of \(S\) from \(S\cap U\) to \(S\)
outside \(U\) must encounter a partner in \(U\) on the side of the outside
endpoint. Thus it is charged to an occurrence of a pair in (\(S\) outside
\(U\)) times \(U\). Expansion on \(S\) and the pair cap \(\mu\) give the
bound \(aD\min(|S\cap U|,|S\setminus U|)\le\mu|U|\,|S\setminus U|\). If
\(S\subseteq U\) and \(U\) is expanding then the inclusion is equality,
since preservation of \(S\) prevents any crossing to \(U\) outside \(S\).
When \(\mu|U|<aD\), a non-contained \(S\) must therefore meet \(U\) in its
smaller side and the product estimate follows. This proof needs expansion of
\(S\) only in the non-containment calculation.

For a family of \(r\) chosen registrations meeting at a site, move along the
lazy walk of the most recent one on a branch. All incident historical rows
there preserve every earlier registered set being tracked, because rows can
only disappear. When the current site occurrence is on one side of a row,
its opposite occurrences determine the next positions of every mark
uniquely. They can be the same or can split into two groups, one at each of
two partners, including a possible return to the same site in a repeated
role. If a row occurs at the same site on both sides, the current preserved
set makes that step a loop and no ambiguity affects its transition. Branches
after splitting use independent transitions on their own latest sets. The
probability of failing to split in \(t\) steps is at most the probability
for the latest walk alone to end in the intersection with one specified
other mark. Use its mixing time and the overlap bound. Restarting the clocks
at splits, at most \(r-1\) branching tests are needed to succeed down to
singleton marks.

For a fixed ordered tree with its leaf labels and numbers of unsplit steps,
let probabilities of producing the two child trees as functions of their
starting sites be \(f,g\), extended by zeros. At a split average over the
current site. The total is at most a constant times \(\mu(\sum f)(\sum
g)/(nD)\), with the constant allowing both starting roles and both child
orders. Before that split a prescribed number of unsplit steps is dominated
by the latest walk (restricted at each step and extended by zero). Its
column sums are \(\le 1\). Each leaf average is at most the marked fraction.
Sum the resulting bound over at most \(4^r r!(t+1)^{r-1}\) choices. This
proves the branching estimates of Section~\ref{sec:C1} and
Section~\ref{sec:F1} with the corresponding normalizations, using the lower
bound on the probability of complete splitting at starts in the
intersection. In the weighted versions \(\mu,D\) are bounds on partner
weight and degree. This argument uses no assumption about pairs on opposite
sides.

\subsection{Synchronizing histories}\label{sec:J4}

Give each permanent root its own graph identity even where its current
pieces happen to be identical to pieces of a different root. A single split
is made on a current graph with no pending losses. Mark every crossing row
globally deleted, and place at most one loss notice at each of its still
present graph incidences. Drain all outstanding losses on a graph before a
new routing or further cut there. Each external threshold change, or
deletion of an entire new set of violations, may be announced as one list
before maintenance. Graphs are processed sequentially. Every real edge of
the original root thus incurs at most one deletion, regardless of the order
of visits. The smaller side of a split pays for relocating its internal
edges. Split-off pieces see only currently surviving rows. In starting a
disjoint new registration batch first discard violations and rows with
partners in the proposed union. Initial splits on these disjoint sets cannot
affect each other, since a surviving row touching two of them would have two
partners in that union. Only after registering the resulting expanding
pieces do we require old maintenance queues to drain, including any new
effects on the batch. Older historical roots were still preserved
throughout. A snapshot uses distinct current pieces for its mean terms.
Temporary repair does not feed the permanent deletion queues. One full
history of decreases therefore uses \(O(nw^{2})\) total root size,
\(O(nw^{3})\) smaller-side charges, and at most \(O(nDw^{2})\) graph-edge
incidences that can ever be deleted. The permanent cost at fixed sampling
power is as claimed in Section~\ref{sec:C1}.

\subsection{Order of the parameter choices}\label{sec:J5}
All the nested fixed powers can be fixed in advance. The computation uses
different independent copies of several modules. Letters in their local
proofs, especially \(A,B,V,P,K,L,R\), are local. The number of
input-dependent rounds is always subject to a proved or explicit cap.

\begin{itemize}
\item First choose \(\zeta_{\mathrm{old}}\) below \(.0005\) and a
\(\kappa_{\mathrm{old}}\) for Section~\ref{sec:F1}. Set \(\delta\) below
\(\kappa_{\mathrm{old}}/5\), \(e\) below \(\delta/25\) and \(.001\), then
\(\zeta_{\mathrm{new}}\) below \(e/20\) and \(\kappa_{\mathrm{new}}\) for
the other use of Section~\ref{sec:F1}. Take \(a_{0}\) strictly below
\(\min(\kappa_{\mathrm{new}},e/5,\delta-19e)\), \(\beta=a_{0}/3\),
\(a=\beta/4\), \(\lambda\) sufficiently small, in particular below
\(\min(\kappa_{\mathrm{old}},\kappa_{\mathrm{new}},e/100,a/10)\). The
Section~\ref{sec:F2} little-oh in the exponent is only as \(n\) grows, with
the role multiplicity power \(J\) fixed, so this fixes the tiny size without
yet knowing \(J\).
\item Fix independent outer date counts in Section~\ref{sec:B} and
Sections~\ref{sec:H1}--\ref{sec:H3}. In Sections~\ref{sec:H1}--\ref{sec:H3}
use \(S\) slots (order \(w^{19e}\)) times the tiny parent count \(T_{1}\).
Each outer count \(T\) can be at least \(w^{10000}\). Use the calibration
Sections~\ref{sec:C1}--\ref{sec:C5} with its own polynomial parameters
separately for each \(T\). The length \(O(T^6)\) of the fine list, and every
required inverse power in the transfer of \eqref{eq:C.3}, are fixed before
the primary sampling power. In Section~\ref{sec:C5}, if temporary
initializations and their loss bounds involve a polynomial \(w^c\) per
positive threshold, choose its \(v\) large enough for the entire
\(T(O(T^6)+1)\) thresholds, both for the quadratic costs
\(O(n^{2}w^{c-2v})\) and the omitted fractions \(O(w^{c-v})\). Restarts
before success cost only primary scans times fixed polynomial powers, plus
costs strictly below quadratic in \(n\). Choose the sampling power after
bounding the number of restarts and all powers on primary scans. Then choose
the final rank threshold and the precision and dimension bounds. See
Section~\ref{sec:C5} for the inner order.
\item In Section~\ref{sec:B} the chart length, global and local bounds, tag
count and progress horizons of Section~\ref{sec:A} are fixed before \(U\),
since the packet fraction condition uses the ratio of label and site bounds,
proportional to \(n\). In Sections~\ref{sec:H1}--\ref{sec:H3} first choose
the subdate count \(V\) after the exceptional-bin exponent of
Section~\ref{sec:H1}. Now the learner count and valid horizons, with the
matching loss and ignored-list threshold of Section~\ref{sec:H3}, are again
fixed before its \(U\). In Section~\ref{sec:H3} the replay bound is \(O(n)\)
representatives per list per microbatch, thus \(n \poly(w)\) arithmetic over
all lists and microbatches. No bound of \(O(n)\) on the total number of
representatives across learners is needed. With all these parameters fixed
one can take the two \(U\)'s separately large. The powers used in
Section~\ref{sec:G4} and Section~\ref{sec:H2} to process many posts may be
chosen after those \(U\)'s.
\item In the large procedure choose the total tolerated numerical erasures
after all these replay costs. Section~\ref{sec:D1}--\ref{sec:D4} has its own
order of powers, using only the bit size and desired population savings,
uniformly over the number of panels. Terms charging per panel, prior probes,
and rectangle errors involve the last block count \(k\). For prior probes
the factor is \(N/k\), and for the other setup terms use
Section~\ref{sec:D4} and Section~\ref{sec:E1}. Choose \(k\) a sufficiently
large dyadic polynomial last. This fixes the size exponent \(G\) of
Section~\ref{sec:E1}, hence a \emph{constant} number of waves. Within one
such wave choose the number-of-batches upper exponent \(B\) of
Section~\ref{sec:E2}, then the high multiplicity threshold and \(J\). As in
Section~\ref{sec:G1}, shortening a witness list is chosen only after fixing
the bit-operation costs on one witness, which do not depend on that
shortening exponent. The Section~\ref{sec:G4} inner date count and
Section~\ref{sec:H2} word layout parameters can depend on all batch costs.
The fact that there are many stages changes a constant, not the chosen
packet horizon.
\item Each use of an existence argument with real coefficients concerns the
original instance or a finite comparison transcript. All operations of the
actual numerical subroutines are on integer, rational, or dyadic data
constructed from indices and past signs alone. The exponent on true input
magnitudes is never a resource. The non-elementary algorithmic references
used below are deterministic (in particular the exact flow algorithm in
Section~\ref{sec:A} and the individual dot-product tradeoff in
Section~\ref{sec:C4} and Section~\ref{sec:H2}). References to
\cite{korogi-pair} concern deterministic subarguments, combinatorial
statements, or motivation for which replacements are specified.

\end{itemize}

\section{Oracle access and running-time bounds}\label{sec:K}

We account for the comparisons and word operations of both parts. Associate
to each label a formal pair of indices. Give each oriented gap four original
indices, a direction and, if necessary, a sentinel flag. First-order word
tags (list names, integer ranks, group IDs) should be distinguished from
genuine gaps. Nonliteral ratios are allowed only in proofs of error counts.

\subsection{Input access}\label{sec:K1}

\begingroup\small\raggedright\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.24}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.485\linewidth}@{}}
\toprule
\textbf{Operation} & \textbf{Actual access} & \textbf{Why it suffices} \\
\midrule\endhead
Orientation, true inversions, rank selection, boundary checks, correction
sorting, merging & \(\one\), then two index comparisons & Always compares
two original labels. \\
\addlinespace[2pt]
Order and selection of signed axis contrasts & \(\two\) with a fixed index
on the other axis & A contrast is a difference of two labels, including the
zero contrast. \\
\addlinespace[2pt]
Stairs in the cutoff prior for Section~\ref{sec:B5} & \(\two\) & For ordered
differences indexed by \((i,k),(j,l)\), the entry of the implicit matrix is
the gap with positive label \((i,j)\) and negative label \((k,l)\). One may
reverse both to handle negated tags. \\
\addlinespace[2pt]
Threshold maintenance, smallest tags of a list, ceilings, reports, median
filters and returned names & \(\two\) & All are original gaps or sentinels.
Internal pivots in selection are actual records. \\
\addlinespace[2pt]
Portal construction in Section~\ref{sec:E2} and its refinement & \(\two\) &
The portal distances themselves never need evaluation. The vertex keys are
individual axis contrasts. The chosen lower and upper names are actual gaps.
\\
\addlinespace[2pt]
Marker, ordinal and local predictions & Integer operations & The
coefficients are computed from past comparison signs or by incidence
matrices. At no point is the unknown input vector used in an algebraic
product. \\
\addlinespace[2pt]
Testing duty applicability & No access & A pressure or demand tag is a
signed gap. The unobserved multiplication of the unknown cutoff by a
positive or negative factor is covered by the rollback proof. Exact checks
compare the gap to an unscaled actual threshold. \\
\addlinespace[2pt]
Word and bit accesses to arithmetic data & On constructed integers only &
Typical high precision is \(\poly(w)\) bits. The potentially very large
analysis-only tuple alphabets in Sections~\ref{sec:F1}--\ref{sec:F3} are
never built. Each actual short table is enumerated from its finite index
fields. \\
\addlinespace[2pt]
\bottomrule
\end{longtable}\endgroup

On equality in \(\two\), compare the signed differences of the first
coordinates, then those of the second coordinates. These can both vanish, in
which case the two gaps are equal. Use extra record numbers only to order
copies in a list, never to force a strict separation of equal mathematical
gaps at a cutoff. On equality to a threshold in
Sections~\ref{sec:H1}--\ref{sec:H3}, use its pressure when no earlier
authorized stop is required.

\subsection{Verification of the computed order}\label{sec:K2}

\begin{itemize}
\item No value returned as an upper name can be below its gap, and no exact
bracket can be incorrect. \(\two\) at the actual boundaries is mandatory. A
multiplicative \emph{quality} guarantee for the upper name may fail.
Section~\ref{sec:H2} treats a shortened prefix as eligible through its upper
pressure, independently of that quality. A shortened direct complaint
receives only the pressure designation. Bounds on the outliers thus charge
time and cannot introduce an inversion.
\item When a predicted group list in Section~\ref{sec:B} has wrong entries,
heaped group boundaries are checked with \(\one\). An inversion removed here
is an actual inversion. A discrepancy between numerical order and the
computed grouping can be paid for by a bad entry of
Sections~\ref{sec:D1}--\ref{sec:D4}, since reported pairs are disjoint. The
proof's deletion of numerical mistakes is never an instruction to recover
their unknown identities. The final surviving groups have true cross-group
order.
\item In the small procedure a posting may be completely invalid, including
after a sequence with invalid cutoffs. First and last boundary tests are
actual \(\one\) queries. On a failed insertion or a split complaint sort the
whole stopped task directly. Successful insertions give the true order even
if the proposed split violated the model. Model validity is used to identify
violated eligible duties on replays, and consequently to bound the number of
stopped tasks.
\item Every exclusion of a whole label or task has an explicit path to
direct comparison sorting or merging. Analytic deletions in
Sections~\ref{sec:F1}--\ref{sec:F3} do not remove input labels. Repeated
numerical values are kept with all their original indices.

\end{itemize}
\subsection{Major budgets}\label{sec:K3}

The following entries count the whole procedure unless the entry specifies
its own volume. A fixed constant number of applications of a procedure is
harmless.

\begingroup\small\raggedright\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.24}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.66\linewidth}@{}}
\toprule
\textbf{Work} & \textbf{Bound and payment} \\
\midrule\endhead
Thinning and calibration & One direct-address setup and flag cost \(O(N)\).
Primary scans \(M=\Theta(N/P)\) multiplied by a fixed polynomial chosen
before \(P\). The searches in Section~\ref{sec:C4} add \(O(N
\poly(w)/r_*^c)\) work with \(r_*\) chosen last there. Temporary square
costs are covered by \(v\) as in Section~\ref{sec:C5}. Other costs save a
fixed power of \(n\). \\
\addlinespace[2pt]
Learners, formation of forecasts, exact training on matching representatives
& \(n^{1+o(1)}\) times fixed polynomials. On raw admissions
Section~\ref{sec:B5} and Section~\ref{sec:H3} only fixed low powers of \(w\)
are needed. Total ordinary admissions fit even at their caps. Exact checks
on extra erased numerical pairs are paid by the accuracy requested in
Sections~\ref{sec:D1}--\ref{sec:D4}. \\
\addlinespace[2pt]
Prior staircase probes & \(O(N/k)\) per probe and \(O(Nw/k)\) once. Choose
\(k\) after bounding the probes. \\
\addlinespace[2pt]
Entire panel computation & Sections~\ref{sec:D1}--\ref{sec:D4} take linear
time in each full product, using the same \(w\) for all, with constants
independent of the last dyadic panel count. Summing their areas gives \(N\).
The extra \(n\)-scale terms save a fixed power even after multiplication by
a polynomial in \(w\). \\
\addlinespace[2pt]
Calendar construction and independent groups & Linear scans and packing plus
\(n^{2-c}\poly(w)\) for absolute \(c>0\). Extra calls to schedule subsets
are on disjoint labels at each scheduling level. \\
\addlinespace[2pt]
Fresh witnesses and static tags & Sum of geometric pass lengths \(O(N)\),
plus \(O(n b R L \log w)\) with \(b=\lceil n/w^\delta \rceil\) and
\(RL=O(w^{19e})\). The Section~\ref{sec:G1} leverage scans use \(n/w^M\) per
site with \(M\) chosen after their individual costs. \\
\addlinespace[2pt]
Sections~\ref{sec:G2}--\ref{sec:G4} searches and fine classifiers & Linear
per request, including radix joins and actual \(\two\) checks, plus
\(n^{1.99}\poly(w)\) and \(n^{1.8+o(1)}\) per group or posting. Additional
sorting of the sparse exceptional lists is covered by the stated savings. \\
\addlinespace[2pt]
Section~\ref{sec:H2} & \(O(N)\) actual requests, \(\poly(w)\) batches each
with additional \(O(N/w^{A'})\) cost for \(A'\) chosen after the batch
count. Each successful insertion has constantly many direct queries, and
local tree operations are on packed short names. \\
\addlinespace[2pt]
Repairs & \(O(N/T^{.026})\) date population in Section~\ref{sec:B} and
\(O(N/T^{.05})\) in Sections~\ref{sec:H1}--\ref{sec:H3} (with separate
values of \(T\)). \(O((N/T^{.1}+N/w^a)g \log w)\) for tiny complaints.
Remaining exclusions are Section~\ref{sec:E1}'s spectral budgets or
explicitly bounded sparse sets. \\
\addlinespace[2pt]
Final order & Sampling and merging in Section~\ref{sec:E1} takes linear
time. The number of tiny waves can depend on fixed exponents, including
\(k\)'s exponent, and is independent of \(n\). Output is exactly \(N\) index
pairs. \\
\addlinespace[2pt]
\bottomrule
\end{longtable}\endgroup

All stated arithmetic on numbers of \(\poly(w)\) bits, including matrix
denominators, weights, rounding tolerances and LLL, is charged on arrays of
words. The number of addresses accessed in any individual case is at most
the number of allocated or computed entries in these budgets. A sufficiently
large constant in the word definition suffices throughout.

\subsection{Explicit slack for the most delicate subquadratic estimates}\label{sec:K4}

Here are possible conservative exponent choices for the inner matrix
calculations. For \(b=.0002\) in Section~\ref{sec:C3} take \(t=b/10000\) as
the maximum thinning exponent in Section~\ref{sec:C2}, then \(d=t/50\) as a
target bound for numerical operator degrees and \(e=t/100\) as the allowed
overhead exponent. Use \(d/4\) internally in the sparsifier and for
individual mean graphs to leave room for fixed powers of \(w\) in combining
lists.

In Section~\ref{sec:C2.1} the overhead \(n^{O(k)}\) can for example use
\(20k\) with \(\log\) powers separated. The entering dimensions are
\(O(n^{.535+k})\) at most, and the number of merges of size \(O(r)\) is
\(O(n/r)\). There are \(O(\sqrt{K})\) sign choices per merge. \(O(K+w)\)
Taylor products of \(O((K+w)\poly(w))\)-bit entries, even with quadratic
arithmetic in the bit lengths, cost \(O(K^{3} \poly(w))\) times the small
matrix product count, or times the number of touched scalar locations at
that merge. Denominators of powers are common up to a degree-dependent
scaling. Sparse outer products use \(O(K)\) extra work per incidence. Hence,
with the thin inverse and product as in Section~\ref{sec:C2.1}, the stated
\(20k\) is conservative. Use \(k=e/1000\) in the first reduction. The
preliminary thin dimensions after combining \(J_{0}\) selections are below
\(n^{.54}\). \(n(n^{.54})^{1.81}=n^{1.9774}\). Even allowing logarithmic
factors, the preliminary reduction is within \((m+n^{1.98})n^e\). Its number
of retained neighbors per vertex per layer is \(n^{.47+k/100+o(1)}\).

For Section~\ref{sec:C2.4} take \(\sigma\) below both \(10^{-7}\) and one
thousandth of its internal \(d\). Use \(l=\lceil 8/\sigma \rceil\) and any
fixed even \(q>6/\sigma\). Including the \(J_{2}\) steps, sparse power and
gradient counts have exponents \(\le 1.991+16\sigma+o(1)<1.993\). The
principal power argument allows \(c_{1}=\sigma/(4\cdot 2^l)\), leaving room
for constants and the tail. For the light part of each \(A S_i\)
multiplication the input list has \(O(n^{1.981})\) entries and nominal
degree at least \(\Omega(n^{.51})\). Apply Section~\ref{sec:C2.1} with
\(k'=10^{-6}\), giving inner rank \(\le n^{.49+k'+o(1)}\). Including all
\(\log\) factors and a fixed number of powers this costs below \(n^{1.99}\).
The resulting approximation to \(A^h\), \(h\) even and \(\ge 2/c_{1}\), has
error at most \(n^{-k'/20}\). The ridge and spectral-power calculation can
use \(c_{2}=k'/(100h)\). Choosing \(\beta\) below
\(\min(c_{2}/100,d/100,10^{-5})\) leaves the final time below \(n^{1.996}\).
All dimensions and powers here are constants or fixed powers with respect to
\(n\), including the very large constant \(h\). Thus the input size \(O(M
\poly(w)/n^t)\) multiplied by \(n^e\) still has a fixed exponent saving.
These choices are far too large or small for an efficient practical
algorithm.

In Section~\ref{sec:C3} the local certificate time has exponent \(\le
2-b/2+5d+o(1)\). For the weighted selection, the light-column term has
exponent at most \(2-.99b+1.04b-.10b+o(1)=2-.05b+o(1)\). The heavy-column
term uses \(2-.89b+.8424b+o(1)=2-.0476b+o(1)\). Small direct eliminations,
trace tables and rotations fit below \(1+100b+o(1)\). The variable-rate
search of Section~\ref{sec:C4} is used only for \(r>r_*\) and uses
\(a<t/(3b)\). Thus its thinning never asks for \(J>n^t\). For the
dot-product formula use \(D=4^m\le n^{3b}\), \(L=30m\). In particular
\(10^L\le n^{90b \log_4 10}<n^{.04}\) and \(\sqrt{K} s\le 10^L\), so the
tiling fits. For any fixed \(a\) here the positive tradeoff exponent \(c\) of
Section~\ref{sec:C4} may be tiny, but it is fixed before the polynomial
\(r_*\) is chosen.

\section{Repeated indices and exceptional comparisons}\label{sec:L}

\subsection{Medium crossing multiplicities}\label{sec:L1}

Take odd \(r,d\), \(n=2rd\). Denote the two halves of the indices on either
axis by copies of \(Z_r\) times \(Z_d\). In the first halves choose
\(i=(a,u)\), \(j=(b,v)\) and in the second halves \(k=(a+b,u)\),
\(l=(a+2b,u+2v)\). Pair the labels \((i,j),(k,l)\) and put this comparison
in batch \(t=u+v \bmod d\). There are \(n^{2}/4\) comparisons, every
participating label occurs once, and every active site has \(r\) occurrences
in every batch. Yet the pair \(i,k\) has total multiplicity \(d\) whenever
compatible and every two-role pair has multiplicity at most one in each
batch. Indeed solving the displayed equations uses only subtraction and the
invertibility of 2. If \(d\) is \((\log n)^p\) up to rounding for a fixed
but large \(p\), a method requiring global crossing counts at most \((\log
n)^\kappa\) with \(\kappa<p\) would lose almost the entire list.
Independently permuting the \(v\)'s among the batches at each \(i,k\) does
not change this obstruction. Nothing in an upper bound on the total number
of loads at a site excludes it.

We use this example only to count multiplicities. \(H\) is free to schedule
the tasks it has to sort, and need not support a prescribed hostile
chronological order. It cannot assume that rearranging batches changes total
crossing counts. Here is the quantitative check for the actual proof, for
arbitrary input coordinates and for the corresponding general family with
crossing counts at most \(w^J\).

\smallskip\noindent\textbf{(1)} In Section~\ref{sec:E2} the high case tests
only within a batch. Any remaining pair therefore has count \(\le w^J\) with
\(J\) fixed after the batch bound. A crossing pair can have multiplicity
much greater than \(w^\kappa\), including in the example. There is no
discard for being in this intermediate range.
\smallskip\noindent\textbf{(2)} In Section~\ref{sec:F1} with unit partner
cap after scaling, the lower size \(d_{0}/D\) of a surviving marker can be
as small as \(n/w^{5\kappa+J}\). This affects the \emph{logarithm} of the
ratio of sizes, total variation mixing after the first move, and the length
of the barrier parameter range. Each costs \(O_{J,\kappa}(\log w)\) times a
fixed power of \(w^\kappa\). At a site with many registrations in a band,
pigeonhole loses \(2^{C_J}\) times \(D/d_{0}\). Choose the constant \(C_J\)
after \(J\). \eqref{eq:F.3} is \(w^{-\kappa C_J/2+O(\kappa)}\) on a
half-size subset, beating that loss normalized by \(n\). This does not
introduce a factor \(w^{\kappa C_J}\) in the branching base. There are only
\(O_{J,\kappa}(\log w)\) memberships.
\smallskip\noindent\textbf{(3)} The bound used at a split of the branching
process, and the column sums in the bilinear operator of
Section~\ref{sec:F2}, both use pairs on the \emph{same} side of a row, never
the two-role cap \(D\). In both places it is one after normalization. Thus
the coefficient bounds in Section~\ref{sec:F2} grow by a factor
\(w^{O(\kappa)+o(1)}\) per degree with the absolute constant in
\(O(\kappa)\) independent of \(J\). The interpolation tuple alphabet needs
\(O_{J,\kappa}(\log w)\) bits, even though the number of letters has an
exponent depending on \(J\). Its length is bounded by a fixed power of the
small factor. The ordinary smoothing tuple uses \(O(w)\) bits per site and
only \(w^{1+O(\kappa)+o(1)}\) slots. In the minor calculation a \(\log n\)
charge is incurred on the specified rows, not on all the generators. These
are the points needed for the \(w^{2+\zeta}\) bit height.
\smallskip\noindent\textbf{(4)} In Section~\ref{sec:G2} the rare-site
reconstruction before the LLL argument uses a constant number of rounds
depending on \(J\). It multiplies the length and height by constants
depending on \(J\). Its explicitly named price symbols number \(\poly(w)\).
The number of colors after this reconstruction is at most
\(2^{O_{J,\kappa}((\log w)^{2})}\) and still smaller than \(2^{w^\zeta}\).
In Section~\ref{sec:F3} the median-order bisection depth is \(O_J(\log w)\).
In Section~\ref{sec:E2} the copied global IDs have \(O_J(\log w)\) bits and
the contribution of a boundary chunk to an actual charge is \(\le
O(nw^{-60}+w^J)\). This small contribution must be estimated on the actual
light occurrences rather than all potential pairs.
\smallskip\noindent\textbf{(5)} Larger polynomial powers depending on \(J\)
really do occur in Section~\ref{sec:G1}'s ordinary inversions,
Section~\ref{sec:G4}'s first multiplicative factor, the last peeling of
Section~\ref{sec:G4} and the number of posts. They occur only in costs with
a power saving, in selection parameters chosen after the batch count, or in
the amplified tolerances of Section~\ref{sec:G4}, which return a
\emph{constant} quality to Sections~\ref{sec:H1}--\ref{sec:H3}. In
particular the outer and inner calendars of
Sections~\ref{sec:H1}--\ref{sec:H3} do not have to dominate the exponent
\(J\). This prevents a circular choice of the number of forecasts.

\subsection{A false early localization and a far insertion}\label{sec:L2}

For arbitrary sorted gap thresholds \(a_{1}<\cdots<a_d\), a trusted upper
name \(s\) can sit above many intervening thresholds, including the true
stopping threshold. One cannot treat it as the true last threshold and to
infer a lower duty below it. Likewise one cannot assume a centered-residue
direction test on adjacent pivots correctly directs a new label far outside
those pivots. The following details avoid these two inferences.

A direct shortened consultation in Sections~\ref{sec:H1}--\ref{sec:H3}
inspects only weak fields ending at the upper pressure, or an earlier
applicable marker stop. If the marker stop is earlier, its gap comparison
can be made directly. If it is later than \(s\) in the descending traversal,
all inspected fields still precede it. The eligibility cut is consequently
sound even on the exceptional records of Section~\ref{sec:G4}. The direct
special stop has only an upper pressure designation. Either weak failure at
the actual consultation gives a different genuine row, or nonprotection
implies a violation of that pressure test, which is guaranteed valid only if
its actual tag is an inlier. A loose upper does not establish anything about
a demand at a lower threshold. The exceptional special count \(O(N/w^a)\)
must be kept outside the outer admission cap since that cap is much smaller.

For the indirect check one needs only the implication below. For any
protected true oriented pair there exists a digit \(t\) with true rounded
increment in \([1-\eta/10,A+1]\) such that at each earlier digit the
increment lies in \([-2\eta,A+1]\). Use the first earlier strict positive
rank bit if one exists, so later bits of that rank are immaterial. If all
circular distances before \(p\) are \(<1/2\) then \(t\ge p\). If the
centered increment at \(p\) is outside \([-2\eta,A+1]\) the pair cannot have
this protection, since all protected increments through \(t\) are centered
automatically. This is a condition on the reported pair, which may be
different from the pair queried at the reached leaf.

The stored checked arcs in Section~\ref{sec:H2} use weaker information. At
their digit the centered increment lies between \(\delta/(2(D+1))\) and
\(A+1\), and only \emph{distances} below \(\delta\) are guaranteed before
it, even if the last unbounded demand wrapped. These facts are sufficient on
the path from the reached leaf through the run of later splits. The wide
direct check gives \(\theta/(2(D+1))\) as the positive lower bound with
\(\theta=1/10\), and the drift of up to \(g\) earlier adjacencies costs at
most \(g\delta\), strictly less than that bound minus \(2\eta\). At the
divergence with the neighboring run the increment \(c\) is \(>4\eta\), so
adding a hypothetical protected increment \(\ge-2\eta\) gives one \(>c/2\).
The total is below \(Q/2\). This contradicts the already observed direction.
In the reflected case the upper bound \(2\eta\) alone contradicts the right
decision. Neither case asserts the direction was globally correct. If weak
validity in any of the consulted arcs fails, Section~\ref{sec:H3} replays
the whole task of that representative and can issue a bottom complaint
instead. A site matching on the reported pair alone would not justify this
replacement.

\subsection{Repeated endpoints and contaminated training records}\label{sec:L3}

In the calibration a row such as \((i,j)-(i,l)\) has four occurrences even
though its site-space linear form is just \(y_j-y_l\). There is no same-side
repetition. For a preserved part containing \(i\) the internal edge is a
loop, as \(j\) and \(l\) must both lie outside the part. A preserved part
may instead contain \(j\) and \(l\), in which case the internal edge
connects them. In all energy calculations the two equal occurrences enter
with their two signs. For example the terms of Section~\ref{sec:F2}
\eqref{eq:F.5} at \(i\) have common multiplier \(G_j=G_l\), and opposite
factors \(d_j-d_l\) and \(d_l-d_j\). At \(i\) the cancellation is exact. The
\(Z\)-matrix approximation in Section~\ref{sec:C2} retains the diagonal
interactions of opposite signs, including these repeated endpoints. Only the
same-side partners contribute to the removed interaction estimate there.

For the booking flow in Section~\ref{sec:C5} a live stub at \(j\) may have
\(i\) as both a prospective recipient and its own same-side partner. On
entry of \(i\) convert the booking first, release the other booking, erase
the now double live edge and replace its receipt, restoring exactly one unit
of excess at \(j\). This costs one replacement, and the absorption already
made on entry remains. A frozen sending site instead keeps the irrevocable
shipment, converted just once. A row can incur a replacement only on its
first loss as a live edge. At outside sites use the original corresponding
incidence lists, not just the already canceled coefficient of that index. In
the slope matching and Section~\ref{sec:H3} replay, distinct \emph{original}
sites of a task are marked once. Multiple uses within one row increase the
local operator norm by at most the constant row-length factor. For
Section~\ref{sec:F3},Sections~\ref{sec:G1}--\ref{sec:G4} the four roles are
separate unknown copies, even when the true input happens to give them equal
numeric values. All existence claims there can be evaluated at those true
values.

Arbitrarily contaminated scale estimates are allowed in the learning proof.
For a single-cutoff learner the history used for a posting is the copy with
index \(i\) in Section~\ref{sec:A6}. Any contamination of that copy makes
its internal maximum \(c_i\) larger than the hidden cutoff. No chain ending
at length \(k\) with maximum at or below the cutoff can be contaminated,
because at each extension the stored posting was exactly that of the
extended copy. This is the only inference from algorithmic validity to the
ordered-tag count, so the induction does not suppose that the current
predictor was trained correctly. If an inadmissible packet carries the full
mass \(x\) of a strict list, its selected prefix of size \(\lceil
\varepsilon x\rceil\) included a tag above the unknown cutoff, which bounds
the individual inliers by \(<\varepsilon x\). The bottom override also uses
full mass but is always ordered below the cutoff. Including its artificial
mass in the potential bound gives \(B_w\le
O(\varepsilon)(B_w+3N)+\poly(w)N/U\) with an absolute leading constant. Thus
the extra mass can be absorbed into the left side. The mandatory
positive-price case, a reversal, and a wrong wide upper are charged by
different steps. In particular no bound on inliers of the lower demand is
inferred from a wrong upper.

\clearpage
\bookmarksetup{startatroot}
\renewcommand{\runningpart}{References}
\medskip
\phantomsection

\end{document}